\documentclass[11pt]{article}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.85in,bottom=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{float}
\usepackage{etoolbox}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc,decorations.pathreplacing}
\usepackage[most]{tcolorbox}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={An infinite family of five-party quantum entropy inequalities, and five more with fixed factors}}
\allowdisplaybreaks
\setlist{itemsep=3pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}   % so that "(3)" is always a step and "(8.3)" an equation

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Mat}{\operatorname{mat}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\braket}[2]{\langle #1|#2\rangle}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bignorm}[1]{\bigl\lVert #1\bigr\rVert}
\newcommand{\Bignorm}[1]{\Bigl\lVert #1\Bigr\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\lel}{\lesssim}
\newcommand{\Lc}[2]{\mathcal L_{#1}(#2)}          % class of operators with exponent at most ...
\newcommand{\Rbar}{\bar R}

\newcommand{\Uh}{\hat U}
\newcommand{\Vh}{\hat V}
\newcommand{\Wp}[2]{W_{#1\to #2}}                 % preparation
\newcommand{\Wc}[2]{W^{\mathrm{cut}}_{#1\to #2}}  % preparation followed by the soft cut
\newcommand{\Wcd}[2]{W^{\mathrm{cut}\,\dagger}_{#1\to #2}} % its adjoint
\newcommand{\til}[1]{\widetilde{#1}}              % index of B_2 moved to the input B
\newcommand{\Env}{\mathcal E}                     % the operator Tr_{B_1} W W^dagger on the environment

\newcommand{\Sp}[1]{S_\psi(#1)}
\newcommand{\Spc}[2]{S_\psi(#1|#2)}
\newcommand{\Ip}[2]{I_\psi(#1{:}#2)}
\newcommand{\Ipc}[3]{I_\psi(#1{:}#2\,|\,#3)}
\newcommand{\Sx}[1]{S_\xi(#1)}
\newcommand{\Sxc}[2]{S_\xi(#1|#2)}
\newcommand{\Ixc}[3]{I_\xi(#1{:}#2\,|\,#3)}

\definecolor{whyc}{HTML}{34506A}
\definecolor{envc}{HTML}{8A4716}
\definecolor{prepc}{HTML}{136D71}
\definecolor{testc}{HTML}{394793}
\definecolor{badc}{HTML}{9B2226}
\newlist{steps}{enumerate}{1}
\setlist[steps]{label=\textbf{(\arabic*)},leftmargin=2.7em,labelsep=.6em,itemsep=3pt,topsep=3pt}
\newcommand{\why}[1]{\par\nobreak{\small\leavevmode\color{whyc}\textit{Reason.}\ #1\par}}
\newcommand{\whyend}[1]{\par\nobreak{\small\leavevmode\color{whyc}\textit{Reason.}\ #1\normalcolor\normalsize\qedhere\par}}
\newcommand{\proofpart}[1]{\par\Needspace{5\baselineskip}\smallskip\noindent\emph{#1}\ }

\newcommand{\rulelabel}[1]{\phantomsection\label{r:#1}}
\newcommand{\ru}[1]{\hyperref[r:#1]{\textup{\textsf{#1}}}}
\newcommand{\factstatement}[2]{\par\medskip\noindent\rulelabel{#1}\textbf{\textsf{#1}}\quad #2\par}
\newcommand{\factproof}[1]{\nobreak{\small\leavevmode\color{whyc}\textit{Proof.}\ #1\par}}
\newcommand{\factexample}[1]{{\small\textit{Example.}\ #1\par}}
\newcommand{\fact}[4]{\factstatement{#1}{#2}\factproof{#3}\factexample{#4}}

\newtcolorbox{mistake}{enhanced,colback=badc!4,colframe=badc!70,boxrule=.5pt,arc=1.5pt,
  left=6pt,right=6pt,top=3pt,bottom=3pt,title={Common mistake},
  fonttitle=\bfseries\small,coltitle=white,before skip=9pt,after skip=9pt}
\newtcolorbox{watch}{enhanced,colback=badc!4,colframe=badc!70,boxrule=.5pt,arc=1.5pt,
  left=6pt,right=6pt,top=3pt,bottom=3pt,title={A point to watch},
  fonttitle=\bfseries\small,coltitle=white,before skip=9pt,after skip=9pt}
\newtcolorbox{remember}{enhanced,colback=testc!4,colframe=testc!60,boxrule=.5pt,arc=1.5pt,
  left=6pt,right=6pt,top=3pt,bottom=3pt,title={What to remember, and where it is used},
  fonttitle=\bfseries\small,coltitle=white,before skip=9pt,after skip=9pt}
\newtcolorbox{numbers}{breakable,enhanced,colback=black!3,colframe=black!50,boxrule=.5pt,arc=1.5pt,
  left=6pt,right=6pt,top=3pt,bottom=3pt,title={Numbers for the examples},
  fonttitle=\bfseries\small,coltitle=white,before skip=9pt,after skip=9pt}
\newtcolorbox{mainbox}{enhanced,colback=prepc!4,colframe=prepc!70,boxrule=.7pt,arc=1.5pt,
  left=8pt,right=8pt,top=4pt,bottom=4pt,before skip=9pt,after skip=9pt}

\tikzset{
  wire/.style={draw=black!75,line width=.6pt},
  flow/.style={wire,-{Stealth[length=1.8mm]}},
  make/.style={draw=prepc,fill=prepc!7,rounded corners=2pt,line width=.7pt},
  gate/.style={draw=testc,fill=testc!7,rounded corners=2pt,line width=.7pt},
  envw/.style={draw=envc,line width=.6pt,-{Stealth[length=1.8mm]}},
  note/.style={font=\small},
  every node/.style={font=\small}}

\newcommand{\outpar}[2]{\par\addvspace{3.5pt plus 1.5pt minus 1pt}\noindent\textbf{#1}\ {\small[#2]}\quad\ignorespaces}

\newcounter{question}
\newcommand{\question}[2]{\refstepcounter{question}\label{#2}\par\medskip\noindent\textbf{Question \thequestion. #1}\par\nobreak\noindent\ignorespaces}

\makeatletter
\patchcmd{\l@section}{1.5em}{2.1em}{}{}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{2.1em}{2.9em}}
\makeatother

\newcommand{\PhE}{\Phi_{\mathrm E}}
\newcommand{\PhN}{\Phi_{\mathrm N}}

\title{An infinite family of five-party quantum entropy inequalities, \\ and five more with fixed factors\\[6pt]
\large Proved step by step, for readers who know linear algebra\\ and what a quantum state is}
\author{Draft prepared by Opus 5.6 for Alexey~Milekhin and Fedor~Popov}
\date{4 January 2027}

\begin{document}
\maketitle

\begin{abstract}
\noindent
We prove infinitely many new linear inequalities for the entropies of
five-party quantum states: an infinite family, four more with fixed coefficients, and one that
is strictly stronger than the recent inequality of Berta, Fanizza and
Fraser (BFF). None of them follows from strong subadditivity, weak
monotonicity and the five-party inequalities of BFF. They are also
independent of each other: no member of the family follows from the
other members, none of the four follows from the other three, and
neither the family, nor the four, nor the last inequality follows from
the rest. No finite list of linear inequalities can replace the family.
\end{abstract}

\tableofcontents
\bigskip

\clearpage
\section{Introduction}\label{s:intro}

\subsection{The question}\label{ss:question}

Five quantum systems $A,B,C,D,X$ are in a joint state $\rho$. It may be any state, pure or mixed. For a block $J$ of these systems let $\rho_J$ be the state of $J$ alone, and let
\[
S(J)=-\Tr\rho_J\log_2\rho_J
\]
be its entropy, in bits. It counts what is not known: $0$ for a pure state, $1$ for a fair random bit. For disjoint blocks $U,V,W$ put
\begin{align*}
S(U|V)&=S(UV)-S(V)&&\text{how uncertain $U$ is if one holds $V$,}\\
I(U{:}V)&=S(U)+S(V)-S(UV)&&\text{what $U$ and $V$ know about each other,}\\
I(U{:}V|W)&=S(UW)+S(VW)-S(W)-S(UVW)&&\text{the same, if $W$ is already known.}
\end{align*}
$UV$ means the two blocks together. Which inequalities hold between these numbers, for \emph{every} state? Strong subadditivity says that $I(U{:}V|W)\ge0$. As far as we know, until December 2026 nothing else was known for all states of five systems, apart from its consequences.

Look at four of the systems. The same information can be counted twice: if $A,B,C,D$ all hold a copy of the same random bit, then $I(A{:}D)=1$ and $I(B{:}C)=1$, but the pair $AD$ and the pair $BC$ know only one bit about each other. So
\[
I(A{:}D)+I(B{:}C)=2\qquad\text{and}\qquad I(AD{:}BC)=1 ,\quad I(AB{:}CD)=1 .
\]
How much can be counted twice? One can compare the sum $I(A{:}D)+I(B{:}C)$ with $I(AD{:}BC)$, or with $I(AB{:}CD)$. This text contains bounds for both. (The first difference can also be positive for another reason. If only $A$ and $D$ hold the bit, nothing is counted twice, but the sum is $1$ and $I(AD{:}BC)=0$. In the theorem the terms with $u$ and $t$ pay for this.) The first comparison leads to an infinite family of inequalities, and the second one to four inequalities with fixed factors and to one more, which is never weaker than the inequality of \cite{BFF}. (The question for $I(AB{:}CD)$ and the example are from the introduction of \cite{BFF}. The comparison with $I(AD{:}BC)$ is not.)

\subsection{The numbers that occur}\label{ss:answer}

All of them are $\ge0$; this is strong subadditivity. To write them in a short way we add a sixth system $Y$ such that the state of all six systems is pure. This is always possible. (If the state of the five systems is already pure, $Y$ is \emph{empty}: a system of dimension one, with the entropy $0$.) $Y$ is only a convenient way of writing: in a pure state a block and its complement have the same entropy, so every entropy with $Y$ is an entropy of some of the five systems. In Sections~\ref{ss:writtenintro}, \ref{ss:fixedintro} and \ref{ss:fourthintro} the theorems are also written without $Y$.
\begin{center}
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}l@{\ }l@{\quad}>{\raggedright\arraybackslash}p{0.52\linewidth}@{}}
$r$&$=I(B{:}C)$,\ \ $s=I(A{:}D)$&the two pairs\\
$z$&$=I(AB{:}CD)$&what $AB$ and $CD$ know about each other\\
&$I(X{:}Y)$&what $X$ and $Y$ know about each other\\
$u$&$=I(B{:}AC|X)+I(A{:}BD|Y)$&what $B$ and $AC$ share beyond what $X$ knows, and the same for $A$, $BD$ and $Y$\\
$t$&$=I(D{:}AC|B)+I(C{:}BD|A)$&the same for $D$, $AC$, $B$ and for $C$, $BD$, $A$\\
$P$&$=I(A{:}B|C)+I(A{:}B|D)$&four more terms of this kind\\
&$\quad+\,I(X{:}DY|B)+I(Y{:}CX|A)$&\\
$a$&$=I(A{:}BY|D)+I(D{:}CX|A)$&what $A$ and $BY$ share beyond what $D$ knows, and what $D$ and $CX$ share beyond what $A$ knows\\
$b$&$=I(B{:}AX|C)+I(C{:}DY|B)$&the same for the pair $BC$
\end{tabular}
\end{center}
To understand $a$ and $b$, put the six systems on two sides, $A,C,X$ on one side and $B,D,Y$ on the other one. The pair $AD$ connects the two sides, and so does the pair $BC$. $a$ measures how much of the connections of $A$ and of $D$ with the other side goes past this pair. If $A$ has to do with $B$ and $Y$ only through $D$, and $D$ with $C$ and $X$ only through $A$, then $a=0$. $b$ is the same number for $B$ and $C$.

\subsection{First result: the family}\label{ss:familyintro}

\begin{mainbox}
\begin{theorem}[the family]\label{t:main1}
For every state of five finite-dimensional systems $A,B,C,D,X$, with purifying system $Y$, and for every $M=1,2,3,\dots$
\begin{equation}
I(A{:}D)+I(B{:}C)\ \le\ I(AD{:}BC)+I(X{:}Y)+P+u+2t+(2M-1)\,a+3^{1-M}\,b .\tag{E$_M$}\label{EM}
\end{equation}
\end{theorem}
\end{mainbox}

\emph{In words.} Suppose that $u$, $t$, $P$, $a$ and $b$ vanish. Then the theorem says
\[
I(A{:}D)+I(B{:}C)\le I(AD{:}BC)+I(X{:}Y) .
\]
Here is the reason in the simplest case. Let the information that $A$ and $D$ share be a random bit. $t=0$ means that $B$ knows everything that $D$ shares with $AC$. So $B$ knows the bit, too, and it counts in $I(AD{:}BC)$. $u=0$ means that $X$ knows everything that $B$ shares with $AC$, and that $Y$ knows everything that $A$ shares with $BD$. So both $X$ and $Y$ know the bit, and it counts in $I(X{:}Y)$, too. So it counts twice on the right side. On the left side it counts at most twice. For quantum systems there may be no such bit, because shared quantum information cannot always be written down as a label. So a different proof is needed.

\emph{What does $M$ do?} Each $M$ gives a true inequality for every state. Only the factors of $a$ and $b$ change:
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}\toprule
$M$&$1$&$2$&$3$&$4$&$5$&\dots\\\midrule
factor of $a$&$1$&$3$&$5$&$7$&$9$&$2M-1$\\
factor of $b$&$1$&$\frac13$&$\frac19$&$\frac1{27}$&$\frac1{81}$&$3^{1-M}$\\\bottomrule
\end{tabular}
\end{center}
So one can almost remove $b$ and pay more for $a$. If $b$ is much larger than $a$, a larger $M$ gives a better bound. (If $a$ is the larger one, exchange the names $A\leftrightarrow B$, $C\leftrightarrow D$, $X\leftrightarrow Y$. Then $a$ and $b$ change their places, and everything else stays as it is.) With the best $M$ for given $a>0$ and $b$ the last two terms are at most
\begin{equation}\label{e:formulaintro}
2a\,\Bigl[1+\log_3\Bigl(1+\frac ba\Bigr)\Bigr] .
\end{equation}
With this formula one does not have to choose $M$ (Corollary~\ref{c:formula}), and $b$ enters only through a logarithm. For $a=0$ both terms disappear, for every $b$.

\subsection{The family written out}\label{ss:writtenintro}

Here is the same theorem without $Y$ and without abbreviations. In this form it can be evaluated directly on a state of the five systems:
\begin{equation}\label{EMout}
\begin{aligned}
I(A{:}D)+I(B{:}C)\ \le\ &I(AD{:}BC)+S(X)+S(X|ABCD)\\
&+I(A{:}B|C)+I(A{:}B|D)+S(X|B)+S(X|AC)\\
&+S(CX|A)+S(CX|BD)+I(B{:}AC|X)+I(A{:}BD|CX)\\
&+2\bigl[\,I(D{:}AC|B)+I(C{:}BD|A)\,\bigr]\\
&+(2M-1)\bigl[\,S(A|D)+S(A|CX)+I(D{:}CX|A)\,\bigr]\\
&+3^{1-M}\bigl[\,S(C|B)+S(C|AX)+I(B{:}AX|C)\,\bigr] .
\end{aligned}
\end{equation}
Single terms such as $S(X|B)$ can be negative. But the sums $S(X)+S(X|ABCD)=I(X{:}Y)$, $S(X|B)+S(X|AC)=I(X{:}DY|B)$, $S(CX|A)+S(CX|BD)=I(Y{:}CX|A)$, $S(A|D)+S(A|CX)=I(A{:}BY|D)$ and $S(C|B)+S(C|AX)=I(C{:}DY|B)$ cannot.

If one inserts the definitions, only plain entropies are left. Multiplied by $3^{M-1}$ the inequality has integer factors. For $M=1$ it is
\begin{equation}\label{E1plain}
\begin{aligned}
&5\,[S(A)+S(B)]+3\,[S(C)+S(D)]+S(AX)+2\,S(CX)\\
&\quad+S(ACDX)+2\,S(ABCX)+6\,S(ABCD)\\
&\quad\le\ 5\,[S(AD)+S(BC)]+2\,[S(AC)+S(BD)]+2\,[S(BX)+S(BCDX)]\\
&\quad\qquad+S(ABC)+S(ABD)+8\,S(ACX) ,
\end{aligned}
\end{equation}
for $M=2$, multiplied by $3$,
\begin{equation}\label{E2plain}
\begin{aligned}
&21\,S(A)+13\,S(B)+7\,S(C)+15\,S(D)+S(AX)+12\,S(CX)\\
&\quad+9\,S(ACDX)+4\,S(ABCX)+18\,S(ABCD)\\
&\quad\le\ 27\,S(AD)+11\,S(BC)+6\,[S(AC)+S(BD)]+6\,[S(BX)+S(BCDX)]\\
&\quad\qquad+3\,[S(ABC)+S(ABD)]+32\,S(ACX) ,
\end{aligned}
\end{equation}
and for $M=3$, multiplied by $9$,
\begin{equation}\label{E3plain}
\begin{aligned}
&81\,S(A)+37\,S(B)+19\,S(C)+63\,S(D)+S(AX)+54\,S(CX)\\
&\quad+45\,S(ACDX)+10\,S(ABCX)+54\,S(ABCD)\\
&\quad\le\ 117\,S(AD)+29\,S(BC)+18\,[S(AC)+S(BD)]+18\,[S(BX)+S(BCDX)]\\
&\quad\qquad+9\,[S(ABC)+S(ABD)]+128\,S(ACX) .
\end{aligned}
\end{equation}
The same $18$ of the $31$ entropies of the five systems occur for every $M$. The formula for all $M$ is \eqref{e:plain} in Section~\ref{ss:writtenfamily}.

\subsection{Relatives of the family}\label{ss:relatives}

The proof gives more than Theorem~\ref{t:main1}. Most of it is contained in one general theorem (Theorem~\ref{t:general}). Three other special cases are worth writing down. First, for $M=1$ one may replace $I(AD{:}BC)$ in \eqref{EM} by $z=I(AB{:}CD)$: for every state
\begin{equation}\label{e:excess0intro}
r+s-z\ \le\ I(X{:}Y)+P+u+2t+a+b .
\end{equation}
The left side $r+s-z=I(B{:}C)+I(A{:}D)-I(AB{:}CD)$ is called the \emph{excess}, as in \cite{BFF}. The other two cases need two more numbers,
\[
c=I(C{:}BY|D)+I(D{:}AX|C)\qquad\text{and}\qquad a'=I(A{:}DY|B)+I(B{:}CX|A) .
\]
They measure for the pairs $CD$ and $AB$ what $a$ and $b$ measure for $AD$ and $BC$. For every state and every $M=1,2,3,\dots$
\begin{align}
r+s-z&\le I(X{:}Y)+P+u+2t+\bigl(M-\tfrac12\bigr)(a+c)+\tfrac12\,3^{1-M}\,(b+a'),\label{e:excessintro}\\
2\,I(A{:}B)+2\,I(C{:}D)&\le z+r+s+I(X{:}Y)+P+u+2t+(2M-1)\,c+3^{1-M}\,a'.\tag{N$_M$}\label{NM}
\end{align}
The last line is a second family. If one adds $r+s$ on both sides of \eqref{EM}, then it has the same form, with the pairs $AD$ and $BC$ in the places of $CD$ and $AB$. In plain entropies \eqref{NM} for $M=1$ is \eqref{E1plain} with $S(AB)+S(CD)$ in the place of $S(AD)+S(BC)$. For every $M$ the plain form is in Lemma~\ref{l:plain}. The bounds \eqref{e:excess0intro}, and \eqref{e:excessintro} for $M=1$, are convenient but not independent: they are sums of \eqref{EM} and \eqref{NM} for $M=1$ with positive factors (Section~\ref{ss:excesschoice}).

\emph{If $b$ is large.} One can also do without $b$: \eqref{EM} remains true if $b$ is replaced by $u+t+Ma$ (end of Section~\ref{ss:elimination}). For $M=1$ this is
\[
r+s\ \le\ I(AD{:}BC)+I(X{:}Y)+P+2u+3t+2a .
\]
This last bound is also in an earlier companion text \cite{SharperForms}.

\subsection{Second result: every member is needed}\label{ss:neededintro}

Can a few members of the family replace all others? No.

A \emph{table} is a list of $31$ numbers, one for every block of the five systems. The numbers need not be the entropies of a state. For every table one can ask whether it obeys strong subadditivity, weak monotonicity ($S(U|V)+S(U|W)\ge0$; for states it follows from strong subadditivity with the help of $Y$; for a table it is a separate condition as long as one uses only blocks of the five systems, see Lemma~\ref{l:elementary}) and the inequalities \eqref{EM}. If one of these inequalities could be derived from the others by adding them, then every table that obeys the others would obey this one, too.

\begin{mainbox}
\begin{theorem}[every member is needed]\label{t:main2}
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item For every $m\ge1$ there is a table of integers that obeys strong subadditivity, weak monotonicity and \eqref{EM} for all $M\ne m$, but violates \eqref{EM} for $M=m$.
\item There is no finite list of \emph{linear} inequalities whose common solutions are exactly the tables that obey strong subadditivity, weak monotonicity and \eqref{EM} for all $M\ge1$.
\end{enumerate}
\end{theorem}
\end{mainbox}
\emph{In words.} (i) No member can be derived from strong subadditivity, weak monotonicity and the other members. (ii) The region that the family describes is not a polyhedron: it has infinitely many faces.

\emph{In which sense?} In this form each inequality is used only as it is written above. But an inequality for five systems may also be used with other names, for instance with $A$ and $C$ exchanged. With $Y$ there are $6!=720$ orders of the names. Take all inequalities that our general theorem gives, in all $720$ orders, among them \eqref{e:excess0intro}, \eqref{e:excessintro} and \eqref{NM} for all $M$. Of all these the table with the number $m$ still violates only one inequality, the member $M=m$ as it is written above. (In the list this inequality occurs more than once, because different orders can give the same inequality. For instance, the exchange $A\leftrightarrow B$, $C\leftrightarrow D$, $X\leftrightarrow Y$ maps the whole list to itself.) And (ii) remains true if all of them are used (Theorems~\ref{t:needed} and \ref{t:nolist}). The bounds without $b$ (end of Section~\ref{ss:relatives}), those of Theorems~\ref{t:main3} and \ref{t:main4} and the inequality \eqref{BFF} of Berta, Fanizza and Fraser, which is stated in Section~\ref{ss:known}, do not help either: the same table obeys them in all orders (Section~\ref{ss:meaning}). So ``needed'' means: needed among all these inequalities. In the same sense every member of the second family \eqref{NM} is needed (Sections~\ref{ss:neededN} and \ref{ss:meaning}). A stronger inequality that is not known yet could imply all members at once. The theorem does not exclude this.

\subsection{Third result: fixed factors}\label{ss:fixedintro}

The terms with $a$ and $b$ are what one pays for the small factors of the other terms. If one wants a bound for the excess $r+s-z$ by $I(X{:}Y)$, $u$, $P$ and $t$ alone, one gets the following.

\begin{mainbox}
\begin{theorem}[fixed factors]\label{t:main3}
For every state of five finite-dimensional systems $A,B,C,D,X$, with purifying system $Y$:
\begin{align}
2\max\{r,s\}-z&\ \le\ I(X{:}Y)+u+4\,P+6\,t,\tag{F3}\label{F3}\\
r+s+\tfrac12|r-s|-z&\ \le\ I(X{:}Y)+u+\tfrac92\,P+\tfrac{11}2\,t,\tag{F4}\label{F4}\\
r+s-z&\ \le\ I(X{:}Y)+u+\tfrac{11}3\,P+7\,t,\tag{F5}\label{F5}\\
2\max\{r,s\}-z&\ \le\ I(X{:}Y)+u+\tfrac{11}2\,P+\tfrac{11}2\,t.\tag{F6}\label{F6}
\end{align}
\end{theorem}
\end{mainbox}
Since $2\max\{r,s\}=r+s+|r-s|$, each left side is at least $r+s-z$. None of the four bounds follows from the other three (Section~\ref{ss:neither}). \eqref{F3} has the shortest proof and is proved first. (The names (F0), (F1) and (F2) belong to older bounds in a companion text \cite{FixedFactors}. \eqref{F3} implies them, see Section~\ref{ss:companion}.)

\emph{Written out.} Without $Y$ and without abbreviations \eqref{F3} says
\begin{equation}\label{F3out}
\begin{aligned}
&2\max\{I(B{:}C),I(A{:}D)\}-I(AB{:}CD)\\
&\quad\le\ S(X)+S(X|ABCD)+I(B{:}AC|X)+I(A{:}BD|CX)\\
&\quad\qquad+4\bigl[\,I(A{:}B|C)+I(A{:}B|D)+S(X|B)+S(X|AC)+S(CX|A)+S(CX|BD)\,\bigr]\\
&\quad\qquad+6\bigl[\,I(D{:}AC|B)+I(C{:}BD|A)\,\bigr] .
\end{aligned}
\end{equation}
The other three have the same right side with other factors in the places of $4$ and $6$:\renewcommand{\arraystretch}{1.25}
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
&\eqref{F3}&\eqref{F4}&\eqref{F5}&\eqref{F6}\\\midrule
left side&$2\max\{r,s\}-z$&$r+s+\frac12|r-s|-z$&$r+s-z$&$2\max\{r,s\}-z$\\
in the place of $4$&$4$&$\frac92$&$\frac{11}3$&$\frac{11}2$\\
in the place of $6$&$6$&$\frac{11}2$&$7$&$\frac{11}2$\\\bottomrule
\end{tabular}
\end{center}
\renewcommand{\arraystretch}{1}In plain entropies \eqref{F3} consists of two inequalities, one for $2s$ and one for $2r$:
\begin{equation}\label{F3plain}
\begin{aligned}
&12\,S(A)+10\,S(B)+4\,S(C)+6\,S(D)+S(CX)+S(ABCX)+14\,S(ABCD)\\
&\quad\le\ S(AB)+S(CD)+6\,S(AD)+4\,S(BC)+6\,[S(AC)+S(BD)]\\
&\quad\qquad+5\,[S(BX)+S(BCDX)]+2\,[S(ABC)+S(ABD)]+10\,S(ACX) ,\\[4pt]
&10\,S(A)+12\,S(B)+6\,S(C)+4\,S(D)+S(CX)+S(ABCX)+14\,S(ABCD)\\
&\quad\le\ S(AB)+S(CD)+4\,S(AD)+6\,S(BC)+6\,[S(AC)+S(BD)]\\
&\quad\qquad+5\,[S(BX)+S(BCDX)]+2\,[S(ABC)+S(ABD)]+10\,S(ACX) .
\end{aligned}
\end{equation}
The plain forms of \eqref{F4}, \eqref{F5} and \eqref{F6} are in Section~\ref{ss:writtenfixed}.

\subsection{Fourth result: never weaker than the bound of Berta, Fanizza and Fraser}\label{ss:fourthintro}

The first inequality of this kind was proved by Berta, Fanizza and Fraser \cite{BFF}. It is \eqref{BFF} in Section~\ref{ss:known}. It has small factors of $P$ and $t$, and for some states it is a better bound for $r+s-z$ than \eqref{F3} and \eqref{e:excess0intro} (Section~\ref{ss:compareintro}). The next bound is at least as good as \eqref{BFF} for \emph{every} state. It contains one more number,
\[
g=(z-r)+(z-s) ,
\]
the part of $z$ that is not between $B$ and $C$, plus the part that is not between $A$ and $D$. It occurs in \eqref{BFF} as well. $g$ is never negative, and $g\ge|r-s|$ (Lemma~\ref{l:signs}).

\begin{mainbox}
\begin{theorem}[never weaker than \eqref{BFF}]\label{t:main4}
For every state of five finite-dimensional systems $A,B,C,D,X$, with purifying system $Y$:
\begin{equation}
r+s-z\ \le\ I(X{:}Y)+P+2u+3t+3\,g .\tag{G}\label{G}
\end{equation}
\end{theorem}
\end{mainbox}
\emph{Comparison with \eqref{BFF}.} There the right side is $I(X{:}Y)+P+3u+3t+12g-6|r-s|$. This is larger than the right side of \eqref{G} by at least $u+3g$ (Proposition~\ref{p:gbff}). So \eqref{G} is strictly better, except if $u=g=0$; then both say the same.

\emph{Comparison with the other bounds.} None of them implies \eqref{G}, and \eqref{G} implies none of them (Section~\ref{ss:neither}). \eqref{G} is inequality (a) of Theorem~A in an earlier companion text \cite{SharperForms}. The proof is in Section~\ref{s:stronger}.

\emph{Written out.} Insert $g=2z-r-s$ and bring all $r$ and $s$ to the left side. Without $Y$ and without abbreviations \eqref{G} says
\begin{equation}\label{Gout}
\begin{aligned}
&4\,I(B{:}C)+4\,I(A{:}D)\\
&\quad\le\ 7\,I(AB{:}CD)+S(X)+S(X|ABCD)\\
&\quad\qquad+I(A{:}B|C)+I(A{:}B|D)+S(X|B)+S(X|AC)+S(CX|A)+S(CX|BD)\\
&\quad\qquad+2\bigl[\,I(B{:}AC|X)+I(A{:}BD|CX)\,\bigr]+3\bigl[\,I(D{:}AC|B)+I(C{:}BD|A)\,\bigr] .
\end{aligned}
\end{equation}
In plain entropies (Lemma~\ref{l:gplain}) it is
\begin{equation}\label{Gplain}
\begin{aligned}
&8\,[S(A)+S(B)]+5\,[S(C)+S(D)]+S(X)+S(ABCDX)\\
&\quad\qquad+2\,[S(CX)+S(ABCX)]+14\,S(ABCD)\\
&\quad\le\ 7\,[S(AB)+S(CD)]+5\,[S(AD)+S(BC)]+3\,[S(AC)+S(BD)]\\
&\quad\qquad+3\,[S(BX)+S(BCDX)]+2\,[S(ABC)+S(ABD)]+6\,S(ACX) .
\end{aligned}
\end{equation}

\subsection{Examples, and factors that cannot be lowered}\label{ss:optimal}

\emph{Example 1.} All five systems hold the same random bit: $\rho=\frac12\proj{00000}+\frac12\proj{11111}$. Every block has the entropy $1$. So $r=s=z=I(AD{:}BC)=1$, and $I(X{:}Y)=S(X)+S(X|ABCD)=1+0=1$. The numbers $u,t,P,a,b,g$ are $0$. \eqref{EM} says $2\le1+1$ for every $M$, and \eqref{F3} to \eqref{F6} and \eqref{G} say $1\le1$.

\emph{Example 2.} Only $A,B,C,D$ hold the bit, and $X$ is empty. Every block that contains one of the systems $A,B,C,D$ has the entropy $1$, and $S(X)=0$. Now $I(X{:}Y)=0$, but $I(B{:}AC|X)=I(B{:}AC)=1$, so $u=1$. The numbers $t,P,a,b,g$ are $0$. \eqref{EM} says $2\le1+1$ for every $M$, and \eqref{F3} to \eqref{F6} say $1\le1$ again. \eqref{G} says $1\le2$, and \eqref{BFF} says $1\le3$.

In example 1 every entropy in the plain forms is $1$, and all these inequalities are equalities. So the factors on both sides must have the same sum. They do: $28$, $100$ and $364$ in \eqref{E1plain}, \eqref{E2plain} and \eqref{E3plain}, $48$ in both lines of \eqref{F3plain}, and $46$ in \eqref{Gplain}. (In example 2 only $S(X)=0$ is different. Of these forms only \eqref{Gplain} contains $S(X)$; its two sides are $45$ and $46$ there.) We shall follow these two examples through the whole proof.

\begin{proposition}\label{p:optimal}
Let $c_1,c_2,\alpha,\beta,\gamma,\gamma'$ be numbers such that one of the two inequalities
\[
\begin{aligned}
r+s&\le I(AD{:}BC)+c_1\,I(X{:}Y)+c_2\,u+\alpha P+\beta t+\gamma a+\gamma'b,\\
r+s-z&\le c_1\,I(X{:}Y)+c_2\,u+\alpha P+\beta t
\end{aligned}
\]
holds for every state of five systems. Then $c_1\ge1$ and $c_2\ge1$.
\end{proposition}
\begin{proof}
Example 1 gives $1\le c_1$, and example 2 gives $1\le c_2$, for both inequalities.
\end{proof}
So the factors of $I(X{:}Y)$ and of $u$ in Theorems~\ref{t:main1} and \ref{t:main3} cannot be lowered, whatever factors one allows for $P$, $t$, $a$ and $b$. (The factor $1$ of $I(AD{:}BC)$ and of $z$ is kept here.) In both examples $g=0$. So the factor $1$ of $I(X{:}Y)$ in \eqref{G} cannot be lowered either, and the factor of $u$ there has to be at least $1$. Whether it has to be $2$ if the other factors stay as they are, we do not know. (With larger factors of $P$ and $t$ the factor $1$ is enough, see \eqref{F3}.)

\emph{The term with $t$.} In \eqref{EM}, \eqref{F3}, \eqref{F4} and \eqref{F6} this term is needed, too. Let $A$ and $D$ hold the same random bit. Let $C$ and $X$ share the state $(\ket{00}+\ket{11})/\sqrt2$ if the bit is $0$, and $(\ket{01}+\ket{10})/\sqrt2$ if it is $1$. Let $B$ be empty. Then $Y$ holds the bit, too. Each of the systems $A,C,D,X,Y$ has the entropy $1$. The pairs $AD$, $AY$, $DY$ and $CX$ have the entropy $1$, and the other six pairs of these systems have $2$. So $r=0$ and $s=z=t=1$, and $I(AD{:}BC)$, $I(X{:}Y)$, $u$, $P$, $a$ and $b$ are $0$. Therefore the factor of $t$ is at least $1$ in \eqref{EM}, \eqref{F3} and \eqref{F6}, and at least $\frac12$ in \eqref{F4}, whatever the other factors are.

\subsection{What was known}\label{ss:known}

Strong subadditivity was proved by Lieb and Ruskai in 1973 \cite{LR}. Up to three parties there are no further linear inequalities between entropies, apart from its consequence, weak monotonicity (Pippenger \cite{Pippenger}). For four parties it is open, as far as we know, whether there is a further inequality for all states (Section~\ref{ss:otherwork}). In December 2026 Berta, Fanizza and Fraser \cite{BFF} (``BFF'' below) proved an inequality for five parties that holds for all states and does not follow from these two. In the notation above it is
\begin{equation}
r+s-z\ \le\ I(X{:}Y)+P+3u+3t+12\,\bigl[(z-r)+(z-s)\bigr]-6\,|r-s| .\tag{BFF}\label{BFF}
\end{equation}
They also derive a large family of further inequalities for five systems, and one for six systems. Their family can be reduced to a finite list (their Theorem 17). The experiment behind our proofs is theirs, with changes that are listed in Section~\ref{ss:different}. A companion text \cite{FixedFactors} contains the bounds $2\max\{r,s\}-z\le I(X{:}Y)+u+4P+7t$ and $r+s-z\le I(X{:}Y)+u+5P+6t$; both are weaker than \eqref{F3}.

For classical random variables infinite families of this kind have been known since 2007: Mat\'u\v s \cite{Matus} used one to show that the region of all entropies of four or more variables is not a polyhedron. For quantum states of eight or more systems similar statements were proved in December 2026 (Section~\ref{ss:otherwork}).

\subsection{A comparison}\label{ss:compareintro}

\eqref{G} is never weaker than \eqref{BFF}. Apart from this, it depends on the state which bound for the excess $r+s-z$ is the best one. \eqref{BFF} and \eqref{G} have small factors of $P$ and $t$, but larger factors of $u$, and they contain the differences $z-r$ and $z-s$ (in \eqref{G} they are in $g$). \eqref{F3} has the factor $1$ of $u$ and does not contain these differences. The bound \eqref{e:excess0intro}, which follows from the two families, has the smallest factors of $I(X{:}Y)$, $P$, $u$ and $t$, but it contains $a$ and $b$.
\begin{center}\small
\begin{tabular}{@{}p{0.45\linewidth}ccccc@{}}\toprule
state or table&left side&\multicolumn{4}{c}{right side of}\\
&$r+s-z$&\eqref{BFF}&\eqref{G}&\eqref{F3}&\eqref{e:excess0intro}\\\midrule
example 1: one random bit, known to all&$1$&$1$&$1$&$1$&$1$\\
example 2: the same, but $X$ is empty&$1$&$3$&$2$&$1$&$1$\\
a Bell pair between $A$ and $C$, the rest empty&$-2$&$48$&$12$&$0$&$0$\\
$C$ is a random qubit of its own, the rest empty&$0$&$2$&$2$&$8$&$4$\\\midrule
table $\hat{\mathbf f}$ of Section~\ref{ss:neither}&$3$&$3$&$2$&$1$&$1$\\
first table in Proposition~\ref{p:tables}~(d)&$4$&$2$&$2$&$8$&$8$\\\bottomrule
\end{tabular}
\end{center}
In the table, \eqref{F3} is used in the form $r+s-z\le I(X{:}Y)+u+4P+6t-|r-s|$. (Among the bounds for $r+s-z$ by the same numbers that follow from the whole family of \cite{BFF}, the best one gives $28$ instead of $48$ in the third line, see Section~\ref{ss:which}.) A \emph{Bell pair} is a pair of qubits in the pure state $(\ket{00}+\ket{11})/\sqrt2$: each qubit alone has the entropy $1$, and both together have the entropy $0$. A \emph{random qubit} is in the state $\frac12\one$.

The last two lines are tables that obey strong subadditivity and weak monotonicity, but belong to no state. The first one obeys \eqref{BFF} for every order of the systems. But it violates \eqref{EM} and \eqref{NM} for every $M$, \eqref{e:excess0intro}, \eqref{e:excessintro} and the bounds of Theorem~\ref{t:main3}, each by $2$, and \eqref{G} by $1$. So the new inequalities do not follow from strong subadditivity, weak monotonicity and \eqref{BFF}. For the other table it is the other way round: it obeys all inequalities of Theorems~\ref{t:main1} and \ref{t:main3} and their relatives for every order of the systems, and it violates \eqref{BFF} and \eqref{G}. So these inequalities imply neither \eqref{BFF} nor \eqref{G}. In the same way one shows that none of our Theorems~\ref{t:main1}, \ref{t:main3} and \ref{t:main4} follows from the other two.

\emph{The whole family of \cite{BFF}.} The table $\hat{\mathbf f}$ obeys all further inequalities of \cite{BFF} as well; this is a part of the proof of their Theorem 20. So our inequalities do not follow from their whole family either. The inequalities for six or more systems that are stated explicitly in the works of Section~\ref{ss:otherwork} do not help either: used for five systems, they follow from strong subadditivity and weak monotonicity (Section~\ref{ss:neither}). (The last statement was checked by a program for most of these works. Some of them also describe general methods that give more inequalities. These were not examined.)

\subsection{What is open, and what is not claimed}\label{ss:open}
\begin{itemize}[itemsep=2pt]
\item \emph{Which terms are necessary?} The terms with $I(X{:}Y)$ and $u$ are, and in \eqref{EM}, \eqref{F3}, \eqref{F4} and \eqref{F6} also the term with $t$ (Section~\ref{ss:optimal}). \eqref{NM} needs a term with $t$ and one with $P$ (Section~\ref{s:simple}). For the other terms we do not know it: for the costs in all inequalities, for $P$ in all inequalities except \eqref{NM}, for $t$ in \eqref{F5}, \eqref{G}, \eqref{e:excess0intro} and \eqref{e:excessintro}, and for $g$ in \eqref{G}. We know no state that violates $r+s-z\le I(X{:}Y)+u$, and no state that violates \eqref{EM} without the terms with $a$ and $b$. Such a state would have to violate Ingleton's inequality, an inequality for four systems that many states obey (Section~\ref{ss:classical}). If the terms with $a$ and $b$ are not necessary, then one stronger inequality implies the whole family, and $M$ is a parameter of the proof only.
\item \emph{Tests with states say nothing about the factors of $a$ and $b$.} We know no state for which a member would be false without its terms with $a$ and $b$ (see the first item). So these factors rest on the proof alone.
\item \emph{Nothing new for four parties.} If one of the six systems is empty, all inequalities of this Introduction follow from strong subadditivity (Section~\ref{ss:trivial}). They also say nothing new in two other cases: for stabiliser states, a special class of states that is often used for tests, and for five classical random variables $A,B,C,D,X$ (Section~\ref{ss:classical}).
\item \emph{What the proof uses.} Strong subadditivity is the only theorem that is used without proof. In particular we do not need that the relative entropy decreases under partial traces.
\item \emph{The region of all entropies.} Theorem~\ref{t:main2} is about tables and about the inequalities that are named there. It does not say that the region of the entropies of all states of five systems is not a polyhedron. As far as we know, this is open (Sections~\ref{ss:meaning} and \ref{ss:otherwork}).
\item \emph{Status.} The results were found, and this text was written and checked, by AI agents for A.~Milekhin. As far as we know, no human has checked the whole proof yet, and no referee has seen it. Theorems~\ref{t:main1}, \ref{t:main2} and \ref{t:main3} were also proved in the proof assistant Lean~4. Theorem~\ref{t:main4} was proved in Lean~4 as well, but in the files that belong to the companion text \cite{SharperForms}. Section~\ref{s:status} says what was checked and by whom, and what the formal proof does not contain.
\item \emph{Priority.} The starting point was the experiment of \cite{BFF}. Two tools come from other sources: the pair check, which is used in the proofs of Theorems~\ref{t:main1} and \ref{t:main3}, grew out of an operator in the unpublished note \cite{Astra}, and the comparison with random registers is an inequality of Maley \cite{Maley} (Section~\ref{ss:different}). The check with two helpers in the proof of Theorem~\ref{t:main4} is a variant of a check in \cite{BFF}. The results themselves are in none of these sources, and we know of no other source that contains them, except our companion text \cite{SharperForms} for Theorem~\ref{t:main4} and for the last bound of Section~\ref{ss:relatives}. A search of public sources on 1 January 2027 found no inequality for all states of five systems beyond strong subadditivity and weak monotonicity, except those of \cite{BFF}. For Theorem~\ref{t:main4} and for the last bound of Section~\ref{ss:relatives} the search used earlier forms with larger factors, and it found no source for them. It was finished before the other results were found. A search cannot exclude an earlier source.
\end{itemize}

\section*{Strategy in outline}\label{s:outline}
\addcontentsline{toc}{section}{Strategy in outline}

\begingroup
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}\setlength{\abovedisplayshortskip}{2pt plus 2pt}\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}\setlength{\intextsep}{6pt plus 2pt minus 2pt}\setlength{\topsep}{4pt plus 1pt minus 1pt}\setlength{\partopsep}{0pt}\captionsetup{skip=5pt}%
This section gives an overview of the proofs: what is done in each step, with which tool, what it achieves and what it costs. Error terms and proofs are in the sections named in brackets. A reader who knows the field can rebuild the proofs from here. \emph{If you are new to the subject, read Section~\ref{s:story} first} (page~\pageref{s:story}): the same story in words, with two examples. The plan is due to Berta, Fanizza and Fraser \cite{BFF}; the last paragraph says what is different here.

\outpar{The plan in one sentence.}{Section~\ref{s:four}} Take $n$ copies of the pure state $\psi$ on $ABCDXY$, build from them another state $\xi$ of more systems by operations that succeed only with a small probability, use strong subadditivity for $\xi$, and translate the entropies of $\xi$ back into entropies of $\psi$.

\outpar{Language.}{Sections~\ref{ss:joint}, \ref{s:exponents}} Let $\Psi=\psi^{\otimes n}$ with large $n$. All entropies without an index are those of one copy of $\psi$. Sizes such as $2^{-n\eta}$ are meant up to factors $2^{o(n)}$; these do not change the exponent per copy when $n$ grows. $\Pi_J$ is the projection onto the typical space of a block $J$; its dimension is $2^{nS(J)}$, and there the marginal of $\Psi$ has the eigenvalues $2^{-nS(J)}$. $E_{UV}$ is a projection onto vectors that look like $\Psi$ on the pair $UV$. (Take the eigenvectors of $(\Pi_U\otimes\Pi_V)\,\Pi_{UV}\,(\Pi_U\otimes\Pi_V)$ with eigenvalues at least $\frac12$.) It hardly changes $\Psi$, and
\[
\Tr_VE_{UV}\le2^{nS(V|U)}\,\one,\qquad \Tr_UE_{UV}\le2^{nS(U|V)}\,\one .\tag{S0}
\]
A sequence of operations has one \emph{effect} $N$: $\bra vN\ket v$ is the probability that all of them succeed on the vector $v$. $N$ has the \emph{exponent} $\eta$ if $N\ge2^{-n\eta}Q$ for some effect $Q$ that accepts $\Psi$ almost surely. Exponents of operators on disjoint systems add. Success probabilities do not multiply, not even for checks that look independent.

\outpar{Step 1. Four new registers.}{Section~\ref{s:preparing}} From $X$ we make a register $B_1$ that behaves like $B$, and from $B_1$ a register $D_1$ that behaves like $D$ (\emph{row $X$}). From $Y$ we make $A_1$, and from $A_1$ a register $C_1$ (\emph{row $Y$}). See Figure~\ref{f:story}. The first operation is
\[
W\ket x=\alpha\,E_{XB_1}\Bigl(\ket x\otimes\sum_k\ket k_{B_1}\ket k_{B_2}\Bigr),\qquad \alpha^2=2^{-nS(B|X)}.\tag{S1}
\]
$W$ acts on $X$ alone, it is a contraction, and it leaves a twin $B_2$ behind. \emph{Achieved:} $B_1$ passes the same later checks as $B$ would. \emph{Price:} let $N$ be the effect of everything that comes later. It acts on $B_1$, on a block $L$ of other systems, and perhaps again on $X$. If $N$ has the exponent $\eta$ when $B_1$ is read as $B$, then $W^\dagger NW$ has the exponent $\eta+I(B{:}L|X)$. \emph{Reason:} $W^\dagger NW=\alpha^2\,\Tr_B[E_{XB}NE_{XB}]$, and the partial trace over $B$ of an effect $Q$ that accepts $\Psi$ has the exponent $-S(B|XL)$ on $XL$. (Let $\Lambda$ project onto the eigenvectors of $\Tr_BQ$ with eigenvalues below $2^{n(S(B|XL)-\theta)}$. $\sqrt Q$ hardly changes $\Psi$, so $\bra\Psi\Lambda\ket\Psi$ is almost $\bra\Psi\sqrt Q\,\Lambda\ket\Psi$. The square of this is at most $\bra\Psi\Lambda Q\Lambda\ket\Psi\le2^{-nS(XBL)}\,\Tr[(\Tr_BQ)\Lambda\Pi_{XL}\Lambda]\le2^{-n\theta}$.) So the price is $S(B|X)-S(B|XL)$. For $B_1$ and for $D_1$ the block $L$ is $AC$, because $A$ and $C$ are checked with these two registers. So the prices are $I(B{:}AC|X)$, $I(D{:}AC|B)$ and their mirror images (exchange $A$ with $B$, $C$ with $D$, $X$ with $Y$), together $u+t$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 reg/.style={draw=prepc,fill=prepc!7,circle,minimum size=.74cm,inner sep=0pt},
 old/.style={draw=black!60,fill=black!4,circle,minimum size=.74cm,inner sep=0pt},
 keep/.style={draw=testc,line width=.9pt}]
\node[old] (X) at (0,0) {$X$}; \node[reg] (B1) at (3.0,0) {$B_1$}; \node[reg] (D1) at (6.0,0) {$D_1$};
\node[old] (C) at (3.0,-1.2) {$C$}; \node[old] (A) at (6.0,-1.2) {$A$};
\draw[flow,prepc] (X)--(B1) node[midway,above,font=\footnotesize] {$I(B{:}AC|X)$};
\draw[flow,prepc] (B1)--(D1) node[midway,above,font=\footnotesize] {$I(D{:}AC|B)$};
\draw[keep] (B1)--(C) node[midway,right] {cost $b$}; \draw[keep] (D1)--(A) node[midway,right] {cost $a$};
\node[old] (Y) at (8.3,0) {$Y$}; \node[reg] (A1) at (11.3,0) {$A_1$}; \node[reg] (C1) at (14.3,0) {$C_1$};
\node[old] (D) at (11.3,-1.2) {$D$}; \node[old] (B) at (14.3,-1.2) {$B$};
\draw[flow,prepc] (Y)--(A1) node[midway,above,font=\footnotesize] {$I(A{:}BD|Y)$};
\draw[flow,prepc] (A1)--(C1) node[midway,above,font=\footnotesize] {$I(C{:}BD|A)$};
\draw[keep] (A1)--(D) node[midway,right] {cost $a$}; \draw[keep] (C1)--(B) node[midway,right] {cost $b$};
\end{tikzpicture}
\caption{The experiment for the first member, $M=1$, as a picture. Grey: the six original systems. Green: new registers. An arrow means ``is made from'', with the price in bits per copy. A blue line is a check between a site and a register; both are kept.}
\label{f:story}
\end{figure}

\outpar{Step 2. The environment.}{Section~\ref{s:cutting}} After the first preparation $X$ and $B_2$ are never used again. They are the \emph{environment}. If the input on $X$ has eigenvalues at most $\nu$, then the state of the environment after $W$ is at most $\nu\,\Env$ with $\Env=\Tr_{B_1}WW^\dagger$. We lower all eigenvalues of $\Env$ that are larger than $2^{-nh}$ to this value,
\[
h=S(B)-I(X{:}O) ,\tag{S2}
\]
where $O$ contains the systems outside $XBL$. For the two rows $h_X=S(B)-I(X{:}DY)$ and $h_Y=S(A)-I(Y{:}CX)$. \emph{Achieved:} the new $\Env$ is at most $2^{-nh}\,\one$. \emph{Price:} none, the price of Step 1 does not change. \emph{Tool:} the lowering is the operation $f(\Env)$ with $f(\lambda)^2=\min\{1,2^{-nh}/\lambda\}$, the \emph{soft cut}. Put $\iota=I(B{:}L|X)$, and let the later checks have the exponent $0$. Let now $N$ be the effect of $f(\Env)W$ and the later checks together, an operator on $XL$, and let $\Lambda$ be the projection onto its eigenvectors with eigenvalues below $2^{-n(\iota+\theta)}$. One has to show that $\bra\Psi\Lambda\ket\Psi$ is small. Read the output $B_2$ of $W$ as an input $B$. Then $W$ becomes $\alpha E_{XB}$, and $E_{XB}$ hardly changes $\Psi$. So $\bra\Psi\Lambda\ket\Psi$ is almost $\alpha^{-1}$ times a matrix element of $W$, with $\Psi$ on the left and $\Lambda\Psi$ on the right. The later checks have the exponent $0$, so they contain an effect $Q$ that accepts $\Psi$. As in Step 1, put $\sqrt Q$ next to the left $\Psi$. This is how the later checks enter the estimate. Split $W$ into the parts with small and with large eigenvalues $\lambda$ of $\Env$, and use Cauchy--Schwarz for each. \emph{In both parts the success probability on $\Lambda$ is kept as a factor.}

\emph{Small eigenvalues.} The square of the matrix element is at most $2^{-nS(XBL)}\,\Tr[N\Lambda\Pi_{XL}\Lambda]$. Here one first uses the eigenvalues of the right vector on $XBL$; then the trace over $B$ moves the index back, and $N$ appears. On $\Lambda$ the eigenvalues of $N$ are below $2^{-n(\iota+\theta)}$, and $\Pi_{XL}$ has the dimension $2^{nS(XL)}$. With $\alpha^{-2}=2^{nS(B|X)}$ the exponents add up to $-\theta$.

\emph{Large eigenvalues.} Write the projection onto them as $\Env^{1/2}\cdot\Env^{-1/2}$. Let $k$ be the index of $B$ that was moved. Give to the left vector the factor $\Env^{1/2}$ and the sum over $k$. Give $\Env^{-1/2}$ to the right vector. The left factor is bounded by sizes: $2^{-nS(XO)}$ (eigenvalues of the left vector on $XO$), $2^{n(S(BO)-S(B))}$ (possibilities in $O$ for a given $k$: this is (S0) for $E_{BO}$, a projection on the moved index and on $O$; it hardly changes the right vector and commutes with everything in between) and $\Tr\Env\le2^{nS(X)}$. The right factor is at most $2^{nh}\,2^{-n(\iota+\theta)}$, because $1/\lambda=2^{nh}f(\lambda)^2$ there. With $\alpha^{-2}$ and (S2) the exponents again add up to $-\theta$. One point needs care: we do not know a single vector near $\Psi$ for which the bounds on $XO$ and on $BO$ both hold. But a matrix element has two sides, and one can take two different vectors.

\outpar{Step 3. How good can the registers be?}{Section~\ref{ss:registers}} Call the first preparation with the soft cut $J$. Every linear map from $X$ to $XB_1B_2$ can be written as $J\ket x=G\bigl(\ket x\otimes\sum_k\ket k_{B_1}\ket k_{B_2}\bigr)$ with an operator $G$ on the environment $XB_2$, and $GG^\dagger=\Tr_{B_1}JJ^\dagger\le2^{-nh_X}\one$ by Step 2. So making $B_1$ is the same as taking a completely random register $B_1$ and then acting on the environment with an operator of squared norm at most $2^{-nh_X}$. No later operation touches the environment. So for everything that is done with $ABCD$ and the registers, the true state is at most $2^{-n(h_X+h_Y)}$ times the state in which $B_1$ and $A_1$ are replaced by $\one$, independent of $ABCD$. In this state, and after the second preparations, a register of type $\tau$ in row $X$ has a marginal of at most $2^{n(S(B)-S(\tau))}\one$, and one in row $Y$ at most $2^{n(S(A)-S(\tau))}\one$. (``Type'': the system whose role it plays.) If one starts from the true input $XY$, with eigenvalues $2^{-nS(XY)}$, then two registers of types $\tau,\tau'$, one from each row, have together eigenvalues of at most $2^{n(I(X{:}Y)-S(\tau)-S(\tau'))}$.

\outpar{Step 4. The pair check.}{Sections~\ref{s:across}, \ref{s:checks}} Each of the systems $A,B,C,D$, the \emph{sites}, is checked with one new register, its \emph{partner}. Let $U$ be the site and $V$ the type of the partner. Divide the other four systems into two parts $\Uh,\Vh$. The check is $T=2^{nS(UV)/2}\,\Mat(\Psi)^\dagger$, where $\Mat(\Psi)$ is the matrix of the amplitudes of $\Psi$ with rows $UV$ and columns in the other four systems. (First replace $\Psi$ by $(\Pi_U\otimes\Pi_{\Uh})\,\Pi_{U\Uh}\,(\Pi_V\otimes\Pi_{\Vh})\,\Psi$. The order is important: $\Pi_{U\Uh}$ acts before $\Pi_U$ and $\Pi_{\Uh}$. Otherwise the following bounds do not hold.) $T$ moves $U$ and the partner to new registers: a copy of $\Uh$ on the side of the site, and a copy of $\Vh$ on the side of the partner. $T^\dagger T$ has the exponent $0$. And $\Tr_V[T^\dagger T]\le2^{nS(V|U)}\,\one=2^{n(S(V)-I(U{:}V))}\,\one$: the check ties the partner to the site by $I(U{:}V)$ bits; this is its \emph{gain}. Expand $\Psi$ in an orthonormal basis of the typical space of $U\Uh$. This gives $T=\sum_kF_k\otimes H_k$, with $F_k$ on the side of the site and $H_k$ on the side of the partner, and
\[
\begin{aligned}
\norm{\textstyle\sum F_kF_k^\dagger}\norm{\textstyle\sum H_kH_k^\dagger}&\le2^{n\delta},&\delta&=S(UV)+S(U\Uh)-S(\Uh)-S(\Vh),\\
\norm{\textstyle\sum F_k^\dagger F_k}\norm{\textstyle\sum H_k^\dagger H_k}&\le2^{n\delta'},&\delta'&=S(UV)+S(U\Uh)-S(U)-S(V).
\end{aligned}
\]
The first number says how much $T$ can increase the largest eigenvalue on the side of the partner, the second one how much it can increase the trace of $\sigma$ in an operator bound $\one\otimes\sigma$. Their sum is the \emph{cost} $\chi=\delta+\delta'=I(U{:}\Vh|V)+I(V{:}\Uh|U)$. With $A,C,X$ on one side and $B,D,Y$ on the other one it is $a$ for the pair $AD$, $b$ for $BC$, $c$ for $CD$ and $a'$ for $AB$.

\outpar{Step 5. The experiment for $M=1$.}{Sections~\ref{ss:fourstatement} to \ref{ss:success}} Check $A$ with $D_1$, $D$ with $A_1$, $B$ with $C_1$ and $C$ with $B_1$. Let $R=AD$ and $\Rbar=BC$; each group has one site in each row. Start with $v_0$, which is $\Psi$ projected onto the typical spaces of $R$, $\Rbar$ and $XY$. Make the registers; call the result $v_2$. Apply the four pair checks. The final vector is $w$ with $\norm w^2=p=2^{-n\ell}$, and $\xi=\proj w/p$. \emph{All outputs are kept.} Compute the exponents backwards, from the checks to the input. Row $X$ ends with an effect on $XAC$ and row $Y$ with one on $YBD$. These blocks are disjoint, so the exponents add: $\ell\le u+t$.

\outpar{Step 6. Strong subadditivity twice for the same state.}{Sections~\ref{s:entropies}, \ref{ss:first}--\ref{ss:sum}} Let $R'$ be the sites $R$ after their checks and $K'_R$ their two partners after the checks; the same for $\Rbar$. Strong subadditivity for $\xi$ says
\[
0\ \le\ S_\xi(R'K'_R)-S_\xi(K'_R)-S_\xi(R'|\Rbar'K'_R) ,\tag{S3}
\]
and the same with $R$ and $\Rbar$ exchanged. Let $T_R$ be the product of the two checks of $R$, and $G_R=T_R\Pi_RT_R^\dagger$, an operator on $R'K'_R$. Let $\kappa_R=-\frac1n\Tr\xi\log G_R$. In the same way $G_{\Rbar}$ and $\kappa_{\Rbar}$. The three entropies, per copy:
\begin{enumerate}[label=(\roman*),itemsep=0pt,parsep=0pt,topsep=2pt]
\item $S_\xi(R'K'_R)\le S(R)+\sum_{e\in R}S(\tau_e|e)+\kappa_R$, where $\tau_e$ is the type of the partner of $e$. \emph{Tool:} the relative entropy of $\xi$ and the state $G_R/\Tr G_R$ is not negative, so $S_\xi\le\log\Tr G_R+n\kappa_R$. And $\Tr G_R=\Tr[\Pi_RT_R^\dagger T_R]$ is counted with the partial traces of Step 4. \emph{There is no $\ell$ in this estimate}, because $G_R$ does not know how $\xi$ was normalised.
\item $-S_\xi(K'_R)\le I(X{:}Y)-\sum_{e\in R}S(\tau_e)+\sum_{e\in R}\delta_e+\ell-\kappa_{\Rbar}$. \emph{Tool:} the logarithm is concave, so $\Tr\xi\log(\xi_{K'_R}\otimes G_{\Rbar}^{-1})\le\log\Tr\xi\,(\xi_{K'_R}\otimes G_{\Rbar}^{-1})$. The left side is $-S_\xi(K'_R)+n\kappa_{\Rbar}$. On the right $G_{\Rbar}^{-1/2}T_{\Rbar}\Pi_{\Rbar}$ is a contraction on other systems than $K'_R$ and can be left out. So the right side is at most $\log\frac1p$ plus the logarithm of the largest eigenvalue of $T_Rv_2$ on $K'_R$. Before $T_R$ this eigenvalue is known from Step 3, and $T_R$ multiplies it by at most $2^{n\sum\delta_e}$.
\item $-S_\xi(R'|\Rbar'K'_R)\le S(\Rbar)-S(ABCD)+\bigl[I(X{:}DY)+I(Y{:}CX)\bigr]-\sum_{e\in\Rbar}I(e{:}\tau_e)+\sum_{e\in R}\delta'_e+\ell$. \emph{Tool:} if the marginal of $\xi$ is at most $\one_{R'}\otimes H$, then $-S_\xi(R'|\,\cdot\,)\le\log\Tr H$. Start from the bound with random registers of Step 3, where $ABCD$ has eigenvalues $2^{-nS(ABCD)}$. Carry it through the checks of $R$. Apply the checks of $\Rbar$ at the very end (they act on other systems) and trace out their partners at once. Then compute $\Tr H$. The order of the traces matters. First the trace over $K'_R$: it gives $2^{n\delta'_e}$ for each check of $R$, and on the partners of $\Rbar$ it leaves random registers, which are at most $2^{n(S(A)+S(B)-\sum_{e\in\Rbar}S(\tau_e))}\,\one$ by Step 3. Then the trace over the partners of $\Rbar$: it gives $2^{nS(\tau_e|e)}$ each. Last the trace over $\Rbar$, which lives in a typical space of dimension $2^{nS(\Rbar)}$. With $h_X+h_Y=S(A)+S(B)-[I(X{:}DY)+I(Y{:}CX)]$ this is (iii).
\end{enumerate}
Insert (i) to (iii) in (S3), and the same with $R$ and $\Rbar$ exchanged, and take the mean. \emph{$\kappa_R$ and $\kappa_{\Rbar}$ cancel}, because both inequalities are about the same state. With the number
\[
\Delta=\sum_eI(e{:}\tau_e)-I(R{:}\Rbar)-I(X{:}Y)-\bigl[I(X{:}DY)+I(Y{:}CX)\bigr]
\]
(sum over all four sites) this is $\Delta\le2\,\ell+\frac12\sum_e\chi_e$. Insert $\ell\le u+t$ and the identity $I(X{:}DY)+I(Y{:}CX)=r+s+P-u$. Here the sum of the gains is $2(r+s)$, and the costs are $a,a,b,b$. The result is \eqref{EM} for $M=1$. Of the two $u$ in $2\ell$ one comes back.

\outpar{Step 7. Repeat the checks of $R$.}{Sections~\ref{ss:repeatidea} to \ref{ss:onerepeat}} Apply $T_R$, then $T_R^\dagger$, then $T_R$, and so on, $m$ operators in total. On $\Rbar$ use instead of $T_e$ the projection $Q_e$ onto the eigenvectors of $T_e^\dagger T_e$ with eigenvalues at least $2^{-n\theta}$, with a small fixed $\theta$. It accepts $\Psi$, and $Q_e\le2^{n\theta}T_e^\dagger T_e$; the partners of $\Rbar$ are now thrown away. Let $w_m$ be the vector after $m$ operators on $R$, and $\norm{w_m}^2=2^{-n\ell_m}$. \emph{All} $\ell_m\le u+t$, because $(T^\dagger T)^m$ has the exponent $0$, too. For each $m$ use (S3) once. The first entropy is now bounded with the trace norm of the matrix of amplitudes, which is at most the product of two norms: that of the last operator, and the length of $w_{m-1}$. So it costs only $\ell_m-\ell_{m-1}$. The second and the third entropy cost $\ell_m$ each. Each operator costs $\chi_e$ across the cut. Together
\[
\Delta\ \le\ 3\,\ell_m-\ell_{m-1}+m\sum_{e\in R}\chi_e .\tag{S4}
\]
\emph{One point needs care.} In the first entropy one counts where the outputs of $R$ can be, in the second one how large the vector is there. Both depend on the operator $\hat G=\sum F\,\Pi_RF^\dagger$ on $R'$, where $F$ runs over the parts of $T_R\cdots T_R^\dagger T_R$ on the side of the sites. Divide the spectrum of $\hat G$ into classes $[\mu,2^{n\theta}\mu)$. Eigenvalues below $2^{-nk}$ with a large fixed $k$ play no role for $w_m$, so the number of classes does not depend on $n$, and one class $\Lambda$ contains a fixed part of $w_m$. Take $\xi$ for $\Lambda w_m$. Then $\Tr\Lambda\le\Tr\hat G/\mu$ in the first entropy and $\Lambda\hat G\Lambda\le2^{n\theta}\mu$ in the second one, and the unknown number $\mu$ cancels. (For odd $m$ one also needs the partial trace $\Tr_{V'}TT^\dagger\le2^{n(S(UV)-S(\Uh))}\,\one$.)

\outpar{Step 8. Eliminate the unknown exponents.}{Section~\ref{ss:elimination}} Since $Q_e\le2^{n\theta}T_e^\dagger T_e$, the vector of Step 5 is not much shorter than $w_1$, so $\ell\le\ell_1+2\theta$. So Step 6 says $\Delta\le2\,\ell_1+\frac12(\chi_R+\chi_{\Rbar})$, with $\chi_R=\sum_R\chi_e$ and $\chi_{\Rbar}=\sum_{\Rbar}\chi_e$. Claim: for every $m$
\[
\Delta\ \le\ 2\,\ell_m+\bigl(m-\tfrac12\bigr)\chi_R+\tfrac12\,3^{1-m}\chi_{\Rbar} .\tag{S5}
\]
Induction: one third of (S5) for $m$ plus two thirds of (S4) for $m+1$ is (S5) for $m+1$. Take $m=M$ and insert $\ell_M\le u+t$. This is the general theorem, and for the partners of Step 5 it is \eqref{EM}. The same partners with $R=AB$ and $M=1$ give \eqref{e:excess0intro}. With $A$--$B_1$, $B$--$A_1$, $C$--$D_1$, $D$--$C_1$ and $R=CD$ it is \eqref{NM}, and with $A$--$D_1$, $C$--$B_1$, $B$--$A_1$, $D$--$C_1$ and $R=AD$ it is \eqref{e:excessintro}. (Use $I(AD{:}BC)=z+I(A{:}B)+I(C{:}D)-r-s$.) \emph{Without the costs of $\Rbar$:} add (S4) for $m=1,\dots,M$ with the weights $3^{m-1}$. Then only $3^M\ell_M-\ell_0$ is left, and $\ell_0\ge0$, because all operations before the first check of $R$ are contractions. So the result of Step 6, where all four partners are kept, is not needed, and \eqref{EM} holds with $u+t+Ma$ in the place of $b$.

\outpar{Step 9. Every member is needed.}{Section~\ref{s:needed}} The table $\mathbf f$ of \cite{BFF}, Section 2, with the values $3$ (one system), $4$ (two systems, but $6$ for $XY$) and $5$ (three systems, but $3$ for $ACX$ and $BDY$) obeys strong subadditivity. It violates every \eqref{EM} by $2$. A Bell pair $AY$ adds $2(2M-1)$ to the right side, and a Bell pair $BX$ adds $2\cdot3^{1-M}$. Take $4m+3$ copies of $\mathbf f$, two pairs $AY$ and $3^m$ pairs $BX$. Then the right side minus the left side is $G(M-m)$ with $G(j)=8j-10+6\cdot3^{-j}$. This is $-4$ for $j=0$, $0$ for $j=\pm1$, and positive for all other $j$. So only the member $m$ is violated. For the other orders of the systems one replaces $BX$ by $12\mathbf f+4\,AD+BC+AC+BD+BX$, which has the same values in the given order. \emph{No finite list:} if finitely many linear inequalities described the same region, one of them would be violated by the tables with the numbers $m$ and $m'$ for two values with $|m-m'|\ge2$. Then their sum violates it, too. But the sum lies in the region, because $-4+G(m-m')>0$.

\outpar{Step 10. Fixed factors: which costs can be paid?}{Sections~\ref{s:third}, \ref{ss:threeids}} For every state
\[
\begin{aligned}
c&=P+t-(y_A+y_B)-\dots,\\
I(A{:}B)+I(C{:}D)&=r+s-t+(y_A+y_B)+\dots,\\ 2\,I(C{:}D)&=r+s-t+2(y_A+y_B)-[I(A{:}B|C)+I(A{:}B|D)]+\dots,
\end{aligned}
\tag{S6}
\]
with $y_A=I(C{:}D|A)$ and $y_B=I(C{:}D|B)$. The dots are sums of conditional informations that are $\ge0$. So $c\le P+t$, but $a$, $b$ and $a'$ cannot be bounded by $P$ and $t$. So for a bound with $I(X{:}Y)$, $u$, $P$ and $t$ alone only the pair check of $C$ and $D$ may be used for kept partners. \emph{New check:} let $B$ have the partner $C_1$. Make from $B$ with the operation (S1) a register $D_5$, and apply the pair check of $C$ and $D$ to $D_5$ and $C_1$. $D_5$ is used up in the check, and its twin stays on the side of $B$. The two outputs of the pair check stay on their two sides, as in Step 4. So the cost is $c$, the gain is $I(C{:}D)$, and there is a price $y_B=I(D{:}C|B)$ in the exponent, by Step 1. In the same way $A$ can be checked with $D_1$ through a register $C_5$, for the price $y_A$.

\outpar{Step 11. Two dropped partners, and the short vector.}{Section~\ref{ss:oneuse}} If the partners of $\Rbar$ are thrown away, use for them the projections $E_{e\tau_e}$ of (S0), \emph{before} the checks of $R$. By Step 3, $e$ finds a fitting partner only with the probability $2^{-nI(e{:}\tau_e)}$, up to the advantage of the true registers. So after these two checks the squared length of the vector is at most $2^{-n\lambda}$ with
\[
\lambda=\sum_{e\in\Rbar}I(e{:}\tau_e)-\bigl[I(X{:}DY)+I(Y{:}CX)\bigr] .
\]
Use (S3) once, with the trace norm for the first entropy as in Step 7. It costs $\ell-\lambda$. The third entropy contains $-\lambda$, too. So $0\le I(R{:}\Rbar)+I(X{:}Y)-\sum_Rg_e+\sum_R\chi_e+3\ell-2\lambda$, where $g_e$ is the gain of the check of $e$, and $\ell\le u+t+{}$prices of the checks. The gains of $\Rbar$ count twice, and of the three $u$ two come back.

\outpar{Step 12. The bound \eqref{F3}.}{Section~\ref{s:f3}} Take $R=BC$: $C$ with $D_1$ directly, $B$ with $C_1$ through $D_5$. And $\Rbar=AD$: $A$ with $B_1$, $D$ with $A_1$. The gains are $I(C{:}D)$ twice in $R$, and $I(A{:}B)$ and $s$ in $\Rbar$. Step 11 gives
\[
I(A{:}B)+I(C{:}D)+2s\ \le\ z+r+s+I(X{:}Y)+2P+u+3t+2c+3y_B .
\]
Insert (S6): the three $y_B$ cancel, and $2s-z\le I(X{:}Y)+u+4P+6t$ is left. The mirror image gives $2r$.

\outpar{Step 13. The other three.}{Section~\ref{s:fixed456}} $B_1$ can be used once more to make a second register of type $D$, and $A_1$ to make a second one of type $C$. Make $D_3$ first and then $D_1$, and $C_3$ first and then $C_1$. The register that is made last is checked with one site only: $D_1$ with $C$, for the additional price $I(D{:}C|B)=y_B$, and $C_1$ with $D$, for the additional price $y_A$.  With this, three more experiments use only the cost $c$: (1) $A$--$D_1$ through $C_5$ and $D$--$C_1$ kept, $B$--$C_3$ and $C$--$B_1$ dropped; (2) $A$--$D_3$ through $C_5$, $C$--$D_1$, $B$--$C_3$ through $D_5$ and $D$--$C_1$, all kept, with Step 6 and $R=AD$; (3) $C$--$D_1$ and $D$--$C_1$ kept, $A$--$B_1$ and $B$--$A_1$ dropped. In (1) only row $Y$ has an additional register, in (2) both rows, in (3) none. Together with the detours the prices are $2y_A$, $2(y_A+y_B)$ and $0$. The three inequalities are
\[
\begin{aligned}
I(C{:}D)-I(A{:}B)+4r&\le z+r+s+I(X{:}Y)+u+2P+3t+2c+6y_A,\\
3\,I(C{:}D)-I(A{:}B)&\le z+I(X{:}Y)+u+P+2t+2c+4(y_A+y_B),\\
2\,I(C{:}D)+4\,I(A{:}B)&\le z+2(r+s)+I(X{:}Y)+u+2P+3t+2c .
\end{aligned}
\]
Then \eqref{F4} is (1) plus the inequality of Step 12, \eqref{F5} is (2) plus twice (3), and \eqref{F6} is three times (2) plus the mirror image of (1). In each case insert (S6), and for \eqref{F6} also $I(A{:}B)\le r+I(A{:}B|C)$.

\outpar{Step 14. The bound \eqref{G}.}{Section~\ref{s:stronger}} \emph{New check.} To compare a site $U$ with a register of type $V$, use two further systems $\Uh,\Vh$ as helpers. Bring in a fresh copy of $\Psi$, projected onto the typical spaces of $\Uh$ and of $\Vh$. Apply $E_{U\Uh}$ to the site and the fresh $\Uh$, and $E_{V\Vh}$ to the register and the fresh $\Vh$. Keep everything: $\Uh$ on the side of the site, $\Vh$ and the rest of the fresh copy on the side of the register. Put $i=I(U{:}\Uh)$, $j=I(V{:}\Vh)$ and $l=I(UV{:}\Uh\Vh)$. The price is $l$: a fresh pair that should have $l$ bits of information with the given one fits with the probability $2^{-nl}$, and if it fits, both comparisons succeed. The gain is $i+j$. An expansion in a basis of the fresh $\Uh$ gives $\delta=-S(\Uh)$ and $\delta'=S(\Uh)-i-j$. \emph{The experiment.} Take $R=BC$ and $\Rbar=AD$. Keep the partners in $C$--$D_1$ with the helpers $B,A$ and in $B$--$A_1$ with the helpers $C,D$; here $i+j=r+s$ and $l=z$ in both cases. Drop the partners in $A$--$B_1$ and $D$--$C_1$. Use Step 11, but bound the length of the vector after the two checks of $\Rbar$ only by $1$. Then the first entropy costs $\ell$, and $0\le I(R{:}\Rbar)+I(X{:}Y)-\sum_Rg_e+\sum_R\chi_e+3\ell-\lambda$ with $\ell\le u+t+2z$. Insert the numbers and $I(AD{:}BC)=z+I(A{:}B)+I(C{:}D)-r-s$. The sum $I(A{:}B)+I(C{:}D)$ cancels against the gains of $\Rbar$, which are contained in $\lambda$. What is left is $4(r+s)\le7z+I(X{:}Y)+P+2u+3t$, and this is \eqref{G}.

\outpar{What is due to whom.}{Section~\ref{ss:different}} The plan is that of Berta, Fanizza and Fraser \cite{BFF}: the exponents, Step 1, the two rows, the sites and partners, the success probability, the three entropies of (S3), further registers in a row, the projections $E_{UV}$, and the two norms in Step 4 that measure what a check does across a cut. Step 2 is theirs as well, with one change: they delete the large eigenvalues and do not keep the success probability in the estimate for them, so their level is only $h-\iota$. That the length of the vector before the last checks enters the first entropy is also in their paper, for a case with six systems. The comparison with random registers in Step 3 is an inequality of Maley \cite{Maley}. The pair check grew out of an operator in \cite{Astra}. Different from \cite{BFF} are the soft cut with its level (S2), the pair check, the two uses of strong subadditivity for one state (Step 6), the repetition and the elimination (Steps 7 and 8), what is built from the table $\mathbf f$ in Step 9, the check through a third system (Step 10), and the use of the short vector (Step 11). The two comparisons in the check of Step 14 are theirs; there the helpers are averaged out, and here they are kept.
\par\endgroup

\section{How to read this document}\label{s:howto}

\paragraph{What you need.} You know vectors, matrices, eigenvalues and tensor products, and you know that the state of a quantum system is a positive matrix with trace one. Everything else is explained when it is used for the first time. One theorem is used without proof, strong subadditivity (rule \ru{EN3}).

\paragraph{Three ways to read.}
\begin{itemize}
\item \emph{Short:} Sections~\ref{s:intro} and \ref{s:story}. They can be read alone. Section~\ref{s:story} gives the idea in words and two small examples. If you know the field, read also the outline on page~\pageref{s:outline}. It gives the steps with their formulas.
\item \emph{Longer:} in addition Section~\ref{ss:setting} (what ``flat'' means, and the two examples), the boxes, the paragraphs called ``Flat case first'', and Sections~\ref{ss:fournumbers}, \ref{ss:fourstatement}, \ref{ss:fourplan}, \ref{ss:sum}, \ref{ss:repeatidea}, \ref{ss:elimination}, \ref{ss:buildingblocks} and \ref{ss:givenorder}. In the flat case no error terms occur, and almost all ideas are visible. Only the repetition of a check is not: in the flat case the second check changes nothing (Section~\ref{ss:repeatidea}). Then go back to the outline.
\item \emph{Complete:} read in order. Every proof that needs more than one argument is a list of numbered steps. Each step has one claim and one reason. The reason quotes a rule, an earlier step, or a lemma.
\end{itemize}
The four theorems of the Introduction are proved in Sections~\ref{s:four} and \ref{s:repeat} (Theorem~\ref{t:main1}), in Section~\ref{s:needed} (Theorem~\ref{t:main2}), in Sections~\ref{s:third} to \ref{s:fixed456} (Theorem~\ref{t:main3}) and in Section~\ref{s:stronger} (Theorem~\ref{t:main4}). The proof of Theorem~\ref{t:main2} is a calculation with tables. It uses no operators and can be read directly after the Introduction. The proof of Theorem~\ref{t:main3} uses Section~\ref{s:four}, but not Section~\ref{s:repeat}. The proof of Theorem~\ref{t:main4} uses Sections~\ref{s:four} and \ref{ss:oneuse}. What comes after Section~\ref{s:stronger} compares, tests and reports.

\paragraph{Rules with a code.} Small facts have codes such as \ru{PT5} (fifth fact about the partial trace). In the pdf file each code is a link. The list on page~\pageref{t:pocket} shows the facts of Section~\ref{s:background} on one page, and the list on page~\pageref{t:pocketb} shows the later ones. Both lists are reminders: some conditions and some second halves are left out there. The exact statement is at the fact itself. The later codes are these:
\begin{center}\small
\begin{tabular}{@{}l@{\ \ }l@{\qquad}l@{\ \ }l@{}}\toprule
\ru{TP1}--\ru{TP5}, \ru{JP1}--\ru{JP3}&typical projections, Section~\ref{s:typical}&
\ru{ES1}--\ru{ES5}&entropy estimates, Section~\ref{s:entropies}\\
\ru{EX1}--\ru{EX10}&success exponents, Section~\ref{s:exponents}&
\ru{ST1}--\ru{ST4}&the experiment, Section~\ref{ss:experiment}\\
\ru{PR1}--\ru{PR3}&preparing a register, Section~\ref{s:preparing}&
\ru{RM1}, \ru{RM2}&one register, Section~\ref{ss:registers}\\
\ru{CU1}--\ru{CU4}, \ru{MI1}, \ru{MI2}&the environment, Section~\ref{s:cutting}&
\ru{RR1}--\ru{RR3}&random registers, Section~\ref{ss:registers}\\
\ru{CR1}, \ru{CR2}&across a cut, Section~\ref{s:across}&
\ru{RC1}--\ru{RC3}&repeated check, Section~\ref{ss:mtimes}\\
\ru{KC1}--\ru{KC4}&the numbers of a check, Section~\ref{s:checks}&
\ru{PQ1}--\ru{PQ3}&its projection, Section~\ref{ss:projection}\\
\ru{EX11}, \ru{VE9}&fresh systems, Section~\ref{ss:mediated}&&\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Words.}\phantomsection\label{t:words} One word for one thing. First the words of the experiment:
\begin{center}\small
\begin{longtable*}{@{}l@{\quad}p{0.74\linewidth}@{}}\toprule
register&a quantum system that we bring in\\
preparation&the operation $W$ that makes a register from another system (Section~\ref{s:preparing})\\
source, row&$X$ and $Y$ are the sources. A row is a source, the registers made from it, and the two sites that are checked with them. In a long row one more register is made (Section~\ref{ss:longrows})\\
site, partner&a site is $A$, $B$, $C$ or $D$; its partner is the register with which it is checked\\
type&the original system whose role a register plays; $B_1$ has the type $B$\\
twin&$B_2,D_2,A_2,C_2$: a second register that a preparation leaves behind\\
environment&the sources and their twins, after the preparations; they are not used again\\
check&an operation on a site and its partner that can succeed or fail (Definition~\ref{d:check})\\
gain, price, cost&three numbers of a check: what it tells us, what it costs in the success probability, and what it costs across a cut\\
group&two sites, one from each row; $R$ is one group and $\Rbar$ the other one\\
kept, dropped&a partner is kept if it appears in the entropies; it is dropped (thrown away) if it is traced out\\
companions&the other four systems, divided into two parts $\Uh,\Vh$, one for each of the two systems of a pair check\\
helpers&two further systems that a check brings in as fresh copies (only in Section~\ref{s:stronger})\\
cut, side&a cut is a division of all systems into two parts, and nothing else; the parts are its two sides. ``The two sides'' $A,C,X$ and $B,D,Y$ are those of the pair checks\\
soft cut, level&an operation that lowers large eigenvalues (Section~\ref{s:cutting}); it has nothing to do with a cut. Its level is the number $h$: eigenvalues above $2^{-nh}$ are lowered to $2^{-nh}$. So a larger $h$ means that more is lowered\\
mirror image&what one gets by the exchange $A\leftrightarrow B$, $C\leftrightarrow D$, $X\leftrightarrow Y$\\\bottomrule
\end{longtable*}
\end{center}
Then the words for numbers and operators:
\begin{center}\small
\begin{longtable*}{@{}l@{\quad}p{0.74\linewidth}@{}}\toprule
member&the inequality \eqref{EM} for one value of $M$\\
table&a list of numbers, one for every block of systems; it need not belong to a state (Section~\ref{ss:tables})\\
order&a way to give the six names $A,B,C,D,X,Y$ to the six systems; there are $720$\\
marginal&what a block of systems sees of a state: the partial trace over all other systems. ``The eigenvalues of a block'' are the eigenvalues of its marginal\\
flat&a state is flat if for every block all nonzero eigenvalues of the marginal are equal (Section~\ref{ss:setting})\\
information&a number of the form $I(U{:}V)$ or $I(U{:}V|W)$; we also use the plural\\
effect&the operator $M$ for which $\bra vM\ket v$ is the probability that an operation, or a whole sequence of operations, succeeds on the vector $v$ (Section~\ref{ss:effects})\\
exponent&an effect has the exponent $a$ if on almost all of $\Psi$ it is at least about $2^{-na}$. A small exponent means that success is frequent (Section~\ref{s:exponents})\\
contraction&an operator that makes no vector longer (rule \ru{LA3})\\
Bell pair, GHZ state&two qubits in the state $\frac1{\sqrt2}(\ket{00}+\ket{11})$; several qubits in the state $\frac1{\sqrt2}(\ket{0\cdots0}+\ket{1\cdots1})$, so that all hold the same random bit\\
empty, trivial&a system of dimension one; it holds nothing\\\bottomrule
\end{longtable*}
\end{center}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 bx/.style={draw=black!60,rounded corners=2pt,align=center,inner sep=4pt,font=\footnotesize,fill=black!2},
 bff/.style={bx,draw=envc,fill=envc!6},
 new/.style={bx,draw=prepc,fill=prepc!10},
 ar/.style={-{Stealth[length=1.6mm]},draw=black!60}]
\node[bx] (bg) at (6.4,0) {Section 3: background, strong subadditivity};
\node[bff] (ty) at (2.0,-1.5) {Section 5\\typical projections};
\node[bff] (ac) at (6.9,-1.5) {Section 9\\across a cut};
\node[bff] (en) at (11.6,-1.5) {Section 11\\operators $\to$ entropies};
\node[bff] (ex) at (2.0,-3.1) {Section 6\\success exponents};
\node[bff] (pr) at (.7,-4.7) {Section 7\\prepare a register};
\node[new] (cu) at (4.2,-4.7) {Section 8\\environment, soft cut};
\node[new] (ch) at (8.3,-3.9) {Section 10\\checks};
\node[new] (fo) at (6.4,-6.4) {Section 12: four kept partners, strong subadditivity twice. The member $M=1$};
\node[new] (re) at (2.4,-8.0) {Section 13: repeated checks\\Theorem \ref{t:main1}, every $M$};
\node[new] (th) at (7.2,-8.0) {Section 15: check through\\a third system};
\node[new] (ff) at (11.7,-8.0) {Sections 16, 17: fixed factors\\Theorem \ref{t:main3}};
\node[new] (ne) at (2.4,-9.6) {Section 14: every member is needed\\Theorem \ref{t:main2}};
\node[new] (gg) at (11.7,-9.6) {Section 18: never weaker than BFF\\Theorem \ref{t:main4}};
\draw[ar] (bg)--(ty); \draw[ar] (bg)--(ac); \draw[ar] (bg)--(en);
\draw[ar] (ty)--(ex); \draw[ar] (ex)--(pr); \draw[ar] (ex)--(cu); \draw[ar] (pr)--(cu);
\draw[ar] (ex)--(ch); \draw[ar] (ac)--(ch); \draw[ar] (ty)--(ch);
\draw[ar] (pr)--(fo); \draw[ar] (cu)--(fo); \draw[ar] (ch)--(fo); \draw[ar] (en.south) -- ($(fo.north)+(5.2,0)$);
\draw[ar] (fo)--(re); \draw[ar] (th)--(ff); \draw[ar] (fo)--(ff); \draw[ar] (ff)--(gg); \draw[ar,densely dashed] (re)--(ne);
\end{tikzpicture}
\caption{Map of the proofs. Brown: lemmas of Berta, Fanizza and Fraser, proved again here (Section 11 also contains two new estimates). Green: the parts that differ from their paper. Section 8 follows their lemmas on the environment, with a better number. In Sections 12, 13 and 16 to 18 the plan of the experiment is theirs; Section~\ref{ss:different} says what is different. The dashed arrow: Section 14 uses only the statement of the general theorem, not its proof. Section 18 uses Section~\ref{ss:oneuse} of Section 16, but not the bounds with fixed factors. Not drawn: all sections use the rules of Section 3, Section 15 uses Sections 7 and 10, and Section 18 uses Sections 5, 6, 9 and 10.}
\label{f:map}
\end{figure}

\Needspace{12\baselineskip}\paragraph{Symbols.} Use this table as a dictionary. Everything is defined again in the text.
\begin{center}\small
\begin{longtable*}{@{}>{\raggedright\arraybackslash}p{0.19\linewidth}p{0.75\linewidth}@{}}
\toprule
symbol&meaning\\\midrule
\endhead
$\psi$, $\Psi$&the given pure state on $ABCDXY$; $n$ copies of it\\
$\Sp J$, $\Ip UV$, $\Ipc UVW$&entropy and informations in the state $\psi$ (one copy). In the Introduction the index $\psi$ is left out\\
$z,r,s,u,t,P$&the numbers of Section~\ref{s:intro}\\
$a,b,c,a'$&the costs of the pair checks of $AD$, $BC$, $CD$ and $AB$, \eqref{e:costs}\\
$\chi$, $\delta$, $\delta'$&cost of a check, $\chi=\delta+\delta'$ (Definition~\ref{d:check})\\
$x_e$, $g_e$, $\delta_e$, $\delta'_e$, $\chi_e$&price, gain and costs of the check of the site $e$ (Definition~\ref{d:check})\\
$g$&in the results: the number $(z-r)+(z-s)$ (Sections~\ref{ss:fourthintro} to \ref{ss:open} and \ref{s:stronger} to \ref{s:status})\\
$M$, $m$&in Section~\ref{s:repeat}: $M$ is the number in \eqref{EM}, and $m\le M$ counts the repetitions. In Section~\ref{s:needed}, $m$ is the number of a table\\
$\omega_J$&marginal of $\Psi$ on the block $J$\\
$\Pi_J$, $E_{UV}$&typical projection of a block; joint typical projection of a pair\\
$\varepsilon_n=n^{-1/4}$&width of the typical window\\
$\lel$, $o(n)$&``at most, up to a factor $2^{o(n)}$''\\
$w_J$, $\Mat(w)$&marginal of a vector; matrix of its amplitudes\\
$M$, $Q$&in Sections~\ref{s:exponents} to \ref{s:cutting}: effect of an operation; accepting effect\\
$\Lambda$&a projection onto some eigenvectors: those with small eigenvalues, or those of one class\\
$\Lc Ha$&operators with exponent at most $a$ on $H$\\
$\Wp XB$, $\Wc XB$&makes a register $B_1$ from $X$; the same with the soft cut of the environment\\
$B_1$, $B_2$&new register in the role of $B$; its twin in the environment\\
$O$, $L$&in Section~\ref{s:cutting}: other systems; systems for later checks\\
$\Env$, $\Gamma$&marginal of $WW^\dagger$ on the environment; projection onto its large eigenvalues\\
$h$, $h_X$, $h_Y$&level of the soft cut, $h=\Sp B-\Ip XO$\\
$\iota$&price of later checks, $\iota=\Ipc BLX$\\
$T=\sum_kF_k\otimes H_k$&operator of a check, decomposed for a cut\\
$c(T)$, $c(T^\dagger)$&crossing constants\\
$R$, $\Rbar$; $K_R$, $K_{\Rbar}$&the two groups of sites; the blocks of their partners. A prime means: after the checks\\
$\tau_e$, $k_e$&type of the partner of the site $e$; the partner itself\\
$v_0,v_1,v_2,w$&the vector in the stages of the experiment; $v_3$ in Section~\ref{ss:oneuse}: after the direct checks\\
$\rho_X$, $\rho_Y$&what the second preparations make of random registers\\
$p$, $\ell$, $\xi$&success probability, $\frac1n\log\frac1p$, state after success\\
$G_R$, $\kappa_R$&where the outputs of $R$ can be, \eqref{e:GR}; how small $G_R$ is where $\xi$ sits\\
$\hat G$, $\mu$&in Section~\ref{ss:class}: the same for the outputs on the side of the sites only; lower end of a class of its eigenvalues\\
$T^{(m)}$, $w_m$, $p_m$, $\ell_m$&check applied $m$ times; the vector after it, its squared length, and $\frac1n\log\frac1{p_m}$\\
$\Delta$&in Section~\ref{ss:elimination}: all terms of the inequality that do not depend on $m$\\
$\mathbf f$, $\mathbf t_m$, $[UV]$&tables: the table of \cite{BFF}, Section 2; those of Theorem~\ref{t:needed}; a Bell pair\\
$\PhN$, $\PhE$&right side minus left side of \eqref{NM} and \eqref{EM} without the costs\\
$y_A$, $y_B$&$\Ipc CDA$ and $\Ipc CDB$, \eqref{e:y}\\
$\lambda$&in Sections~\ref{ss:oneuse} and \ref{ss:gproof}: exponent of the short vector\\
$i$, $j$, $l$, $q$, $O'$&in Section~\ref{ss:mediated}: three informations that give the numbers of a check with two helpers ($l$ is not the success exponent $\ell$); the fresh vector that contains the helpers; the rest of this fresh copy\\
\bottomrule
\end{longtable*}
\end{center}
\emph{Letters with two meanings.} The letters of the results first. $M$ is the number of the member in \eqref{EM}; in Sections~\ref{s:exponents} to \ref{s:cutting} it is an effect. $a$ and $b$ are the costs of the Introduction; in Sections~\ref{s:exponents} to \ref{s:cutting} $a$ is an exponent, and in the boxes with numbers $b$ is also the value of a bit. $g$ is the gain of a check, but in the results (Sections~\ref{ss:fourthintro} to \ref{ss:open} and \ref{s:stronger} to \ref{s:status}) it is the number $(z-r)+(z-s)$. $x$ is the price of a check, and also a vector or an eigenvalue. $\lambda$ is an eigenvalue or a factor, and in Sections~\ref{ss:oneuse} and \ref{ss:gproof} the exponent of the short vector. $\Uh$ and $\Vh$ are the companions of a pair check, and the helpers in Section~\ref{ss:mediated}. $q$ is $3^m$ in Section~\ref{s:needed} and a vector in Section~\ref{ss:mediated}. $N$ is the matrix of a vector; in the outline and in Sections~\ref{ss:average} and \ref{s:cutting} it is an effect, and in Section~\ref{ss:class} a number that does not depend on $n$, twice the number $J$ of classes. $S$ is the entropy; in Sections~\ref{ss:repeatidea}, \ref{ss:mtimes} and \ref{ss:onerepeat} $S$ and $S_m$ are also the last operator of a repeated check. $C$ is a system; $C_e$ and $C_{\Rbar}$ in Sections~\ref{ss:success} and \ref{ss:third} are checks. $\rho_J$ is the marginal of $\psi$ on $J$, but $\rho_X$ and $\rho_Y$ are the operators of Section~\ref{ss:registers}. $G_X$ is the product of all operators of row $X$ in the proof of Proposition~\ref{p:success}, and an operator on $XB_2$ in Lemma~\ref{l:random}. $J$ is a block; in the outline it is also the first preparation with the soft cut, and in the proof of Lemma~\ref{l:class} an integer. $\eta$ is an exponent in the outline, and $\eta_M$ is a factor at the end of Section~\ref{ss:elimination}. Then the other ones. $H$ is a block in Section~\ref{s:exponents} and in $\Lc Ha$; it is an operator in \ru{EN10}, in \ru{ES3} and in Section~\ref{ss:third}. $E$ is a projection, except in \ru{EN6} and in step (3) of the proof of Lemma~\ref{l:elementary}, where it is a block; $E_M$ is a number in Section~\ref{s:needed}. $V$ is a block, except in \ru{VE7} and in Section~\ref{ss:second}, where it is a contraction; with an index, $V_X$ and $V_Y$ are operators (Section~\ref{ss:registers}); in Section~\ref{ss:neither} $T$ is a table and $V(T)$ is a number. $W$ is a block in $I(U{:}V|W)$, and otherwise the operator of a preparation. $Z$ is a system in \ru{EN10}, \ru{ES3} and \ru{VE9}, an operator in the proof of \ru{EN8}, a random variable in the proof of Lemma~\ref{l:typ}, and a linear map in Section~\ref{s:cutting}. $G$ is an operator, but in \ru{CR2} it stands for further systems and in Section~\ref{s:third} for the third system; $G(j)$ is a function in Section~\ref{s:needed}. $K$ is a block, except in Sections~\ref{s:background}, \ref{s:cutting} and \ref{s:checks}, where it is also an operator. The operator $\Env$ of Section~\ref{s:cutting} is not one of the projections $E$. A tilde moves an index in Section~\ref{s:cutting}; in Lemma~\ref{l:third} $\widetilde T$ is a product of two operators. The text says each time what is meant.

\section{Background from zero}\label{s:background}

This section proves every small fact that is used later, except \ru{VE9}, which is needed only for \eqref{G} and stands in Section~\ref{ss:mediated}. Each fact has a code, for instance \ru{PT5}. Later proofs quote the code, and in the pdf file the code is a link to the fact. A reader who knows a fact can skip its proof. The list on page~\pageref{t:pocket} collects the codes of this section. The later ones are on page~\pageref{t:pocketb}.

\subsection{Vectors and operators}\label{ss:linalg}

\paragraph{Conventions.}
A \emph{system} is a complex vector space of finite dimension with an inner product $\braket vw$. The length of a vector is $\norm v=\sqrt{\braket vv}$. Several systems together have the tensor product of their spaces. A \emph{block} is a set of systems. If the blocks $U$ and $V$ have no system in common, we call them \emph{disjoint} and write $UV$ for their union. The empty block has the one-dimensional space of numbers. A \emph{qubit} is a system with the orthonormal basis $\ket0,\ket1$.

We write $\ket v$ for a vector $v$, and $\bra v$ for the linear map that sends a vector $w$ to the number $\braket vw$. So $\ket v\bra w$ is the operator that sends $x$ to $\braket wx\,v$, and $\bra vM\ket w$ is the inner product of $v$ with $Mw$. If $v$ is a vector on $V$ only, $\bra v$ also acts on vectors on $UV$, and the result is a vector on $U$.

An \emph{operator} is a linear map, possibly from one space to another one. $G^\dagger$ is the adjoint of $G$, and $\one$ is an identity operator. We do not write identity operators: if $G$ acts on $U$ and $w$ is a vector on $UV$, then $Gw$ means $(G\otimes\one_V)w$. If $G$ acts on $U$ and $G'$ acts on $V$ and $U,V$ are disjoint, then $GG'=G'G=G\otimes G'$. We quote this as \emph{disjoint blocks commute}. An operator that ``acts on $J$'' may also map $J$ to other systems $J'$. Then $J$ is replaced by $J'$ in the result. For instance the rule \ru{VE3} below reads $(Gw)_{J'}=Gw_JG^\dagger$ in this case.

In Sections~\ref{ss:linalg}, \ref{ss:ptrace} and \ref{ss:on} and in \ru{EN8} the letters $A,B,C$ are names of arbitrary operators. Everywhere else $A,B,C,D,X,Y$ are systems. (In Sections~\ref{s:preparing} and \ref{s:cutting} $X$ and $B$ stand for arbitrary blocks.)

An operator $M$ from a space to itself is \emph{positive}, $M\ge0$, if $M=M^\dagger$ and $\bra vM\ket v\ge0$ for every vector $v$. ($M=M^\dagger$ is called \emph{Hermitian}.) For a Hermitian operator $M\ge0$ means that no eigenvalue is negative. $A\le B$ means $B-A\ge0$. Such inequalities can be chained, added, and multiplied by numbers $\ge0$. A \emph{projection} is an operator $\Pi=\Pi^\dagger=\Pi^2$. If $M=\sum_i\lambda_i\proj i$ with orthonormal eigenvectors $\ket i$, then $f(M)=\sum_if(\lambda_i)\proj i$ for every function $f$. In particular $\sqrt M$ is defined for $M\ge0$.

\fact{LA1}{\emph{An inequality survives a sandwich.} If $A\le B$, then $GAG^\dagger\le GBG^\dagger$ for every operator $G$.}
{$\bra vG(B-A)G^\dagger\ket v=\bra{G^\dagger v}(B-A)\ket{G^\dagger v}\ge0$ for every $v$.}
{For $G=\bra0$ on one qubit this is the inequality $\bra0A\ket0\le\bra0B\ket0$ between two numbers.}

\factstatement{LA2}{\emph{Norm.} $\norm G$ is the largest value of $\norm{Gv}$ for vectors $v$ of length one.
\begin{itemize}[itemsep=0pt,topsep=2pt,leftmargin=3.4em]
\item[(a)] $\norm{GG'}\le\norm G\norm{G'}$.
\item[(b)] $G^\dagger G$ and $GG^\dagger$ have the same nonzero eigenvalues with the same multiplicities, and $\norm G^2=\norm{G^\dagger G}=\norm{GG^\dagger}$.
\item[(c)] For $M\ge0$ the norm $\norm M$ is the largest eigenvalue, and $M\le\lambda\one$ holds exactly if $\norm M\le\lambda$.
\item[(d)] $\norm{G\otimes G'}=\norm G\norm{G'}$.
\item[(e)] $G$, its adjoint $G^\dagger$, its complex conjugate $\overline G$ and its transpose $G^{\mathsf T}$ (both taken in fixed orthonormal bases) have the same norm.
\end{itemize}}
\begin{steps}
\item (a) holds: $\norm{GG'}\le\norm G\,\norm{G'}$.
\why{$\norm{GG'v}\le\norm G\,\norm{G'v}\le\norm G\,\norm{G'}$ for $\norm v=1$.}
\item (c) holds: for $M\ge0$ the norm $\norm M$ is the largest eigenvalue, and $M\le\lambda\one$ means $\norm M\le\lambda$.
\why{Write $v=\sum_iv_i\ket i$ in an eigenbasis of $M$. Then $\norm{Mv}^2=\sum_i\lambda_i^2|v_i|^2$, and this is largest if $v$ is the eigenvector with the largest eigenvalue. $M\le\lambda\one$ means $\lambda_i\le\lambda$ for all $i$.}
\item If $G^\dagger Gx=\lambda x$ with $\lambda\ne0$ and $x\ne0$, then $GG^\dagger(Gx)=\lambda(Gx)$ and $Gx\ne0$.
\why{$GG^\dagger(Gx)=G(G^\dagger Gx)=\lambda Gx$. If $Gx$ were $0$, then $\lambda x=G^\dagger Gx=0$.}
\item The first half of (b) holds: $G^\dagger G$ and $GG^\dagger$ have the same nonzero eigenvalues with the same multiplicities.
\why{By (3), $G$ maps the eigenspace of $G^\dagger G$ for $\lambda$ into that of $GG^\dagger$ for $\lambda$ and sends no vector except $0$ to $0$. So the second space has at least the dimension of the first. Exchange $G$ and $G^\dagger$ to get the converse.}
\item The second half of (b) holds: $\norm G^2=\norm{G^\dagger G}=\norm{GG^\dagger}$.
\why{$\norm{Gv}^2=\bra vG^\dagger G\ket v$. Its largest value is the largest eigenvalue of $G^\dagger G$, which is $\norm{G^\dagger G}$ by (c). By (4), $GG^\dagger$ has the same largest eigenvalue.}
\item (d) holds: $\norm{G\otimes G'}=\norm G\,\norm{G'}$.
\why{$(G\otimes G')^\dagger(G\otimes G')=G^\dagger G\otimes G'^\dagger G'$. Its eigenvalues are the products of the eigenvalues of the two factors. Use (b) and (c).}
\item (e) holds: $G$, $G^\dagger$, $\overline G$ and $G^{\mathsf T}$ have the same norm.
\why{$\norm{G^\dagger}^2=\norm{GG^\dagger}=\norm G^2$ by (b). The vector $\overline Gv$ is the complex conjugate of $G\overline v$ and has the same length, so $\norm{\overline G}=\norm G$. The transpose is the complex conjugate of $G^\dagger$.}
\end{steps}
\factexample{$G=3\,\ket0\bra1$ has $G^\dagger G=9\proj1$ and $GG^\dagger=9\proj0$, so $\norm G=3$.}

\fact{LA3}{\emph{Contractions.} $G$ is a contraction if $\norm G\le1$. This is the same as $G^\dagger G\le\one$ and the same as $GG^\dagger\le\one$. Products and tensor products of contractions are contractions. Projections are contractions. The trace of a projection is its rank.}
{\ru{LA2}~(b), (c) for the first statement, \ru{LA2}~(a), (d) for products. A projection has eigenvalues $0$ and $1$, and $1$ occurs as often as the rank says.}
{``Multiply by $\tfrac12$'' is a contraction. ``Multiply by $\tfrac12$ for each of $n$ copies'' is multiplication by $2^{-n}$.}

\fact{LA4}{\emph{Traces.} For $A,B\ge0$ we have $0\le\Tr AB\le\norm A\,\Tr B$. If $A\le A'$ and $B\ge0$, then $\Tr AB\le\Tr A'B$; here $A$ and $A'$ need only be Hermitian.}
{$\Tr AB=\Tr\sqrt BA\sqrt B$, because the trace is cyclic, and $\sqrt BA\sqrt B\ge0$ for $A\ge0$ by \ru{LA1}. So $\Tr AB\ge0$. Apply this to $A'-A$ in place of $A$, and to $\norm A\one-A$, which is positive by \ru{LA2}~(c).}
{$A=\proj0$, $B=\operatorname{diag}(p,1-p)$: $\Tr AB=p\le1=\norm A\Tr B$.}

\fact{LA5}{\emph{Tensor products.} If $0\le A\le A'$ and $0\le B\le B'$, then $A\otimes B\le A'\otimes B'$.}
{$A'\otimes B'-A\otimes B=(A'-A)\otimes B'+A\otimes(B'-B)$. A tensor product of positive operators is positive, because its eigenvalues are products of eigenvalues.}
{A projection $\Pi$ has $\Pi\le\one$. So $\Pi\otimes B\le\one\otimes B$ for $B\ge0$.}

\fact{LA6}{\emph{Selecting eigenvalues.} Let $M$ be Hermitian and $t$ a real number. $\one\{M<t\}$ is the projection onto the span of the eigenvectors of $M$ with eigenvalue less than $t$. The projection $\one\{M\ge t\}$ is $\one-\one\{M<t\}$. In the same way for $\le$ and $>$. All of them commute with $M$. If $M\ge0$, $t>0$ and $\Lambda=\one\{M<t\}$, then
\[\Lambda M\Lambda\le t\,\Lambda\qquad\text{and}\qquad M\ge t\,(\one-\Lambda).\]}
{All operators are diagonal in the eigenbasis of $M$. For an eigenvalue $\lambda<t$ the two claims read $\lambda\le t$ and $\lambda\ge0$. For $\lambda\ge t$ they read $0\le0$ and $\lambda\ge t$.}
{$M=\operatorname{diag}(0.1,\,0.9)$ and $t=\tfrac12$: $\Lambda=\proj0$, $\Lambda M\Lambda=0.1\proj0\le\tfrac12\proj0$, $M\ge\tfrac12\proj1$.}

\fact{LA7}{\emph{A bound and a support.} If $0\le M\le\lambda\one$ and $M=\Pi M\Pi$ with a projection $\Pi$, then $M\le\lambda\Pi$.}
{$M=\Pi M\Pi\le\Pi(\lambda\one)\Pi=\lambda\Pi$ by \ru{LA1}.}
{$M=\tfrac12\proj0$ is at most $\tfrac12\proj0$, which says more than $M\le\tfrac12\one$.}

\factstatement{LA8}{\emph{Cauchy--Schwarz.} $|\braket vw|\le\norm v\norm w$. For operators put $\norm G_2=\sqrt{\Tr G^\dagger G}$. Then $|\Tr G^\dagger G'|\le\norm G_2\norm{G'}_2$ and $\norm{GG'}_2\le\norm G\,\norm{G'}_2$.}
\begin{steps}
\item $|\braket vw|\le\norm v\norm w$.
\why{For $\norm v=\norm w=1$ and $c=\braket wv$ we have $0\le\norm{v-cw}^2=1-|c|^2$. Scaling gives the general case.}
\item $|\Tr G^\dagger G'|\le\norm G_2\norm{G'}_2$.
\why{The entries of a matrix form a long vector. $\Tr G^\dagger G'$ is the inner product of two such vectors, and $\norm G_2$ is the length. Use (1).}
\item $\norm{GG'}_2\le\norm G\,\norm{G'}_2$.
\why{$\norm{GG'}_2^2=\Tr(G^\dagger G)(G'G'^\dagger)\le\norm{G^\dagger G}\Tr G'G'^\dagger=\norm G^2\norm{G'}_2^2$ by \ru{LA4} and \ru{LA2}~(b).}
\end{steps}
\factexample{$G=\one$ on a qubit: $\norm G=1$ but $\norm G_2=\sqrt2$.}

\factstatement{LA9}{\emph{Rows and columns of operators.} Let $G_1,\dots,G_m$, $K_1,\dots,K_m$ and $N$ be operators and $v_1,\dots,v_m$ vectors.
\begin{align*}
\text{(a)}\quad&\Bignorm{\sum_iG_iv_i}^2\le\Bignorm{\sum_iG_iG_i^\dagger}\ \sum_i\norm{v_i}^2,\\
\text{(b)}\quad&\Bignorm{\sum_iG_iNK_i}^2\le\Bignorm{\sum_iG_iG_i^\dagger}\ \norm N^2\ \Bignorm{\sum_iK_i^\dagger K_i}.
\end{align*}}
\begin{steps}
\item Let $\mathsf R$ be the operator that maps a list $(v_1,\dots,v_m)$ to $\sum_iG_iv_i$ (a row of operators). Then $\norm{\mathsf R}^2=\bignorm{\sum_iG_iG_i^\dagger}$.
\why{$\mathsf R^\dagger$ maps $v$ to the list $(G_1^\dagger v,\dots,G_m^\dagger v)$, so $\mathsf R\mathsf R^\dagger=\sum_iG_iG_i^\dagger$. Use \ru{LA2}~(b).}
\item (a) holds: $\bignorm{\sum_iG_iv_i}^2\le\bignorm{\sum_iG_iG_i^\dagger}\,\sum_i\norm{v_i}^2$.
\why{$\norm{\mathsf R(v_1,\dots,v_m)}^2\le\norm{\mathsf R}^2\sum_i\norm{v_i}^2$.}
\item Let $\mathsf C$ be the operator that maps $v$ to the list $(K_1v,\dots,K_mv)$ (a column of operators). Then $\norm{\mathsf C}^2=\bignorm{\sum_iK_i^\dagger K_i}$.
\why{$\mathsf C^\dagger$ maps a list $(w_1,\dots,w_m)$ to $\sum_iK_i^\dagger w_i$, so $\mathsf C^\dagger\mathsf C=\sum_iK_i^\dagger K_i$. Use \ru{LA2}~(b).}
\item (b) holds: $\bignorm{\sum_iG_iNK_i}^2\le\bignorm{\sum_iG_iG_i^\dagger}\,\norm N^2\,\bignorm{\sum_iK_i^\dagger K_i}$.
\why{$\sum_iG_iNK_i=\mathsf R\,(\one\otimes N)\,\mathsf C$, where $\one\otimes N$ applies $N$ to every member of the list. Use \ru{LA2}~(a) and (d).}
\end{steps}
\factexample{$G_1=\proj0$, $G_2=\proj1$: $\sum_iG_iG_i^\dagger=\one$, so the row has norm $1$, although $\norm{G_1}+\norm{G_2}=2$.}

\subsection{Partial trace}\label{ss:ptrace}

Let $A$ be an operator on $UV$ (or from $UV$ to $U'V$). Its \emph{partial trace} over $V$ is
\[
\Tr_VA=\sum_v\bra vA\ket v ,
\]
where $\ket v$ runs through an orthonormal basis of $V$ and $\bra v$ acts on $V$ only. So $\Tr_VA$ is an operator on $U$ (or from $U$ to $U'$). It answers all questions about $U$ alone.

\fact{PT1}{\emph{Basic properties.} $\Tr_VA$ does not depend on the basis. It is linear in $A$, and $\Tr(\Tr_VA)=\Tr A$. Partial traces may be taken one after the other, in any order: $\Tr_{VV'}A=\Tr_V(\Tr_{V'}A)=\Tr_{V'}(\Tr_VA)$. If $A\ge0$, then $\Tr_VA\ge0$. Hence $A\le B$ implies $\Tr_VA\le\Tr_VB$.}
{For two bases, $\sum_{v'}\bra{v'}A\ket{v'}=\sum_{v',v_1,v_2}\braket{v'}{v_1}\bra{v_1}A\ket{v_2}\braket{v_2}{v'}=\sum_{v_1,v_2}\braket{v_2}{v_1}\bra{v_1}A\ket{v_2}=\sum_{v}\bra{v}A\ket{v}$. The trace of $A$ is the sum of $\bra{uv}A\ket{uv}$ over product basis vectors. For two traced systems use the basis $\ket v\ket{v'}$ of $VV'$. For a vector $x$ on $U$, $\bra x\Tr_VA\ket x=\sum_v\bra{xv}A\ket{xv}\ge0$ if $A\ge0$. Apply this to $B-A$.}
{For the \emph{Bell vector} $\ket\beta=(\ket{00}+\ket{11})/\sqrt2$ on $UV$ one finds $\Tr_V\proj\beta=\tfrac12\proj0+\tfrac12\proj1=\tfrac12\one$.}

\fact{PT2}{\emph{Operators on $U$ can be pulled out.} $\Tr_V[GAG']=G\,(\Tr_VA)\,G'$ if $G$ and $G'$ act on $U$.}
{$\bra v$ and $G$ act on different systems, so $\bra vGAG'\ket v=G\bra vA\ket vG'$.}
{$\Tr_V[\proj0_U\,\proj\beta]=\proj0\cdot\tfrac12\one=\tfrac12\proj0$.}

\fact{PT3}{\emph{Operators on $V$ are cyclic.} If $G$ maps $V$ to $V'$ and $A$ maps $UV'$ to $UV$, then $\Tr_{V'}[GA]=\Tr_V[AG]$.}
{$\sum_{v'}\bra{v'}GA\ket{v'}=\sum_{v,v'}\bra{v'}G\ket v\,\bra vA\ket{v'}=\sum_{v,v'}\bra vA\ket{v'}\,\bra{v'}G\ket v=\sum_v\bra vAG\ket v$. The $\bra{v'}G\ket v$ are numbers and can be moved.}
{For trivial $U$ this is $\Tr GA=\Tr AG$.}

\fact{PT4}{\emph{Weighted partial trace.} Let $A\ge0$ on $UV$ and $K\ge0$ on $V$. Then $\Tr_V[KA]=\Tr_V[\sqrt KA\sqrt K]\ge0$. It can only grow if $A$ or $K$ is replaced by a larger operator. For every operator $B$ on $U$ we have $\Tr\bigl[B\,\Tr_V[KA]\bigr]=\Tr[(B\otimes K)A]$.}
{The first equality is \ru{PT3} for one of the two factors $\sqrt K$. Positivity follows from \ru{LA1} and \ru{PT1}. The expression is linear in $A$ and linear in $K$, so positivity gives monotonicity in both. The last formula is \ru{PT2} together with $\Tr\Tr_V=\Tr$.}
{$A=\proj{00}+\proj{11}$ and $K=\tfrac12\one$ on $V$: $\Tr_V[KA]=\tfrac12\one$. This is the probability that a random bit $v$ agrees with the bit $u$.}

\fact{PT5}{\emph{A contraction on the traced system can only decrease.} Let $A\ge0$ on $UV$ and let $G$ be a contraction from $V$ to $V'$. Then $\Tr_{V'}[GAG^\dagger]\le\Tr_VA$.}
{$\Tr_{V'}[GAG^\dagger]=\Tr_V[G^\dagger G\,A]$ by \ru{PT3}, and $G^\dagger G\le\one$ by \ru{LA3}. Use \ru{PT4} with $K=G^\dagger G$ and with $K=\one$.}
{Project $V$ of the Bell vector onto $\ket0$: $\Tr_V[\proj0_V\proj\beta\proj0_V]=\tfrac12\proj0\le\tfrac12\one$.}

\fact{PT6}{\emph{Products.} If $A$ acts on $UV$ and $A'$ on $U'V'$, then $\Tr_{VV'}[A\otimes A']=\Tr_VA\otimes\Tr_{V'}A'$.}
{Use the product basis $\ket v\ket{v'}$.}
{$n$ copies: $\Tr_{V^n}[A^{\otimes n}]=(\Tr_VA)^{\otimes n}$.}

\subsection{Vectors on several systems}\label{ss:vectors}

A \emph{state} on a block $J$ is an operator $\rho\ge0$ on $J$ with $\Tr\rho=1$. It is \emph{pure} if $\rho=\proj v$ with a vector $v$ of length one. We work with vectors, and often with vectors that are not of length one: their squared length will play the role of a probability.

A \emph{yes--no measurement} is described by a contraction $G$. If the system is in the pure state given by $v$, the answer is ``yes'' with probability $\norm{Gv}^2=\bra vG^\dagger G\ket v$, and after a ``yes'' the vector is $Gv$ divided by its length. We say that $G$ \emph{accepts} $v$ if this probability is $1$ or close to $1$. The number $\bra vM\ket v$ is called the \emph{expectation value} of $M$ in $v$.

A \emph{cut} is a division of all systems into two parts. A vector is \emph{entangled} across a cut if it is not a product of a vector on one part and a vector on the other part. The Bell vector is an example. For systems that are not in a pure state we use the word only as a picture. The precise statement is then that a conditional entropy is negative.

Let $w$ be a vector on a set of systems, $J$ a block of them and $J^c$ the block of the other systems. The \emph{marginal} of $w$ on $J$ is the positive operator
\[
w_J=\Tr_{J^c}\proj w .
\]
For an operator $\rho$ on several systems, for instance a state, we write in the same way $\rho_J=\Tr_{J^c}\rho$.

\fact{VE1}{\emph{What a marginal is good for.} $\Tr w_J=\norm w^2$, and $\bra wM\ket w=\Tr Mw_J$ for every operator $M$ on $J$.}
{\ru{PT2} and $\Tr\Tr_{J^c}=\Tr$ give $\Tr Mw_J=\Tr\bigl(M\proj w\bigr)=\bra wM\ket w$. For $M=\one$ this is the first claim.}
{For the Bell vector $\beta$ on $UV$ the marginal is $\beta_U=\tfrac12\one$. The probability to find $U$ in $\ket0$ is $\Tr\proj0\,\tfrac12\one=\tfrac12$.}

\fact{VE2}{\emph{A contraction elsewhere can only decrease a marginal.} If $G$ is a contraction on a block that is disjoint from $J$, then $(Gw)_J\le w_J$.}
{$(Gw)_J=\Tr[G\proj wG^\dagger]$, where the trace is over the systems outside $J$. A contraction on traced systems can only decrease the result (\ru{PT5}).}
{$w=\beta$ on $UV$, $J=U$, and $G=\proj0$ on $V$: $(Gw)_U=\frac12\proj0\le\frac12\one=w_U$.}

\fact{VE3}{\emph{An operator on $J$ itself.} If $G$ acts on $J$, then $(Gw)_J=Gw_JG^\dagger$. In particular, if $\Pi$ is a projection on $J$ and $\Pi w=w$, then $w_J=\Pi w_J\Pi$.}
{$(Gw)_J=\Tr_{J^c}[G\proj wG^\dagger]$, and operators on $J$ can be pulled out of the trace over $J^c$ (\ru{PT2}).}
{$w=\beta$, $G=\proj0$ on $J=U$: $(Gw)_U=\proj0\,\tfrac12\one\,\proj0=\tfrac12\proj0$.}

\paragraph{The matrix of a vector.} Choose orthonormal bases $\ket j$ of $J$ and $\ket k$ of $J^c$. We write $\Mat(w)$ for the matrix with the entries $\braket{jk}{w}$; $j$ labels the rows and $k$ the columns. It is an operator from $J^c$ to $J$. If the two sides have to be named, we say ``the matrix of $w$ for the cut $J\,|\,J^c$''. $G^{\mathsf T}$ is the transpose of $G$ in the chosen bases.

\fact{VE4}{\emph{Dictionary between a vector and its matrix.} Let $N=\Mat(w)$ for the cut $J\,|\,J^c$. (a) If $G$ acts on $J$ and $G'$ on $J^c$, then $\Mat(GG'w)=GNG'^{\mathsf T}$. (b) $w_J=NN^\dagger$ and $w_{J^c}=(N^\dagger N)^{\mathsf T}$. (c) $\norm w=\norm N_2$.}
{(a) $\bra{jk}GG'\ket w=\sum_{j',k'}G_{jj'}\,G'_{kk'}\,N_{j'k'}=(GNG'^{\mathsf T})_{jk}$. (b) $\bra jw_J\ket{j'}=\sum_kN_{jk}\overline{N_{j'k}}=(NN^\dagger)_{jj'}$ and $\bra kw_{J^c}\ket{k'}=\sum_jN_{jk}\overline{N_{jk'}}=(N^\dagger N)_{k'k}$. (c) Both sides squared are the sum of all $|N_{jk}|^2$.}
{The Bell vector has $N=\tfrac1{\sqrt2}\one$, so $NN^\dagger=\tfrac12\one$.}

\fact{VE5}{\emph{The two sides of a cut have the same nonzero eigenvalues.} $w_J$ and $w_{J^c}$ have the same nonzero eigenvalues with the same multiplicities. In particular $\norm{w_J}=\norm{w_{J^c}}=\norm{\Mat(w)}^2$.}
{$w_J=NN^\dagger$ and $w_{J^c}=(N^\dagger N)^{\mathsf T}$ by \ru{VE4}. $NN^\dagger$ and $N^\dagger N$ have the same nonzero eigenvalues by \ru{LA2}~(b). A matrix and its transpose have the same eigenvalues.}
{$w=\sqrt{0.9}\ket{00}+\sqrt{0.1}\ket{11}$: both marginals are $\operatorname{diag}(0.9,\,0.1)$.}

\factstatement{VE6}{\emph{Schmidt decomposition.} Every vector $w$ can be written as $w=\sum_ks_k\ket{x_k}\ket{y_k}$ with $s_k>0$, orthonormal $\ket{x_k}$ on $J$ and orthonormal $\ket{y_k}$ on $J^c$. The $s_k^2$ are the nonzero eigenvalues of $w_J$.}
\begin{steps}
\item Let $\ket{x_k}$ be a complete list of orthonormal eigenvectors of $w_J$ with eigenvalues $s_k^2>0$. Put $\ket{y_k}=s_k^{-1}\braket{x_k}w$, where the inner product is taken on $J$ only, so that $\ket{y_k}$ is a vector on $J^c$. The $\ket{y_k}$ are orthonormal.
\why{$\braket{y_k}{y_l}=\frac1{s_ks_l}\bra w\,\bigl(\ket{x_k}\bra{x_l}\bigr)\,\ket w=\frac1{s_ks_l}\bra{x_l}w_J\ket{x_k}$ by \ru{VE1}. This is $1$ for $k=l$ and $0$ otherwise.}
\item If $w_J\ket x=0$, then $\braket xw=0$.
\why{$\norm{\braket xw}^2=\bra xw_J\ket x=0$.}
\item $w=\sum_k\ket{x_k}\braket{x_k}w=\sum_ks_k\ket{x_k}\ket{y_k}$.
\why{Expand $w$ on the side of $J$ in an eigenbasis of $w_J$. By (2) the eigenvectors with eigenvalue $0$ do not contribute.}
\end{steps}
\factexample{$(\ket{000}+\ket{111})/\sqrt2$ for the cut ``first system against the other two'': $s_1=s_2=1/\sqrt2$, $\ket{x_1}=\ket0$, $\ket{y_1}=\ket{00}$.}

\factstatement{VE7}{\emph{Trace norm.} For a matrix $N$ put $\norm N_1=\Tr\sqrt{NN^\dagger}$. Then $\Tr\sqrt{w_J}=\norm{\Mat(w)}_1$, and $\norm{NN'}_1\le\norm N_2\,\norm{N'}_2$.}
\begin{steps}
\item $\Tr\sqrt{w_J}=\norm{\Mat(w)}_1$.
\why{$w_J=NN^\dagger$ by \ru{VE4}~(b).}
\item $G=NN'$ can be written as $G=\sum_ks_k\ket{a_k}\bra{b_k}$ with $s_k>0$, orthonormal $a_k$ and orthonormal $b_k$. Then $\norm G_1=\sum_ks_k$.
\why{This is \ru{VE6} for the vector whose matrix is $G$; $b_k$ is the complex conjugate of $y_k$. And $GG^\dagger=\sum_ks_k^2\proj{a_k}$.}
\item $V=\sum_k\ket{a_k}\bra{b_k}$ is a contraction, and $\Tr V^\dagger G=\sum_ks_k=\norm G_1$.
\why{$VV^\dagger=\sum_k\proj{a_k}$ is a projection (\ru{LA3}), and $V^\dagger G=\sum_ks_k\proj{b_k}$.}
\item $\norm G_1=\Tr(V^\dagger N)N'\le\norm{V^\dagger N}_2\,\norm{N'}_2\le\norm N_2\,\norm{N'}_2$.
\why{(3), then the second and the third statement of \ru{LA8} with $\norm{V^\dagger}\le1$. (A matrix and its adjoint have the same $\norm\cdot_2$.)}
\end{steps}
\factexample{The Bell vector: $\Tr\sqrt{\tfrac12\one}=2\cdot\tfrac1{\sqrt2}=\sqrt2$.}

\fact{VE8}{\emph{Purification.} Every state $\rho$ on a block $J$ is a marginal of a pure state on $JY$ for some further system $Y$.}
{Let $\rho=\sum_k\lambda_k\proj{x_k}$ with orthonormal eigenvectors and take $\ket\psi=\sum_k\sqrt{\lambda_k}\ket{x_k}\ket k_Y$. Its squared length is $\sum_k\lambda_k=1$. Its marginal on $J$ is $\rho$, because $\braket kl=0$ for $k\ne l$.}
{The mixed bit $\tfrac12\one$ is the marginal of the Bell vector.}

\subsection{Entropies}\label{ss:entropies}

All logarithms have base $2$, except $\ln$, the natural logarithm; $\log y=\ln y/\ln2$. The \emph{entropy} of a state $\rho$ with eigenvalues $\lambda_i$ is
\[
S(\rho)=-\Tr\rho\log\rho=\sum_{i:\lambda_i>0}\lambda_i\log\frac1{\lambda_i} .
\]
The entropy counts in bits what is not known: it is $0$ for a pure state, $1$ for a fair random bit, and $\log d$ for $d$ equal eigenvalues $1/d$.

For a state named $\varphi$ of several systems (pure or not) and a block $J$ we write $S_\varphi(J)=S(\varphi_J)$ for the entropy of the marginal on $J$. The index says which state is meant. We put $S_\varphi(\emptyset)=0$. For disjoint blocks we use
\begin{align*}
S_\varphi(U|V)&=S_\varphi(UV)-S_\varphi(V)&&\text{(conditional entropy)},\\
I_\varphi(U{:}V)&=S_\varphi(U)+S_\varphi(V)-S_\varphi(UV)&&\text{(mutual information)},\\
I_\varphi(U{:}V\,|\,W)&=S_\varphi(UW)+S_\varphi(VW)-S_\varphi(W)-S_\varphi(UVW)&&\text{(conditional mutual information)}.
\end{align*}
If only one state occurs in a proof, we leave out its index there. Each of the three quantities is a sum and difference of entropies. Inserting the definitions one finds $I_\varphi(U{:}V)=S_\varphi(U)-S_\varphi(U|V)$ and $I_\varphi(U{:}V|W)=S_\varphi(U|W)-S_\varphi(U|VW)$. A conditional entropy can be negative: for a Bell pair $UV$ it is $S(U|V)=0-1=-1$.

\fact{EN1}{\emph{Purity.} If $\psi$ is pure on all systems together, then $S_\psi(J)=S_\psi(J^c)$.}
{The two marginals have the same nonzero eigenvalues by \ru{VE5}, and the entropy depends only on these.}
{If $\psi$ is pure on $ABCDXY$, then $S_\psi(XY)=S_\psi(ABCD)$ and $S_\psi(BDY)=S_\psi(ACX)$.}

\fact{EN2}{\emph{Chain rule.} $I_\varphi(U{:}VV'|W)=I_\varphi(U{:}V|W)+I_\varphi(U{:}V'|VW)$.}
{The right side is $[S(UW)+S(VW)-S(W)-S(UVW)]+[S(UVW)+S(VV'W)-S(VW)-S(UVV'W)]$, all in the state $\varphi$. The terms $S(VW)$ and $S(UVW)$ cancel. What is left is the left side.}
{$I(B{:}AC)=I(B{:}C)+I(B{:}A|C)$.}

\factstatement{EN3}{\emph{Strong subadditivity} (Lieb and Ruskai \cite{LR}; quoted, not proved here). For every state and all disjoint blocks $U,V,W$, which may be empty,
\[
I_\varphi(U{:}V\,|\,W)\ge0 .
\]}
\emph{In words:} what $U$ and $V$ tell about each other, after $W$ is known, is never negative. The same statement reads $S_\varphi(U|VW)\le S_\varphi(U|W)$: whoever knows more is less uncertain. For empty $W$ it says $I_\varphi(U{:}V)\ge0$. This is the only theorem that we use without proof.

\fact{EN4}{\emph{More systems, more information.} $I_\varphi(U{:}V|W)\le I_\varphi(U{:}VV'|W)$.}
{\ru{EN2}, and the extra term is nonnegative by \ru{EN3}.}
{$I(B{:}C)\le I(AB{:}CD)$: use the fact twice, once for each side.}

\fact{EN5}{\emph{Purity for differences.} Let $\psi$ be pure. If $W'$ is the block of all systems outside $UVW$, then $I_\psi(U{:}V|W)=I_\psi(U{:}V|W')$. If $V'$ is the block of all systems outside $UV$, then $S_\psi(U|V)=-S_\psi(U|V')$.}
{By \ru{EN1}, $S(UW)=S(VW')$, $S(VW)=S(UW')$, $S(W)=S(UVW')$ and $S(UVW)=S(W')$. Insert this in the definition. In the same way $S(UV)-S(V)=S(V')-S(UV')$.}
{On $ABCDXY$: $I_\psi(B{:}AC|X)=I_\psi(B{:}AC|DY)$.}

\fact{EN6}{\emph{Weak monotonicity.} $S_\varphi(U|V)+S_\varphi(U|W)\ge0$ for disjoint $U,V,W$.}
{Purify the state on $UVW$ with a system $E$ (\ru{VE8}). By \ru{EN5}, $S(U|W)=-S(U|VE)$. So the sum is $S(U|V)-S(U|VE)=I(U{:}E|V)\ge0$ by \ru{EN3}.}
{If $U$ is half of a Bell pair with $V$, then $S(U|V)=-1$. So $S(U|W)\ge1$: nobody else knows anything about $U$.}

\factstatement{EN7}{\emph{Entropy from norms.} For every state $\rho$: $\ -\log\norm\rho\le S(\rho)\le2\log\Tr\sqrt\rho$.}
\begin{steps}
\item $S(\rho)\ge-\log\norm\rho$.
\why{$\log\frac1{\lambda_i}\ge\log\frac1{\norm\rho}$ for every eigenvalue $\lambda_i>0$, and the $\lambda_i$ add up to $1$.}
\item $\ln y\le y-1$ for every $y>0$.
\why{The function $y-1-\ln y$ has the derivative $1-1/y$. So it has its minimum at $y=1$, and there it is $0$.}
\item For numbers $x_i>0$ and weights $p_i\ge0$ with $\sum_ip_i=1$: $\ \sum_ip_i\log x_i\le\log\sum_ip_ix_i$.
\why{Put $m=\sum_ip_ix_i$. By (2) with $y=x_i/m$, $\log x_i\le\log m+\frac1{\ln2}(\frac{x_i}m-1)$. Multiply by $p_i$ and add. The last term gives $\frac1{\ln2}(\frac mm-1)=0$.}
\item $S(\rho)=2\sum_i\lambda_i\log\lambda_i^{-1/2}\le2\log\sum_i\lambda_i^{1/2}=2\log\Tr\sqrt\rho$.
\why{(3) with $p_i=\lambda_i$ and $x_i=\lambda_i^{-1/2}$, over the eigenvalues $\lambda_i>0$.}
\end{steps}
\factexample{If $\rho$ has $d$ equal eigenvalues $1/d$, all three numbers are $\log d$.}

\factstatement{EN8}{\emph{The logarithm respects the order of operators.} Let $A$ and $B$ be positive operators without eigenvalue $0$. If $A\le B$, then $\log A\le\log B$.}
\begin{steps}
\item All eigenvalues of $Z=A^{-1/2}BA^{-1/2}$ are at least $1$.
\why{$\one=A^{-1/2}AA^{-1/2}\le A^{-1/2}BA^{-1/2}$ by \ru{LA1}.}
\item \emph{Inverses reverse the order:} $B^{-1}\le A^{-1}$.
\why{By (1), $Z^{-1}=A^{1/2}B^{-1}A^{1/2}\le\one$. Sandwich this with $A^{-1/2}$ (\ru{LA1}).}
\item \emph{The logarithm is an integral of inverses:} $\ln x=\int_0^\infty\bigl(\frac1{1+t}-\frac1{x+t}\bigr)\,dt$ for every number $x>0$.
\why{The integral up to $T$ is $\ln(1+T)-\ln(x+T)+\ln x$, and $\frac{1+T}{x+T}\to1$ for $T\to\infty$.}
\item $\ln A=\int_0^\infty\bigl(\frac1{1+t}\one-(A+t\one)^{-1}\bigr)\,dt$, and the same for $B$.
\why{Apply (3) to every eigenvalue of $A$. All operators are diagonal in the eigenbasis of $A$.}
\item $\ln A\le\ln B$, and so $\log A\le\log B$.
\why{$A+t\one\le B+t\one$ for every $t\ge0$. By (2), $-(A+t\one)^{-1}\le-(B+t\one)^{-1}$. So for every vector $v$ the expectation value of the integrand in (4) is at most the one for $B$. Integrate over $t$. The factor between $\ln$ and $\log$ is $\ln2>0$.}
\end{steps}
\factexample{The square does \emph{not} respect the order of operators, so the property is special. Take $A=\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)$ and $B=\bigl(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\bigr)$. Then $B-A=\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)\ge0$, but $B^2-A^2=\bigl(\begin{smallmatrix}3&1\\1&0\end{smallmatrix}\bigr)$ has the determinant $-1$ and so a negative eigenvalue.}

\factstatement{EN9}{\emph{Relative entropy is not negative.} If $\rho$ is a state and $\sigma$ a state without eigenvalue $0$, then $\Tr\rho\log\sigma\le\Tr\rho\log\rho$.}
\begin{steps}
\item Let $\rho=\sum_ip_i\proj i$ and $\sigma=\sum_jq_j\proj j$ with orthonormal eigenvectors, and $c_{ij}=|\braket ij|^2$. Then $\sum_jc_{ij}=1$ for every $i$, and $\sum_ic_{ij}=1$ for every $j$.
\why{The $\ket i$ and the $\ket j$ are two orthonormal bases.}
\item $\Tr\rho\log\sigma-\Tr\rho\log\rho=\displaystyle\sum_{i:p_i>0}\sum_jp_ic_{ij}\log\frac{q_j}{p_i}$.
\why{$\Tr\rho\log\sigma=\sum_{i,j}p_ic_{ij}\log q_j$, and $\Tr\rho\log\rho=\sum_{i:p_i>0}p_i\log p_i$, where $1=\sum_jc_{ij}$ may be inserted.}
\item This is at most $\displaystyle\frac1{\ln2}\sum_{i:p_i>0}\sum_jp_ic_{ij}\Bigl(\frac{q_j}{p_i}-1\Bigr)=\frac1{\ln2}\Bigl(\sum_{i:p_i>0}\sum_jc_{ij}q_j-1\Bigr)\le0$.
\why{$\ln y\le y-1$ from step (2) of \ru{EN7}. Then (1): $\sum_{i,j}p_ic_{ij}=\sum_ip_i=1$ and $\sum_{i,j}c_{ij}q_j=\sum_jq_j=1$. If some $i$ are left out, the sum can only become smaller.}
\end{steps}
\factexample{$\rho=\proj0$, $\sigma=\tfrac12\one$: $\Tr\rho\log\sigma=-1\le0=\Tr\rho\log\rho$.}

\factstatement{EN10}{\emph{Conditional entropy from an operator bound.} Let $\xi$ be a state on $UZ$ and $H\ge0$ an operator on $Z$ with $\xi\le\one_U\otimes H$. Then $-S_\xi(U|Z)\le\log\Tr H$.}
\begin{steps}
\item Let $\nu>0$ and $H_\nu=H+\nu\one$. Then $\xi+\nu\one\le\one_U\otimes H_\nu$, and no eigenvalue on either side is $0$.
\why{Add $\nu\one$ on both sides of the assumption.}
\item $\Tr\xi\log(\xi+\nu\one)\le\Tr\xi_Z\log H_\nu$.
\why{$\log(\xi+\nu\one)\le\log(\one_U\otimes H_\nu)=\one_U\otimes\log H_\nu$ by (1) and \ru{EN8}; the equality holds because both sides have the eigenvectors $\ket u\ket h$ with the same eigenvalues $\log h$, where $\ket h$ is an eigenvector of $H_\nu$ with the eigenvalue $h$. Multiply with $\xi$ and take the trace (\ru{LA4}). On the right the trace over $U$ can be taken first (\ru{PT4}).}
\item $\Tr\xi_Z\log H_\nu\le\log\Tr H_\nu+\Tr\xi_Z\log\xi_Z=\log\Tr H_\nu-S_\xi(Z)$.
\why{Write $H_\nu=c_\nu\Theta$ with the number $c_\nu=\Tr H_\nu$ and the state $\Theta$. Then $\log H_\nu=(\log c_\nu)\one+\log\Theta$. Use \ru{EN9} for $\Tr\xi_Z\log\Theta$.}
\item $-S_\xi(UZ)\le\log\Tr H-S_\xi(Z)$, which is the claim.
\why{Let $\nu\to0$ in (2) and (3). The left side of (2) is $\sum_i\lambda_i\log(\lambda_i+\nu)$ with the eigenvalues $\lambda_i>0$ of $\xi$, and it tends to $-S_\xi(UZ)$. And $\Tr H_\nu\to\Tr H$. Finally $S_\xi(U|Z)=S_\xi(UZ)-S_\xi(Z)$.}
\end{steps}
\factexample{The Bell state obeys $\proj\beta\le\one_U\otimes\one_Z$. Here $\Tr H=2$, and $-S(U|Z)=1=\log2$: equality.}

\subsection{\texorpdfstring{Calculating with $2^{o(n)}$}{Calculating with subexponential factors}}\label{ss:on}

We shall take $n$ copies of a state and let $n$ grow. All interesting numbers are of the form $2^{nx}$. We are interested in the exponent $x$ and want to ignore everything that grows more slowly.

\begin{definition}\label{d:on}
A sequence $f(n)$ of real numbers is $o(n)$ if $f(n)/n\to0$. It is $o(1)$ if $f(n)\to0$. Let $A=(A_n)$ and $B=(B_n)$ be sequences of positive operators, or of numbers $\ge0$. We write
\[
A\lel B\qquad\text{if}\qquad A_n\le2^{f(n)}B_n\ \text{ for all large $n$, with some }f(n)=o(n) .
\]
In words: $A$ is at most $B$, up to a factor that grows more slowly than every exponential $2^{n\theta}$, $\theta>0$.
\end{definition}

For example $n^{3/4}$, $\log n$ and the constant $17$ are $o(n)$, but $n/100$ is not. In this document every such factor is of the form $2^{c+kn^{3/4}}$ with fixed numbers $c$ and $k$.

\fact{LO1}{\emph{Chains and constants.} If $A\lel B$ and $B\lel C$, then $A\lel C$. If $A_n\le cB_n$ with a number $c>0$ that does not depend on $n$, then $A\lel B$.}
{$2^{f(n)}2^{g(n)}=2^{f(n)+g(n)}$, and $(f(n)+g(n))/n\to0$. A constant $c$ is $2^{\log c}$, and $(\log c)/n\to0$.}
{$5\cdot2^{2n+n^{3/4}}\lel2^{2n}$.}

\fact{LO2}{\emph{Operators.} If $A\lel B$, then $GAG^\dagger\lel GBG^\dagger$ and $\Tr_VA\lel\Tr_VB$. If $A\lel B$ and $A'\lel B'$, then $A\otimes A'\lel B\otimes B'$.}
{\ru{LA1}, \ru{PT1} and \ru{LA5}, applied for each $n$. The factor $2^{f(n)}$ is a number and can be pulled out.}
{For numbers the last statement says that two such inequalities may be multiplied.}

\fact{LO3}{\emph{From $\lel$ to exponents.} Let $p_n>0$. Then $p\lel2^{nx}$ implies $\frac1n\log p_n\le x+o(1)$.}
{$\frac1n\log p_n\le x+f(n)/n$ for all large $n$.}
{$p_n=5\cdot2^{2n+n^{3/4}}$: $\frac1n\log p_n=2+\frac{\log5}n+n^{-1/4}$.}

\begin{mistake}
The rules may be used a fixed number of times only, a number that does not depend on $n$. A factor $2$ for each of the $n$ copies is $2^n$, and this is not $2^{o(n)}$. In our proofs the number of steps is the same for all $n$.
\end{mistake}

\Needspace*{34\baselineskip}
\subsection{Pocket list of the rules}\label{t:pocket}

This list is a reminder. Some second halves are left out. The exact statement is at the rule itself; follow the link.
\begin{center}\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}l@{\ \ }p{0.42\linewidth}@{\quad}l@{\ \ }p{0.42\linewidth}@{}}
\toprule
\ru{LA1}&$A\le B\Rightarrow GAG^\dagger\le GBG^\dagger$&
\ru{VE5}&$w_J$ and $w_{J^c}$ have the same nonzero eigenvalues\\
\ru{LA2}&$\norm{GG'}\le\norm G\norm{G'}$; $\norm G^2=\norm{G^\dagger G}=\norm{GG^\dagger}$; for $M\ge0$: $M\le\lambda\one\Leftrightarrow\norm M\le\lambda$&
\ru{VE6}&Schmidt: $w=\sum_ks_k\ket{x_k}\ket{y_k}$\\
\ru{LA3}&contraction: $G^\dagger G\le\one$; products of contractions are contractions; projection: $\Tr\Pi=\rk\Pi$&
\ru{VE7}&$\Tr\sqrt{w_J}=\norm{\Mat(w)}_1$; $\norm{NN'}_1\le\norm N_2\norm{N'}_2$\\
\ru{LA4}&$0\le\Tr AB\le\norm A\Tr B$ for $A,B\ge0$&
\ru{VE8}&every state is a marginal of a pure state\\
\ru{LA5}&$A\le A'$, $B\le B'$ $\Rightarrow$ $A\otimes B\le A'\otimes B'$ (all $\ge0$)&
\ru{EN1}&pure state: $S_\psi(J)=S_\psi(J^c)$\\
\ru{LA6}&$M\ge0$, $t>0$, $\Lambda=\one\{M<t\}$: $\Lambda M\Lambda\le t\Lambda$, $M\ge t(\one-\Lambda)$&
\ru{EN2}&$I(U{:}VV'|W)=I(U{:}V|W)+I(U{:}V'|VW)$\\
\ru{LA7}&$M\le\lambda\one$ and $M=\Pi M\Pi$ give $M\le\lambda\Pi$&
\ru{EN3}&$I(U{:}V|W)\ge0$ (strong subadditivity, quoted)\\
\ru{LA8}&$|\braket vw|\le\norm v\norm w$; $|\Tr G^\dagger G'|\le\norm G_2\norm{G'}_2$&
\ru{EN4}&$I(U{:}V|W)\le I(U{:}VV'|W)$\\
\ru{LA9}&$\norm{\sum_iG_iv_i}^2\le\norm{\sum_iG_iG_i^\dagger}\sum_i\norm{v_i}^2$&
\ru{EN5}&pure: $I(U{:}V|W)=I(U{:}V|W')$; $S(U|V)=-S(U|V')$\\
\ru{PT1}&$A\le B\Rightarrow\Tr_VA\le\Tr_VB$; any order of traces&
\ru{EN6}&$S(U|V)+S(U|W)\ge0$ (weak monotonicity)\\
\ru{PT2}&$\Tr_V[GAG']=G(\Tr_VA)G'$ for $G,G'$ on $U$&
\ru{EN7}&$-\log\norm\rho\le S(\rho)\le2\log\Tr\sqrt\rho$\\
\ru{PT3}&$\Tr_{V'}[GA]=\Tr_V[AG]$ for $G$ from $V$ to $V'$&
\ru{EN8}&$A\le B\Rightarrow\log A\le\log B$, if $A,B$ have only eigenvalues $>0$\\
\ru{PT4}&$\Tr[B\,\Tr_V[KA]]=\Tr[(B\otimes K)A]$; for $A,K\ge0$ it grows with both&
\ru{EN9}&states $\rho,\sigma$: $\Tr\rho\log\sigma\le\Tr\rho\log\rho$\\
\ru{PT5}&$\Tr_{V'}[GAG^\dagger]\le\Tr_VA$ for $A\ge0$ and a contraction $G$ on $V$&
\ru{EN10}&$\xi\le\one_U\otimes H\Rightarrow-S_\xi(U|Z)\le\log\Tr H$\\
\ru{PT6}&$\Tr_{VV'}[A\otimes A']=\Tr_VA\otimes\Tr_{V'}A'$&
\ru{LO1}&$A\lel B\lel C\Rightarrow A\lel C$; constants do not matter\\
\ru{VE1}&$\bra wM\ket w=\Tr Mw_J$&
\ru{LO2}&$A\lel B\Rightarrow GAG^\dagger\lel GBG^\dagger$, $\Tr_VA\lel\Tr_VB$; tensor products of such bounds\\
\ru{VE2}&$(Gw)_J\le w_J$ for a contraction $G$ outside $J$&
\ru{LO3}&$p\lel2^{nx}\Rightarrow\frac1n\log p\le x+o(1)$\\
\ru{VE3}&$(Gw)_J=Gw_JG^\dagger$ for $G$ on $J$; if $\Pi w=w$, then $w_J=\Pi w_J\Pi$&&\\
\ru{VE4}&$N=\Mat(w)$: $\Mat(GG'w)=GNG'^{\mathsf T}$, $w_J=NN^\dagger$&&\\
\bottomrule
\end{tabular}
\end{center}

\section{The idea in words, and two examples}\label{s:story}

This section says in plain words what is done and why it leads to an inequality. Then it goes through the experiment for the two examples of the Introduction. It contains no proofs. Readers who know the field find the same steps with their formulas in the outline on page~\pageref{s:outline}. The plan of the experiment is due to Berta, Fanizza and Fraser \cite{BFF}.

\subsection{Why an inequality comes out}

\paragraph{Why we build something.} Let $\psi$ be the pure state of the six systems $A,B,C,D,X,Y$. The given state of the five systems is what one sees of it without $Y$. Strong subadditivity holds for every state. For $\psi$ itself it gives only the old inequalities. So we build from $\psi$ a new state $\xi$ with more systems, and we use strong subadditivity for $\xi$. We know how $\xi$ was made, so its entropies can be estimated by entropies of $\psi$. The additional systems are called \emph{registers}. They are made from $X$ and $Y$ only (Figure~\ref{f:story}): from $X$ a substitute for $B$ and one for $D$, and from $Y$ a substitute for $A$ and one for $C$. What the first two have in common with the last two can only come from what $X$ and $Y$ have in common. This is how $\Ip XY$ enters the result.

\paragraph{A new register is partly a guess.} We take $n$ copies of $\psi$. For large $n$ everything becomes simple: a system with entropy $S$ behaves like a system with $2^{nS}$ equally likely possibilities, and all probabilities are of the form $2^{-n\ell}$. We take the system $X$ and produce from it a register $B_1$ that should behave like $B$. (The operation leaves another register behind, the \emph{twin} $B_2$. It is not used again.) Later $B_1$ is checked with $C$. From $B_1$ we also make a register $D_1$ that should behave like $D$, and $D_1$ is checked with $A$. So $B_1$ has to fit both $A$ and $C$, in the way in which $B$ fits them. We do not touch $B$ itself, because $B$ waits for a check of its own. So we use only what $X$ knows, and we guess the rest. A guess is right with a small probability. The price, in bits per copy, is the part that $X$ does not know,
\[
\Ipc B{AC}X .
\]
If $X$ knows all that $B$ and $AC$ share, the register is free.

The other three registers are made in the same way: $D_1$ from $B_1$, for the price $\Ipc D{AC}B$; $A_1$ from $Y$, in the role of $A$, for the price $\Ipc A{BD}Y$; and $C_1$ from $A_1$, in the role of $C$, for the price $\Ipc C{BD}A$. The prices of the two first registers $B_1,A_1$ add up to $u$, and those of the two second registers $D_1,C_1$ to $t$. [Sections~\ref{s:typical}, \ref{s:preparing}]

\paragraph{A check creates correlations.} Does $A$ fit $D_1$? Does $D$ fit $A_1$? Does $B$ fit $C_1$? Does $C$ fit $B_1$? Each check is a measurement with the answers ``yes'' and ``no''. After a ``yes'' the systems $A$ and $D_1$ are as strongly correlated as $A$ and $D$ were. We keep only the runs in which all four answers are ``yes''. This may be a tiny part of all runs, say a part $p=2^{-n\ell}$. That does not matter. What is left is again a quantum state; call it $\xi$. It is different from $\psi$, and it has more systems. [Section~\ref{s:checks}]

\paragraph{Whoever knows more is less uncertain.} Strong subadditivity holds for every state, so it holds for $\xi$. Let $S_\xi(U|V)=S_\xi(UV)-S_\xi(V)$; this measures how uncertain $U$ is for somebody who holds $V$. We use the theorem in the form
\begin{equation}\label{e:story}
S_\xi(AD\,|\,BC\,D_1A_1)\ \le\ S_\xi(AD\,|\,D_1A_1) .
\end{equation}
This looks simple. But each side can be estimated in terms of the \emph{original} entropies, because we know how $\xi$ was made.
\begin{itemize}
\item The right side is small. $D_1$ and $A_1$ have been checked with $A$ and $D$, so they know a lot about $AD$.
\item The left side is large. Right after $B_1$ and $A_1$ are made, all systems fall into two parts: what is not used again (the \emph{environment}: $X$, $Y$ and the twins), and the rest. All together are in a pure state, so the two parts have the same entropy. The environment has a large entropy, so the rest has a large entropy too. And the left side of \eqref{e:story} is the entropy of $ABCD\,D_1A_1$ minus the entropy of $BC\,D_1A_1$. So a large entropy of the rest makes the left side large. [Sections~\ref{s:cutting}, \ref{ss:registers}, \ref{ss:third}]
\item The checks of $B$ and $C$ are not useless, although their partners do not appear in \eqref{e:story}. Each of them makes our estimate of the left side larger, by the information $\Ip BC$ that the site has about the system that its partner imitates.
\end{itemize}
So \eqref{e:story} says that something large is at most something small. This is possible only if the numbers of the original state satisfy an inequality. That inequality is our theorem.

\subsection{Three ideas that make the inequality better}

\paragraph{First idea: pay the price only twice.} The state $\xi$ is the result divided by its probability $p$. Each entropy estimate that works with the length of a vector becomes worse by $\log\frac1p$ because of this division. In \eqref{e:story} there are two conditional entropies. Written out, we need three estimates: one for the entropy of $AD\,D_1A_1$, one for that of $D_1A_1$, and one for the left side. So one would expect that each price appears three times.

But the first of the three can be estimated in another way: by counting. After a ``yes'' the outputs of the checks can only be in certain places, and the number of these places is known before the experiment is made. It does not matter how rare the ``yes'' is. There is one difficulty. The possible places are not all equally good: a check can accept a vector with a small weight only. If the final state sits at such a bad place, the counting gives too little, and we have to pay an unknown number $\kappa$.

Here is the trick. Keep the partners of \emph{all four} sites, and use \eqref{e:story} a second time for the \emph{same} state $\xi$, with the roles of the pairs $AD$ and $BC$ exchanged. In the second use the number $\kappa$ of the pair $AD$ helps: to be at a bad place is a rare event, and this makes our lower bound for another entropy larger, by exactly $\kappa$. So in the sum of both uses the unknown numbers cancel. The price is paid only twice. And a part of $u$ comes back, because a guess is random: in the production of $B_1$ a twin of the guess stays behind in the environment, and it is just as random. So the less $X$ knows, the more entropy the environment has. In the end $u$ is paid once and $t$ twice. [Sections~\ref{ss:sizeestimates}, \ref{s:four}]

What does it cost to keep a partner? In \eqref{e:story} the site $A$ stands to the left of the bar and its partner $D_1$ to the right of it. The check acts on both, so it acts across the cut between them. This costs the number $a$ for the pair $AD$ and $b$ for the pair $BC$. So we get the first member of the family.

\paragraph{Second idea: check again.} If $b$ is large, we do not want to keep the partners of $B$ and $C$. But without them the trick does not work, and we have to pay for the first entropy. How much? Only for the \emph{last} operation that was made on $AD$ and its partners: what was lost before does not matter. So we check $A$ and $D$ several times, one check after the other. A pair that has passed the check many times will almost surely pass once more. So the last check is almost free. Each repetition costs $a$ once more for each of the two sites. That is why $a$ has a growing factor.

How many repetitions are needed? We do not know the loss in each step. But the losses of all steps together are limited by $u+t$. We write down one inequality for each number of repetitions. For the start we take the inequality of the first idea, in which the loss is not yet replaced by $u+t$. Then we add them with such weights that the unknown losses cancel. The weights are $1,2,6,18,\dots$, and their sum is $3^{M-1}$. The inequality of the first idea is the only one that contains $b$, and it has the weight $1$. So $b$ gets the factor $3^{1-M}$. [Section~\ref{s:repeat}]

\paragraph{Third idea: make a detour.} For a bound with fixed factors the costs $a$ and $b$ are a problem, because they cannot be bounded by $P$ and $t$. But the cost $c$ of the pair $CD$ can. So we check $B$ with $C_1$ by a detour: from $B$ we make a register $D_5$ that behaves like $D$, and then we check $D_5$ with $C_1$. In this check only the cost $c$ occurs. The detour has a price, $\Ipc CDB$. In the end it is paid back exactly: two identities between the entropies of $\psi$ contain the same number with the other sign. [Sections~\ref{s:third}, \ref{s:f3}]

\paragraph{The bound \eqref{G}} uses none of these three ideas. It comes from a fourth one: to compare a site with its partner, bring in a fresh copy of two other systems, compare the site with one of them and the partner with the other one, and then keep these two helpers. Here $C$ is compared with $D_1$ by means of a fresh pair $BA$, and $B$ with $A_1$ by means of a fresh pair $CD$. No pair check is made, so none of the costs $a$, $b$, $c$, $a'$ occurs, but the number $(z-r)+(z-s)$ does. [Section~\ref{s:stronger}]

\subsection{First run: everybody knows the bit}\label{ss:run1}

Take one copy of the GHZ state. All six systems hold the same random bit $j$. We write only the values of the bit; each line is the superposition of the line with $j=0$ and the line with $j=1$. Each check asks whether two bits are equal. (The checks also write the bit into new registers. This is not shown.)

\begin{center}\small
\begin{tabular}{@{}llc@{}}\toprule
step&who holds the bit $j$&probability of ``yes''\\\midrule
start&$A,B,C,D,X,Y$&\\
make $B_1$ from $X$&\dots{} and $B_1$, and a twin $B_2$ that stays behind&$1$\\
make $D_1$ from $B_1$&\dots{} and $D_1$, and a twin $D_2$&$1$\\
make $A_1$ from $Y$, then $C_1$ from $A_1$&\dots{} and $A_1,A_2,C_1,C_2$&$1$\\
check $C=B_1$? $B=C_1$?&no change, all bits are equal&$1$\\
check $A=D_1$? $D=A_1$?&no change, all bits are equal&$1$\\\bottomrule
\end{tabular}
\end{center}
Every check succeeds, so $p=1$ and $\ell=0$. At the end all systems hold the same bit, so both conditional entropies in \eqref{e:story} are $0$. So \eqref{e:story} is an equality, $0\le0$, and our inequality is an equality as well: $r+s=2$, $\Ip{AD}{BC}=1$, $\Ip XY=1$, and everything else is $0$. To repeat a check changes nothing here.

\subsection{\texorpdfstring{Second run: $X$ knows nothing}{Second run: X knows nothing}}\label{ss:run2}

Now only $A,B,C,D,Y$ hold the bit $j$, and $X$ is empty.

\begin{center}\small
\begin{tabular}{@{}llc@{}}\toprule
step&what the systems hold&probability of ``yes''\\\midrule
start&$A,B,C,D,Y$ hold $j$&\\
make $B_1$ from nothing&$B_1$ and $B_2$ hold a new random bit $g$, the guess&$1$\\
make $D_1$ from $B_1$&$D_1$ and $D_2$ hold $g$ as well&$1$\\
make $A_1$ from $Y$, $C_1$ from $A_1$&$A_1,A_2,C_1,C_2$ hold $j$&$1$\\
check $C=B_1$?&``yes'' forces $g=j$&$\frac12$\\
check $B=C_1$?&both hold $j$&$1$\\
check $A=D_1$? $D=A_1$?&$D_1$ holds $g=j$, the others hold $j$&$1$\\\bottomrule
\end{tabular}
\end{center}
So $p=\frac12$ per copy and $\ell=1$. This is the predicted price $\Ipc B{AC}X=\Ip B{AC}=1$. Look at the last three lines. The whole price is paid in the check of $C$. After it the check of $A$ with $D_1$ is free, because the guess is already fixed. (Taken alone, the check of $A$ with $D_1$ also succeeds only with probability $\frac12$. But both checks together succeed with probability $\frac12$ and not with $\frac12\cdot\frac12$, because they ask about the same guess. So one cannot multiply the probabilities of single checks. Section~\ref{s:exponents} explains what has to be controlled.)

After success again all systems hold one bit, and \eqref{e:story} is $0\le0$. How good are our three estimates?
\begin{itemize}
\item \emph{The entropy of $AD\,D_1A_1$.} After a ``yes'' all four bits are equal. So there are two possible places, $0000$ and $1111$, and the entropy is at most $\log2=1$. This is the true value. The small probability does not appear.
\item \emph{The entropy of $D_1A_1$.} Before the checks the guess and the true bit are two independent random bits. So we estimate $2$ bits, and one of them is lost by the small probability. The result $1$ is the true value.
\item \emph{The left side of \eqref{e:story}.} We lose $\ell=1$ because of the small probability, but we win the same amount, because the twin $B_2$ of the guess is a completely random bit in the environment. The result is $0$, the true value.
\end{itemize}
Nothing is lost at all, and our inequality is an equality: $2\le1+0+1$.

\subsection{Where is the quantum effect?}\label{ss:run3}

In the two runs all information was classical. Here is the quantum effect that makes the left side of \eqref{e:story} large. Let $B$ and $X$ share a Bell pair $\frac1{\sqrt2}(\ket{00}+\ket{11})$, and let the other systems be empty. We make $B_1$ from $X$. The operation does the following (Example~\ref{ex:bell}): it moves the old content of $X$ to $B_2$, and it puts a fresh Bell pair on $X$ and $B_1$. So now $B_1$ is in a Bell pair with $X$, and $B$ is in a Bell pair with $B_2$.

$X$ and $B_2$ are not used any more. They are the environment. Two Bell pairs connect the environment with the rest, one with $B$ and one with $B_1$. So the environment has the entropy $2$, and $BB_1$ has the entropy $2$ as well. If the new register had been made by copying a classical bit, as in the first run, the environment would hold only copies of the same bit, and the entropy would be $1$. The additional bit is the gain from entanglement. It is the number $h=1$ of Section~\ref{s:cutting}. In the second run $h$ is $1$ as well. But there the price is also $1$. Here the price $\Ipc B{AC}X$ is $0$.

\subsection{What has to be proved}

The story has seven gaps, and the following sections fill them.
\begin{enumerate}
\item Why is the price of the register $B_1$ equal to $\Ipc B{AC}X$? [Section~\ref{s:preparing}]
\item Why do the four prices add up? Single probabilities cannot be combined in general. [Section~\ref{s:exponents}]
\item Why does the environment have small eigenvalues for \emph{every} state, and not only for Bell pairs? (Small eigenvalues mean a large entropy: $d$ equal eigenvalues $1/d$ give the entropy $\log d$.) [Section~\ref{s:cutting}]
\item What does a check do to the eigenvalues, if it acts on both sides of a cut, that is, on both of the two parts into which we divide the systems? [Sections~\ref{s:across}, \ref{s:checks}]
\item How does one count the possible places, and how do bounds on eigenvalues become bounds on entropies? [Section~\ref{s:entropies}]
\item Why do the unknown numbers $\kappa$ cancel exactly? [Section~\ref{s:four}]
\item Why is the last one of many checks almost free, and how do the unknown losses cancel? [Section~\ref{s:repeat}]
\end{enumerate}

\section{Tool 1: many copies and typical projections}\label{s:typical}

\paragraph{What this tool is for.}
A general state has many different eigenvalues. This is a nuisance, because every estimate would contain the largest or the smallest of them. If we take $n$ copies of the state, almost all of the probability sits on eigenvalues that are equal up to a factor $2^{o(n)}$. The projection onto these eigenvectors is called a \emph{typical projection}. This idea is due to Schumacher \cite{Schumacher}. On its range the state looks flat: all eigenvalues are about $2^{-nS}$, and there are about $2^{nS}$ of them.

\subsection{Setting for the rest of the document}\label{ss:setting}

$\ket\psi$ is a pure state on the six systems $A,B,C,D,X,Y$. The number of copies is $n$, and
\[
\ket\Psi=\ket\psi^{\otimes n}.
\]
We do not write the superscript $n$ on systems: from now on the letter $A$ in an operator on $\ket\Psi$ means all $n$ copies of the system $A$. For a block $J$ of the six systems let $\rho_J$ be the marginal of one copy $\psi$, and
\[
\omega_J=\rho_J^{\otimes n}=\Psi_J
\]
the marginal of $n$ copies (\ru{PT6}). All entropies $\Sp J$ refer to \emph{one} copy of $\psi$.

\begin{definition}[flat]\label{d:flat}
$\psi$ is \emph{flat} if for every block $J$ all nonzero eigenvalues of $\rho_J$ are equal.
\end{definition}
If $\rho_J$ has $d$ equal nonzero eigenvalues, each of them is $1/d$ and $\Sp J=\log d$. So for a flat state every nonzero eigenvalue of $\rho_J$ is $2^{-\Sp J}$, and every nonzero eigenvalue of $\omega_J$ is $2^{-n\Sp J}$. Both examples below are flat.

\begin{example}[the two states that we follow]\label{ex:two}
\emph{Example 1}, the six-party GHZ state:
\[
\ket\psi=\tfrac1{\sqrt2}\bigl(\ket{000000}+\ket{111111}\bigr)\quad\text{on }ABCDXY .
\]
For every block $J$ that is neither empty nor everything, $\rho_J=\tfrac12\proj{0\cdots0}+\tfrac12\proj{1\cdots1}$ and $\Sp J=1$. All six systems hold the same random bit.

\emph{Example 2}, a GHZ state that $X$ does not take part in:
\[
\ket\psi=\tfrac1{\sqrt2}\bigl(\ket{00000}+\ket{11111}\bigr)\quad\text{on }ABCDY,\qquad X\text{ trivial (one-dimensional)} .
\]
Here $\Sp J=1$ if $J$ contains some but not all of the five systems $A,B,C,D,Y$, and $\Sp J=0$ otherwise. All systems except $X$ hold the same random bit. $X$ knows nothing.
\end{example}

\subsection{The typical projection of one block}

\paragraph{Flat case first.} If $\psi$ is flat, let $\Pi_J$ be the projection onto the support of $\omega_J$, that is, onto the span of all eigenvectors with nonzero eigenvalue. Then
\begin{equation}\label{e:flatPi}
\omega_J=2^{-n\Sp J}\,\Pi_J,\qquad \rk\Pi_J=2^{n\Sp J},\qquad \Pi_J\ket\Psi=\ket\Psi .
\end{equation}
The first equation is the meaning of ``flat''. The second one is its trace (\ru{LA3}). The third one holds because $\norm{(\one-\Pi_J)\Psi}^2=\Tr(\one-\Pi_J)\omega_J=0$ (\ru{VE1}). No error term occurs.

\paragraph{General case.} Put
\[
\varepsilon_n=n^{-1/4},
\]
and let $\Pi_J$ be the projection onto the span of the eigenvectors of $\omega_J$ whose eigenvalues lie between $2^{-n(\Sp J+\varepsilon_n)}$ and $2^{-n(\Sp J-\varepsilon_n)}$ (ends included). For a flat state this is the same projection as before. (Why $n^{-1/4}$? We need $\varepsilon_n\to0$ and $n\varepsilon_n^2\to\infty$. Every such choice works.)

\begin{lemma}[typical projection; compare \cite{BFF}, equation (31)]\label{l:typ}
For every block $J$:
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{}}
\rulelabel{TP1}\textbf{\textsf{TP1}}&$\rk\Pi_J\le2^{n(\Sp J+\varepsilon_n)}$&there are not too many eigenvectors,\\[3pt]
\rulelabel{TP2}\textbf{\textsf{TP2}}&$\Pi_J\le2^{n(\Sp J+\varepsilon_n)}\,\omega_J$&$\Pi_J$ is bounded by a multiple of the state,\\[3pt]
\rulelabel{TP3}\textbf{\textsf{TP3}}&$\Pi_J\omega_J\Pi_J\le2^{-n(\Sp J-\varepsilon_n)}\,\Pi_J$&what is left of the state has small eigenvalues,\\[3pt]
\rulelabel{TP4}\textbf{\textsf{TP4}}&$\norm{(\one-\Pi_J)\Psi}\to0$ for $n\to\infty$&the projection hardly changes $\ket\Psi$.
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{TP3} and \ru{TP2} hold: $\Pi_J\omega_J\Pi_J\le2^{-n(\Sp J-\varepsilon_n)}\,\Pi_J$ and $\Pi_J\le2^{n(\Sp J+\varepsilon_n)}\,\omega_J$.
\why{$\Pi_J$ and $\omega_J$ have a common eigenbasis. On the range of $\Pi_J$ the eigenvalues of $\omega_J$ are at most $2^{-n(\Sp J-\varepsilon_n)}$, which is \ru{TP3}, and at least $2^{-n(\Sp J+\varepsilon_n)}$, which is \ru{TP2}. Outside the range \ru{TP2} says $0\le$ an eigenvalue of $\omega_J$.}
\item \ru{TP1} holds: $\rk\Pi_J\le2^{n(\Sp J+\varepsilon_n)}$.
\why{The trace of \ru{TP2} is $\rk\Pi_J\le2^{n(\Sp J+\varepsilon_n)}\Tr\omega_J$, and $\Tr\omega_J=1$.}
\item Let $\lambda_1,\lambda_2,\dots$ be the nonzero eigenvalues of $\rho_J$. Let $Z$ be the random variable that takes the value $\log\frac1{\lambda_j}$ with probability $\lambda_j$. The mean value of $Z$ is $\Sp J$.
\why{$\sum_j\lambda_j\log\frac1{\lambda_j}$ is the definition of the entropy. The $\lambda_j$ add up to $1$, so they are probabilities.}
\item Let $\bar Z$ be the average of $n$ independent copies of $Z$. Then $\norm{(\one-\Pi_J)\Psi}^2$ is the probability that $|\bar Z-\Sp J|>\varepsilon_n$.
\why{$\norm{(\one-\Pi_J)\Psi}^2=\Tr(\one-\Pi_J)\omega_J$ by \ru{VE1}. This is the sum of those eigenvalues of $\omega_J$ that lie outside the window. The eigenvalues of $\omega_J=\rho_J^{\otimes n}$ are the products $\lambda_{j_1}\cdots\lambda_{j_n}$. Such a product is the probability of the outcome $(j_1,\dots,j_n)$, and it equals $2^{-n\bar Z}$ for this outcome. It lies in the window exactly if $|\bar Z-\Sp J|\le\varepsilon_n$.}
\item (Chebyshev) This probability is at most $\dfrac{\Var(Z)}{n\,\varepsilon_n^2}=\dfrac{\Var(Z)}{\sqrt n}$, where $\Var(Z)$ is the mean value of $(Z-\Sp J)^2$.
\why{Let $Z_i$ be the $i$-th copy and $d_i=Z_i-\Sp J$; its mean value is $0$. The mean value of $(\bar Z-\Sp J)^2=\frac1{n^2}\sum_{i,k}d_id_k$ is $\frac1n\Var(Z)$, because for $i\ne k$ the variables $d_i$ and $d_k$ are independent, and the mean value of $d_id_k$ is $0\cdot0$. On the other hand this mean value is at least $\varepsilon_n^2$ times the probability that $|\bar Z-\Sp J|>\varepsilon_n$. Finally $n\varepsilon_n^2=\sqrt n$.}
\item \ru{TP4} holds: $\norm{(\one-\Pi_J)\Psi}\to0$.
\whyend{$Z$ takes finitely many values, so $\Var(Z)$ is a finite number that does not depend on $n$. So the bound in (5) tends to $0$.}
\end{steps}
\end{proof}

With the sign $\lel$ of Definition~\ref{d:on} the first three facts read
\[
\rk\Pi_J\lel2^{n\Sp J},\qquad \Pi_J\lel2^{n\Sp J}\omega_J,\qquad \Pi_J\omega_J\Pi_J\lel2^{-n\Sp J}\Pi_J .
\]
This is the flat case \eqref{e:flatPi} up to factors $2^{o(n)}$.

\begin{numbers}
In both examples the state is flat. For a block $J$ with $\Sp J=1$, $\Pi_J=(\proj{0\cdots0}+\proj{1\cdots1})^{\otimes n}$ has rank $2^n$. In example 2 the block $X$ has $\Sp X=0$ and $\Pi_X=\one$ on a one-dimensional space.
\end{numbers}

\subsection{Several projections, one after the other}

We often apply several projections that do not commute. Each of them hardly changes $\ket\Psi$. Then their product hardly changes $\ket\Psi$.

\begin{lemma}[products that almost fix a vector; compare \cite{BFF}, Section 4.1]\label{l:prod}
\rulelabel{TP5}\textup{(\textsf{TP5})} Let $G_1,\dots,G_k$ be contractions. Then $\norm{G_1G_2\cdots G_k\Psi-\Psi}\le\sum_{i=1}^k\norm{G_i\Psi-\Psi}$. So if each $\norm{G_i\Psi-\Psi}$ tends to $0$ for $n\to\infty$ and $k$ is fixed, then $\norm{G_1\cdots G_k\Psi-\Psi}\to0$.
\end{lemma}
\begin{proof}
\begin{steps}
\item $G_1\cdots G_k\Psi-\Psi=\displaystyle\sum_{i=1}^kG_1\cdots G_{i-1}\,(G_i\Psi-\Psi)$.
\why{The sum telescopes: the term with $i$ is $G_1\cdots G_i\Psi-G_1\cdots G_{i-1}\Psi$.}
\item The length of the $i$-th term is at most $\norm{G_i\Psi-\Psi}$.
\whyend{$G_1\cdots G_{i-1}$ is a product of contractions, so it is a contraction (\ru{LA3}).}
\end{steps}
\end{proof}

\begin{numbers}
Both examples are flat. So every $\Pi_J$ fixes $\Psi$ exactly, and both sides of \ru{TP5} are $0$. Here is a case with an error: $v=\sqrt{0.99}\,\ket0+\sqrt{0.01}\,\ket1$ and $G_1=G_2=\proj0$. Then $\norm{G_iv-v}=\sqrt{0.01}=0.1$. \ru{TP5} promises $\norm{G_1G_2v-v}\le0.1+0.1$. The true value is $0.1$, because $G_1G_2=\proj0$.
\end{numbers}

\subsection{\texorpdfstring{The joint typical projection $E_{UV}$ of a pair}{The joint typical projection of a pair}}\label{ss:joint}

\paragraph{What it is for.} Let $U,V$ be disjoint blocks. We want a projection on $UV$ that asks: ``do these two systems look like the pair $UV$ of the state $\Psi$?'' It should accept $\ket\Psi$, it should be small, and it should live inside $\Pi_U\otimes\Pi_V$, so that we can use the bounds for $U$ and for $V$ as well.

\paragraph{Flat case first.} Take $E_{UV}=\Pi_{UV}$, the support projection of $\omega_{UV}$. It lies inside $\Pi_U\otimes\Pi_V$: since $\Pi_U\Psi=\Psi$, we have $\Pi_U\omega_{UV}=\omega_{UV}$ by \ru{VE3}, so $\Pi_U\Pi_{UV}=\Pi_{UV}$, and the same for $V$. And
\[
\Tr_VE_{UV}=2^{n\Sp{UV}}\,\Tr_V\omega_{UV}=2^{n\Sp{UV}}\omega_U=2^{n(\Sp{UV}-\Sp U)}\,\Pi_U=2^{n\Spc VU}\,\Pi_U .
\]
\emph{In words:} for every typical $u$ there are $2^{n\Spc VU}$ possibilities for $v$. This is literally true for classical random variables. For entangled systems $\Spc VU$ can be negative. Then the formula is still right, but ``number of possibilities'' is only a picture (see Example~\ref{ex:bell}).

\paragraph{General case.} $\Pi_{UV}$ and $\Pi_U\otimes\Pi_V$ do not commute in general. So we sandwich, and then we keep only the eigenvectors with large eigenvalues. Put
\[
\Pi=\Pi_U\otimes\Pi_V,\qquad F_{UV}=\Pi\,\Pi_{UV}\,\Pi,\qquad E_{UV}=\one\{F_{UV}\ge\tfrac12\} .
\]
This construction is taken from \cite{BFF}, Section 4.1. (For a flat state $F_{UV}=\Pi_{UV}$, and $E_{UV}$ is the same projection as before.)

\begin{lemma}[joint typical projection]\label{l:joint}
For all disjoint blocks $U,V$:
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{}}
\rulelabel{JP1}\textbf{\textsf{JP1}}&$E_{UV}$ is a projection, and $\Pi_UE_{UV}=E_{UV}=\Pi_VE_{UV}$&it lives inside $\Pi_U\otimes\Pi_V$,\\[3pt]
\rulelabel{JP2}\textbf{\textsf{JP2}}&$\norm{(\one-E_{UV})\Psi}\to0$&it accepts $\ket\Psi$,\\[3pt]
\rulelabel{JP3}\textbf{\textsf{JP3}}&$\Tr_VE_{UV}\le2\cdot2^{n(\Spc VU+2\varepsilon_n)}\,\Pi_U$&it is small,\\[3pt]
&$\Tr_UE_{UV}\le2\cdot2^{n(\Spc UV+2\varepsilon_n)}\,\Pi_V$&on both sides.
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
\begin{steps}
\item Every eigenvector $x$ of $F_{UV}$ with eigenvalue $\lambda\ge\frac12$ satisfies $\Pi x=x$.
\why{$x=\lambda^{-1}F_{UV}x$ and $\Pi F_{UV}=F_{UV}$.}
\item \ru{JP1} holds: $E_{UV}$ is a projection, and $\Pi_UE_{UV}=E_{UV}=\Pi_VE_{UV}$.
\why{$E_{UV}$ is the projection onto the span of some eigenvectors (\ru{LA6}). By (1), $\Pi E_{UV}=E_{UV}$. Since $\Pi_U\Pi=\Pi$, also $\Pi_UE_{UV}=\Pi_U\Pi E_{UV}=E_{UV}$; the same with $\Pi_V$. Taking adjoints, $E_{UV}\Pi_U=E_{UV}=E_{UV}\Pi_V$.}
\item $\one-E_{UV}\le2(\one-F_{UV})$ and $E_{UV}\le2F_{UV}$.
\why{$0\le F_{UV}\le\one$, because $F_{UV}=(\Pi_{UV}\Pi)^\dagger(\Pi_{UV}\Pi)$ with a contraction $\Pi_{UV}\Pi$. All operators are diagonal in the eigenbasis of $F_{UV}$. For $\lambda<\frac12$ the claims are $1\le2(1-\lambda)$ and $0\le2\lambda$. For $\lambda\ge\frac12$ they are $0\le2(1-\lambda)$ and $1\le2\lambda$.}
\item \ru{JP2} holds: $\norm{(\one-E_{UV})\Psi}\to0$.
\why{$\bra\Psi F_{UV}\ket\Psi=\norm{\Pi_{UV}\Pi_U\Pi_V\Psi}^2\to1$: each of the three projections almost fixes $\Psi$ (\ru{TP4}), so their product does too (\ru{TP5}). So by (3), $\norm{(\one-E_{UV})\Psi}^2=\bra\Psi(\one-E_{UV})\ket\Psi\le2(1-\bra\Psi F_{UV}\ket\Psi)\to0$.}
\item $\Tr_VF_{UV}\le2^{n(\Sp{UV}+\varepsilon_n)}\,\Pi_U\omega_U\Pi_U$.
\why{$F_{UV}\le2^{n(\Sp{UV}+\varepsilon_n)}\,\Pi\,\omega_{UV}\,\Pi$: this is \ru{TP2} for $\Pi_{UV}$, in a sandwich with $\Pi$ (\ru{LA1}). In $\Tr_V[\Pi_U\Pi_V\omega_{UV}\Pi_V\Pi_U]$ the operators $\Pi_U$ can be pulled out (\ru{PT2}), and the contraction $\Pi_V$ on the traced system can only decrease the result (\ru{PT5}). What is left is $\Pi_U(\Tr_V\omega_{UV})\Pi_U=\Pi_U\omega_U\Pi_U$.}
\item The first line of \ru{JP3} holds: $\Tr_VE_{UV}\le2\cdot2^{n(\Spc VU+2\varepsilon_n)}\,\Pi_U$.
\why{$\Tr_VE_{UV}\le2\Tr_VF_{UV}$ by (3), because a partial trace keeps $\le$ (\ru{PT1}). Insert (5) and then \ru{TP3}, $\Pi_U\omega_U\Pi_U\le2^{-n(\Sp U-\varepsilon_n)}\Pi_U$. The exponent is $n(\Sp{UV}-\Sp U+2\varepsilon_n)=n(\Spc VU+2\varepsilon_n)$.}
\item The second line of \ru{JP3} holds: $\Tr_UE_{UV}\le2\cdot2^{n(\Spc UV+2\varepsilon_n)}\,\Pi_V$.
\whyend{Exchange the letters $U$ and $V$. The definition of $E_{UV}$ does not change under this exchange, so $E_{UV}=E_{VU}$.}
\end{steps}
\end{proof}

\begin{numbers}
For $U=A$, $V=B$ in example 1 and in example 2:\quad $E_{AB}=(\proj{00}+\proj{11})^{\otimes n}$. It asks ``are the two bits equal?'' $\Tr_BE_{AB}=\one_A$, which is $2^{n\cdot0}\,\Pi_A$, and $\Spc BA=1-1=0$.

For $U=X$, $V=B$ in example 2: $X$ is trivial, $E_{XB}=\Pi_B=\one$, and $\Tr_BE_{XB}=2^n$. Here $\Spc BX=1$.
\end{numbers}

\begin{remember}
On the range of $\Pi_J$ all eigenvalues of $\omega_J$ are about $2^{-n\Sp J}$. The rank of $\Pi_J$ is at most about $2^{n\Sp J}$, and $\Pi_J$ accepts $\ket\Psi$. $E_{UV}$ is a yes--no question to the pair $UV$. It accepts $\ket\Psi$, and its partial traces are at most about $2^{n\Spc VU}\,\Pi_U$ and $2^{n\Spc UV}\,\Pi_V$. Everything else in this document is built from these projections. \ru{TP1}--\ru{TP4} are used everywhere. \ru{JP3} gives the gain $\Ip UV$ of the direct checks, and it makes the vector before the last checks short (Lemma~\ref{l:short}). It is also used in every preparation (\ru{PR1}, \ru{PR2}).
\end{remember}

\begin{mistake}
$E_{UV}$ is not the product of $\Pi_{UV}$ with $\Pi_U\otimes\Pi_V$, and these projections do not commute in general. It is correct to use \ru{JP1}--\ru{JP3}. It is not correct to replace $E_{UV}$ by $\Pi_{UV}$ and at the same time to use that it lives inside $\Pi_U\otimes\Pi_V$.
\end{mistake}

\section{Tool 2: success exponents, and how to add them}\label{s:exponents}

\paragraph{What this tool is for.}
The experiment in Section~\ref{s:four} consists of several operations, and all of them have to succeed. The probability of this will be of the form $2^{-n\ell}$. We need an upper bound on $\ell$. It would be nice to have a number for each operation and to add these numbers. For $\log\frac1{\text{probability}}$ this is false in general. In this section we define a number that can be added, the \emph{exponent}.

\subsection{Operations, effects, and looking backwards}\label{ss:effects}

An operation with the outcomes ``success'' and ``failure'' is described by a linear operator $G$: on success the vector $v$ becomes $Gv$. The probability of success is
\begin{equation}\label{e:effect}
\norm{Gv}^2=\bra vG^\dagger G\ket v=\bra vM\ket v,\qquad M=G^\dagger G .
\end{equation}
$M$ is called the \emph{effect} of the operation. If $G$ is a projection, then $M=G$. If $G$ is not a contraction, then $\bra vM\ket v$ may be larger than $1$ and is not a probability. We shall allow this; see question~\ref{q:norm} in Section~\ref{s:questions}.

If we apply first $W$ and then an operation with effect $M$, the success probability is $\bra vW^\dagger MW\ket v$. So the effect of the whole is
\[
W^\dagger MW .
\]
\emph{In words:} the effect of a sequence of operations is computed backwards, from the last operation to the first one. At the end one has an operator on the original systems, and only then the original vector enters. This is how we shall compute the success probability.

\subsection{Why success probabilities are not enough}\label{ss:notenough}

\begin{mistake}
``Check 1 succeeds with probability $\frac12$, check 2 succeeds with probability $\frac12$, so both succeed with probability at least $\frac14$.'' This is false. Take the Bell vector $(\ket{00}+\ket{11})/\sqrt2$ on $UV$. Check 1 asks ``is $U$ in $\ket0$?'' Check 2 asks ``is $V$ in $\ket1$?'' Each of them has probability $\frac12$, because each of $U$ and $V$ is a random bit. Both act on different systems, so they commute. But they never succeed together, because the two bits are equal. (This example is from \cite{BFF}, Section 4.3.)

The reason: each check has a probability of order one, but each of them accepts only a part of the vector, and the two parts have nothing in common. What we need is a check that says ``yes'' on \emph{almost the whole} vector, perhaps with a small probability on all of it.
\end{mistake}

For many copies the difference becomes sharp. Compare two effects on a system $U$ that is a random bit in each copy:
\[
M_1=\proj0^{\otimes n},\qquad M_2=2^{-n}\,\one .
\]
Both have the success probability $2^{-n}$. $M_2$ is ``a coin flip that has nothing to do with the system''; it can be combined with everything. $M_1$ is zero on almost all of the vector. Definition~\ref{d:class} below makes this precise: $M_2$ has the exponent $1$, and $M_1$ has no exponent at all. (Neither of them is ``accepting'' in the sense of the next definition, because both success probabilities tend to $0$.)

\subsection{Accepting effects}

\begin{definition}\label{d:accept}
A sequence $Q=Q_n$ of operators on a block $H$ with $0\le Q\le\one$ is \emph{accepting} if $\bra\Psi Q\ket\Psi\to1$ for $n\to\infty$.
\end{definition}
\emph{In words:} the original state passes the test $Q$ almost surely. A projection $E$ is accepting exactly if $\norm{E\Psi-\Psi}\to0$, because $\norm{(\one-E)\Psi}^2=\bra\Psi(\one-E)\ket\Psi=1-\bra\Psi E\ket\Psi$. So the projections $E_{UV}$ are accepting by \ru{JP2}, and the $\Pi_J$ by \ru{TP4}. The next lemma says that accepting effects can be combined: what is accepted almost surely by two tests is accepted almost surely by both together.

\begin{lemma}[accepting effects]\label{l:accept}
\leavevmode
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{EX1}\textbf{\textsf{EX1}}] If $Q$ is accepting, then $\norm{\sqrt Q\,\Psi-\Psi}\to0$.
\item[\rulelabel{EX2}\textbf{\textsf{EX2}}] If $Q_1$ on $H_1$ and $Q_2$ on $H_2$ are accepting and $H_1,H_2$ are disjoint, then $Q_1\otimes Q_2$ is accepting.
\item[\rulelabel{EX3}\textbf{\textsf{EX3}}] If $Q$ is accepting and $G$ is a contraction on the same block with $\norm{G\Psi-\Psi}\to0$, then $G^\dagger QG$ is accepting.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item For a number $0\le q\le1$ we have $(1-\sqrt q)^2\le1-q$.
\why{$1-\sqrt q\le1+\sqrt q$, and $(1-\sqrt q)(1+\sqrt q)=1-q$.}
\item \ru{EX1} holds: if $Q$ is accepting, then $\norm{\sqrt Q\,\Psi-\Psi}\to0$.
\why{By (1), eigenvalue by eigenvalue, $(\one-\sqrt Q)^2\le\one-Q$. So $\norm{(\one-\sqrt Q)\Psi}^2\le1-\bra\Psi Q\ket\Psi\to0$.}
\item \ru{EX2} holds: if $Q_1$ and $Q_2$ are accepting and act on disjoint blocks, then $Q_1\otimes Q_2$ is accepting.
\why{$(\one-Q_1)\otimes(\one-Q_2)\ge0$, because both factors are positive (\ru{LA5}). Multiply out: $\one-Q_1\otimes Q_2\le(\one-Q_1)+(\one-Q_2)$. Both terms on the right have expectation values in $\Psi$ that tend to $0$. And $0\le Q_1\otimes Q_2\le\one$ by \ru{LA5}.}
\item \ru{EX3} holds: if $Q$ is accepting and $G$ is a contraction with $\norm{G\Psi-\Psi}\to0$, then $G^\dagger QG$ is accepting.
\whyend{$0\le G^\dagger QG\le G^\dagger G\le\one$ by \ru{LA1} and \ru{LA3}. The operators $\sqrt Q$ and $G$ almost fix $\Psi$, by (2) and by assumption. So their product almost fixes $\Psi$ (\ru{TP5}): $\norm{\sqrt QG\Psi-\Psi}\to0$. Hence $\bra\Psi G^\dagger QG\ket\Psi=\norm{\sqrt QG\Psi}^2\to1$.}
\end{steps}
\end{proof}

\begin{numbers}
In both examples $Q_1=E_{AB}$ asks ``is $A=B$?'' and $Q_2=E_{CD}$ asks ``is $C=D$?''. Both accept $\Psi$ with certainty, and so does $Q_1\otimes Q_2$.

Compare \ru{EX2} with the box in Section~\ref{ss:notenough}. There two checks with probability $\frac12$ each never succeed together. Here let $Q_1$ and $Q_2$ each accept with probability $0.99$. Then $Q_1\otimes Q_2$ accepts with probability at least $1-0.01-0.01=0.98$, whatever the correlations are. For tests that say yes almost always, correlations do no harm.
\end{numbers}

\subsection{\texorpdfstring{The class $\mathcal L_H(a)$: operators with exponent at most $a$}{The class L(a): operators with exponent at most a}}

\begin{definition}[\cite{BFF}, equation (7)]\label{d:class}
Let $M=M_n\ge0$ be a sequence of operators on the block $H$ and $a$ a real number. We write $M\in\Lc Ha$ and say that $M$ \emph{has exponent at most $a$ on $H$}, if for every $\theta>0$
\[
\bra\Psi\;\one\{M_n<2^{-n(a+\theta)}\}\;\ket\Psi\ \longrightarrow\ 0\qquad(n\to\infty) .
\]
\end{definition}
\emph{In words:} the part of $\ket\Psi$ that lies in eigenspaces of $M$ with eigenvalues smaller than about $2^{-na}$ disappears. So on almost the whole vector the operator $M$ is at least about $2^{-na}$. The vector $\ket\Psi$ is part of the definition. We call it the \emph{reference state}.

\emph{Flat case.} If $\psi$ is flat, the simplest members of the class are the operators with $M\ge2^{-na}\,\Pi_H$, because $\Pi_H$ accepts $\Psi$ (see \ru{EX4} below).

The definition speaks about eigenvalues. The next lemma gives a second description that is easier to use.

\begin{lemma}[second description]\label{l:second}
\rulelabel{EX4}\textup{(\textsf{EX4})} $M\in\Lc Ha$ holds if and only if for every $\theta>0$ there is a sequence $Q$ of accepting effects on $H$ with
\[
M\ \ge\ 2^{-n(a+\theta)}\,Q\qquad\text{for all large }n .
\]
\end{lemma}
\begin{proof}
\emph{From the definition to the second description.}
\begin{steps}
\item Let $Q=\one\{M\ge2^{-n(a+\theta)}\}$. Then $Q$ is accepting and $M\ge2^{-n(a+\theta)}Q$.
\why{$\bra\Psi Q\ket\Psi=1-\bra\Psi\one\{M<2^{-n(a+\theta)}\}\ket\Psi\to1$ by Definition~\ref{d:class}. The inequality is \ru{LA6}.}
\end{steps}
\emph{From the second description to the definition.} Let $\theta>0$ and $\Lambda=\one\{M<2^{-n(a+\theta)}\}$. Let $Q$ be the accepting effects that belong to $\theta/2$.
\begin{steps}[resume]
\item $\norm{\sqrt Q\Lambda}^2\le2^{-n\theta/2}$ for all large $n$.
\why{$\norm{\sqrt Q\Lambda}^2=\norm{\Lambda Q\Lambda}$ by \ru{LA2}~(b). By \ru{LA1} and \ru{LA6}, $\Lambda Q\Lambda\le2^{n(a+\theta/2)}\Lambda M\Lambda\le2^{n(a+\theta/2)}2^{-n(a+\theta)}\Lambda=2^{-n\theta/2}\Lambda$.}
\item $\norm{\Lambda\Psi}\le\norm{\Lambda\sqrt Q\,\Psi}+\norm{\Lambda(\Psi-\sqrt Q\,\Psi)}\le2^{-n\theta/4}+\norm{\Psi-\sqrt Q\,\Psi}\to0$.
\why{Triangle inequality. For the first term use (2) and $\norm{\Lambda\sqrt Q}=\norm{(\sqrt Q\Lambda)^\dagger}$ with \ru{LA2}~(e). For the second term use that $\Lambda$ is a contraction, and \ru{EX1}.}
\item So $\bra\Psi\Lambda\ket\Psi=\norm{\Lambda\Psi}^2\to0$, which is the definition.
\whyend{$\Lambda=\Lambda^\dagger\Lambda$ for a projection.}
\end{steps}
\end{proof}

\begin{numbers}
Both examples: let $M=2^{-n}E_{AB}$. This is the check ``is $A=B$?'' followed by a coin flip that says yes with probability $2^{-n}$. \emph{Second description:} $M\ge2^{-n(1+\theta)}E_{AB}$, and $E_{AB}$ is accepting. So the exponent is at most $1$. \emph{Definition:} the eigenvalues of $M$ are $2^{-n}$ and $0$. So $\one\{M<2^{-n(1+\theta)}\}=\one-E_{AB}$, and its expectation value in $\Psi$ is $0$. Both ways give $M\in\Lc{AB}1$.
\end{numbers}

\subsection{Rules for exponents}

The next lemma contains the rules for calculating with exponents. The most important ones are \ru{EX7}, which replaces the wrong rule ``multiply the probabilities'', and \ru{EX8}, which leads back to a probability at the end.

\begin{lemma}[rules; \ru{EX7} and \ru{EX8} are \cite{BFF}, Lemma 5]\label{l:exrules}
\leavevmode
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{EX5}\textbf{\textsf{EX5}}] \emph{Comparison and scaling.} If $M\in\Lc Ha$ and $M'\ge2^{nc-f(n)}M$ with a real number $c$ and some $f(n)=o(n)$, then $M'\in\Lc H{a-c}$. An accepting sequence $Q$ is in $\Lc H0$.
\item[\rulelabel{EX6}\textbf{\textsf{EX6}}] \emph{Closure.} If $M\in\Lc H{a+\theta}$ for every $\theta>0$, then $M\in\Lc Ha$. If $M\in\Lc Ha$ and $a\le a'$, then $M\in\Lc H{a'}$.
\item[\rulelabel{EX7}\textbf{\textsf{EX7}}] \emph{Exponents add on disjoint blocks.} If $M_1\in\Lc{H_1}{a_1}$, $M_2\in\Lc{H_2}{a_2}$ and $H_1,H_2$ are disjoint, then $M_1\otimes M_2\in\Lc{H_1H_2}{a_1+a_2}$.
\item[\rulelabel{EX8}\textbf{\textsf{EX8}}] \emph{Back to probabilities.} Let $M\in\Lc Ha$ and let $v=v_n$ be vectors on the six systems with $\norm{v-\Psi}\to0$. Then for every $\theta>0$ we have $\bra vM\ket v\ge2^{-n(a+\theta)}$ for all large $n$.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{EX5} holds: if $M$ has exponent at most $a$ and $M'\ge2^{nc-f(n)}M$, then $M'$ has exponent at most $a-c$. Accepting effects have exponent at most $0$.
\why{Let $\theta>0$. By \ru{EX4}, $M\ge2^{-n(a+\theta/2)}Q$ with accepting $Q$. So $M'\ge2^{-n(a-c+\theta/2)-f(n)}Q\ge2^{-n(a-c+\theta)}Q$ as soon as $f(n)\le n\theta/2$. Use \ru{EX4} in the other direction. For accepting $Q$ use \ru{EX4} with $M=Q$, $a=0$.}
\item \ru{EX6} holds: exponent at most $a+\theta$ for every $\theta>0$ means exponent at most $a$; and exponent at most $a$ implies exponent at most $a'$ for $a'\ge a$.
\why{For the first claim apply Definition~\ref{d:class} to the class $\Lc H{a+\theta/2}$ with $\theta/2$: the threshold is $2^{-n(a+\theta/2+\theta/2)}=2^{-n(a+\theta)}$. For the second claim note that $2^{-n(a'+\theta)}\le2^{-n(a+\theta)}$, so the projection in the definition becomes smaller.}
\item \ru{EX7} holds: $M_1\otimes M_2$ has exponent at most $a_1+a_2$ on $H_1H_2$.
\why{By \ru{EX4}, $M_i\ge2^{-n(a_i+\theta/2)}Q_i$ with accepting $Q_i$. By \ru{LA5}, $M_1\otimes M_2\ge2^{-n(a_1+a_2+\theta)}Q_1\otimes Q_2$, and $Q_1\otimes Q_2$ is accepting by \ru{EX2}. Use \ru{EX4} in the other direction.}
\item \ru{EX8} holds: $\bra vM\ket v\ge2^{-n(a+\theta)}$ for all large $n$.
\whyend{By \ru{EX4}, $\bra vM\ket v\ge2^{-n(a+\theta/2)}\norm{\sqrt Qv}^2$ with accepting $Q$. Here $\norm{\sqrt Qv}\ge\norm{\sqrt Q\Psi}-\norm{v-\Psi}\to1$ by the triangle inequality, because $\sqrt Q$ is a contraction, and by \ru{EX1}. So $\norm{\sqrt Qv}^2\ge\frac12\ge2^{-n\theta/2}$ for all large $n$.}
\end{steps}
\end{proof}

\begin{mistake}
In \ru{EX8} the vector $v$ is only \emph{close} to $\Psi$. One may not argue ``$\norm{v-\Psi}$ is small, so $\bra vM\ket v$ is close to $\bra\Psi M\ket\Psi$''. The number $\bra\Psi M\ket\Psi$ may be as small as $2^{-5n}$, and an error of size $1/n$ in the vector is much larger than that. \ru{EX8} is true because $M$ is bounded from below by $2^{-n(a+\theta)}Q$, and only the question ``how large is $\norm{\sqrt Qv}$'' is answered by closeness. That number is close to $1$.
\end{mistake}

\begin{numbers}
In both examples $\Pi_{AB}=E_{AB}$ is accepting, so $E_{AB}\in\Lc{AB}0$. The effect $2^{-n}\one$ is in $\Lc H1$. The effect $\proj0^{\otimes n}$ on $A$ is in no class $\Lc Aa$: it has the eigenvalue $0$ on the range of $\one-\proj0^{\otimes n}$. So for every $a$ the projection $\one\{M<2^{-n(a+\theta)}\}$ contains $\one-\proj0^{\otimes n}$, and this has the expectation value $1-2^{-n}\to1$.
\end{numbers}

\subsection{Averaging over one system}\label{ss:average}

\paragraph{What the next lemma is for.}
Suppose we have a good test $Q$ on a pair $UV$. In the experiment the system $U$ is not given. It is produced in a way that leads to the partial trace $\Tr_UQ$; this will happen in Section~\ref{s:preparing}. So we need the exponent of $\Tr_UQ$ on $V$. The lemma is a special case of \cite{BFF}, Lemma 11. The proof here is a little simpler, because \ru{EX4} lets us start with an accepting effect.

\paragraph{Flat case first.} Let $\psi$ be flat and let $Q$ be an effect on $UV$ that accepts exactly, $Q\Psi=\Psi$. Then $Q\ge\Pi_{UV}$: $Q\Psi=\Psi$ gives $Q\omega_{UV}=\omega_{UV}$, because $Q$ can be pulled out of the partial trace that defines $\omega_{UV}$ (\ru{PT2}). So $Q$ acts as the identity on the support of $\omega_{UV}$, and $Q$ is $\Pi_{UV}$ plus a positive operator on the orthogonal complement. With Section~\ref{ss:joint}
\[
\Tr_UQ\ge\Tr_U\Pi_{UV}=2^{n\Spc UV}\,\Pi_V .
\]
So the exponent on $V$ is $-\Spc UV$. \emph{In words:} for a given typical state of $V$ the test accepts $2^{n\Spc UV}$ states of $U$.

\Needspace{9\baselineskip}
\begin{lemma}[averaging; \cite{BFF}, Lemma 11 and equation (37)]\label{l:average}
\rulelabel{EX9}\textup{(\textsf{EX9})} Let $U,V$ be disjoint blocks and let $Q$ be a sequence of accepting effects on $UV$. Then $\Tr_UQ\in\Lc V{-\Spc UV}$.
\end{lemma}
\begin{proof}
\emph{The idea.} $\Lambda$ below marks the vectors on $V$ where the averaged effect $N$ is small. We have to show that $\Psi$ has almost no part there. We put $\sqrt Q$ next to $\Psi$, which changes $\Psi$ only a little. Then the matrix element is bounded by $N$, and $N$ is small on $\Lambda$.

Put $N=\Tr_UQ$, which is $\ge0$ by \ru{PT1}. Let $\theta>0$ and $\Lambda=\one\{N<2^{-n(-\Spc UV+\theta)}\}$, a projection on $V$. We have to show $\bra\Psi\Lambda\ket\Psi\to0$.
\begin{steps}
\item Let $\varphi=\Pi_V\Pi_{UV}\Psi$. Then $\norm{\varphi-\Psi}\to0$.
\why{Each of the two projections almost fixes $\Psi$ (\ru{TP4}), so their product does too (\ru{TP5}).}
\item $\varphi_{UV}\le2^{-n(\Sp{UV}-\varepsilon_n)}\,\one_U\otimes\Pi_V$.
\why{By \ru{VE3}, $\varphi_{UV}=\Pi_V\,(\Pi_{UV}\omega_{UV}\Pi_{UV})\,\Pi_V$. By \ru{TP3} the middle part is at most $2^{-n(\Sp{UV}-\varepsilon_n)}\,\one$. A sandwich keeps $\le$ (\ru{LA1}).}
\item $|\bra\Psi\sqrt Q\,\Lambda\ket\varphi|^2\le\norm{\sqrt Q\,\Lambda\varphi}^2=\Tr[Q\,\Lambda\varphi_{UV}\Lambda]\le2^{-n(\Sp{UV}-\varepsilon_n)}\,\Tr\bigl[Q\,(\one_U\otimes\Lambda\Pi_V\Lambda)\bigr]$.
\why{Cauchy--Schwarz with $\norm\Psi=1$. The equality: for $v=\Lambda\varphi$ we have $\norm{\sqrt Qv}^2=\bra vQ\ket v=\Tr[Qv_{UV}]$ (\ru{VE1}) and $v_{UV}=\Lambda\varphi_{UV}\Lambda$ (\ru{VE3}). For the last step insert (2): a sandwich with $\Lambda$ keeps $\le$ (\ru{LA1}), and so does the trace with $Q\ge0$ (\ru{LA4}).}
\item $\Tr\bigl[Q\,(\one_U\otimes\Lambda\Pi_V\Lambda)\bigr]=\Tr[\Lambda N\Lambda\,\Pi_V]\le2^{n(\Spc UV-\theta)}\,\rk\Pi_V\le2^{n(\Spc UV-\theta)}\,2^{n(\Sp V+\varepsilon_n)}$.
\why{The equality: $\Lambda\Pi_V\Lambda$ acts on $V$ only, so the trace over $U$ can be taken first (\ru{PT1}, \ru{PT2}); this gives $\Tr[N\,\Lambda\Pi_V\Lambda]$, and the trace is cyclic. $\Lambda N\Lambda\le2^{n(\Spc UV-\theta)}\one$ by the definition of $\Lambda$ (\ru{LA6}). Then use $\Tr AB\le\norm A\Tr B$ (\ru{LA4}) and $\Tr\Pi_V=\rk\Pi_V$ with the bound \ru{TP1}.}
\item Together: $|\bra\Psi\sqrt Q\,\Lambda\ket\varphi|^2\le2^{-n(\theta-2\varepsilon_n)}\to0$.
\why{Insert (4) in (3). The exponents are $-\Sp{UV}+\Spc UV+\Sp V=0$, and $-\theta$, and $2\varepsilon_n$. For large $n$, $2\varepsilon_n<\theta/2$.}
\item $\bra\Psi\Lambda\ket\Psi\le|\bra\Psi\sqrt Q\,\Lambda\ket\varphi|+\norm{\Psi-\sqrt Q\,\Psi}+\norm{\varphi-\Psi}\to0$.
\whyend{$\bra\Psi\Lambda\ket\Psi-\bra\Psi\sqrt Q\Lambda\ket\varphi=\braket{\Psi-\sqrt Q\Psi}{\Lambda\varphi}+\bra\Psi\Lambda\ket{\Psi-\varphi}$, and $\norm{\Lambda\varphi}\le1$. The three terms tend to $0$ by (5), \ru{EX1} and (1).}
\end{steps}
\end{proof}

The preparation in Section~\ref{s:preparing} needs this for effects that are not accepting but have some exponent $a$. The proof has three short steps.

\begin{corollary}[averaging a general effect; \cite{BFF}, equation (37)]\label{c:average}
\rulelabel{EX10}\textup{(\textsf{EX10})} Let $M\in\Lc{UV}a$ and let $E$ be a projection on $UV$ with $\norm{E\Psi-\Psi}\to0$. Then $\Tr_U[EME]\in\Lc V{a-\Spc UV}$.
\end{corollary}
\begin{proof}
\begin{steps}
\item For every $\theta>0$ there are accepting effects $Q$ with $\Tr_U[EME]\ge2^{-n(a+\theta)}\,\Tr_U[EQE]$ for all large $n$.
\why{$M\ge2^{-n(a+\theta)}Q$ for all large $n$, with accepting $Q$ (\ru{EX4}). Sandwich this with $E$ (\ru{LA1}) and take the partial trace (\ru{PT1}).}
\item $EQE$ is accepting, so $\Tr_U[EQE]\in\Lc V{-\Spc UV}$.
\why{$E$ is a contraction that almost fixes $\Psi$, so $EQE$ is accepting (\ru{EX3}). And the partial trace of an accepting effect has exponent at most $-\Spc UV$ (\ru{EX9}).}
\item $\Tr_U[EME]\in\Lc V{a+\theta-\Spc UV}$ for every $\theta>0$, and so $\Tr_U[EME]\in\Lc V{a-\Spc UV}$.
\whyend{By (1) the operator is at least $2^{-n(a+\theta)}$ times the one in (2). So its exponent is at most $a+\theta$ larger (\ru{EX5} with $c=-(a+\theta)$). Since this holds for every $\theta>0$, $\theta$ can be left out (\ru{EX6}).}
\end{steps}
\end{proof}

\begin{numbers}
One copy. Take $U=B$, $V=A$ and $Q=E_{AB}$, the question ``are the two bits equal?''. In both examples $\Tr_BE_{AB}=\one_A$. The exponent is $0=-\Spc BA$: for a given bit of $A$ one bit of $B$ is accepted.

Take $U=B$, $V=X$ and $Q=E_{XB}$ in example 2. $X$ is trivial, $E_{XB}=\one_B$ and $\Tr_BE_{XB}=2$. The exponent is $-1=-\Spc BX$: both bits are accepted.
\end{numbers}

\begin{remember}
An exponent is a statement about eigenvalues on almost all of the reference state. Exponents of operators on disjoint blocks add (\ru{EX7}). An exponent gives a lower bound on a probability (\ru{EX8}). The partial trace over $U$ changes the exponent by $-\Spc UV$ (\ru{EX10}). These rules are used in Section~\ref{s:preparing} (preparation), Section~\ref{s:cutting} (environment), Section~\ref{ss:success} (success probability) and Section~\ref{ss:mediated} (fresh systems).
\end{remember}

\section{Tool 3: preparing a register that behaves like another system}\label{s:preparing}

\paragraph{What this tool is for.}
We have the system $X$. We want a new register $B_1$ that behaves like $B$ in later checks together with some other systems $L$. The original $B$ waits for its own check, so this operation must not act on it. It acts on $X$ alone.

The operation itself costs nothing in the exponent: on typical vectors it always succeeds, up to a factor $2^{o(n)}$. But $B_1$ is partly a guess. So the later checks on $B_1$ and $L$ succeed less often than they would with the original $B$. This section computes by how much: the success exponent of all later checks together grows by at most $\Ipc BLX$ per copy, that is, by what $B$ and $L$ share beyond what $X$ knows. We call this number the \emph{price} of the preparation. If $X$ knows everything that $B$ and $L$ share, the register is free of charge.

The construction and the lemma are due to Berta, Fanizza and Fraser (\cite{BFF}, Lemma 2 and Section 5.1).

\paragraph{Letters in this section.} $X,B,L$ stand for \emph{any} three disjoint blocks. In Section~\ref{s:four} the construction is used four times. In Section~\ref{s:third} it is used once more inside a check, and in Section~\ref{ss:longrows} for one or two further registers. (In the first and in the third line the soft cut of Section~\ref{s:cutting} is added, and \ru{CU4} takes the place of \ru{PR3}.)
\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
operation&$X$ is replaced by&$B$ by&$L$ by&price\\\midrule
$\Wp XB$&$X$&$B$&$AC$&$\Ipc B{AC}X$\\
$\Wp BD$&$B$ (the new register $B_1$)&$D$&$AC$&$\Ipc D{AC}B$\\
$\Wp YA$&$Y$&$A$&$BD$&$\Ipc A{BD}Y$\\
$\Wp AC$&$A$ (the new register $A_1$)&$C$&$BD$&$\Ipc C{BD}A$\\\bottomrule
\end{tabular}
\end{center}

\subsection{The construction}

Let $B_1$ and $B_2$ be two new registers, both of the size of ($n$ copies of) $B$. Choose an orthonormal basis $\ket k$ of $B$ and use the same basis for $B_1$ and $B_2$. Consider the vector
\[
\ket\Phi=\sum_k\ket k_{B_1}\ket k_{B_2} .
\]
It is not of length one. We use it only inside formulas, and two rules are all that we need.
\begin{align}
\bra\Phi\,M\,\ket\Phi&=\Tr_{B_1}M&&\text{for every operator $M$ that does not act on $B_2$,}\label{e:Phi1}\\
\Tr_{B_2}\proj\Phi&=\one_{B_1} .&&\label{e:Phi2}
\end{align}
\emph{Proof.} $\sum_{k,l}\bra kM\ket l\,\braket kl=\sum_k\bra kM\ket k$, and $\sum_{k,l}\ket k\bra l\,\braket lk=\sum_k\proj k$. \qed

\begin{definition}[preparation]\label{d:W}
$\Wp XB$ is the operator from $X$ to $XB_1B_2$ given by
\[
\Wp XB\ket x=\alpha\;E_{XB_1}\bigl(\ket x\otimes\ket\Phi_{B_1B_2}\bigr),\qquad
\alpha^2=\tfrac12\,2^{-n(\Spc BX+2\varepsilon_n)} .
\]
$E_{XB_1}$ is the joint typical projection $E_{XB}$ of Section~\ref{ss:joint}, acting on $X$ and on the register $B_1$ in the role of $B$.
\end{definition}

\emph{In words.} Take all basis vectors of $B$ at once (this is $\ket\Phi$), keep a copy of the label in $B_2$, and project $X$ and $B_1$ onto the vectors that look like the pair $XB$. The number $\alpha$ is chosen such that the result is a contraction. The operator is fixed by the marginal of $\psi$ on $XB$; the systems $L$ do not enter.

\emph{For example}, if $X$ and $B$ hold the same random bit, then $\Wp XB\ket x=\ket x_X\ket x_{B_1}\ket x_{B_2}$: the bit is copied. If $B$ is a random bit and $X$ knows nothing, then $\Wp XB=\frac1{\sqrt2}\bigl(\ket{00}+\ket{11}\bigr)_{B_1B_2}$: a random bit and its twin. (One copy, normalisation of the flat case. Section~\ref{ss:prepex} has the calculation.)

In the picture every line is a system, and the box is an operator. Read it from left to right. The bent line is the vector $\ket\Phi$; its two ends are $B_1$ and the twin $B_2$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[flow] (0,0) node[left] {$X$}--(2.2,0);
\draw[make] (2.2,.35) rectangle (4.5,-1.15);
\node at (3.35,-.4) {$\alpha\,E_{XB_1}$};
\draw[flow] (1.1,-.85)--(2.2,-.85);
\draw[wire] (1.1,-.85) arc (90:270:.35);
\draw[envw] (1.1,-1.55)--(6.6,-1.55) node[right] {$B_2$\quad its twin, a copy of the label};
\node[left] at (.72,-1.2) {$\ket\Phi$};
\draw[flow] (4.5,0)--(6.6,0) node[right] {$X$};
\draw[flow] (4.5,-.85)--(6.6,-.85) node[right] {$B_1$\quad the new register};
\end{tikzpicture}
\end{center}

\subsection{The lemma}

\begin{lemma}[preparation; \cite{BFF}, Lemma 2]\label{l:W}
Let $W=\Wp XB$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{PR1}\textbf{\textsf{PR1}}] \emph{$W$ is a contraction.} $W^\dagger W\le\Pi_X\le\one$.
\item[\rulelabel{PR2}\textbf{\textsf{PR2}}] \emph{Size of the outputs.} $\Tr_{B_2}WW^\dagger=\alpha^2E_{XB_1}$. Hence
\[
\Tr_{B_1B_2}WW^\dagger\le\one_X,\qquad \Tr_{XB_2}WW^\dagger\le2^{n(\Sp X-\Sp B)}\,\one_{B_1} .
\]
\item[\rulelabel{PR3}\textbf{\textsf{PR3}}] \emph{Price.} Let $M\ge0$ be a sequence of operators on $XB_1L$, and suppose $M\in\Lc{XBL}a$ when $B_1$ is read as $B$. Then
\[
W^\dagger MW\in\Lc{XL}{\,a+\Ipc BLX\,} .
\]
\end{itemize}
\end{lemma}

What does ``when $B_1$ is read as $B$'' mean? $M$ is an operator. In the experiment it acts on the new register $B_1$. To find its exponent we put the same operator on the original state $\Psi$ and let it act on the original system $B$. This is a calculation on paper, about an operator. In the experiment $M$ never acts on the original $B$.

\paragraph{Flat case first.} Here we can take $\alpha^2=2^{-n\Spc BX}$ and $E_{XB}=\Pi_{XB}$. Insert the definition of $W$ on both sides of $M$ and use \eqref{e:Phi1}. This gives $W^\dagger MW=\alpha^2\,\Tr_B[\Pi_{XB}M\Pi_{XB}]$ for every $M\ge0$, where $B_1$ is read as $B$.
\begin{itemize}
\item For $M=\one$ it is $W^\dagger W=\alpha^2\,\Tr_B\Pi_{XB}=2^{-n\Spc BX}\,2^{n\Spc BX}\,\Pi_X=\Pi_X$, by Section~\ref{ss:joint}. On the typical vectors the preparation \emph{always} succeeds.
\item Suppose $M\ge2^{-na}\,\Pi_{XBL}$. Then
\begin{align*}
W^\dagger MW&\ge2^{-na}\alpha^2\,\Tr_B[\Pi_{XB}\Pi_{XBL}\Pi_{XB}]=2^{-na}\alpha^2\,\Tr_B\Pi_{XBL}\\
&=2^{-na}\,2^{-n\Spc BX}\,2^{n\Spc B{XL}}\,\Pi_{XL} .
\end{align*}
The first step is the formula above with \ru{LA1} and \ru{PT1}. The second one uses $\Pi_{XB}\Pi_{XBL}=\Pi_{XBL}$, and the last one is Section~\ref{ss:joint} for the pair of blocks $XL$ and $B$. The exponent is $a+\Spc BX-\Spc B{XL}=a+\Ipc BLX$.
\end{itemize}
\emph{In words:} for every typical $x$ there are $2^{n\Spc BX}$ possible labels $b$. The preparation produces all of them with equal weight. The later checks accept only those that also fit $L$, and these are $2^{n\Spc B{XL}}$. The price is the logarithm of the ratio of the two numbers, per copy. (This is the picture for classical labels, where $\Spc BX\ge0$. The formulas above hold in all cases.)

\begin{proof}[Proof of Lemma~\ref{l:W}, general case]
\begin{steps}
\item $W^\dagger MW=\alpha^2\,\Tr_{B_1}[E_{XB_1}ME_{XB_1}]$ for every $M\ge0$ on $XB_1L$.
\why{Insert the definition of $W$ on both sides and use rule \eqref{e:Phi1} for the operator $E_{XB_1}ME_{XB_1}$, which does not act on $B_2$.}
\item \ru{PR1} holds: $W^\dagger W\le\Pi_X$.
\why{(1) with $M=\one$ gives $W^\dagger W=\alpha^2\Tr_BE_{XB}\le\alpha^2\cdot2\cdot2^{n(\Spc BX+2\varepsilon_n)}\,\Pi_X=\Pi_X$ by \ru{JP3}.}
\item $\Tr_{B_2}WW^\dagger=\alpha^2E_{XB_1}$.
\why{$WW^\dagger=\alpha^2E_{XB_1}\bigl(\one_X\otimes\proj\Phi\bigr)E_{XB_1}$. $E_{XB_1}$ does not act on $B_2$, so it can be pulled out of the trace (\ru{PT2}). Then use rule \eqref{e:Phi2} and $E_{XB_1}^2=E_{XB_1}$.}
\item $\Tr_{B_1B_2}WW^\dagger\le\one_X$.
\why{Take $\Tr_{B_1}$ of (3) and use $\alpha^2\Tr_BE_{XB}\le\one$ from (2).}
\item $\Tr_{XB_2}WW^\dagger\le2^{n(\Sp X-\Sp B)}\,\one_{B_1}$.
\why{Take $\Tr_X$ of (3). By \ru{JP3}, $\Tr_XE_{XB}\le2\cdot2^{n(\Spc XB+2\varepsilon_n)}\,\one$. The factors $2$ and $2^{2n\varepsilon_n}$ cancel against $\alpha^2$. What is left is $2^{n(\Spc XB-\Spc BX)}$, and $\Spc XB-\Spc BX=\Sp{XB}-\Sp B-\Sp{XB}+\Sp X$.}
\item $\Tr_B[E_{XB}ME_{XB}]\in\Lc{XL}{\,a-\Spc B{XL}\,}$.
\why{\ru{EX10}: the partial trace over $B$ of an operator with exponent at most $a$ on $XBL$ has exponent at most $a-\Spc B{XL}$ on $XL$. The projection there is $E=E_{XB}$. It almost fixes $\Psi$ by \ru{JP2}.}
\item \ru{PR3} holds: $W^\dagger MW\in\Lc{XL}{\,a+\Ipc BLX\,}$.
\whyend{$W^\dagger MW$ is $\alpha^2$ times the operator in (6), by (1). Since $\alpha^2=2^{-n\Spc BX-(1+2n\varepsilon_n)}$ and $1+2n\varepsilon_n=o(n)$, rule \ru{EX5} with $c=-\Spc BX$ gives the exponent $a-\Spc B{XL}+\Spc BX$. By definition $\Spc BX-\Spc B{XL}=\Ipc BLX$.}
\end{steps}
\end{proof}

\subsection{Examples}\label{ss:prepex}

In the examples we use the normalisation of the flat case, $\alpha^2=2^{-\Spc BX}$ per copy.

\begin{numbers}
\emph{Example 1, $X$ makes $B_1$.} $\Spc BX=0$, so $\alpha=1$ per copy, and $E_{XB}=\proj{00}+\proj{11}$. Hence
\[
W\ket x=\ket x_X\ket x_{B_1}\ket x_{B_2},\qquad x=0,1 .
\]
The preparation copies the bit. Price: $\Ipc B{AC}X=1+1-1-1=0$.

\emph{Example 2, $X$ makes $B_1$.} $X$ is trivial, $\Spc BX=1$, so $\alpha^2=\frac12$ per copy and
\[
W=\tfrac1{\sqrt2}\bigl(\ket{00}+\ket{11}\bigr)_{B_1B_2} .
\]
$B_1$ is a random bit, a guess. $B_2$ keeps a copy of the guess. Price: $\Ipc B{AC}X=\Ip B{AC}=1+1-1=1$. This is the probability $\frac12$ per copy that the guess agrees with the bit that $A$ and $C$ hold.

\emph{Both examples, $B_1$ makes $D_1$.} $\Spc DB=0$: the bit is copied, price $\Ipc D{AC}B=0$.
\end{numbers}

\begin{example}[a third state: one Bell pair between $B$ and $X$]\label{ex:bell}
Let $\ket\psi=\tfrac1{\sqrt2}(\ket{00}+\ket{11})_{BX}$ and let all other systems be trivial. Then $\Spc BX=0-1=-1$ and $\alpha^2=2$ per copy: the factor $\alpha$ is \emph{larger than one}. Write $\ket\beta$ for the Bell vector. $E_{XB}=\proj\beta$, and for a basis vector $\ket x$ of $X$
\[
W\ket x=\sqrt2\;\ket\beta_{XB_1}\;\bigl(\bra\beta_{XB_1}\ket x_X\ket\Phi_{B_1B_2}\bigr)=\sqrt2\;\ket\beta_{XB_1}\cdot\tfrac1{\sqrt2}\ket x_{B_2}=\ket\beta_{XB_1}\ket x_{B_2} .
\]
So $W$ moves the old content of $X$ to $B_2$ and puts a \emph{fresh Bell pair} on $XB_1$. It succeeds always. No classical copy is made, and the original $B$ is still entangled with the old content of $X$, which now sits in $B_2$. This example shows that $B_1$ is not a copy of $B$. It is a register that passes the same checks as $B$ would.
\end{example}

\begin{mistake}
``$W$ acts on $X$ alone, but its price $\Ipc BLX$ contains $B$ and $L$. So $W$ must use them.'' It does not. $W$ is built from our \emph{knowledge} of the marginal $\rho_{XB}$, as a formula on paper. $L$ enters only when we ask how likely it is that later checks succeed.
\end{mistake}

\begin{remember}
$\Wp XB$ makes $B_1$ out of $X$. It is a contraction. The marginal of $B_1$ is at most $2^{n(\Sp X-\Sp B)}$ times the largest eigenvalue on the input. All later checks together pay $\Ipc BLX$ in the exponent, once and not once per check ($M$ in \ru{PR3} is the effect of everything that follows). \ru{PR2} is used for the marginals of the registers (Section~\ref{ss:registers}), \ru{PR3} in the success probability.
\end{remember}

\section{Tool 4: the environment}\label{s:cutting}

\paragraph{What this tool is for.}
After the preparation of $B_1$ from $X$ we do not use $X$ and $B_2$ any more. Everything that is not used again is called the \emph{environment}. We do not throw it away in our calculation. We keep it, because then the whole state stays a vector, and for a vector the two sides of a cut have the same nonzero eigenvalues (\ru{VE5}). So if all eigenvalues of the environment are small, then all eigenvalues of the rest are small as well, and the rest has a large entropy. In the proof of the theorem this is used in the form of a comparison with random registers (Lemma~\ref{l:random}), and it is used twice.

\paragraph{Letters in this section.} $X,B,L,O$ stand for any four disjoint blocks that together contain all six systems. $L$ contains the systems on which later checks act together with $B_1$ or with a register that is made from $B_1$. $O$ contains all others. In Section~\ref{s:four} the lemma is used twice:
\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
operation&$X$&$B$&$L$&$O$\\\midrule
$\Wc XB$&$X$&$B$&$AC$&$DY$\\
$\Wc YA$&$Y$&$A$&$BD$&$CX$\\\bottomrule
\end{tabular}
\end{center}
(In the first line $A$ and $C$ are checked with $B_1$ or with registers that are made from $B_1$. So both belong to $L$.) We write $\iota=\Ipc BLX$ for the price of later checks (Section~\ref{s:preparing}).

\paragraph{The idea.} We want the environment to have small eigenvalues. The operator $\Env$ of Definition~\ref{d:cut} says by which factor the preparation changes them: if the input has eigenvalues at most $\lambda$, then the environment has a marginal that is at most $\lambda\,\Env$. So we want the eigenvalues of $\Env$ to be at most $2^{-nh}$, with a number $h$ as large as possible. Some of them will be larger. We lower these to the value $2^{-nh}$ and leave the others as they are. This costs success probability. The question is how much. The lemma of this section says: with
\begin{equation}\label{e:h}
h=\Sp B-\Ip XO
\end{equation}
the bound $\iota$ for the price of the later checks is the same as without this step.

\paragraph{Where this comes from.} The idea to look at the environment is due to Berta, Fanizza and Fraser, and most of this section follows their Lemmas 3, 13 and 26 \cite{BFF}. In Section 6.4 of their paper they show that the gain from the environment is essential: without it the same proof would give only a weaker inequality, and that one already follows from strong subadditivity and weak monotonicity. They \emph{delete} the eigenvectors with large eigenvalues, and their $h$ is smaller than ours by the price of Section~\ref{s:preparing}. We \emph{lower} the large eigenvalues. Section~\ref{ss:different} says what this changes. (Up to now a \emph{cut} was a division of the systems into two parts. The \emph{soft cut} of this section is something else. It changes eigenvalues.)

\subsection{The soft cut}

\begin{definition}\label{d:cut}
Let $W=\Wp XB$. The operator $\Env=\Tr_{B_1}WW^\dagger$ acts on the environment $XB_2$. Put $h=\Sp B-\Ip XO$ and
\[
\Wc XB=f(\Env)\,\Wp XB\qquad\text{with}\qquad f(\lambda)=\begin{cases}1&\text{if }\lambda\le2^{-nh},\\[2pt]\sqrt{2^{-nh}/\lambda}&\text{if }\lambda>2^{-nh}.\end{cases}
\]
We call the multiplication with $f(\Env)$ the \emph{soft cut}, and the number $h$ its \emph{level}. A larger level means that more eigenvalues are lowered, and that they are lowered further.
\end{definition}

\emph{What is $\Env$?} It is the part of $WW^\dagger$ that the environment sees. If the input vector has a marginal on $X$ that is at most $\lambda\one$, then the environment after the preparation has a marginal that is at most $\lambda\Env$ (\ru{VE3}, \ru{LA1}, \ru{PT1}). $\Env$ is not a state. Its trace can be as large as about $2^{n\Sp X}$, see \eqref{e:traceEnv}.

\emph{What kind of operation is the soft cut?} $f(\Env)$ acts on the environment $XB_2$ and is a contraction. So it is one more operation that can succeed or fail (Section~\ref{ss:effects}). On an eigenvector of $\Env$ with the eigenvalue $\lambda$ it succeeds with probability $f(\lambda)^2$. We keep only the runs in which it succeeds.

\emph{What does it do?} An eigenvalue $\lambda$ of $\Env$ becomes $f(\lambda)\,\lambda f(\lambda)$. This is $\lambda$ if $\lambda$ is at most $2^{-nh}$, and it is $2^{-nh}$ if $\lambda$ is larger. So every eigenvalue that is too large is lowered to the allowed value. In both examples that we follow, all nonzero eigenvalues of $\Env$ are equal to $2^{-nh}$, and $f(\Env)$ changes nothing. Section~\ref{ss:cutexamples} has a state where something happens.

\emph{What is $h$?} If the input has the eigenvalues $2^{-n\Sp X}$, the environment after the soft cut has eigenvalues at most $2^{-n(\Sp X+h)}$, and $\Sp X+h=\Sp B+\Spc XO$. So we ask for the full entropy $\Sp B$ of the twin $B_2$, plus the entropy that $X$ has for somebody who holds $O$. Why not the full entropy of $X$? Look at example 1. There $X$, the twin and $O$ hold the same bit. The environment has the entropy $1$, and $\Sp X+\Sp B=2$ would be too much. We do not claim that $h$ is the best number for each single state. It is a number that works for every state. Step (10) of Section~\ref{ss:cutflat} shows where it comes from. $h$ can be negative; then the allowed value $2^{-nh}$ is larger than $1$.

We also need $h$ in a second form:
\begin{equation}\label{e:hiota}
h-\iota=\Sp{XO}-\Sp{BO}+\Sp B-\Sp{XB} .
\end{equation}
\begin{proof}
\begin{steps}
\item $h-\iota=\Sp B-\Sp X-\Sp O+\Sp{XO}-\Sp{XB}-\Sp{XL}+\Sp X+\Sp{XBL}$.
\why{Definitions of $\Ip XO$ and $\Ipc BLX$.}
\item $h-\iota=\Sp{XO}-\Sp{BO}+\Sp B-\Sp{XB}$.
\whyend{By \ru{EN1}, $\Sp{XBL}=\Sp O$ and $\Sp{XL}=\Sp{BO}$. The terms with $\Sp X$ and $\Sp O$ cancel.}
\end{steps}
\end{proof}

\begin{lemma}[soft cut; compare \cite{BFF}, Lemmas 3 and 13]\label{l:cut}
Let $W^{\rm cut}=\Wc XB$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{CU1}\textbf{\textsf{CU1}}] $W^{\rm cut}$ is a contraction.
\item[\rulelabel{CU2}\textbf{\textsf{CU2}}] \emph{The operator of the environment has small eigenvalues:}\quad $\Tr_{B_1}\bigl[W^{\rm cut}W^{{\rm cut}\dagger}\bigr]\le2^{-nh}\,\one_{XB_2}$.
\item[\rulelabel{CU3}\textbf{\textsf{CU3}}] \emph{The register $B_1$ is as before:}\quad $\Tr_{XB_2}\bigl[W^{\rm cut}W^{{\rm cut}\dagger}\bigr]\le2^{n(\Sp X-\Sp B)}\,\one_{B_1}$.
\item[\rulelabel{CU4}\textbf{\textsf{CU4}}] \emph{The price is as before:} let $M\ge0$ be a sequence of operators on $B_1L$ with $M\in\Lc{BL}a$ when $B_1$ is read as $B$. Then $W^{{\rm cut}\dagger}MW^{\rm cut}\in\Lc{XL}{\,a+\Ipc BLX\,}$.
\end{itemize}
\end{lemma}

\paragraph{How can the soft cut be free of charge?} ``Free of charge'' means: the bound $\iota$ of \ru{PR3} for the price is still true. The success probability itself can become much smaller. But for later checks with the exponent $0$, the case that we explain here, it is not smaller than about $2^{-n\iota}$. This is surprising, because the soft cut multiplies probabilities by numbers that may be very small. Here is the reason in words. Look at the eigenvectors of $\Env$ with one eigenvalue $2^{-ne}$ that is too large, $e<h$. We call them a \emph{piece} of the environment. Its \emph{success exponent} is the number $\sigma$ for which $2^{-n\sigma}$ is the probability that the environment is found in this piece and that the later checks succeed.
\begin{itemize}[itemsep=1pt,parsep=0pt,topsep=3pt]
\item The soft cut multiplies the probability of this piece by $2^{-n(h-e)}$.
\item The sum of all eigenvalues of $\Env$ is at most about $2^{n\Sp X}$. So the piece has at most about $2^{n(\Sp X+e)}$ directions. The larger the eigenvalue, the fewer the directions. As in the proof we write $\Psi\approx E_{XB}\Psi$. Here we split $E_{XB}$ into the contributions of the single pieces; the proof takes all large eigenvalues together. A piece with few directions contributes much only if it passes the later checks with a large probability. The estimate of Section~\ref{ss:cutflat}, made for this piece alone, says: if the success exponent of the piece is larger than $\iota-(h-e)$, then its contribution to $\Psi$ is exponentially small, and we can forget the piece. So every piece that matters has a success exponent of at most $\iota-(h-e)$.
\item For a piece that matters the exponent after the soft cut is at most $\iota-(h-e)+(h-e)=\iota$.
\end{itemize}
So a piece that matters and has a large eigenvalue has more success probability than we need. The soft cut uses up exactly this surplus. (A piece that does not matter may have less. This does no harm, because its contribution to $\Psi$ is exponentially small.)

\ru{CU1}, \ru{CU2} and \ru{CU3} have short proofs. \ru{CU4} is the main point and needs the rest of the section.
\begin{proof}[Proof of \ru{CU1}, \ru{CU2}, \ru{CU3}]
\begin{steps}
\item \ru{CU1} holds: $W^{\rm cut}=f(\Env)\,W$ is a contraction.
\why{$0\le f\le1$, so $f(\Env)$ is a contraction, and $W$ is a contraction by \ru{PR1}. A product of contractions is a contraction (\ru{LA3}).}
\item \ru{CU2} holds: $\Tr_{B_1}\bigl[W^{\rm cut}W^{{\rm cut}\dagger}\bigr]\le2^{-nh}\,\one_{XB_2}$.
\why{$f(\Env)$ does not act on $B_1$, so $\Tr_{B_1}[f(\Env)WW^\dagger f(\Env)]=f(\Env)\,\Env\,f(\Env)$ by \ru{PT2}. Its eigenvalues are the numbers $f(\lambda)^2\lambda$. They are at most $2^{-nh}$ by the definition of $f$.}
\item \ru{CU3} holds: $\Tr_{XB_2}\bigl[W^{\rm cut}W^{{\rm cut}\dagger}\bigr]\le2^{n(\Sp X-\Sp B)}\,\one_{B_1}$.
\whyend{$f(\Env)$ is a contraction on the systems $XB_2$, and these are traced out. So it can be left out: $\Tr_{XB_2}[f(\Env)WW^\dagger f(\Env)]\le\Tr_{XB_2}WW^\dagger$ by \ru{PT5}. The second bound in \ru{PR2} completes the step.}
\end{steps}
\end{proof}

\subsection{\texorpdfstring{A plan for \ru{CU4}, and three small facts}{A plan for CU4, and three small facts}}

\paragraph{The plan.} Let $\Lambda$ project onto the vectors on $XL$ for which the later checks, after the soft cut, succeed too rarely. We have to show that $\Psi$ has almost no part there: $\bra\Psi\Lambda\ket\Psi\to0$ (Definition~\ref{d:class}). There are four moves.
\begin{enumerate}[itemsep=1pt]
\item $E_{XB}$ hardly changes $\Psi$. So $\bra\Psi\Lambda\ket\Psi$ is almost the same as $\bra\Psi E_{XB}\Lambda\ket\Psi$.
\item Up to the factor $\alpha$, $E_{XB}$ is the operator $W$ with one index moved.
\item Split $W$ into the part with the small and the part with the large eigenvalues of $\Env$.
\item Estimate both parts with the Cauchy--Schwarz inequality. In both of them one factor is the success probability after the soft cut, and this is tiny on $\Lambda$.
\end{enumerate}
The three facts below are the tools for the second and the fourth move.

\paragraph{The size of $\Env$.} The sum of all eigenvalues of $\Env$ is limited:
\begin{equation}\label{e:traceEnv}
\Tr\Env\le2^{n(\Sp X+\varepsilon_n)} .
\end{equation}
\begin{proof}
$\Tr\Env=\Tr WW^\dagger=\Tr W^\dagger W\le\Tr\Pi_X=\rk\Pi_X$, because $W^\dagger W\le\Pi_X$ (\ru{PR1}). And $\rk\Pi_X\le2^{n(\Sp X+\varepsilon_n)}$ by \ru{TP1}.
\end{proof}

\paragraph{Moving an index.} For the second move we have to write $E_{XB}$ with the help of $W$. $W$ has one input, $X$, and three outputs. $E_{XB}$ has two inputs, $X$ and $B$. So we turn the output $B_2$ of $W$ into an input.

\begin{definition}\label{d:tilde}
For a linear map $Z$ from $X$ to $XB_1B_2$ let $\til Z$ be the linear map from $XB$ to $XB_1$ with
\[
\til Z\,\bigl(\ket x_X\ket k_B\bigr)=\bra k_{B_2}\,Z\,\ket x_X .
\]
The same can be written as $\til Z=\bra\Phi_{BB_2}\,Z$ with $\ket\Phi_{BB_2}=\sum_j\ket j_B\ket j_{B_2}$: the input $B$ and the output $B_2$ get the same label, and one takes the sum over it. Indeed $\bra\Phi_{BB_2}Z\ket x_X\ket k_B=\sum_j\braket jk\,\bra j_{B_2}Z\ket x=\bra k_{B_2}Z\ket x$.
\end{definition}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {0/Z,7.2/{\til Z}}{
\begin{scope}[shift={(\x,0)}]
\draw[gate] (1.3,.35) rectangle (2.9,-1.45);
\node at (2.1,-.55) {$\lab$};
\draw[flow] (.1,0) node[left] {$X$}--(1.3,0);
\draw[flow] (2.9,0)--(4.1,0) node[right] {$X$};
\draw[flow] (2.9,-.55)--(4.1,-.55) node[right] {$B_1$};
\end{scope}}
\draw[envw] (2.9,-1.1)--(4.1,-1.1) node[right] {$B_2$};
\draw[envw] (7.3,-1.1) node[left] {$B$}--(8.5,-1.1);
\node at (5.7,-.5) {$\longrightarrow$};
\end{tikzpicture}
\end{center}
The brown line is turned from an output into an input. This is only a way to rearrange the entries of a matrix. Nobody does this in the experiment. The next lemma says what the operators $W$ and $W^\dagger MW$ become.

\begin{lemma}[rules for the moved index; \cite{BFF}, equation (89)]\label{l:tilde}
\leavevmode
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{MI1}\textbf{\textsf{MI1}}] $\til Z$ is linear in $Z$. If the output $B_1$ is read as $B$, then $\til W=\alpha E_{XB}$.
\item[\rulelabel{MI2}\textbf{\textsf{MI2}}] For every operator $M$ on $B_1L$: $\ \Tr_B[\til Z^\dagger M\til Z]=Z^\dagger MZ$, an operator on $XL$.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{MI1} holds: $\til Z$ is linear in $Z$, and $\til W=\alpha E_{XB}$.
\why{The right side of Definition~\ref{d:tilde} is linear in $Z$. And $\bra k_{B_2}W\ket x=\alpha E_{XB_1}\ket x\sum_l\ket l_{B_1}\braket kl=\alpha E_{XB_1}\ket x\ket k_{B_1}$.}
\item \ru{MI2} holds: $\Tr_B[\til Z^\dagger M\til Z]=Z^\dagger MZ$.
\whyend{$\Tr_B[\til Z^\dagger M\til Z]=\sum_k(\til Z\ket k_B)^\dagger M(\til Z\ket k_B)=\sum_kZ^\dagger\ket k_{B_2}M\bra k_{B_2}Z=Z^\dagger MZ$, because $M$ does not act on $B_2$ and $\sum_k\proj k=\one$.}
\end{steps}
\end{proof}

\begin{numbers}
One copy. \emph{Example 1:} $W\ket x=\ket x_X\ket x_{B_1}\ket x_{B_2}$. So $\til W\ket x_X\ket k_B$ is $\ket x_X\ket x_{B_1}$ for $k=x$ and $0$ for $k\ne x$. This is $E_{XB}=\proj{00}+\proj{11}$, and $\alpha=1$.

\emph{Example 2:} $W=\frac1{\sqrt2}(\ket{00}+\ket{11})_{B_1B_2}$. So $\til W\ket k_B=\frac1{\sqrt2}\ket k_{B_1}$, that is $\til W=\frac1{\sqrt2}\one_B=\alpha E_{XB}$. For \ru{MI2} take the check $M=E_{AB_1}$, ``is $A=B_1$?''. Then $\Tr_B[\til W^\dagger M\til W]=\frac12\Tr_BE_{AB}=\frac12\one_A$. This is right: the guess agrees with the bit of $A$ with probability $\frac12$.
\end{numbers}

\paragraph{The part with large eigenvalues.} Let $\Gamma=\one\{\Env>2^{-nh}\}$ be the projection onto the eigenvectors whose eigenvalues are lowered. On the range of $\Gamma$ all eigenvalues are positive, so $\Env^{-1/2}$ is defined there. The next lemma bounds the contribution of $\Gamma W$ to a matrix element between two vectors $\zeta$ and $y$. In between there is also an operator $G$ on $B_1L$, which will be a later check.

\begin{lemma}[compare \cite{BFF}, Lemma 26]\label{l:piece}
Let $G$ be an operator on $B_1L$. Let $y$ be a vector on $XBLO$ and $\Pi_*$ a projection on $BO$ with $\Pi_*y=y$. Let $\zeta$ be a vector on $XB_1LO$. Then
\[
\bigl|\bra\zeta\,G\,\til{\Gamma W}\,\ket y\bigr|^2\ \le\ \norm{\zeta_{XO}}\cdot\norm{\Tr_O\Pi_*}\cdot\Tr\Env\cdot\norm{G\,\Gamma\Env^{-1/2}W\,y}^2 .
\]
\end{lemma}
\emph{In words:} the matrix element is small if the left vector has small eigenvalues on $XO$, if the right vector lives in a small space on $BO$, or if success is rare. Up to the weight $\Env^{-1}$ the last factor is a success probability: take the vector $y$, prepare $B_1$, ask whether the environment is in the range of $\Gamma$, and make the check $G$.

In \cite{BFF} the operator $\Env^{-1/2}$ does not occur, and the last factor is bounded by $1$. To keep this factor, with the right weight, is the only essential point where the proof of \ru{CU4} differs from theirs.
\begin{proof}
\begin{steps}
\item $\bra\zeta G\,\til{\Gamma W}\ket y=\bra\zeta\bra\Phi_{BB_2}\;G\,\Gamma\,W\ket y$.
\why{Definition~\ref{d:tilde}. $G$ acts on $B_1L$ and not on $B$, $B_2$, so it commutes with $\bra\Phi_{BB_2}$.}
\item $G\,\Gamma\,W\ket y=\Env^{1/2}\,\Pi_*\;G\,\Gamma\Env^{-1/2}\,W\ket y$.
\why{$\Gamma=\Env^{1/2}\,\Gamma\Env^{-1/2}$ and $y=\Pi_*y$. $\Pi_*$ acts on $BO$, $G$ on $B_1L$, $\Env$ and $\Gamma$ on $XB_2$, and $W$ on $X$. Disjoint blocks commute, so $\Pi_*$ and $\Env^{1/2}$ can be moved to the left.}
\item $|\bra\zeta G\,\til{\Gamma W}\ket y|^2\le\norm{\Env^{1/2}\Pi_*(\zeta\otimes\Phi)}^2\cdot\norm{G\,\Gamma\Env^{-1/2}W y}^2$.
\why{By (1) and (2) the number is the inner product of $\Env^{1/2}\Pi_*(\zeta\otimes\Phi)$ with $G\Gamma\Env^{-1/2}Wy$. Use Cauchy--Schwarz (\ru{LA8}).}
\item $\norm{\Env^{1/2}\Pi_*(\zeta\otimes\Phi)}^2=\Tr\bigl[(\Env\otimes\Pi_*)\,(\zeta_{XO}\otimes\proj\Phi_{BB_2})\bigr]$.
\why{$\Env^{1/2}$ and $\Pi_*$ commute, and $\Env\otimes\Pi_*$ acts on $XB_2BO$. The marginal of $\zeta\otimes\Phi$ on these systems is $\zeta_{XO}\otimes\proj\Phi$. Then use $\norm{Kw}^2=\bra wK^\dagger K\ket w=\Tr[K^\dagger K\,w_J]$ for an operator $K$ on $J$ (\ru{VE1}).}
\item This is at most $\norm{\zeta_{XO}}\;\bra\Phi\,(\Tr_O\Pi_*)_B\otimes(\Tr_X\Env)_{B_2}\,\ket\Phi$.
\why{$\zeta_{XO}\le\norm{\zeta_{XO}}\,\one$, so $\zeta_{XO}\otimes\proj\Phi\le\norm{\zeta_{XO}}\,\one_{XO}\otimes\proj\Phi$ (\ru{LA5}). The trace with the positive operator $\Env\otimes\Pi_*$ keeps $\le$ (\ru{LA4}). Now only $\Env\otimes\Pi_*$ acts on $X$ and $O$. So the trace over $X$ and $O$ can be taken first (\ru{PT1}, \ru{PT2}), and it gives $\Tr_X\Env\otimes\Tr_O\Pi_*$ (\ru{PT6}).}
\item For $N\ge0$ on $B$ and $N'\ge0$ on $B_2$: $\bra\Phi N\otimes N'\ket\Phi=\Tr N^{\mathsf T}N'\le\norm N\Tr N'$.
\why{$\bra\Phi N\otimes N'\ket\Phi=\sum_{k,l}\bra kN\ket l\bra kN'\ket l$, which is the trace of $N^{\mathsf T}N'$. $N^{\mathsf T}$ is Hermitian and has the same eigenvalues as $N$, so it is positive, and it has the same norm (\ru{LA2}~(e)). The inequality is $\Tr AB\le\norm A\Tr B$ (\ru{LA4}).}
\item $\norm{\Env^{1/2}\Pi_*(\zeta\otimes\Phi)}^2\le\norm{\zeta_{XO}}\cdot\norm{\Tr_O\Pi_*}\cdot\Tr\Env$. With (3) this is the claim.
\whyend{Use (4), (5), and then (6) with $N=\Tr_O\Pi_*$ and $N'=\Tr_X\Env$, where $\Tr N'=\Tr\Env$.}
\end{steps}
\end{proof}

\subsection{\texorpdfstring{Proof of \ru{CU4}: flat case first}{Proof of CU4: flat case first}}\label{ss:cutflat}

Let $\psi$ be flat, $\alpha^2=2^{-n\Spc BX}$, $E_{XB}=\Pi_{XB}$, and let $M\ge2^{-na}\,\Pi_{BL}$. Write
\begin{align*}
W=Z_1+Z_2,\qquad Z_1&=(\one-\Gamma)W\quad\text{(small eigenvalues; the soft cut does not touch them)},\\
Z_2&=\Gamma W\quad\text{(large eigenvalues; the soft cut lowers them)},
\end{align*}
and $N=W^{{\rm cut}\dagger}\,\Pi_{BL}\,W^{\rm cut}$. Then $W^{{\rm cut}\dagger}MW^{\rm cut}\ge2^{-na}N$, so it is enough to show $N\in\Lc{XL}\iota$ (\ru{EX5} with $c=-a$). Let $\theta>0$ and
\[
\Lambda=\one\{N<2^{-n(\iota+\theta)}\},\quad\text{a projection on }XL .
\]
We want to show that $\bra\Psi\Lambda\ket\Psi$ tends to $0$.

\emph{Why do we split $W$ and not $W^{\rm cut}$?} Because $E_{XB}$ is made from $W$ (\ru{MI1}). But $N$ is made from $W^{\rm cut}$. The bridge between the two are two properties of $f$. $\Gamma$ and $f(\Env)$ are functions of $\Env$, and by the definition of $f$
\begin{equation}\label{e:fprop}
\one-\Gamma\le f(\Env)^2\qquad\text{and}\qquad \Gamma\,\Env^{-1}\le2^{nh}f(\Env)^2 .
\end{equation}
For an eigenvalue $\lambda\le2^{-nh}$ the first one reads $1\le1$ and the second one $0\le2^{nh}$. For $\lambda>2^{-nh}$ the first one reads $0\le f(\lambda)^2$ and the second one is the equality $\lambda^{-1}=2^{nh}\cdot2^{-nh}\lambda^{-1}$. The first property is used for $Z_1$ in step (4), and the second one for $Z_2$ in step (9).

\emph{Which $B$ is meant?} The maps $\til W,\til{Z_1},\til{Z_2}$ have the input $B$ and the output $B_1$. Both have the same size and the same basis. As in \ru{MI1} we read the output $B_1$ as $B$. So in a matrix element $\bra\zeta\,\til{Z_1}\,\ket y$ the letter $B$ in the right vector $y$ is the input, and the letter $B$ in the left vector $\zeta$ is the output $B_1$. In the same way $\Pi_{BL}$ acts on $B_1L$ when it stands to the left of $W$, $Z_1$ or $\til{Z_1}$. The new name changes neither the length of a vector nor its marginal on $XO$.

\begin{steps}
\item $\bra\Psi\Lambda\ket\Psi=\bra\Psi E_{XB}\,\Lambda\ket\Psi=\alpha^{-1}\bra\Psi\til{Z_1}\Lambda\ket\Psi+\alpha^{-1}\bra\Psi\til{Z_2}\Lambda\ket\Psi$.
\why{$E_{XB}\Psi=\Psi$ by \eqref{e:flatPi}. Then \ru{MI1}: $\alpha E_{XB}=\til W=\til{Z_1}+\til{Z_2}$.}
\end{steps}
\proofpart{The first term (small eigenvalues).}
\begin{steps}[resume]
\item $|\bra\Psi\til{Z_1}\Lambda\ket\Psi|^2\le\norm{\Pi_{BL}\til{Z_1}\Lambda\Psi}^2=\Tr\bigl[\til{Z_1}^\dagger\Pi_{BL}\til{Z_1}\;\Lambda\,\omega_{XBL}\,\Lambda\bigr]$.
\why{$\Psi=\Pi_{BL}\Psi$ on the left side. Then Cauchy--Schwarz with $\norm\Psi=1$. The equality: for $v=\Lambda\Psi$ the squared length is $\bra v\til{Z_1}^\dagger\Pi_{BL}\til{Z_1}\ket v=\Tr\bigl[\til{Z_1}^\dagger\Pi_{BL}\til{Z_1}\,v_{XBL}\bigr]$ (\ru{VE1}), and $v_{XBL}=\Lambda\omega_{XBL}\Lambda$ (\ru{VE3}).}
\item $\omega_{XBL}=2^{-n\Sp{XBL}}\,\Pi_{XBL}\le2^{-n\Sp{XBL}}\;\one_B\otimes\Pi_{XL}$.
\why{\eqref{e:flatPi}; and $\Pi_{XBL}$ lies inside $\one_B\otimes\Pi_{XL}$, because $\Pi_{XL}\Psi=\Psi$.}
\item $|\bra\Psi\til{Z_1}\Lambda\ket\Psi|^2\le2^{-n\Sp{XBL}}\;\Tr[N\,\Lambda\Pi_{XL}\Lambda]$.
\why{Insert (3) in (2): the sandwich with $\Lambda$ keeps $\le$ (\ru{LA1}), and so does the trace with a positive operator (\ru{LA4}). The operator $\one_B\otimes\Lambda\Pi_{XL}\Lambda$ is the identity on $B$, so the trace over $B$ can be taken first (\ru{PT4}). By \ru{MI2} it turns $\til{Z_1}^\dagger\Pi_{BL}\til{Z_1}$ into $Z_1^\dagger\Pi_{BL}Z_1$. This is at most $N$: $\Env$ acts on $XB_2$ and commutes with $\Pi_{BL}$, so $Z_1^\dagger\Pi_{BL}Z_1=W^\dagger\,\Pi_{BL}(\one-\Gamma)\,W\le W^\dagger\,\Pi_{BL}f(\Env)^2\,W=N$ by \eqref{e:fprop}, \ru{LA5} and \ru{LA1}. The trace with $\Lambda\Pi_{XL}\Lambda\ge0$ keeps this $\le$ (\ru{LA4}).}
\item $\Tr[N\,\Lambda\Pi_{XL}\Lambda]\le2^{-n(\iota+\theta)}\,2^{n\Sp{XL}}$.
\why{The trace is cyclic, so the left side is $\Tr[\Lambda N\Lambda\,\Pi_{XL}]$. And $\Lambda N\Lambda\le2^{-n(\iota+\theta)}\one$ by the definition of $\Lambda$ (\ru{LA6}). Then $\Tr AB\le\norm A\Tr B$ (\ru{LA4}), and $\Tr\Pi_{XL}=\rk\Pi_{XL}=2^{n\Sp{XL}}$.}
\item $\alpha^{-1}|\bra\Psi\til{Z_1}\Lambda\ket\Psi|\le2^{-n\theta/2}$.
\why{$\alpha^{-2}=2^{n\Spc BX}$. Together with (4) and (5) the exponent of the square is $\Spc BX-\Sp{XBL}+\Sp{XL}-\iota-\theta=\Spc BX-\Spc B{XL}-\iota-\theta=-\theta$.}
\end{steps}
\proofpart{The second term (large eigenvalues).}
\begin{steps}[resume]
\item $|\bra\Psi\til{Z_2}\Lambda\ket\Psi|^2\le\norm{\omega_{XO}}\cdot\norm{\Tr_O\Pi_{BO}}\cdot\Tr\Env\cdot\norm{\Pi_{BL}\,\Gamma\Env^{-1/2}W\Lambda\Psi}^2$.
\why{Lemma~\ref{l:piece} with $G=\Pi_{BL}$, $\zeta=\Psi$, $y=\Lambda\Psi$, $\Pi_*=\Pi_{BO}$. On the left side $\bra\Psi=\bra\Psi\Pi_{BL}$. The condition $\Pi_*y=y$ holds because $\Lambda$ acts on $XL$, which is disjoint from $BO$, and $\Pi_{BO}\Psi=\Psi$.}
\item The first three factors are at most $2^{-n\Sp{XO}}$, $\ 2^{n(\Sp{BO}-\Sp B)}$ and $2^{n\Sp X}$.
\why{\eqref{e:flatPi}; Section~\ref{ss:joint} for the pair $B,O$; and \eqref{e:traceEnv}, where $\varepsilon_n$ does not occur in the flat case.}
\item The last factor is at most $2^{n(h-\iota-\theta)}$.
\why{$\Env$ commutes with $\Pi_{BL}$. So the last factor is $\bra\Psi\Lambda\,W^\dagger\,\Pi_{BL}\,\Gamma\Env^{-1}\,W\Lambda\ket\Psi$. By \eqref{e:fprop}, \ru{LA5} and \ru{LA1} this is at most $2^{nh}\,\bra\Psi\Lambda N\Lambda\ket\Psi$, and $\Lambda N\Lambda\le2^{-n(\iota+\theta)}\one$ (\ru{LA6}).}
\item $\alpha^{-1}|\bra\Psi\til{Z_2}\Lambda\ket\Psi|\le2^{-n\theta/2}$.
\why{$\alpha^{-2}=2^{n(\Sp{XB}-\Sp X)}$. Together with (7), (8) and (9) the exponent of the square is
\[
\underbrace{\Sp{XB}-\Sp{XO}+\Sp{BO}-\Sp B}_{-(h-\iota)\text{ by \eqref{e:hiota}}}\;+\;(h-\iota-\theta)\;=\;-\theta .
\]}
\item $\bra\Psi\Lambda\ket\Psi\le2\cdot2^{-n\theta/2}\to0$.
\why{By (1) the number is at most the sum of the two terms that are bounded in (6) and (10). So $N\in\Lc{XL}\iota$, and \ru{CU4} holds in the flat case.}
\end{steps}

\emph{Where does the number $h$ come from?} From step (10). Four facts about sizes enter in (8) and in $\alpha$: the eigenvalues on $XO$, the number of possibilities in $O$ for a given $b$, the trace of $\Env$, and the normalisation of $W$. Their exponents add up to $-(h-\iota)$. Step (9) contributes $(\text{level of the soft cut})-\iota-\theta$. So the two contributions cancel, up to $\theta$, exactly if the level is $h$. With a higher number in place of $h$ these bounds do not suffice.

\emph{How good is $h$?} No operation that makes $B_1$ from $X$ at the price $\iota$ can reach a level above $h+\Ipc XOB$ (Maley \cite{Maley}, equation (2.3); quoted here, not needed for our proof). So $h$ is the best level if $\Ipc XOB=0$, for instance in both examples that we follow. For other states a higher level can be possible. The simplest example: $X$ shares a Bell pair with a system of $O$, and $B$ is empty. Then $h=-2$, but $W$ is the identity, $\Env=\one$, and at the level $0$ nothing has to be lowered.

\subsection{\texorpdfstring{Proof of \ru{CU4}: general case}{Proof of CU4: general case}}\label{ss:cutgeneral}

What changes? $\Psi$ itself does not have exactly flat marginals. In step (3) of the flat case we used a bound on the marginal of the \emph{right} vector on $XBL$. In step (7) we used a bound on the marginal of the \emph{left} vector on $XO$, and the support of the right vector on $BO$. The blocks $XO$ and $BO$ overlap, and we do not know how to find one vector near $\Psi$ that has all these properties. (This is a known problem; \cite{BFF}, page 44, gives references.) But we do not need one vector. A matrix element has two sides, so we may take \emph{two different vectors}, $\zeta$ on the left and $\varphi$ on the right, both close to $\Psi$. This trick is from \cite{BFF}, Appendix A.

The letters $Z_1$, $Z_2$, $\Gamma$ and the names $B$, $B_1$ are used as in the flat case. The properties \eqref{e:fprop} of $f$ hold for every state.

\begin{proof}[Proof of \ru{CU4}]
\proofpart{Part A. Reduction to an accepting effect.}
\begin{steps}
\item It is enough to prove: if $Q$ is a sequence of accepting effects on $BL$, then $N=W^{{\rm cut}\dagger}QW^{\rm cut}\in\Lc{XL}\iota$.
\why{For every $\theta>0$ there is such a $Q$ with $M\ge2^{-n(a+\theta)}Q$ for all large $n$ (\ru{EX4}). So $W^{{\rm cut}\dagger}MW^{\rm cut}\ge2^{-n(a+\theta)}N$ by \ru{LA1}, which is in $\Lc{XL}{a+\theta+\iota}$ by \ru{EX5}. This holds for every $\theta>0$. Use \ru{EX6}.}
\end{steps}
Let $\theta>0$ and $\Lambda=\one\{N<2^{-n(\iota+\theta)}\}$, a projection on $XL$. We have to show $\bra\Psi\Lambda\ket\Psi\to0$.

\proofpart{Part B. The left vector} $\ \zeta=\sqrt Q\,\Psi'$ with $\Psi'=\Pi_{XO}\Psi$.
\begin{steps}[resume]
\item $\norm{\zeta-\Psi}\to0$.
\why{$\sqrt Q$ almost fixes $\Psi$ by \ru{EX1}, and $\Pi_{XO}$ almost fixes $\Psi$ by \ru{TP4}. So their product does too (\ru{TP5}).}
\item $\norm{\Psi'_{XO}}\le2^{-n(\Sp{XO}-\varepsilon_n)}$.
\why{$\Psi'_{XO}=\Pi_{XO}\omega_{XO}\Pi_{XO}$ by \ru{VE3}, and \ru{TP3} bounds it.}
\end{steps}

\proofpart{Part C. The right vector} $\ \varphi=\Pi_{XL}\,\varphi_0$ with $\varphi_0=E_{BO}\,\Pi_{BO}\,\Psi$. Here $E_{BO}$ is the joint typical projection of the pair $B,O$ (Section~\ref{ss:joint}). It takes the place of $\Pi_*$ in Lemma~\ref{l:piece}.

\emph{What are the three projections good for?} $\Pi_{BO}$ makes the eigenvalues on $BO$ small. $E_{BO}$ puts the vector into a space on $BO$ whose partial traces are small. Both together give small eigenvalues on $O$, and so also on the complement $XBL$; this replaces step (3) of the flat case. $\Pi_{XL}$ puts the vector into the typical space of $XL$.
\begin{steps}[resume]
\item $\norm{\varphi-\Psi}\to0$ and $\norm\varphi\le1$.
\why{Each of the three projections almost fixes $\Psi$ (\ru{TP4}, \ru{JP2}), so their product does too (\ru{TP5}). Projections do not increase the length, and $\norm\Psi=1$.}
\item $E_{BO}\,\varphi=\varphi$ and $\norm{\Tr_OE_{BO}}\le2\cdot2^{n(\Sp{BO}-\Sp B+2\varepsilon_n)}$.
\why{$E_{BO}$ and $\Pi_{XL}$ act on disjoint blocks and commute, and $E_{BO}^2=E_{BO}$. So $E_{BO}\varphi=\Pi_{XL}E_{BO}\varphi_0=\varphi$. The bound is \ru{JP3}, with $\Spc OB=\Sp{BO}-\Sp B$.}
\item $(\varphi_0)_{BO}\le2^{-n(\Sp{BO}-\varepsilon_n)}\,E_{BO}$.
\why{$(\varphi_0)_{BO}=E_{BO}\bigl(\Pi_{BO}\omega_{BO}\Pi_{BO}\bigr)E_{BO}$ by \ru{VE3}. The inner part is at most $2^{-n(\Sp{BO}-\varepsilon_n)}\,\one$ by \ru{TP3}. A sandwich with $E_{BO}$ keeps $\le$ (\ru{LA1}).}
\item $\varphi_O\le2\cdot2^{-n(\Sp O-3\varepsilon_n)}\,\one$.
\why{$\Pi_{XL}$ is a contraction that does not act on $O$, so $\varphi_O\le(\varphi_0)_O$ (\ru{VE2}). And $(\varphi_0)_O$ is the trace of $(\varphi_0)_{BO}$ over $B$. Use (6) with \ru{PT1}, and $\Tr_BE_{BO}\le2\cdot2^{n(\Sp{BO}-\Sp O+2\varepsilon_n)}\,\one$ from \ru{JP3}. The exponents are $-\Sp{BO}+\varepsilon_n+\Sp{BO}-\Sp O+2\varepsilon_n=-\Sp O+3\varepsilon_n$.}
\item $\varphi_{XBL}\le2\cdot2^{-n(\Sp O-3\varepsilon_n)}\;\one_B\otimes\Pi_{XL}$.
\why{The complement of $O$ is $XBL$, and the two sides of a cut have the same nonzero eigenvalues (\ru{VE5}). So (7) also gives $\varphi_{XBL}\le2\cdot2^{-n(\Sp O-3\varepsilon_n)}\,\one$. And $\Pi_{XL}\varphi=\varphi$, so $\varphi_{XBL}=\Pi_{XL}\varphi_{XBL}\Pi_{XL}$ (\ru{VE3}). Use \ru{LA7} for the projection $\one_B\otimes\Pi_{XL}$.}
\end{steps}

\proofpart{Part D. One matrix element.} Put $\gamma=\bra\zeta E_{XB}\,\Lambda\ket\varphi$.
\begin{steps}[resume]
\item $\norm{E_{XB}\zeta-\Psi}\to0$.
\why{$\norm{E_{XB}\zeta-\Psi}\le\norm{E_{XB}(\zeta-\Psi)}+\norm{E_{XB}\Psi-\Psi}$. The first term tends to $0$ by (2), and the second one by \ru{JP2}.}
\item $|\bra\Psi\Lambda\ket\Psi-\gamma|\le\norm{E_{XB}\zeta-\Psi}+\norm{\varphi-\Psi}\to0$.
\why{$\bra\Psi\Lambda\ket\Psi-\gamma=\bra{\Psi-E_{XB}\zeta}\Lambda\ket\Psi+\bra{E_{XB}\zeta}\Lambda\ket{\Psi-\varphi}$, and $\Lambda$, $E_{XB}$, $\zeta$, $\Psi$ have norm at most one. Use (9) and (4).}
\item $\gamma=\alpha^{-1}(\gamma_1+\gamma_2)$ with $\gamma_1=\bra\zeta\til{Z_1}\Lambda\ket\varphi$ and $\gamma_2=\bra\zeta\til{Z_2}\Lambda\ket\varphi$.
\why{$\alpha E_{XB}=\til W$ by \ru{MI1}. And $\til W=\til{Z_1}+\til{Z_2}$, because $W=Z_1+Z_2$ and $\til Z$ is linear in $Z$.}
\end{steps}

\proofpart{Part E. The small eigenvalues.}
\begin{steps}[resume]
\item $|\gamma_1|^2\le\norm{\sqrt Q\,\til{Z_1}\Lambda\varphi}^2=\Tr\bigl[\til{Z_1}^\dagger Q\,\til{Z_1}\;\Lambda\varphi_{XBL}\Lambda\bigr]$.
\why{$\bra\zeta=\bra{\Psi'}\sqrt Q$ with $\norm{\Psi'}\le1$. Use Cauchy--Schwarz. The equality is the same as in step (2) of the flat case (\ru{VE1}, \ru{VE3}).}
\item $|\gamma_1|^2\le2\cdot2^{-n(\Sp O-3\varepsilon_n)}\,\Tr[N\,\Lambda\Pi_{XL}\Lambda]$.
\why{Insert (8): the sandwich with $\Lambda$ keeps $\le$ (\ru{LA1}), and so does the trace with a positive operator (\ru{LA4}). The operator $\one_B\otimes\Lambda\Pi_{XL}\Lambda$ is the identity on $B$, so the trace over $B$ can be taken first (\ru{PT4}), and \ru{MI2} turns $\til{Z_1}^\dagger Q\til{Z_1}$ into $Z_1^\dagger QZ_1$. This is $W^\dagger\,Q(\one-\Gamma)\,W\le W^\dagger\,Qf(\Env)^2\,W=N$, as in step (4) of the flat case.}
\item $\Tr[N\Lambda\Pi_{XL}\Lambda]\le2^{-n(\iota+\theta)}\,2^{n(\Sp{XL}+\varepsilon_n)}$.
\why{As in step (5) of the flat case: $\Lambda N\Lambda\le2^{-n(\iota+\theta)}\one$ by \ru{LA6}, and $\Tr AB\le\norm A\Tr B$ by \ru{LA4}. Here $\Tr\Pi_{XL}=\rk\Pi_{XL}\le2^{n(\Sp{XL}+\varepsilon_n)}$ by \ru{TP1}.}
\item $\alpha^{-2}|\gamma_1|^2\le4\cdot2^{-n(\theta-6\varepsilon_n)}\to0$.
\why{$\alpha^{-2}=2\cdot2^{n(\Spc BX+2\varepsilon_n)}$. Insert (14) in (13). Since $\Sp O=\Sp{XBL}$, we have $-\Sp O+\Sp{XL}=-\Spc B{XL}$. The exponents are $\Spc BX-\Spc B{XL}-\iota-\theta=-\theta$ plus $(2+3+1)\,\varepsilon_n$. The bound tends to $0$, because $\theta$ is fixed and $\varepsilon_n\to0$.}
\end{steps}

\proofpart{Part F. The large eigenvalues.}
\begin{steps}[resume]
\item $|\gamma_2|^2\le\norm{\Psi'_{XO}}\cdot\norm{\Tr_OE_{BO}}\cdot\Tr\Env\cdot\norm{\sqrt Q\,\Gamma\Env^{-1/2}W\Lambda\varphi}^2$.
\why{Lemma~\ref{l:piece} with $G=\sqrt Q$, $\Pi_*=E_{BO}$, the left vector $\Psi'$ and $y=\Lambda\varphi$; note $\bra\zeta=\bra{\Psi'}\sqrt Q$. The condition $\Pi_*y=y$ holds by (5), because $\Lambda$ acts on $XL$ and $E_{BO}$ on $BO$.}
\item The last factor is at most $2^{n(h-\iota-\theta)}$.
\why{$\Env$ commutes with $Q$. So the last factor is $\bra\varphi\Lambda\,W^\dagger\,Q\,\Gamma\Env^{-1}\,W\Lambda\ket\varphi\le2^{nh}\,\bra\varphi\Lambda N\Lambda\ket\varphi$ by \eqref{e:fprop}, \ru{LA5} and \ru{LA1}. And $\Lambda N\Lambda\le2^{-n(\iota+\theta)}\one$ by \ru{LA6}, $\norm\varphi\le1$ by (4).}
\item $\alpha^{-2}|\gamma_2|^2\le4\cdot2^{-n(\theta-6\varepsilon_n)}\to0$.
\why{Insert (3), (5), \eqref{e:traceEnv} and (17) in (16). The exponents are $\Spc BX-\Sp{XO}+\Sp{BO}-\Sp B+\Sp X+h-\iota-\theta$ plus $(2+1+2+1)\,\varepsilon_n$. Since $\Spc BX+\Sp X=\Sp{XB}$, the first five terms add up to $-(h-\iota)$ by \eqref{e:hiota}. The bound tends to $0$, because $\theta$ is fixed and $\varepsilon_n\to0$.}
\item $\bra\Psi\Lambda\ket\Psi\to0$. So $N\in\Lc{XL}\iota$, and by (1) \ru{CU4} holds: $W^{{\rm cut}\dagger}MW^{\rm cut}\in\Lc{XL}{\,a+\iota\,}$.
\whyend{By (11), $|\gamma|\le\alpha^{-1}|\gamma_1|+\alpha^{-1}|\gamma_2|$. Both terms tend to $0$ by (15) and (18). So $\gamma\to0$, and (10) gives the first claim. It holds for every $\theta>0$, and this is the definition of $N\in\Lc{XL}\iota$ (Definition~\ref{d:class}).}
\end{steps}
\end{proof}

\subsection{Examples}\label{ss:cutexamples}

\begin{numbers}
\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
state (one copy)&$\Env$&eigenvalue&$h=\Sp B-\Ip X{DY}$&$\iota=\Ipc B{AC}X$\\\midrule
example 1&$\proj{00}+\proj{11}$&$1=2^{-0}$&$1-1=0$&$0$\\[2pt]
example 2&$\tfrac12\one$&$\tfrac12=2^{-1}$&$1-0=1$&$1$\\[3pt]
Bell pair $BX$&$\tfrac12\one$&$\tfrac12=2^{-1}$&$1-0=1$&$0$\\\bottomrule
\end{tabular}
\end{center}
In all three cases the nonzero eigenvalue is exactly $2^{-h}$. So nothing has to be lowered, and the bound \ru{CU2} is sharp.

\emph{Example 2 in words.} $B_1$ is a guess, and its twin $B_2$ keeps a copy of the guess. The later check with $A$ succeeds only with probability $\frac12$ per copy; this is the price $\iota=1$. But for the same reason the environment $B_2$ is a completely random bit, and $h=1$. So the price of one bit comes together with one bit of entropy in the environment.
\end{numbers}

\begin{example}[the simplest state where something is lowered]\label{ex:simplelowered}
One random bit, known to $X$, $B$ and $A$. The other systems are empty. The preparation copies the bit, $W\ket x=\ket x_X\ket x_{B_1}\ket x_{B_2}$, as in example 1. So $\Env=\proj{00}+\proj{11}$ has the eigenvalue $1$, twice. But now $D$ and $Y$ are empty, and $h=\Sp B-\Ip X{DY}=1$. So both eigenvalues are lowered from $1$ to $\frac12$ per copy. The soft cut is here a coin flip that has nothing to do with the state: $f(\Env)W=2^{-n/2}\,W$ for $n$ copies. The later check ``$A=B_1$?'' succeeds with certainty without the soft cut, and with probability $\frac12$ per copy after it. \ru{CU4} allows exactly this: the price is $\iota=\Ipc B{AC}X=1+1-1-0=1$.

\emph{What does the example teach?} Without the soft cut the price that is really paid is $0$. But our proof works for all states, and all that it knows about the price is the bound $\iota=1$ of \ru{PR3}. With the soft cut the price that is really paid is $1$. This is still within the bound. And the operator of the environment now has the eigenvalue $\frac12$ and not $1$. So the bound for the price did not become worse, and the bound for the environment became better. In this sense the soft cut is free of charge.
\end{example}

\begin{watch}
\emph{On which systems does $f(\Env)$ act?} On $X$ and $B_2$ only, the environment. This is used several times.
\begin{itemize}[itemsep=1pt]
\item In \ru{CU4}: $\Env$ commutes with $\Pi_*$, which acts on $BO$, and with the later check, which acts on $B_1L$. So the later check must not act on $X$ or $B_2$.
\item In \ru{CU3} the soft cut can be left out, because it acts on traced systems only.
\item In \ru{CU2} it can be pulled out of the trace over $B_1$.
\end{itemize}
The second preparation, $\Wp BD$, has \emph{no} soft cut. Its input register $B_1$ is used again later, so $B_1$ is not environment.
\end{watch}

\begin{remember}
After the soft cut the environment $XB_2$ has eigenvalues at most $2^{-nh}$ times the largest eigenvalue of the input on $X$, with $h=\Sp B-\Ip XO$. The price of later checks on $B_1L$ is still at most $\Ipc BLX$. \ru{CU4} is used in the success probability, \ru{CU2} in the comparison with random registers (Lemma~\ref{l:random}), and \ru{CU3} in the second entropy estimate. \ru{CU1} says that the operation is possible in an experiment. It is also used where the length of a vector must not grow: in Lemma~\ref{l:class}, for \eqref{e:noRbar}, and in the first entropy estimate of Proposition~\ref{p:dropped2}. The other entropy estimates do not need it.
\end{remember}

\section{Tool 5: an operator that acts across a cut}\label{s:across}

\paragraph{What this tool is for.}
In the second and third entropy estimate we know a bound on the marginal of some systems, and then a check is applied. If the check is a contraction and acts on the other side of the cut only, it cannot make the bound worse (\ru{VE2}). But the check of $A$ with its partner $D_1$ acts on \emph{both} sides of the cut between $D_1$ and the rest. Such an operator can make eigenvalues larger.

A small example (from \cite{BFF}, Section 3.3): a unitary on two qubits can turn the Bell vector into $\ket{00}$. The largest eigenvalue of the marginal of one qubit grows from $\frac12$ to $1$. Nothing was lost or gained in length, but the operator has moved weight across the cut. We need a number that says how much this can be.

\subsection{Two numbers for one operator}

Let $T$ be an operator from $U\otimes V$ to $U'\otimes V'$. It can be written as a finite sum of products, because $\ket{u'v'}\bra{uv}=\ket{u'}\bra u\otimes\ket{v'}\bra v$, and $T$ is a sum of multiples of such operators:
\begin{equation}\label{e:decomp}
T=\sum_kF_k\otimes H_k,\qquad F_k:U\to U',\quad H_k:V\to V' .
\end{equation}
There are many such decompositions. For each check we shall choose one and say which one it is.

\begin{definition}[crossing constants]\label{d:crossing}
For the chosen decomposition \eqref{e:decomp} put
\[
c(T)=\Bignorm{\sum_kF_kF_k^\dagger}\cdot\Bignorm{\sum_kH_kH_k^\dagger},\qquad
c(T^\dagger)=\Bignorm{\sum_kF_k^\dagger F_k}\cdot\Bignorm{\sum_kH_k^\dagger H_k} .
\]
\end{definition}
The second number is the first one computed for $T^\dagger=\sum_kF_k^\dagger\otimes H_k^\dagger$. This is why it is called $c(T^\dagger)$. If $T=F\otimes H$ is a single product of two contractions, both numbers are at most $1$: such an operator acts on each side separately.

The next lemma says what the two numbers are good for.

\begin{lemma}[crossing; for $c(T)$ see \cite{BFF}, Lemma 9, for $c(T^\dagger)$ compare \cite{BFF}, Lemma 10]\label{l:crossing}
Let $T=\sum_kF_k\otimes H_k$ be an operator from $UV$ to $U'V'$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{CR1}\textbf{\textsf{CR1}}] \emph{Largest eigenvalue.} Let $w$ be a vector on $U\,V$ and further systems. Let $J$ be a block that contains $V$ and not $U$. Let $w'=Tw$, and let $J'$ be the block $J$ with $V$ replaced by $V'$. Then
\[
\norm{w'_{J'}}\le c(T)\;\norm{w_J} .
\]
\item[\rulelabel{CR2}\textbf{\textsf{CR2}}] \emph{Operator bound with an identity.} Let $G$ be any further systems and $\rho\ge0$ an operator on $VG$. There is an operator $\sigma\ge0$ on $V'G$ with
\[
T\,(\one_U\otimes\rho)\,T^\dagger\le\one_{U'}\otimes\sigma\qquad\text{and}\qquad \Tr_{V'}\sigma\le c(T^\dagger)\;\Tr_V\rho .
\]
\end{itemize}
\end{lemma}
\begin{proof}
\emph{\ru{CR1}.} Let $N$ be the matrix of $w$ for the cut (systems outside $J$) $|$ $J$. Its rows belong to the side of $U$ and its columns to the side of $V$.
\begin{steps}
\item The matrix of $w'$ is $N'=\sum_kF_k\,N\,H_k^{\mathsf T}$.
\why{\ru{VE4}~(a) for each term of $T$. If the two sides contain further systems, $F_k$ and $H_k$ stand for $F_k\otimes\one$ and $H_k\otimes\one$. This does not change the norms in $c(T)$ (\ru{LA2}~(d)).}
\item $\norm{N'}^2\le\bignorm{\sum_kF_kF_k^\dagger}\;\norm N^2\;\bignorm{\sum_k(H_k^{\mathsf T})^\dagger H_k^{\mathsf T}}$.
\why{\ru{LA9}~(b) with $G_k=F_k$ and $K_k=H_k^{\mathsf T}$.}
\item $\bignorm{\sum_k(H_k^{\mathsf T})^\dagger H_k^{\mathsf T}}=\bignorm{\sum_kH_kH_k^\dagger}$.
\why{$(H_k^{\mathsf T})^\dagger H_k^{\mathsf T}=\overline{H_k}\,H_k^{\mathsf T}$ is the complex conjugate of $H_kH_k^\dagger$. Complex conjugation does not change a norm (\ru{LA2}~(e)).}
\item $\norm{w'_{J'}}=\norm{N'}^2\le c(T)\norm N^2=c(T)\norm{w_J}$.
\why{The largest eigenvalue of a marginal is the squared norm of the matrix (\ru{VE5}), for $w'$ and for $w$. The inequality is (2) with (3).}
\end{steps}
\emph{\ru{CR2}.} Put $f=\bignorm{\sum_kF_k^\dagger F_k}$ and $\sigma=f\sum_kH_k\,\rho\,H_k^\dagger$. Then $\sigma\ge0$ by \ru{LA1}.
\begin{steps}[resume]
\item For every vector $x$ on $U'V'G$: $\bra xT(\one\otimes\rho)T^\dagger\ket x=\bignorm{\sum_kF_k^\dagger\,y_k}^2$ with $y_k=\sqrt\rho\,H_k^\dagger x$.
\why{The left side is $\norm{\sqrt\rho\,T^\dagger x}^2$, and $T^\dagger=\sum_kF_k^\dagger\otimes H_k^\dagger$. $F_k^\dagger$ acts on $U'$ and commutes with $\sqrt\rho$ and $H_k^\dagger$.}
\item This is at most $f\sum_k\norm{y_k}^2=\bra x\,\one_{U'}\otimes\sigma\,\ket x$.
\why{\ru{LA9}~(a) with $F_k^\dagger$ in the place of the operators $G_i$ there. The norm that appears is that of $\sum_kF_k^\dagger F_k$. And $\norm{y_k}^2=\bra xH_k\rho H_k^\dagger\ket x$.}
\item $\Tr_{V'}\sigma=f\,\Tr_V\bigl[\bigl(\sum_kH_k^\dagger H_k\bigr)\,\rho\bigr]\le c(T^\dagger)\,\Tr_V\rho$.
\whyend{\ru{PT3} moves $H_k$ to the other side. Then the sum in the round bracket may be replaced by something larger (\ru{PT4}): $\sum_kH_k^\dagger H_k\le\bignorm{\sum_kH_k^\dagger H_k}\,\one$.}
\end{steps}
\end{proof}

\subsection{The two numbers are different}

\begin{mistake}
$c(T)$ and $c(T^\dagger)$ answer different questions. Bounds on the \emph{largest eigenvalue} use $c(T)$. Bounds of the form $\one\otimes\rho$, where later a \emph{trace} of $\rho$ is taken, use $c(T^\dagger)$. Mixing them up gives wrong inequalities. A simple operator for which they differ is ``add a Bell pair'':
\[
T=\one_U\otimes\one_V\otimes\ket\beta_{U_1V_1}=\sum_{k=0,1}\bigl(\one_U\otimes\ket k_{U_1}\bigr)\otimes\bigl(\tfrac1{\sqrt2}\,\one_V\otimes\ket k_{V_1}\bigr),\qquad U'=UU_1,\ V'=VV_1 .
\]
\begin{itemize}[itemsep=1pt]
\item $\sum_kF_kF_k^\dagger=\one$ and $\sum_kH_kH_k^\dagger=\frac12\one$. So $c(T)=\frac12$. This is right: the side of $V$ gets a random bit, and all eigenvalues are halved.
\item $\sum_kF_k^\dagger F_k=2\cdot\one$ and $\sum_kH_k^\dagger H_k=\frac12\cdot2\cdot\one=\one$. So $c(T^\dagger)=2$. This is right as well: if $\proj\beta\le\one_{U_1}\otimes\sigma$, then $\Tr\sigma\ge2$ by \ru{EN10}, because $-S(U_1|V_1)=1$.
\end{itemize}
\end{mistake}

\begin{numbers}
In both examples $E_{AD}=\sum_{b}\proj b_A\otimes\proj b_D$ for one copy. With $F_b=\proj b$ and $H_b=\proj b$ we get $\sum_bF_bF_b^\dagger=\sum_bH_bH_b^\dagger=\one$. So $c(E_{AD})=c(E_{AD}^\dagger)=1$: to compare two classical bits costs nothing across a cut. The pair check makes the same comparison (Section~\ref{ss:direct}, numbers).
\end{numbers}

\begin{remember}
An operator across a cut multiplies the largest eigenvalue by at most $c(T)$, and it multiplies the trace-type bound (a bound of the form $\one\otimes\rho$, of which we later take the trace) by at most $c(T^\dagger)$. \ru{CR1} is used in the second entropy estimate, \ru{CR2} in the third one. Checks whose partner is thrown away never act across a cut that matters. That is why they need no crossing constant. (Berta, Fanizza and Fraser say this on page 18 of \cite{BFF}.) So for these checks we can use the plain projection $E_{UV}$ (Section~\ref{ss:direct}).
\end{remember}

\section{Tool 6: checks}\label{s:checks}

\paragraph{What this tool is for.}
In the experiment each of the systems $A,B,C,D$ is checked together with one of the new registers, for instance $A$ with $D_1$. We call the system a \emph{site} and the register its \emph{partner}. The check asks: ``do the site and its partner look like the pair $AD$ of the original state?'' After the check the partner is either \emph{kept}, which means that it appears in the entropies that we estimate, or \emph{dropped}, which means that we take the partial trace over it.

In this section $U$ is the site and $V$ is the system whose role the partner plays. We say that the partner has the \emph{type} $V$. So the check acts on $UV$.

\subsection{The numbers of a check}\label{ss:fournumbers}

In Sections~\ref{s:four} and \ref{s:f3} to \ref{s:stronger} all that we need to know about a check are four numbers, and for a dropped partner in Sections~\ref{s:f3} to \ref{s:stronger} also that the check is a contraction.

\begin{definition}[check]\label{d:check}
A \emph{check} of the site $U$ with a partner of type $V$ is a sequence of operators $T=T_n$ from $UV$ to systems $U'V'$, with a decomposition $T=\sum_kF_k\otimes H_k$ as in \eqref{e:decomp}. The outputs $U'$ belong to the side of the site, and the outputs $V'$ to the side of the partner. The check has the \emph{price} $x$, the \emph{gain} $g$ and the \emph{costs} $\delta,\delta'$ if
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{}}
\rulelabel{KC1}\textbf{\textsf{KC1}}&$T^\dagger T\in\Lc{UV}x$&it accepts $\Psi$ up to the exponent $x$,\\[2pt]
\rulelabel{KC2}\textbf{\textsf{KC2}}&$\Tr_V[T^\dagger T]\lel2^{n(\Sp V-g)}\,\one_U$&it ties the partner to the site by $g$ bits per copy,\\[2pt]
\rulelabel{KC3}\textbf{\textsf{KC3}}&$c(T)\lel2^{n\delta}$&what it costs in the largest eigenvalue across the cut,\\[2pt]
\rulelabel{KC4}\textbf{\textsf{KC4}}&$c(T^\dagger)\lel2^{n\delta'}$&what it costs in the trace-type bound across the cut.
\end{tabular}
\end{center}
The sum $\chi=\delta+\delta'$ is called the \emph{cost} of the check.
\end{definition}
\emph{In words.} \ru{KC1}: a small price means that the check succeeds often on the pair $UV$ of $\Psi$ itself. (With a new register as partner even a check with the price $0$ can succeed rarely: in example 2 the check of $C$ with $B_1$ succeeds with probability $\frac12$ per copy. This is counted in the price of the register, Section~\ref{s:preparing}.) \ru{KC2}: without a check the partner can be in about $2^{n\Sp V}$ different states. For a given state of the site the check accepts only about $2^{n(\Sp V-g)}$ of them. \ru{KC3} and \ru{KC4} are needed only if the partner is kept. Then the check acts across the cut between the site and its partner, and both numbers of Section~\ref{s:across} appear.

\emph{May a check change the systems}, from $UV$ to $U'V'$? Yes. The final state only has to be a state, because strong subadditivity holds for every state.

Four checks are described by these four numbers:
\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
check&price $x$&gain $g$&cost $\chi$&where\\\midrule
pair check&$0$&$\Ip UV$&$\Ipc U{\Vh}V+\Ipc V{\Uh}U$&Section~\ref{ss:pair}\\
direct check&$0$&$\Ip UV$&no useful bound: drop the partner&Section~\ref{ss:direct}\\
pair check through a&$\Ipc GVU$&$\Ip GV$&the cost of the pair check of $G$ and $V$&Section~\ref{s:third}\\
\quad third system $G$&&&&\\
check with two helpers&\multicolumn{3}{l}{price $l$, gain $i+j$, cost $-(i+j)$, in the notation of Lemma~\ref{l:mediated}}&Section~\ref{ss:mediated}\\\bottomrule
\end{tabular}
\end{center}
In the first line $\Uh$ and $\Vh$ are two parts into which the other four systems are divided; this is explained now. In the last line $i$, $j$ and $l$ are informations that contain two further systems, also called $\Uh$ and $\Vh$; this check is needed only for \eqref{G}. Section~\ref{s:repeat} makes two more operators from a pair check: the pair check applied $m$ times, and a projection for dropped partners (Lemma~\ref{l:projection}).

\subsection{Pair check}\label{ss:pair}

\paragraph{The idea.} One could take the projection $E_{UV}$ itself as a check. But it may be expensive across the cut. After the projection has succeeded we are free to apply any operation that maps the accepted vectors to other vectors, as long as it does not change lengths. We look for an operation after which the result has nicer properties across the cut. There is such an operation. The state $\psi$ is pure. So its amplitudes form a matrix with the rows $UV$ and with columns that belong to the other four systems. Divide these other systems into two parts, $\Uh$ and $\Vh$, which we call the \emph{companions} of $U$ and $V$. The amplitudes of $\psi$ define a linear map between $UV$ and $\Uh\Vh$. This map is our check: it moves $UV$ to a copy of $\Uh\Vh$. If $\Uh$ is what belongs to $U$ and $\Vh$ is what belongs to $V$, then the map respects the cut: it takes $U$ to $\Uh$ and $V$ to $\Vh$, almost independently of each other.

\emph{For example}, let all six systems hold the same random bit. Then the map is $T=\sum_b\bigl(\ket{bb}\bra b\bigr)\otimes\bigl(\ket{bb}\bra b\bigr)$ for one copy. It tests whether the two bits are equal, and then it writes the bit into the new registers. Each term acts on $U$ and on $V$ separately.

\paragraph{Notation.} Let $U,V,\Uh,\Vh$ be disjoint blocks that together contain all six systems. In the first experiment one of the checks will have $U=A$, $V=D$, $\Uh=CX$, $\Vh=BY$. Put
\begin{equation}\label{e:chi}
\chi=\Ipc U{\Vh}V+\Ipc V{\Uh}U .
\end{equation}
\emph{In words:} what $U$ knows about the companions of $V$ beyond what $V$ knows, plus what $V$ knows about the companions of $U$ beyond what $U$ knows. So $\chi$ measures how much of what $U$ and $V$ have to do with the other side goes past the pair $UV$. (It does not measure how well the two sides $U\Uh$ and $V\Vh$ are separated: for a Bell pair between $U$ and $V$, or between $\Uh$ and $\Vh$, the sides are connected, but $\chi=0$.) $\chi\ge0$ by \ru{EN3}.

\begin{lemma}[pair check; compare \cite{Astra}, Section 2]\label{l:pair}
There is a check $T$ of the site $U$ with a partner of type $V$ with the price $x=0$, the gain $g=\Ip UV$ and the costs
\[
\delta=\Sp{UV}+\Sp{U\Uh}-\Sp{\Uh}-\Sp{\Vh},\qquad \delta'=\Sp{UV}+\Sp{U\Uh}-\Sp U-\Sp V .
\]
Its outputs $U'$ and $V'$ are new registers of the sizes of $\Uh$ and $\Vh$. Moreover $\delta+\delta'=\chi$.
\end{lemma}
Since $\Sp V-\Ip UV=\Spc VU$, \ru{KC2} says here that $\Tr_V[T^\dagger T]\lel2^{n\Spc VU}\,\one_U$.

\paragraph{Flat case first.} Let $\psi$ be flat. Read $\Psi$ as a matrix $\mathsf M$ with the rows $UV$ and the columns $\Uh\Vh$. Then $\mathsf M\mathsf M^\dagger=\omega_{UV}=2^{-n\Sp{UV}}\Pi_{UV}$. So
\[
T=2^{n\Sp{UV}/2}\,\mathsf M^\dagger\qquad\text{satisfies}\qquad T^\dagger T=\Pi_{UV} .
\]
The probability of success is the same as for the projection $\Pi_{UV}$: a vector is accepted with certainty exactly if it lies in the support of $\omega_{UV}$. But then it is moved, without changing lengths, from $UV$ to copies of $\Uh\Vh$.

To see the cost across the cut, decompose $\Psi$ differently. Let $\ket i$ be an orthonormal basis of the range of $\Pi_{U\Uh}$. Since $\Pi_{U\Uh}\Psi=\Psi$, we have $\Psi=\sum_i\ket i_{U\Uh}\otimes\ket{y_i}_{V\Vh}$ with $\ket{y_i}=\braket i\Psi$. Each term is a product for the cut $U\Uh\,|\,V\Vh$. So $\mathsf M=\sum_i\Mat(i)\otimes\Mat(y_i)$, with matrices $\Mat(i)$ from $\Uh$ to $U$ and $\Mat(y_i)$ from $\Vh$ to $V$. After taking the adjoint this is a decomposition of $T$ into products for the cut $U|V$. The sizes are partial traces of $\Pi_{U\Uh}$ and of $\omega_{V\Vh}$, which we know:
\[
\sum_i\proj i=\Pi_{U\Uh}=2^{n\Sp{U\Uh}}\,\omega_{U\Uh},\qquad \sum_i\proj{y_i}=\Tr_{U\Uh}\proj\Psi=\omega_{V\Vh} .
\]
So the four norms in $c(T)$ and $c(T^\dagger)$ are norms of partial traces or of their transposes:
\begin{align*}
c(T)&=\norm{\Tr_U\Pi_{U\Uh}}\cdot2^{n\Sp{UV}}\norm{\Tr_V\omega_{V\Vh}}=2^{n(\Sp{U\Uh}-\Sp{\Uh})}\,2^{n(\Sp{UV}-\Sp{\Vh})}=2^{n\delta},\\
c(T^\dagger)&=\norm{\Tr_{\Uh}\Pi_{U\Uh}}\cdot2^{n\Sp{UV}}\norm{\Tr_{\Vh}\omega_{V\Vh}}=2^{n(\Sp{U\Uh}-\Sp U)}\,2^{n(\Sp{UV}-\Sp V)}=2^{n\delta'} .
\end{align*}
And $\Tr_V[T^\dagger T]=\Tr_V\Pi_{UV}=2^{n\Spc VU}\,\Pi_U$. This is the whole idea. In the general case a few typical projections have to be inserted.

\begin{proof}[Proof of Lemma~\ref{l:pair}, general case]
\proofpart{Part A. The operator.} Put
\begin{equation}\label{e:pairphi}
\varphi=\bigl(\Pi_U\otimes\Pi_{\Uh}\bigr)\,\Pi_{U\Uh}\,\bigl(\Pi_V\otimes\Pi_{\Vh}\bigr)\,\Psi .
\end{equation}
Let $\mathsf M$ be the matrix of $\varphi$ for the cut $UV\,|\,\Uh\Vh$. Put $T=2^{n\Sp{UV}/2}\,\mathsf M^\dagger$. This is an operator from $UV$ to $\Uh\Vh$. The outputs are new registers of the size of $\Uh$ and $\Vh$; we call them $U'$ and $V'$. They are not the original systems $\Uh$ and $\Vh$. This check does not act on those.
\begin{steps}
\item $\norm{\varphi-\Psi}\to0$ and $\norm\varphi\le1$.
\why{All projections in \eqref{e:pairphi} almost fix $\Psi$ (\ru{TP4}), so their product does too (\ru{TP5}). Projections are contractions, so $\norm\varphi\le\norm\Psi=1$.}
\item Let $\ket i$ be an orthonormal basis of the range of $\Pi_{U\Uh}$, and put
\[
\ket{x_i}=\bigl(\Pi_U\otimes\Pi_{\Uh}\bigr)\ket i\ \text{ on }U\Uh,\qquad \ket{y_i}=\bra i\bigl(\Pi_V\otimes\Pi_{\Vh}\bigr)\ket\Psi\ \text{ on }V\Vh .
\]
Then $\varphi=\sum_i\ket{x_i}\otimes\ket{y_i}$.
\why{$\Pi_{U\Uh}=\sum_i\proj i$. Insert this in \eqref{e:pairphi}.}
\item $T=\sum_iF_i\otimes H_i$ with $F_i=\Mat(x_i)^\dagger$ from $U$ to $U'$ and $H_i=2^{n\Sp{UV}/2}\,\Mat(y_i)^\dagger$ from $V$ to $V'$. Here $\Mat(x_i)$ is the matrix of $x_i$ with the rows $U$ and the columns $\Uh$, and $\Mat(y_i)$ has the rows $V$ and the columns $\Vh$.
\why{By (2) the entry of $\mathsf M$ in row $(u,v)$ and column $(\hat u,\hat v)$ is $\sum_i\braket{u\hat u}{x_i}\braket{v\hat v}{y_i}$. So $\mathsf M=\sum_i\Mat(x_i)\otimes\Mat(y_i)$. Take the adjoint.}
\end{steps}
This is the decomposition that we choose for $c(T)$ and $c(T^\dagger)$.

\proofpart{Part B. The crossing constants.} Let $\mathsf X=\sum_i\proj{x_i}$, an operator on $U\Uh$, and $\mathsf Y=\sum_i\proj{y_i}$, an operator on $V\Vh$.
\begin{steps}[resume]
\item $\sum_iF_i^\dagger F_i=\Tr_{\Uh}\mathsf X$, and $\sum_iF_iF_i^\dagger$ is the transpose of $\Tr_U\mathsf X$.
\why{$F_i^\dagger F_i=\Mat(x_i)\Mat(x_i)^\dagger$ is the marginal of $x_i$ on $U$, and $F_iF_i^\dagger=\Mat(x_i)^\dagger\Mat(x_i)$ is the transpose of its marginal on $\Uh$ (\ru{VE4}~(b)). Add over $i$.}
\item $\mathsf X=(\Pi_U\otimes\Pi_{\Uh})\,\Pi_{U\Uh}\,(\Pi_U\otimes\Pi_{\Uh})\le2^{n(\Sp{U\Uh}+\varepsilon_n)}\,(\Pi_U\otimes\Pi_{\Uh})\,\omega_{U\Uh}\,(\Pi_U\otimes\Pi_{\Uh})$.
\why{The definition of $x_i$ and $\sum_i\proj i=\Pi_{U\Uh}$. Then insert $\Pi_{U\Uh}\le2^{n(\Sp{U\Uh}+\varepsilon_n)}\,\omega_{U\Uh}$ (\ru{TP2}) in the sandwich (\ru{LA1}).}
\item $\Tr_{\Uh}\mathsf X\lel2^{n(\Sp{U\Uh}-\Sp U)}\,\one$ and $\Tr_U\mathsf X\lel2^{n(\Sp{U\Uh}-\Sp{\Uh})}\,\one$.
\why{Take the trace over $\Uh$ in (5). $\Pi_U$ is pulled out (\ru{PT2}) and $\Pi_{\Uh}$ is left out (\ru{PT5}). What is left is $\Pi_U\omega_U\Pi_U\lel2^{-n\Sp U}\one$ (\ru{TP3}). For the second bound exchange $U$ and $\Uh$.}
\item $\bignorm{\sum_iF_i^\dagger F_i}\lel2^{n(\Sp{U\Uh}-\Sp U)}$ and $\bignorm{\sum_iF_iF_i^\dagger}\lel2^{n(\Sp{U\Uh}-\Sp{\Uh})}$.
\why{(4) and (6). A matrix and its transpose have the same norm (\ru{LA2}~(e)).}
\item $\sum_iH_i^\dagger H_i=2^{n\Sp{UV}}\,\Tr_{\Vh}\mathsf Y$, and $\sum_iH_iH_i^\dagger$ is the transpose of $2^{n\Sp{UV}}\,\Tr_V\mathsf Y$.
\why{The same as (4), with $y_i$, $V$, $\Vh$ in place of $x_i$, $U$, $\Uh$ and with the factor $2^{n\Sp{UV}}$ from the definition of $H_i$.}
\item $\mathsf Y\le(\Pi_V\otimes\Pi_{\Vh})\,\omega_{V\Vh}\,(\Pi_V\otimes\Pi_{\Vh})$.
\why{Let $\Psi'=(\Pi_V\otimes\Pi_{\Vh})\Psi$. By definition $\mathsf Y=\sum_i\braket i{\Psi'}\braket{\Psi'}i=\Tr_{U\Uh}\bigl[\Pi_{U\Uh}\proj{\Psi'}\Pi_{U\Uh}\bigr]$. The projection under the trace can be left out (\ru{PT5}). What is left is the marginal of $\Psi'$ on $V\Vh$ (\ru{VE3}).}
\item $\Tr_{\Vh}\mathsf Y\lel2^{-n\Sp V}\,\one$ and $\Tr_V\mathsf Y\lel2^{-n\Sp{\Vh}}\,\one$.
\why{As in (6), now for (9): one projection is pulled out of the trace (\ru{PT2}), and the other one is left out (\ru{PT5}). What is left is $\Pi_V\omega_V\Pi_V$ or $\Pi_{\Vh}\omega_{\Vh}\Pi_{\Vh}$, and \ru{TP3} bounds it.}
\item $\bignorm{\sum_iH_i^\dagger H_i}\lel2^{n(\Sp{UV}-\Sp V)}$ and $\bignorm{\sum_iH_iH_i^\dagger}\lel2^{n(\Sp{UV}-\Sp{\Vh})}$.
\why{Insert (10) in (8). A matrix and its transpose have the same norm (\ru{LA2}~(e)).}
\item \ru{KC3} holds: $c(T)\lel2^{n\delta}$ with $\delta=\Sp{UV}+\Sp{U\Uh}-\Sp{\Uh}-\Sp{\Vh}$.
\why{$c(T)$ is the product of the two norms with $F_iF_i^\dagger$ and $H_iH_i^\dagger$. By (7) and (11) the exponent is $(\Sp{U\Uh}-\Sp{\Uh})+(\Sp{UV}-\Sp{\Vh})=\delta$.}
\item \ru{KC4} holds: $c(T^\dagger)\lel2^{n\delta'}$ with $\delta'=\Sp{UV}+\Sp{U\Uh}-\Sp U-\Sp V$.
\why{$c(T^\dagger)$ is the product of the two norms with $F_i^\dagger F_i$ and $H_i^\dagger H_i$. By (7) and (11) the exponent is $(\Sp{U\Uh}-\Sp U)+(\Sp{UV}-\Sp V)=\delta'$.}
\item $\delta+\delta'=\chi$.
\why{By definition $\chi=[\Sp{UV}+\Sp{V\Vh}-\Sp V-\Sp{UV\Vh}]+[\Sp{UV}+\Sp{U\Uh}-\Sp U-\Sp{UV\Uh}]$. By purity (\ru{EN1}) $\Sp{V\Vh}=\Sp{U\Uh}$, $\Sp{UV\Vh}=\Sp{\Uh}$ and $\Sp{UV\Uh}=\Sp{\Vh}$. So $\chi=2\Sp{UV}+2\Sp{U\Uh}-\Sp U-\Sp V-\Sp{\Uh}-\Sp{\Vh}$, which is $\delta+\delta'$.}
\end{steps}

\proofpart{Part C. The partial trace.}
\begin{steps}[resume]
\item $T^\dagger T=2^{n\Sp{UV}}\,\mathsf M\mathsf M^\dagger=2^{n\Sp{UV}}\,\varphi_{UV}$.
\why{$T=2^{n\Sp{UV}/2}\,\mathsf M^\dagger$ by definition, and $\mathsf M\mathsf M^\dagger$ is the marginal of $\varphi$ on $UV$ (\ru{VE4}~(b)).}
\item $\varphi_{U\Uh}\le(\Pi_U\otimes\Pi_{\Uh})\,\omega_{U\Uh}\,(\Pi_U\otimes\Pi_{\Uh})$.
\why{The contraction $\Pi_V\otimes\Pi_{\Vh}$ acts outside $U\Uh$ and can only decrease the marginal (\ru{VE2}). By \ru{VE3} the other operators in \eqref{e:pairphi} give the sandwich $(\Pi_U\otimes\Pi_{\Uh})\Pi_{U\Uh}\,\omega_{U\Uh}\,\Pi_{U\Uh}(\Pi_U\otimes\Pi_{\Uh})$. Since $\Pi_{U\Uh}$ commutes with $\omega_{U\Uh}$, $\Pi_{U\Uh}\omega_{U\Uh}\Pi_{U\Uh}\le\omega_{U\Uh}$. Insert this in the sandwich (\ru{LA1}).}
\item $\varphi_U\le\Pi_U\omega_U\Pi_U\lel2^{-n\Sp U}\,\one$.
\why{Take the trace over $\Uh$ in (16): $\Pi_U$ is pulled out (\ru{PT2}), and $\Pi_{\Uh}$ is left out (\ru{PT5}). \ru{TP3} gives the last bound.}
\item \ru{KC2} holds: $\Tr_V[T^\dagger T]\lel2^{n\Spc VU}\,\one_U$.
\why{$\Tr_V[T^\dagger T]=2^{n\Sp{UV}}\varphi_U\lel2^{n(\Sp{UV}-\Sp U)}\one$ by (15) and (17), and $\Sp{UV}-\Sp U=\Spc VU$.}
\end{steps}

\proofpart{Part D. Acceptance.} We have to show \ru{KC1}. Let $\theta>0$ and $\Lambda=\one\{T^\dagger T<2^{-n\theta}\}$, a projection on $UV$.
\begin{steps}[resume]
\item $\Lambda\varphi_{UV}=\Lambda\varphi_{UV}\Lambda\le2^{-n(\Sp{UV}+\theta)}\,\one$.
\why{$\varphi_{UV}=2^{-n\Sp{UV}}\,T^\dagger T$ by (15), so $\Lambda$ commutes with it. And $\Lambda\,T^\dagger T\,\Lambda\le2^{-n\theta}\one$ by the definition of $\Lambda$ (\ru{LA6}).}
\item $\bra\varphi\Pi_{UV}\Lambda\ket\varphi=\Tr[\Pi_{UV}\,\Lambda\varphi_{UV}]\le2^{-n(\Sp{UV}+\theta)}\,\rk\Pi_{UV}\le2^{-n(\theta-\varepsilon_n)}\to0$.
\why{The equality is $\bra\varphi K\ket\varphi=\Tr[K\varphi_{UV}]$ for an operator $K$ on $UV$ (\ru{VE1}). Both $\Pi_{UV}$ and $\Lambda\varphi_{UV}=\Lambda\varphi_{UV}\Lambda$ are positive, so $\Tr[\Pi_{UV}\,\Lambda\varphi_{UV}]\le\norm{\Lambda\varphi_{UV}}\,\Tr\Pi_{UV}$ (\ru{LA4}). Insert (19), and $\Tr\Pi_{UV}=\rk\Pi_{UV}\le2^{n(\Sp{UV}+\varepsilon_n)}$ (\ru{TP1}).}
\item $\bra\Psi\Lambda\ket\Psi\to0$. So \ru{KC1} holds: $T^\dagger T\in\Lc{UV}0$.
\whyend{$\bra\Psi\Lambda\ket\Psi-\bra\varphi\Pi_{UV}\Lambda\ket\varphi=\bra{\Psi-\Pi_{UV}\varphi}\Lambda\ket\Psi+\bra{\Pi_{UV}\varphi}\Lambda\ket{\Psi-\varphi}$. Both terms tend to $0$ by (1) and \ru{TP4}. Use (20).}
\end{steps}
\end{proof}

\subsection{The pair checks for two sites at a time}\label{ss:twopair}

Every pair check is made for two systems, and it can be used in two ways: for the site $A$ with a partner of type $D$, and for the site $D$ with a partner of type $A$. In the second case exchange $U$ with $V$ and $\Uh$ with $\Vh$. The number $\chi$ does not change, see \eqref{e:chi}. ($\delta$ and $\delta'$ do not change either, because $\Sp{U\Uh}=\Sp{V\Vh}$ by purity, \ru{EN1}.) The pairs and the companions that we use are
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
pair $UV$&$\Uh$&$\Vh$&cost $\chi$\\\midrule
$AD$&$CX$&$BY$&$a=\Ipc A{BY}D+\Ipc D{CX}A$\\
$BC$&$DY$&$AX$&$b=\Ipc B{AX}C+\Ipc C{DY}B$\\
$CD$&$AX$&$BY$&$c=\Ipc C{BY}D+\Ipc D{AX}C$\\
$AB$&$CX$&$DY$&$a'=\Ipc A{DY}B+\Ipc B{CX}A$\\\bottomrule
\end{tabular}
\end{center}
These are the numbers $a,b,c,a'$ of the Introduction. In all four lines $A,C,X$ are on one side and $B,D,Y$ on the other one. By purity (\ru{EN1}) the four costs in entropies are
\begin{equation}\label{e:costs}
\begin{aligned}
a&=2\Sp{AD}+2\Sp{ACX}-\Sp A-\Sp D-\Sp{CX}-\Sp{BY},\\
b&=2\Sp{BC}+2\Sp{ACX}-\Sp B-\Sp C-\Sp{AX}-\Sp{DY},\\
c&=2\Sp{CD}+2\Sp{ACX}-\Sp C-\Sp D-\Sp{AX}-\Sp{BY},\\
a'&=2\Sp{AB}+2\Sp{ACX}-\Sp A-\Sp B-\Sp{CX}-\Sp{DY}.
\end{aligned}
\end{equation}
(This is step (14) of the last proof, $\chi=2\Sp{UV}+2\Sp{U\Uh}-\Sp U-\Sp V-\Sp{\Uh}-\Sp{\Vh}$, for each line.) For other companions the proofs below work as well, with other numbers in the place of $a,b,c,a'$.

\subsection{Direct check: the partner is dropped}\label{ss:direct}

If the partner is dropped, we can use the joint typical projection itself.

\begin{lemma}[direct check]\label{l:direct}
The joint typical projection $E=E_{UV}$ is a check with the price $0$ and the gain $\Ip UV$. It is a contraction, and $E^\dagger E=E$.
\end{lemma}
\begin{proof}
\begin{steps}
\item $E$ is a projection, so it is a contraction and $E^\dagger E=E$.
\why{$E_{UV}$ is a projection by \ru{JP1}, and projections are contractions (\ru{LA3}).}
\item \ru{KC1} holds with $x=0$: $E\in\Lc{UV}0$.
\why{$E$ almost fixes $\Psi$ (\ru{JP2}), so it is accepting. Accepting effects have exponent at most $0$ (\ru{EX5}).}
\item \ru{KC2} holds with $g=\Ip UV$: $\Tr_VE\lel2^{n\Spc VU}\one_U$.
\whyend{$\Tr_VE\le2\cdot2^{n(\Spc VU+2\varepsilon_n)}\,\Pi_U$ by \ru{JP3}, and $\Pi_U\le\one$. The factor $2\cdot2^{2n\varepsilon_n}$ is $2^{o(n)}$.}
\end{steps}
\end{proof}
Nothing else will be needed for a dropped partner, in particular no number $c(E)$. The reason is the order in which we can work: the check of a dropped partner can be applied at the very end, and its partner is traced out immediately afterwards. So no bound has to be carried through this check (see also question~\ref{q:dropped}).

\begin{numbers}
$U=A$, $V=D$, $\Uh=CX$, $\Vh=BY$, one copy. In example 1, $\mathsf M=\frac1{\sqrt2}\sum_b\ket{bb}_{AD}\bra{bb\,bb}$ and $T=\sum_b\bigl(\ket{bb}_{U'}\bra b_A\bigr)\otimes\bigl(\ket{bb}_{V'}\bra b_D\bigr)$. The check projects onto ``the two bits are equal'' and then writes the bit into the outputs. In example 2, $X$ is trivial and $\ket{bb}_{U'}$ becomes $\ket b_{U'}$.

In both examples $\delta=1+1-1-1=0$ and $\delta'=1+1-1-1=0$. So the cost of this check, the number $a$ of the pair $AD$, is $0$. Directly from $T$: $\sum_bF_bF_b^\dagger=\sum_b\proj{bb}\le\one$, $\sum_bF_b^\dagger F_b=\one$, and the same for $H_b$. So $c(T)=c(T^\dagger)=1$, in agreement with $\delta=\delta'=0$. And $\Tr_V[T^\dagger T]=\one_U$, in agreement with $\Spc DA=0$. In the same way $b=c=a'=0$ in both examples.

\emph{When is a cost large?} Let $A$ and $Y$ share a Bell pair, and let all other systems be empty. Then $a=\Ipc A{BY}D=\Ip AY=2$. The pair check of $A$ and $D$ has to put $Y$ on the side of $D$, but $Y$ belongs to $A$. In the same way $a'=2$, and $b=c=0$.
\end{numbers}

\begin{remember}
\begin{itemize}[itemsep=1pt]
\item A check has a price, a gain and a cost. The price is paid in the success probability, the gain is what we want, and the cost is paid if the partner is kept.
\item Kept partner: use the pair check; only for \eqref{G} the check with two helpers (Section~\ref{ss:mediated}). Dropped partner: use $E_{UV}$ (in Section~\ref{s:repeat} a projection that is made from the pair check). The pair check and $E_{UV}$ have the price $0$ and the gain $\Ip UV$.
\end{itemize}
\end{remember}

\section{Tool 7: from operators to entropies}\label{s:entropies}

\paragraph{What this tool is for.}
At the end of the experiment we have a vector $w$ that is not of length one. Its squared length $p=\norm w^2$ is the success probability (if a check has a norm larger than one, $p$ is only a positive number, see question~\ref{q:norm}; the lemmas do not need $p\le1$), and
\[
\xi=\frac1p\,\proj w
\]
is the state after success. We need its entropies. What we can compute are statements about operators. This section translates them into entropies. There are two groups of estimates. Those of the first group use the vector $w$ and have to pay for the normalisation, $\log\frac1p$. The second group uses an operator that is known before the experiment is made. Its upper bound does not pay $\log\frac1p$ but another number, $\kappa$.

\subsection{Three estimates with norms}\label{ss:normestimates}

\begin{lemma}[three entropy estimates; \cite{BFF}, Lemma 6]\label{l:three}
Let $w\ne0$ be a vector on several systems, $p=\norm w^2$ and $\xi=\frac1p\proj w$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{ES1}\textbf{\textsf{ES1}}] \emph{An upper bound for an entropy.} For every block $J$: $\ \Sx J\le2\log\norm{\Mat(w)}_1+\log\frac1p$, where $\Mat(w)$ is the matrix of $w$ for the cut $J\,|\,J^c$.
\item[\rulelabel{ES2}\textbf{\textsf{ES2}}] \emph{A lower bound for an entropy.} For every block $J$: $\ -\Sx J\le\log\norm{w_J}+\log\frac1p$.
\item[\rulelabel{ES3}\textbf{\textsf{ES3}}] \emph{A lower bound for a conditional entropy.} Let $U,Z$ be disjoint blocks and $H\ge0$ an operator on $Z$ with $w_{UZ}\le\one_U\otimes H$. Then $\ -\Sxc UZ\le\log\Tr H+\log\frac1p$.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{ES1} holds: $\Sx J\le2\log\norm{\Mat(w)}_1+\log\frac1p$.
\why{$\xi_J=w_J/p$, so $\Tr\sqrt{\xi_J}=p^{-1/2}\,\Tr\sqrt{w_J}=p^{-1/2}\,\norm{\Mat(w)}_1$ by \ru{VE7}. Insert this in $\Sx J\le2\log\Tr\sqrt{\xi_J}$ (\ru{EN7}).}
\item \ru{ES2} holds: $-\Sx J\le\log\norm{w_J}+\log\frac1p$.
\why{$\norm{\xi_J}=\norm{w_J}/p$. Insert this in $\Sx J\ge-\log\norm{\xi_J}$ (\ru{EN7}).}
\item \ru{ES3} holds: $w_{UZ}\le\one_U\otimes H$ gives $-\Sxc UZ\le\log\Tr H+\log\frac1p$.
\whyend{$\xi_{UZ}=w_{UZ}/p\le\one_U\otimes(H/p)$. \ru{EN10} with $H/p$ in place of $H$ gives $-\Sxc UZ\le\log\Tr(H/p)$.}
\end{steps}
\end{proof}

\emph{In words.} \ru{ES1}: if the matrix of $w$ has a small trace norm, the entropy is small. \ru{ES2}: if no eigenvalue is large, the entropy is large. \ru{ES3}: if the joint marginal is below ``identity on $U$ times something of small trace'', then $U$ is very uncertain for somebody who holds $Z$.

\begin{numbers}
In example 1, after all checks, $w$ is a GHZ vector of length one on all systems, and $p=1$. Let $J$ be the block of the sites $A$, $D$ and their partners after the checks. The matrix of $w$ for the cut $J\,|\,J^c$ has the two singular values $\frac1{\sqrt2}$ (the numbers $s_k$ of \ru{VE6}), so $2\log\norm{\Mat(w)}_1=2\log\sqrt2=1$ and \ru{ES1} gives $\Sx J\le1$. \ru{ES2} gives $-\Sx J\le\log\frac12=-1$. So $\Sx J=1$.

In example 2, $w$ is $\frac1{\sqrt2}$ times a GHZ vector, and $p=\frac12$. The singular values are $\frac12,\frac12$. \ru{ES1}: $\Sx J\le2\log1+1=1$. \ru{ES2}: $-\Sx J\le\log\frac14+1=-1$. Again $\Sx J=1$. The term $\log\frac1p$ corrects exactly for the missing length, if the operator bounds are sharp.
\end{numbers}

\subsection{Two estimates with one operator}\label{ss:sizeestimates}

Suppose that we know more: the state $\xi$ sits on $J$ only where a certain positive operator $G$ is not zero. In the experiment $G$ will be made from a check. We know $G$ before the experiment is made, and its trace is a number that we can compute. The trace of $G$ plays the role of a number of possibilities.

\paragraph{Notation.} Let $G\ge0$ be an operator on a block $J$, $G\ne0$. Its \emph{range} is the span of its eigenvectors with eigenvalues $>0$. ``\emph{$\xi$ sits on the range of $G$}'' means $\xi_J=\Pi\,\xi_J\,\Pi$, where $\Pi$ is the projection onto the range. Then $\log G$ and $G^{-1}$ are defined on the range (apply the function to each eigenvalue $>0$), and we put
\[
\kappa=-\Tr\xi_J\log G .
\]
\emph{In words:} if the eigenvectors of $G$ are measured in the state $\xi$, then $\kappa$ is the mean value of $\log\frac1x$, where $x$ is the eigenvalue that is found. It says how small $G$ is at the place where $\xi$ sits. If $G$ is a projection, then $\kappa=0$.

\begin{lemma}[two estimates with one operator]\label{l:size}
Let $\xi$ be a state, $J$ and $K$ disjoint blocks, and $G\ge0$ an operator on $J$ such that $\xi$ sits on the range of $G$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{ES4}\textbf{\textsf{ES4}}] \emph{An upper bound for an entropy.} $\ \Sx J\le\log\Tr G+\kappa$.
\item[\rulelabel{ES5}\textbf{\textsf{ES5}}] \emph{A lower bound for the entropy of another block.} $\ -\Sx K\le\log\Tr\bigl[\xi_{KJ}\,(\xi_K\otimes G^{-1})\bigr]-\kappa$.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{ES4} holds.
\why{On the range of $G$ let $\sigma=G/\Tr G$. This is a state without eigenvalue $0$ there. By \ru{EN9}, $\Tr\xi_J\log\sigma\le\Tr\xi_J\log\xi_J=-\Sx J$. And $\Tr\xi_J\log\sigma=\Tr\xi_J\log G-\log\Tr G=-\kappa-\log\Tr G$.}
\item Let $N=\xi_K\otimes G^{-1}$, an operator on (range of $\xi_K$) $\otimes$ (range of $G$). It has no eigenvalue $0$ there, and $\xi_{KJ}$ sits on this space.
\why{Let $\Lambda$ be the projection onto the eigenvectors of $\xi_K$ with eigenvalue $0$, or the projection $\one-\Pi$ on $J$. In both cases $\Tr\Lambda\,\xi_{KJ}\Lambda=0$: in the first case this is $\Tr\Lambda\,\xi_K$, and in the second one $\Tr(\one-\Pi)\,\xi_J$, which is $0$ by assumption (\ru{PT1}, \ru{PT2}). So $\norm{\sqrt{\xi_{KJ}}\,\Lambda}_2=0$, and $\Lambda\,\xi_{KJ}=0$.}
\item $\Tr\xi_{KJ}\log N\le\log\Tr\xi_{KJ}N$.
\why{Let $x_i$ be the eigenvalues of $N$, $\ket i$ the eigenvectors, and $p_i=\bra i\xi_{KJ}\ket i$. By (2) the $p_i$ add up to $1$. The left side is $\sum_ip_i\log x_i$, and the right side is $\log\sum_ip_ix_i$. Use step (3) of \ru{EN7}.}
\item $\Tr\xi_{KJ}\log N=-\Sx K+\kappa$.
\why{$\log N=\log\xi_K\otimes\one-\one\otimes\log G$, because both sides have the same eigenvectors $\ket k\ket x$ and the same eigenvalues. Then take the trace over the other block first (\ru{PT1}, \ru{PT2}).}
\item \ru{ES5} holds.
\whyend{Insert (4) in (3).}
\end{steps}
\end{proof}

\emph{In words.} \ru{ES4}: a state has at most the entropy $\log\Tr G$, if it sits where $G$ is about $1$. If it sits where $G$ is small, we pay $\kappa$. \ru{ES5} is a better form of \ru{ES2}: with $G=\one$ it says $-\Sx K\le\log\Tr\xi_K^2$, which is at most $\log\norm{\xi_K}$. In general the factor $G^{-1}$ makes the first term on the right larger, just where $\xi$ sits, and $-\kappa$ makes the right side smaller. So \ru{ES5} helps if the first term has a bound that does not depend on where $\xi$ sits. In Section~\ref{ss:second} this is so, because there $G^{-1/2}$ times the check is a contraction. Then the bound for the entropy of $K$ is better by $\kappa$. So the \emph{same} number $\kappa$ makes one estimate worse and the other one better. This will be the key of the next section.

\begin{watch}
\emph{How often do we pay for the small success probability?} In each of \ru{ES1}, \ru{ES2} and \ru{ES3} the term $\log\frac1p$ stands once. It comes from the normalisation: the operator bounds are for $w$, and the entropies are for $w/\sqrt p$. Strong subadditivity contains four entropies, two with a plus and two with a minus sign. But the payments do not cancel, because we use upper bounds for some entropies and lower bounds for the others, and in every such bound $\log\frac1p$ stands with a plus sign.

\ru{ES4} does not contain $\log\frac1p$. The operator $G$ knows nothing about the normalisation. \ru{ES5} pays $\log\frac1p$ like \ru{ES2}; the payment is hidden in its first term, because $\xi=\proj w/p$. So with \ru{ES4} in the place of \ru{ES1}, and \ru{ES5} in the place of \ru{ES2}, we pay $\log\frac1p$ twice and not three times, and $\kappa$ in addition. How one gets rid of $\kappa$ is shown in Section~\ref{s:four}. (Section~\ref{s:repeat} goes back to \ru{ES1} and makes the last step cheap.)

There is a small saving already in \ru{ES3}. $\Sxc UZ$ is the difference of two entropies. If we estimated both of them separately, we would pay twice. \ru{ES3} estimates the difference in one step and pays once.
\end{watch}

\begin{numbers}
Example 2, with $J$ as above. After the checks the sites $A$, $D$ and their partners hold equal bits. Let $G$ be the projection onto the two vectors in which all bits of $J$ are equal. Then $\kappa=0$ and $\Tr G=2$, and \ru{ES4} gives $\Sx J\le\log2+0=1$, the true value. The small probability $p=\frac12$ does not appear.

\emph{An example with $\kappa\ne0$.} Let $G=\proj0+\frac14\proj1$ on one qubit. For $\xi=\proj0$: $\kappa=0$. For $\xi=\proj1$: $\kappa=\log4=2$. In both cases $\Sx J=0$, and \ru{ES4} says $0\le\log\frac54$ and $0\le\log\frac54+2$.
\end{numbers}

\begin{remember}
Upper bound: trace norm, or the trace of an operator $G$ that the state sits on. Lower bound: largest eigenvalue; better with $G^{-1}$. Conditional entropy: operator inequality with an identity. \ru{ES1}, \ru{ES2}, \ru{ES3} cost $\log\frac1p$ once each. \ru{ES4} costs $\kappa$ and no $\log\frac1p$. \ru{ES5} gives $\kappa$ back; it pays $\log\frac1p$ like \ru{ES2}, hidden in its first term, because $\xi=\proj w/p$.
\end{remember}

\Needspace{12\baselineskip}
\paragraph{Pocket list, second part.}\label{t:pocketb} These are the rules of Sections~\ref{s:typical} to \ref{s:entropies}, and the small facts of Sections~\ref{s:four}, \ref{s:repeat} and \ref{ss:mediated}. ``$v\approx\Psi$'' means that the length of the difference tends to $0$. ``Exponent $a$ on $H$'' means $M\in\Lc Ha$. As in the first list, some second halves are left out; the exact statement is at the rule itself.
{\footnotesize\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}%
\renewcommand{\arraystretch}{1.1}
\begin{longtable*}{@{}l@{\quad}p{0.82\linewidth}@{}}
\toprule
\endhead
\ru{TP1}, \ru{TP2}&$\rk\Pi_J\lel2^{n\Sp J}$;\quad $\Pi_J\lel2^{n\Sp J}\,\omega_J$\\
\ru{TP3}, \ru{TP4}&$\Pi_J\omega_J\Pi_J\lel2^{-n\Sp J}\,\Pi_J$;\quad $\Pi_J\Psi\approx\Psi$\\
\ru{TP5}&a product of a fixed number of contractions that almost fix $\Psi$ almost fixes $\Psi$\\
\ru{JP1}, \ru{JP2}&$E_{UV}$ is a projection, $\Pi_UE_{UV}=E_{UV}=\Pi_VE_{UV}$;\quad $E_{UV}\Psi\approx\Psi$\\
\ru{JP3}&$\Tr_VE_{UV}\lel2^{n\Spc VU}\,\Pi_U$, and the same with $U$ and $V$ exchanged\\\midrule
\ru{EX1}--\ru{EX3}&$Q$ accepting: $\sqrt Q\,\Psi\approx\Psi$;\quad $Q_1\otimes Q_2$ is accepting (disjoint blocks);\quad $G^\dagger QG$ is accepting for a contraction $G$ with $G\Psi\approx\Psi$\\
\ru{EX4}&exponent $a$ $\Leftrightarrow$ for every $\theta>0$: $M\ge2^{-n(a+\theta)}Q$ for all large $n$, with accepting $Q$\\
\ru{EX5}, \ru{EX6}&$M'\ge2^{nc-o(n)}M$ has the exponent $a-c$;\quad exponent $a+\theta$ for every $\theta>0$ gives exponent $a$\\
\ru{EX7}&exponents of operators on disjoint blocks add up\\
\ru{EX8}&$v\approx\Psi$ gives $\bra vM\ket v\ge2^{-n(a+\theta)}$ for all large $n$\\
\ru{EX9}&$Q$ accepting on $UV$: $\Tr_UQ$ has the exponent $-\Spc UV$ on $V$\\
\ru{EX10}&$M$ with exponent $a$ on $UV$, $E$ a projection on $UV$ with $E\Psi\approx\Psi$: $\Tr_U[EME]$ has the exponent $a-\Spc UV$ on $V$\\\midrule
\ru{PR1}, \ru{PR2}&$W^\dagger W\le\Pi_X$;\quad $\Tr_{B_1B_2}WW^\dagger\le\one_X$;\quad $\Tr_{XB_2}WW^\dagger\le2^{n(\Sp X-\Sp B)}\,\one_{B_1}$\\
\ru{PR3}&$M$ with exponent $a$ on $XB_1L$: $W^\dagger MW$ has the exponent $a+\Ipc BLX$ on $XL$\\
\ru{CU1}, \ru{CU2}&$W^{\rm cut}$ is a contraction;\quad $\Tr_{B_1}[W^{\rm cut}W^{{\rm cut}\dagger}]\le2^{-nh}\,\one$ with $h=\Sp B-\Ip XO$\\
\ru{CU3}, \ru{CU4}&as the last bound of \ru{PR2} and as \ru{PR3}, for $W^{\rm cut}$; in \ru{CU4} the operator $M$ acts on $B_1L$ only\\
\ru{MI1}, \ru{MI2}&$\til W=\alpha E_{XB}$;\quad $\Tr_B[\til Z^\dagger M\til Z]=Z^\dagger MZ$\\\midrule
\ru{CR1}&$\norm{w'_{J'}}\le c(T)\,\norm{w_J}$ for $w'=Tw$, if the block $J$ contains $V$ and not $U$\\
\ru{CR2}&$T(\one_U\otimes\rho)T^\dagger\le\one_{U'}\otimes\sigma$ with $\Tr_{V'}\sigma\le c(T^\dagger)\,\Tr_V\rho$\\
\ru{KC1}, \ru{KC2}&a check with price $x$ and gain $g$: $T^\dagger T$ has the exponent $x$ on $UV$;\quad $\Tr_V[T^\dagger T]\lel2^{n(\Sp V-g)}\,\one_U$\\
\ru{KC3}, \ru{KC4}&$c(T)\lel2^{n\delta}$;\quad $c(T^\dagger)\lel2^{n\delta'}$;\quad the cost is $\chi=\delta+\delta'$\\\midrule
\ru{ES1}, \ru{ES2}&$\Sx J\le2\log\norm{\Mat(w)}_1+\log\frac1p$;\quad $-\Sx J\le\log\norm{w_J}+\log\frac1p$\\
\ru{ES3}&$w_{UZ}\le\one_U\otimes H$ gives $-\Sxc UZ\le\log\Tr H+\log\frac1p$\\
\ru{ES4}, \ru{ES5}&$\Sx J\le\log\Tr G+\kappa$;\quad $-\Sx K\le\log\Tr[\xi_{KJ}(\xi_K\otimes G^{-1})]-\kappa$, if $\xi$ sits on the range of $G$ on $J$\\\midrule
\ru{ST1}&$v_0\approx\Psi$, $\norm{v_0}\le1$, $\Pi_Rv_0=v_0=\Pi_{\Rbar}v_0$\\
\ru{ST2}&$(v_0)_{XY}\lel2^{-n\Sp{XY}}\,\one$;\quad $(v_0)_{ABCD}\lel2^{-n\Sp{ABCD}}\,\one_R\otimes\Pi_{\Rbar}$\\
\ru{ST3}, \ru{ST4}&the four checks may be applied in any order;\quad $\Pi_Rv_2=v_2=\Pi_{\Rbar}v_2$\\
\ru{RM1}, \ru{RM2}&($\rho_X$, $\rho_Y$: operators of Section~\ref{ss:registers}, not marginals of $\psi$) register $k$ of type $\tau$ in row $X$: $\Tr_{\ne k}\rho_X\le2^{n(\Sp B-\Sp\tau)}\,\one_k$;\quad $\Tr_{\ne k}[V_XV_X^\dagger]\le2^{n(\Sp X-\Sp\tau)}\,\one_k$;\quad and the mirror images\\
\ru{RR1}, \ru{RR2}&$(v_1)_{ABCDB_1A_1}\le2^{-n(h_X+h_Y)}(v_0)_{ABCD}\otimes\one$;\quad for $v_2$ the same with $\rho_X\otimes\rho_Y$ in place of $\one$\\
\ru{RR3}&one partner from each row, types $\tau,\tau'$: $(v_2)_K\lel2^{n(\Ip XY-\Sp\tau-\Sp{\tau'})}\,\one$;\quad $\Tr_{\ne K}[\rho_X\otimes\rho_Y]\le2^{n(\Sp A+\Sp B-\Sp\tau-\Sp{\tau'})}\,\one$\\\midrule
\ru{RC1}, \ru{RC2}&check applied $m$ times: $T^{(m)\dagger}T^{(m)}$ has the exponent $0$;\quad $c(T^{(m)\dagger})\lel2^{n\delta'_m}$\\
\ru{RC3}&$\norm{\Tr_{V'}\Theta}\,\norm{\sum F^\dagger F}\,\norm{\sum HH^\dagger}\lel2^{n(m\chi+\Spc VU-\delta'_m)}$\\
\ru{PQ1}--\ru{PQ3}&$Q$, the projection that belongs to a check: accepting;\quad $\Tr_VQ\lel2^{n(\Sp V-g+\theta)}\,\one_U$;\quad $Q\le2^{n\theta}\,T^\dagger T$\\
\ru{EX11}, \ru{VE9}&$Q$ accepting on $UV$: $\Tr_U[\omega_UQ]$ has the exponent $\Ip UV$ on $V$;\quad $\bra wM\ket w=\Tr_J[w_JM]$, if $M$ acts on $J$ and on systems that do not belong to $w$\\
\bottomrule
\end{longtable*}
}

\section{Four kept partners: the first member of the family}\label{s:four}

All tools are ready. In this section we make one experiment in which all four partners are kept. For its final state we use strong subadditivity twice. The result is the inequality \eqref{EM} with $M=1$. The plan of the experiment and the way to estimate the entropies are those of Berta, Fanizza and Fraser \cite{BFF}, Sections 4.6, 6.1 and 6.2. What is different is listed in Section~\ref{ss:different}.

\subsection{Statement, and the choice of the partners}\label{ss:fourstatement}

\paragraph{The numbers.} We repeat the definitions. All entropies are those of $\psi$.
\begin{align*}
r&=\Ip BC,\qquad s=\Ip AD,\\
u&=\Ipc B{AC}X+\Ipc A{BD}Y,\\
t&=\Ipc D{AC}B+\Ipc C{BD}A,\\
P&=\Ipc ABC+\Ipc ABD+\Ipc X{DY}B+\Ipc Y{CX}A,\\
a&=\Ipc A{BY}D+\Ipc D{CX}A,\qquad b=\Ipc B{AX}C+\Ipc C{DY}B .
\end{align*}

\begin{mainbox}
\begin{theorem}[first member]\label{t:first}
For every pure state $\psi$ on $ABCDXY$
\begin{equation}
r+s\ \le\ \Ip{AD}{BC}+\Ip XY+P+u+2t+a+b .\tag{E$_1$}\label{E1}
\end{equation}
\end{theorem}
\end{mainbox}

\paragraph{The two rows.} The registers come from two sources. From $X$ we make $B_1$, and from $B_1$ we make $D_1$. This is row $X$. From $Y$ we make $A_1$, and from $A_1$ we make $C_1$. This is row $Y$. $B_1$ plays the role of $B$, $D_1$ the role of $D$, and so on. We say: the register $B_1$ has the \emph{type} $B$.

Each of the four sites is checked with one register. The two sites of row $X$ are $A$ and $C$, and those of row $Y$ are $B$ and $D$. For \eqref{E1} we choose
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}\toprule
row&site $e$&its partner&type $\tau_e$&gain $\Ip e{\tau_e}$&cost $\chi_e$&group\\\midrule
$X$&$A$&$D_1$&$D$&$s$&$a$&$R$\\
$X$&$C$&$B_1$&$B$&$r$&$b$&$\Rbar$\\
$Y$&$B$&$C_1$&$C$&$r$&$b$&$\Rbar$\\
$Y$&$D$&$A_1$&$A$&$s$&$a$&$R$\\\bottomrule
\end{tabular}
\end{center}
All four checks are pair checks, with the companions of Section~\ref{ss:twopair}. All four partners are kept. The last column divides the sites into two groups, $R=AD$ and $\Rbar=BC$. \emph{Each group contains one site of each row.} This will be needed (question~\ref{q:rows}).

\paragraph{One proof for all choices.} There are other choices of this kind, and we shall need them: for the second family, and in Section~\ref{s:fixed456}. In the proofs we use only the following.
\begin{itemize}[itemsep=1pt]
\item The partners of $A$ and $C$ are $B_1$ and $D_1$ in one of the two orders, and the partners of $B$ and $D$ are $A_1$ and $C_1$ in one of the two orders. $\tau_e$ is the type of the partner of the site $e$.
\item $R$ consists of one site of row $X$ and one site of row $Y$. $\Rbar$ consists of the other two sites. $K_R$ and $K_{\Rbar}$ are the blocks of their partners.
\item The check $T_e$ of each site $e$ has a price $x_e$, a gain $g_e$ and costs $\delta_e,\delta'_e$ (Definition~\ref{d:check}), and $\chi_e=\delta_e+\delta'_e$. If it is a pair check, its companions may be \emph{any} division of the other four systems into two parts (Lemma~\ref{l:pair}), and it may be a different one for each site. For \eqref{E1} we take those of Section~\ref{ss:twopair}.
\end{itemize}
Read $e$ as ``one of the sites $A,B,C,D$'', and look up the line of the table. For \eqref{E1} all prices $x_e$ are $0$, and the gains are those in the table. In the general form the result of this section is the next theorem.

\begin{theorem}[four kept partners]\label{t:four}
For every pure state $\psi$ on $ABCDXY$ and every choice as above
\begin{equation}\label{e:four}
\sum_{e}g_e\ \le\ \Ip R{\Rbar}+\Ip XY+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]+\tfrac12\sum_e\chi_e+2\Bigl(u+t+\sum_ex_e\Bigr) .
\end{equation}
The sums run over the four sites.
\end{theorem}
\emph{Where the terms come from.} The gains come from the four checks. $\Ip R{\Rbar}$ is what the two groups of sites know about each other, $\Ip XY$ is what the two sources know about each other, and the square bracket is what the two sources know about other systems. Half of the costs is paid. And $u+t+\sum x_e$, the price of the whole experiment, is paid twice.

\paragraph{The mirror.} Consider the exchange of letters
\[
A\leftrightarrow B,\qquad C\leftrightarrow D,\qquad X\leftrightarrow Y .
\]
We call it the \emph{mirror}. It exchanges row $X$ and row $Y$: the source $X$ with the source $Y$, the registers $B_1,D_1$ with $A_1,C_1$, and the sites $A,C$ with $B,D$. It exchanges $r$ and $s$, and also $a$ and $b$. It exchanges the two terms of $u$, the two terms of $t$, the first two terms of $P$, and the last two terms of $P$. It leaves $z$, $\Ip{AD}{BC}$, $\Ip XY$, $\Ip AB$ and $\Ip CD$ as they are. So $u,t,P$ do not change. The state $\psi$ is an arbitrary pure state on six systems, and with exchanged names it is again such a state. So whenever we have proved a statement about row $X$ for all states, the mirrored statement about row $Y$ is proved as well. Below, the word ``mirror'' refers to this argument.

\subsection{The plan: one state, two uses of strong subadditivity}\label{ss:fourplan}

Let $\xi$ be the state after all four checks have succeeded. We write $A',B',C',D'$ for the sites after their checks and $D_1',C_1',B_1',A_1'$ for the partners after the checks. So $R'=A'D'$ and $K'_R=D_1'A_1'$. Strong subadditivity (\ru{EN3}) for $\xi$ says
\begin{equation}\label{e:ssafour}
0\ \le\ \Ixc{R'}{\Rbar'}{K'_R}=\Sx{R'K'_R}-\Sx{K'_R}-\Sxc{R'}{\Rbar'K'_R} .
\end{equation}
(Both sides are $\Sx{R'K'_R}+\Sx{\Rbar'K'_R}-\Sx{K'_R}-\Sx{R'\Rbar'K'_R}$.) The partners of $\Rbar$ do not occur; they are traced out. The same is true if $R$ and $\Rbar$ are exchanged:
\begin{equation}\label{e:ssafourbar}
0\ \le\ \Ixc{\Rbar'}{R'}{K'_{\Rbar}}=\Sx{\Rbar'K'_{\Rbar}}-\Sx{K'_{\Rbar}}-\Sxc{\Rbar'}{R'K'_{\Rbar}} .
\end{equation}
We estimate the three entropies in \eqref{e:ssafour}. For \eqref{e:ssafourbar} the estimates are the same, with $R$ and $\Rbar$ exchanged. Then we add.

\emph{Why both?} For the first entropy we use \ru{ES4}, because it does not contain the success probability. But then we have to pay the number $\kappa$ of \ru{ES4} for the group $R$. The two uses help each other: the second entropy gets better if the outputs of the \emph{other} group sit where their operator is small. So in \eqref{e:ssafour} we pay $\kappa_R$ and get $\kappa_{\Rbar}$ back, and in \eqref{e:ssafourbar} it is the other way round. In the sum both numbers cancel. For this it is important that both inequalities are about the \emph{same} state $\xi$.

\subsection{The experiment}\label{ss:experiment}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {.55/{v_0},3.2/{v_1},6.2/{v_2},12.0/{w}}{
 \draw[densely dotted,black!55] (\x,.75)--(\x,-9.1);
 \node at (\x,.98) {$\lab$};}
\foreach \yy/\src/\regA/\regB/\regC/\regD/\siteA/\siteB/\mapA/\mapB/\chA/\chB in
 {0/X/{B_1}/{B_2}/{D_1}/{D_2}/C/A/{\Wc XB}/{\Wp BD}/{T_C}/{T_A},
  -4.9/Y/{A_1}/{A_2}/{C_1}/{C_2}/D/B/{\Wc YA}/{\Wp AC}/{T_D}/{T_B}}{
\begin{scope}[shift={(0,\yy)}]
\draw[flow] (-.1,0) node[left] {$\src$}--(1.1,0);
\draw[make] (1.1,.35) rectangle (2.9,-1.55);
\node at (2,-.6) {$\mapA$};
\draw[envw] (2.9,0)--(12.5,0) node[right] {$\src$};
\draw[envw] (2.9,-.55)--(12.5,-.55) node[right] {$\regB$};
\draw[flow] (2.9,-1.2)--(4.4,-1.2) node[pos=.62,above] {$\regA$};
\draw[make] (4.4,-.9) rectangle (5.9,-4.05);
\node at (5.15,-2.5) {$\mapB$};
\draw[envw] (5.9,-3.8)--(12.5,-3.8) node[right] {$\regD$};
\draw[flow] (5.9,-1.2)--(7.7,-1.2) node[pos=.45,above] {$\regA$};
\draw[flow] (7.0,-1.8) node[left] {$\siteA$}--(7.7,-1.8);
\draw[gate] (7.7,-.95) rectangle (8.9,-2.05);
\node at (8.3,-1.5) {$\chA$};
\draw[flow] (8.9,-1.2)--(12.5,-1.2) node[right] {$\regA'$, kept};
\draw[flow] (8.9,-1.8)--(12.5,-1.8) node[right] {site $\siteA'$};
\draw[flow] (5.9,-2.6)--(10.2,-2.6) node[pos=.19,above] {$\regC$};
\draw[flow] (9.8,-3.2) node[left] {$\siteB$}--(10.2,-3.2);
\draw[gate] (10.2,-2.35) rectangle (11.4,-3.45);
\node at (10.8,-2.9) {$\chB$};
\draw[flow] (11.4,-2.6)--(12.5,-2.6) node[right] {$\regC'$, kept};
\draw[flow] (11.4,-3.2)--(12.5,-3.2) node[right] {site $\siteB'$};
\end{scope}}
\end{tikzpicture}
\caption{The experiment for \eqref{E1}. Time runs from left to right. Green boxes are preparations, blue boxes are checks. Brown lines are systems that are not used any more (the environment). The systems $A,B,C,D$ wait until the checks. Above: row $X$. Below: row $Y$, the mirror image. All boxes are linear operators, and we keep only the runs in which all of them succeed.}
\label{f:circuit}
\end{figure}

Figure~\ref{f:circuit} shows the experiment. Its four vectors are
\begin{align}
v_0&=\bigl(\Pi_R\otimes\Pi_{\Rbar}\bigr)\,\Pi_{XY}\,\Psi&&\text{(restrict to typical vectors)},\label{e:v0}\\*
v_1&=\bigl(\Wc XB\otimes\Wc YA\bigr)\,v_0&&\text{(first preparations with soft cut)},\label{e:v1}\\*
v_2&=\bigl(\Wp BD\otimes\Wp AC\bigr)\,v_1&&\text{(second preparations)},\label{e:v2}\\*
w&=\bigl(T_R\otimes T_{\Rbar}\bigr)\,v_2&&\text{(four checks)}.\label{e:w}
\end{align}
For \eqref{E1}, $\Pi_R=\Pi_{AD}$ and $\Pi_{\Rbar}=\Pi_{BC}$. The preparation $\Wp BD$ acts on the register $B_1$ and has the outputs $B_1,D_1,D_2$, and $\Wp AC$ acts on $A_1$ and has the outputs $A_1,C_1,C_2$. $T_R$ is the product of the two checks $T_e$ of the sites $e\in R$, for \eqref{E1} $T_R=T_A\otimes T_D$, and $T_{\Rbar}$ is the product of the other two. The levels of the two soft cuts are given by the numbers $h$ of Definition~\ref{d:cut},
\[
h_X=\Sp B-\Ip X{DY},\qquad h_Y=\Sp A-\Ip Y{CX} .
\]
So
\begin{equation}\label{e:hsum}
h_X+h_Y=\Sp A+\Sp B-\bigl[\Ip X{DY}+\Ip Y{CX}\bigr] .
\end{equation}
(We start with $v_0$ and not with $\Psi$. This changes $\Psi$ only a little, and it gives the facts \ru{ST1} and \ru{ST2} below.)

\Needspace{11\baselineskip}
\paragraph{Names of the final systems.}
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
name&for \eqref{E1}&what it is\\\midrule
$R$, $R'$&$AD$, $A'D'$&one group of sites, before and after the checks\\
$K_R$, $K'_R$&$D_1A_1$, $D_1'A_1'$&the partners of $R$, before and after the checks\\
$\Rbar$, $\Rbar'$&$BC$, $B'C'$&the other group of sites\\
$K_{\Rbar}$, $K'_{\Rbar}$&$C_1B_1$, $C_1'B_1'$&the partners of $\Rbar$\\
environment&$X,B_2,D_2,\ Y,A_2,C_2$&is never used again\\\bottomrule
\end{tabular}
\end{center}
A prime at a system always means: after the check. If a check has several outputs, those on the side of the site belong to $R'$ or $\Rbar'$, and those on the side of the partner belong to $K'_R$ or $K'_{\Rbar}$. No output is thrown away.

\paragraph{Four facts about the experiment.} They are used again and again below.
\begin{lemma}[compare \cite{BFF}, (53)]\label{l:facts}
\leavevmode
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{ST1}\textbf{\textsf{ST1}}] $\norm{v_0}\le1$, $\norm{v_0-\Psi}\to0$, and $\Pi_Rv_0=v_0=\Pi_{\Rbar}v_0$.
\item[\rulelabel{ST2}\textbf{\textsf{ST2}}] $(v_0)_{XY}\lel2^{-n\Sp{XY}}\,\one$ and $(v_0)_{ABCD}\lel2^{-n\Sp{ABCD}}\,\one_R\otimes\Pi_{\Rbar}$. The same holds with $R$ and $\Rbar$ exchanged.
\item[\rulelabel{ST3}\textbf{\textsf{ST3}}] The four checks act on disjoint pairs of systems. So they may be applied in any order, and the vector $w$ is the same.
\item[\rulelabel{ST4}\textbf{\textsf{ST4}}] The preparations act on $X$, $Y$ and new registers only. They do not touch $A,B,C,D$. So $\Pi_Rv_2=v_2=\Pi_{\Rbar}v_2$.
\end{itemize}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{ST1} holds: $\norm{v_0}\le1$, $\norm{v_0-\Psi}\to0$, and $\Pi_Rv_0=v_0=\Pi_{\Rbar}v_0$.
\why{$R$, $\Rbar$ and $XY$ are disjoint blocks, so the three projections commute. With $\Pi_R^2=\Pi_R$ this gives $\Pi_Rv_0=v_0$, and the same for $\Rbar$. Projections are contractions (\ru{LA3}) and $\norm\Psi=1$, so $\norm{v_0}\le1$. Each of the three projections almost fixes $\Psi$ (\ru{TP4}), so their product does too (\ru{TP5}).}
\item The first half of \ru{ST2} holds: $(v_0)_{XY}\lel2^{-n\Sp{XY}}\,\one$.
\why{$(\Pi_{XY}\Psi)_{XY}=\Pi_{XY}\omega_{XY}\Pi_{XY}\lel2^{-n\Sp{XY}}\one$ by \ru{VE3} and \ru{TP3}. The contraction $\Pi_R\otimes\Pi_{\Rbar}$ acts outside $XY$, so it can only decrease this marginal (\ru{VE2}).}
\item The second half of \ru{ST2} holds: $(v_0)_{ABCD}\lel2^{-n\Sp{ABCD}}\,\one_R\otimes\Pi_{\Rbar}$.
\why{$ABCD$ and $XY$ are the two sides of a cut, so both marginals of $v_0$ have the same largest eigenvalue (\ru{VE5}), and $\Sp{XY}=\Sp{ABCD}$ (\ru{EN1}). So (2) gives $(v_0)_{ABCD}\lel2^{-n\Sp{ABCD}}\,\one$ (\ru{LA2}~(c)). By (1) and \ru{VE3} this marginal does not change in the sandwich with $\Pi_{\Rbar}$. So the identity on $\Rbar$ may be replaced by $\Pi_{\Rbar}$ (\ru{LA7}).}
\item \ru{ST3} holds: the four checks may be applied in any order.
\why{The sites are four different systems. The partners $B_1,D_1,A_1,C_1$ are four different registers, one for each site.}
\item \ru{ST4} holds: $\Pi_Rv_2=v_2=\Pi_{\Rbar}v_2$.
\whyend{See \eqref{e:v1} and \eqref{e:v2}. Disjoint blocks commute, so $\Pi_R$ can be moved through the preparations to $v_0$. There it changes nothing, by (1).}
\end{steps}
\end{proof}

\paragraph{The final state.} Put
\[
p=\norm w^2,\qquad \ell=\frac1n\log\frac1p,\qquad \xi=\frac1p\proj w .
\]
We shall see that $p>0$ for all large $n$. $p$ is called the success probability, and $\ell$ the success exponent; both depend on $n$. If a pair check is not a contraction, $p$ may be larger than one, and then $\ell<0$ (question~\ref{q:norm}). This does no harm: below we use only $p>0$ and the upper bound for $\ell$ in Proposition~\ref{p:success}.

\begin{numbers}
Both examples are flat. So every $\Pi_J$ fixes $\Psi$, and $v_0=\Psi$. \ru{ST2}: in example 1, $(v_0)_{XY}=\frac12(\proj{00}+\proj{11})$ for one copy; in example 2, $X$ is trivial and $(v_0)_Y=\frac12\one$. In both cases the largest eigenvalue is $\frac12=2^{-\Sp{XY}}$. And in both cases $(v_0)_{ABCD}=\frac12(\proj{0000}+\proj{1111})$.

Example 1: all checks succeed, $p=1$ and $\ell=0$. Example 2: $B_1$ and its copy $D_1$ are a guess, because $X$ knows nothing. If $C$ is checked first, this check succeeds with probability $\frac12$, and the check of $A$ with $D_1$ is then free. If $A$ is checked first, it is the other way round. The final vector is the same. So $p=\frac12$ and $\ell=1$ per copy. In both examples $\xi$ is a GHZ state: after success all systems hold the same bit.
\end{numbers}

\subsection{The success probability}\label{ss:success}

\begin{proposition}[success probability; compare \cite{BFF}, (54), (55)]\label{p:success}
Let each site $e$ be checked with its partner by an operator $C_e$ with $C_e^\dagger C_e\in\Lc{e\,\tau_e}{x_e}$, and let $w=(C_A\otimes C_B\otimes C_C\otimes C_D)\,v_2$. Then for every $\theta>0$ we have, for all large $n$,
\[
\ell\ \le\ u+t+\sum_ex_e+\theta .
\]
In particular $p>0$ for all large $n$.
\end{proposition}
\emph{In words:} the success exponent per copy is at most the sum of the prices of the four preparations and of the four checks. The two soft cuts cost nothing.

We state this for any operators $C_e$, because we shall use it again in the next sections, with other checks. We compute backwards (Section~\ref{ss:effects}).
\begin{proof}
Put $M_e=C_e^\dagger C_e$.
\begin{steps}
\item \emph{Row $X$, both checks.} $M_A\otimes M_C\in\Lc{ABCD}{x_A+x_C}$, where $B_1$ and $D_1$ are read as $B$ and $D$.
\why{$M_A$ acts on $A$ and on its partner of type $\tau_A$, and $M_C$ acts on $C$ and on its partner of type $\tau_C$. One of these two types is $B$ and the other one is $D$. So the blocks $A\tau_A$ and $C\tau_C$ are disjoint, and together they are $ABCD$. Exponents on disjoint blocks add up (\ru{EX7}).}
\item \emph{Before the second preparation.} In the experiment $M_A\otimes M_C$ acts on $A$, $C$ and on the registers $B_1,D_1$. Let $M'_X=\Wp BD^\dagger\,(M_A\otimes M_C)\,\Wp BD$, an operator on $B_1AC$. Then $M'_X\in\Lc{BAC}{x_A+x_C+\Ipc D{AC}B}$.
\why{\ru{PR3}: looking back through a preparation adds its price to the exponent. Here $X,B,L$ are replaced by $B,D,AC$, so the price is $\Ipc D{AC}B$. The input of this preparation is the register $B_1$, read as $B$. The new register $D_1$ is read as $D$.}
\item \emph{Before the first preparation.} Let $M_X=\Wcd XB\,M'_X\,\Wc XB$, an operator on $XAC$. Then $M_X\in\Lc{XAC}{x_A+x_C+\Ipc D{AC}B+\Ipc B{AC}X}$.
\why{\ru{CU4}: a preparation with soft cut adds its price, too, and nothing else. Here $X,B,L,O$ are $X,B,AC,DY$, so the price is $\Ipc B{AC}X$. The operator $M'_X$ does not act on the environment $XB_2$, as required.}
\item \emph{Row $Y$.} Let $M_Y=\Wcd YA\Wp AC^\dagger(M_B\otimes M_D)\Wp AC\Wc YA$, an operator on $YBD$. Then $M_Y\in\Lc{YBD}{x_B+x_D+\Ipc C{BD}A+\Ipc A{BD}Y}$.
\why{The mirror of (1) to (3).}
\item \emph{Both rows.} $M_X\otimes M_Y\in\Lc{ABCDXY}{\,u+t+\sum_ex_e\,}$.
\why{The blocks $XAC$ and $YBD$ are disjoint, so the exponents in (3) and (4) add up (\ru{EX7}). The four prices of the preparations are the four terms of $u+t$.}
\item $p=\bra{v_0}\,M_X\otimes M_Y\,\ket{v_0}$.
\why{Each operator in \eqref{e:v1}, \eqref{e:v2} and each $C_e$ belongs to one of the two rows, and operators of different rows act on disjoint systems. So $w=(G_X\otimes G_Y)v_0$, where $G_X$ is the product of the operators of row $X$ and $G_Y$ that of row $Y$. Hence $G_X^\dagger G_X=M_X$ and $G_Y^\dagger G_Y=M_Y$. Use \eqref{e:effect}.}
\item The claim holds.
\whyend{$\norm{v_0-\Psi}\to0$ by \ru{ST1}. So the exponent gives a lower bound on the probability (\ru{EX8}): $p\ge2^{-n(u+t+\sum x_e+\theta)}$ for all large $n$.}
\end{steps}
\end{proof}
For the pair checks all $x_e$ are $0$ (Lemma~\ref{l:pair}), and $\ell\le u+t+\theta$.

\begin{mistake}
In (1) the register $B_1$ is compared with the system $B$ of the original state, while in row $Y$ the same system $B$ is a site. Is $B$ used twice? No. The comparison in (1) is a calculation with an operator and with the original state on paper. Its result, (3), is an operator on $XAC$ alone. Only the operators $M_X$ and $M_Y$ meet in (6), and there every original system appears once.
\end{mistake}

\begin{numbers}
Example 1: $u=t=0$, so $\ell\le\theta$. The true value is $0$. Example 2: $u=\Ipc B{AC}X=1$ and $t=0$, so $\ell\le1+\theta$. The true value is $1$.
\end{numbers}

\subsection{The registers}\label{ss:registers}

We need to know how large the marginals of the registers are. Three situations occur: a register of type $\tau$ that was made from the true source; the same, if the first register was completely random; and the comparison of the two.

\paragraph{Notation.} Let $V_X=\Wp BD\,\Wc XB$ be both preparations of row $X$ together. It maps $X$ to the registers $X,B_2,B_1,D_1,D_2$. Let $V_Y=\Wp AC\,\Wc YA$ be the mirror. So $v_2=(V_X\otimes V_Y)v_0$. Put
\[
\rho_X=\Tr_{D_2}\bigl[\Wp BD\Wp BD^\dagger\bigr]\ \text{ on }B_1D_1,\qquad \rho_Y=\Tr_{C_2}\bigl[\Wp AC\Wp AC^\dagger\bigr]\ \text{ on }A_1C_1 .
\]
This is what the second preparations make of the operator $\one$ on $B_1$ and $A_1$, that is, of completely random registers $B_1$ and $A_1$. For a register or a block $k$ we write $\Tr_{\ne k}$ for the partial trace over all registers that occur, except $k$.

\begin{lemma}[one register; compare \cite{BFF}, (57)]\label{l:oneregister}
Let $k$ be one of the registers $B_1$, $D_1$, and $\tau$ its type. Then
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\rulelabel{RM1}\textbf{\textsf{RM1}}&$\Tr_{\ne k}\,\rho_X\le2^{n(\Sp B-\Sp\tau)}\,\one_k$,\\[3pt]
\rulelabel{RM2}\textbf{\textsf{RM2}}&$\Tr_{\ne k}\bigl[V_XV_X^\dagger\bigr]\le2^{n(\Sp X-\Sp\tau)}\,\one_k$.
\end{tabular}
\end{center}
Mirror: for $k=A_1$ or $C_1$ the same holds with $\rho_Y$, $\Sp A$, $V_Y$ and $\Sp Y$ in the places of $\rho_X$, $\Sp B$, $V_X$ and $\Sp X$.
\end{lemma}
\emph{In words.} \ru{RM2}: an input $X$ with eigenvalues $2^{-n\Sp X}$ gives a register with eigenvalues at most $2^{-n\Sp\tau}$, as it should be for a register of type $\tau$. The soft cut does not change it. \ru{RM1} says the same for the second preparation alone. For $k=B_1$ the factor in \ru{RM1} is $1$.
\begin{proof}
\begin{steps}
\item \ru{RM1} holds.
\why{These are the two bounds in \ru{PR2}, with $X,B$ replaced by $B,D$: $\Tr_{D_1D_2}[\Wp BD\Wp BD^\dagger]\le\one_{B_1}$ and $\Tr_{B_1D_2}[\Wp BD\Wp BD^\dagger]\le2^{n(\Sp B-\Sp D)}\one_{D_1}$.}
\item $\Tr_{XB_2}\bigl[V_XV_X^\dagger\bigr]\le2^{n(\Sp X-\Sp B)}\;\Wp BD\Wp BD^\dagger$.
\why{$\Wp BD$ acts on $B_1$ and not on $X,B_2$. So it can be pulled out (\ru{PT2}), and what is left is $\Tr_{XB_2}[\Wc XB\Wcd XB]\le2^{n(\Sp X-\Sp B)}\one_{B_1}$ by \ru{CU3}. The sandwich with $\Wp BD$ keeps $\le$ (\ru{LA1}).}
\item \ru{RM2} holds.
\whyend{Take the trace over $D_2$ and the other register in (2) and use (1). The exponents add up: $\Sp X-\Sp B+\Sp B-\Sp\tau=\Sp X-\Sp\tau$.}
\end{steps}
\end{proof}

\paragraph{Comparison with random registers.} Here we use what the two soft cuts were made for (\ru{CU2}). The registers $B_1$ and $A_1$ are made from $X$ and $Y$. They know something about $ABCD$, because $X$ and $Y$ do. How much can this be? We compare them with registers that know nothing: completely random ones, independent of all other systems.

\begin{lemma}[random registers; \ru{RR1} is \cite{Maley}, inequality (2.2), in the language of states; compare also \cite{BFF}, proof of (56)]\label{l:random}
\leavevmode
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{RR1}\textbf{\textsf{RR1}}] $(v_1)_{ABCD\,B_1A_1}\ \le\ 2^{-n(h_X+h_Y)}\;(v_0)_{ABCD}\otimes\one_{B_1A_1}$.
\item[\rulelabel{RR2}\textbf{\textsf{RR2}}] $(v_2)_{ABCD\,B_1D_1A_1C_1}\ \le\ 2^{-n(h_X+h_Y)}\;(v_0)_{ABCD}\otimes\rho_X\otimes\rho_Y$.
\item[\rulelabel{RR3}\textbf{\textsf{RR3}}] Let $K$ consist of one register of row $X$, of type $\tau$, and one register of row $Y$, of type $\tau'$. Then
\begin{align*}
\Tr_{\ne K}[\rho_X\otimes\rho_Y]&\le2^{n(\Sp A+\Sp B-\Sp\tau-\Sp{\tau'})}\,\one_K,\\
(v_2)_K&\lel2^{n(\Ip XY-\Sp\tau-\Sp{\tau'})}\,\one_K .
\end{align*}
\end{itemize}
\end{lemma}
\emph{In words.} On the right side of \ru{RR1}, $ABCD$ is in its old state, and $B_1$ and $A_1$ are completely random and know nothing. An event on $ABCD\,B_1A_1$ has for the true registers at most the probability that one computes with this right side. The second line of \ru{RR3}: if $X$ and $Y$ were independent, two registers from different rows would be independent and would have the entropy $\Sp\tau+\Sp{\tau'}$. The correlation between $X$ and $Y$ can lower this by at most $\Ip XY$.

\emph{How large is the factor in \ru{RR1}?} $\one_{B_1A_1}$ is not normalised. Think of random registers that take only the typical values; there are about $2^{n\Sp B}$ of them for $B_1$ and $2^{n\Sp A}$ for $A_1$. So their state is about $2^{-n(\Sp A+\Sp B)}\,\one$. By \eqref{e:hsum} the true registers are, in any test on $ABCD\,B_1A_1$, better than such random ones by at most the factor $2^{n[\Ip X{DY}+\Ip Y{CX}]}$. This is the influence of what the two sources know.
\begin{proof}
Let $\ket\Phi=\sum_k\ket k\ket k$ on $B_1B_2$, as in Section~\ref{s:preparing}.
\begin{steps}
\item \emph{The first preparation acts like a random register and an operation on the environment.} There is an operator $G_X$ on $XB_2$ such that $\Wc XB\ket x=G_X\bigl(\ket x_X\otimes\ket\Phi_{B_1B_2}\bigr)$ for every $x$.
\why{Put $G_X\bigl(\ket x_X\ket k_{B_2}\bigr)=\bra k_{B_1}\Wc XB\ket x$, a vector on $XB_2$. (As in Definition~\ref{d:tilde} this only rearranges the entries of a matrix: here the output $B_1$ becomes an input $B_2$.) Then $G_X\bigl(\ket x\otimes\ket\Phi\bigr)=\sum_k\ket k_{B_1}\otimes\bra k_{B_1}\Wc XB\ket x=\Wc XB\ket x$.}
\item $G_XG_X^\dagger=\Tr_{B_1}\bigl[\Wc XB\Wcd XB\bigr]$, and so $\norm{G_X}^2\le2^{-nh_X}$.
\why{By (1), $\Wc XB\Wcd XB=G_X\bigl(\one_X\otimes\proj\Phi\bigr)G_X^\dagger$. $G_X$ does not act on $B_1$, so it can be pulled out of the trace (\ru{PT2}), and $\Tr_{B_1}\proj\Phi=\one_{B_2}$, as in \eqref{e:Phi2}. This is the equality. \ru{CU2} bounds the right side by $2^{-nh_X}\one$. Use \ru{LA2}~(b), (c).}
\item $v_1=(G_X\otimes G_Y)\bigl(v_0\otimes\Phi_{B_1B_2}\otimes\Phi_{A_1A_2}\bigr)$, where $G_Y$ acts on $YA_2$ and $\norm{G_Y}^2\le2^{-nh_Y}$.
\why{(1), (2) and their mirror images, inserted in \eqref{e:v1}.}
\item \ru{RR1} holds.
\why{$G_X\otimes G_Y$ acts on $XB_2YA_2$, and for the marginal on $ABCDB_1A_1$ these systems are traced out. Divided by its norm it is a contraction. So leaving it out can only increase the marginal, apart from the factor $\norm{G_X}^2\norm{G_Y}^2\le2^{-n(h_X+h_Y)}$ (\ru{VE2}, \ru{LA2}~(d)). Without it the vector is $v_0\otimes\Phi\otimes\Phi$, and its marginal is $(v_0)_{ABCD}\otimes\one_{B_1}\otimes\one_{A_1}$ (\ru{PT6}, \eqref{e:Phi2}).}
\item \ru{RR2} holds.
\why{Apply $\Wp BD\otimes\Wp AC$ to both sides of \ru{RR1} (\ru{LA1}) and take the trace over $D_2$ and $C_2$ (\ru{PT1}). On the left side this gives the marginal of $v_2$ (\ru{VE3}). On the right side the operators act on $\one_{B_1A_1}$ only, and the result is $\rho_X\otimes\rho_Y$.}
\item The first line of \ru{RR3} holds.
\why{$\rho_X\otimes\rho_Y$ is a product of an operator of row $X$ and an operator of row $Y$, so the partial trace is the product of two partial traces (\ru{PT6}). \ru{RM1} bounds the first one by $2^{n(\Sp B-\Sp\tau)}\one$, and the mirror bounds the second one by $2^{n(\Sp A-\Sp{\tau'})}\one$. Multiply the two bounds (\ru{LA5}).}
\item The second line of \ru{RR3} holds.
\whyend{$v_2=(V_X\otimes V_Y)v_0$, so the marginal of $v_2$ on all registers is $(V_X\otimes V_Y)(v_0)_{XY}(V_X\otimes V_Y)^\dagger$ by \ru{VE3}. Insert $(v_0)_{XY}\lel2^{-n\Sp{XY}}\,\one$ (\ru{ST2}, \ru{LO2}), take the partial trace of the product (\ru{PT6}), and use \ru{RM2} and its mirror. The exponents add up to $-\Sp{XY}+\Sp X-\Sp\tau+\Sp Y-\Sp{\tau'}=\Ip XY-\Sp\tau-\Sp{\tau'}$.}
\end{steps}
\end{proof}

\begin{watch}
\emph{Why is the comparison made for $v_1$, immediately after the first preparations?} At this moment the environment consists of $X,B_2,Y,A_2$, and \ru{CU2} says something about all of it. After the second preparations $D_2$ and $C_2$ belong to the environment too, and \ru{CU2} says nothing about them. So we make the comparison first, and then we let the second preparations act on both sides.
\end{watch}

\begin{numbers}
One copy. Example 1: $\Wc XB\ket x=\ket x_X\ket x_{B_1}\ket x_{B_2}$, and $G_X=\proj{00}+\proj{11}$ on $XB_2$. So to copy the bit of $X$ is the same as to take the pair $\Phi_{B_1B_2}$ and to test whether the twin $B_2$ agrees with $X$. $h_X=h_Y=0$. \ru{RR1} says that $\frac12\sum_b\proj{bbbb}\otimes\proj{bb}$ is at most $\frac12\sum_b\proj{bbbb}\otimes\one$.

Example 2: $X$ is trivial, $\Wc XB=\frac1{\sqrt2}\ket\Phi$ and $G_X=\frac1{\sqrt2}\one$. Here $h_X=1$ and $h_Y=0$. \ru{RR1} says that $\frac12\sum_b\proj{bbbb}\otimes\frac12\one_{B_1}\otimes\proj b_{A_1}$ is at most $\frac12\cdot\frac12\sum_b\proj{bbbb}\otimes\one_{B_1}\otimes\one_{A_1}$. For $B_1$ nothing is lost, because $B_1$ really is a random bit.

\ru{RR3} for $K=K_R=D_1A_1$. Example 1: both registers hold the same bit, and the largest eigenvalue of $(v_2)_K$ is $\frac12=2^{1-1-1}$. Example 2: $D_1$ holds the guess and $A_1$ holds the true bit. They are independent before the checks, and the eigenvalues are $\frac14=2^{0-1-1}$.
\end{numbers}

\subsection{The first entropy: an upper bound without the success probability}\label{ss:first}

For each group of sites we define one operator. Put
\begin{equation}\label{e:GR}
G_R=T_R\,\Pi_R\,T_R^\dagger\ \text{ on }R'K'_R,\qquad G_{\Rbar}=T_{\Rbar}\,\Pi_{\Rbar}\,T_{\Rbar}^\dagger\ \text{ on }\Rbar'K'_{\Rbar} .
\end{equation}
\emph{In words:} start with all typical vectors of the group $R$ and with all vectors of the partners, and apply the checks. $G_R$ describes where the outputs can be, and how large they can be there. It depends only on the state $\psi$ and not on what happens in the experiment. In the flat case the checks do not change lengths, $T_R^\dagger T_R$ is a projection, and if it commutes with $\Pi_R$, then $G_R$ is a projection, too.

Let
\[
\kappa_R=-\frac1n\Tr\xi\log G_R,\qquad \kappa_{\Rbar}=-\frac1n\Tr\xi\log G_{\Rbar},
\]
as in Section~\ref{ss:sizeestimates}, divided by $n$.

\begin{proposition}[first entropy]\label{p:first}
\[
\frac1n\Sx{R'K'_R}\ \le\ \Sp R+\sum_{e\in R}\bigl(\Sp{\tau_e}-g_e\bigr)+\kappa_R+o(1) .
\]
\end{proposition}
\emph{In words:} the sites have the entropy $\Sp R$. Given the site $e$, its partner can have $2^{n(\Sp{\tau_e}-g_e)}$ values. The success exponent $\ell$ does not occur. Instead we pay $\kappa_R$.
\begin{proof}
\begin{steps}
\item $\xi$ sits on the range of $G_R$.
\why{$w=T_R\Pi_R\,(T_{\Rbar}v_2)$, because $\Pi_Rv_2=v_2$ (\ru{ST4}) and $T_{\Rbar}$ acts on other systems. So the marginal of $w$ on $R'K'_R$ is $T_R\Pi_R\,(\cdots)\,\Pi_RT_R^\dagger$ (\ru{VE3}), and its range is contained in the range of $T_R\Pi_R$. This is also the range of $G_R=(T_R\Pi_R)(T_R\Pi_R)^\dagger$.}
\item $\Sx{R'K'_R}\le\log\Tr G_R+n\,\kappa_R$.
\why{\ru{ES4} for the block $J=R'K'_R$.}
\item $\Tr G_R=\Tr\bigl[\Pi_R\,T_R^\dagger T_R\bigr]=\Tr_R\Bigl[\Pi_R\bigotimes_{e\in R}\Tr_{k_e}[T_e^\dagger T_e]\Bigr]$, where $k_e$ is the partner of $e$.
\why{The trace is cyclic. $\Pi_R$ does not act on the partners, so the trace over the partners can be taken first (\ru{PT2}, \ru{PT6}).}
\item $\Tr G_R\lel2^{n\sum_{e\in R}(\Sp{\tau_e}-g_e)}\ \rk\Pi_R\lel2^{n[\Sp R+\sum_{e\in R}(\Sp{\tau_e}-g_e)]}$.
\why{\ru{KC2} for both checks; multiply the two bounds (\ru{LO2}) and insert them in (3) (\ru{LA4}). What is left is $\Tr\Pi_R=\rk\Pi_R\lel2^{n\Sp R}$ (\ru{TP1}).}
\item The claim holds.
\whyend{Insert (4) in (2) and divide by $n$ (\ru{LO3}).}
\end{steps}
\end{proof}

\begin{numbers}
One copy, $R=AD$. $T_A^\dagger T_A$ is the projection ``the bits of $A$ and $D_1$ are equal''. Its trace over $D_1$ is $\one_A$, and the same holds for $T_D$. So $\Tr G_R=\Tr\Pi_{AD}=2$. Both examples are flat, and $G_R$ is the projection onto the two vectors in which all bits of $R'K'_R$ are equal. So $\kappa_R=0$, and the bound is $\Sx{R'K'_R}\le1$ in both examples. This is the true value. In example 2 the success probability is $\frac12$, but we do not pay for it here.
\end{numbers}

\subsection{The second entropy: a lower bound, with a part of the payment back}\label{ss:second}

\begin{proposition}[second entropy]\label{p:second}
\[
-\frac1n\Sx{K'_R}\ \le\ \Ip XY-\sum_{e\in R}\Sp{\tau_e}+\sum_{e\in R}\delta_e+\ell-\kappa_{\Rbar}+o(1) .
\]
\end{proposition}
\emph{In words:} the two partners of $R$ were made from $X$ and from $Y$. If $X$ and $Y$ were independent, they would have the entropy $\sum\Sp{\tau_e}$. The correlation between $X$ and $Y$ can lower this by at most $\Ip XY$, and the checks by $\delta_e$ each. The last term is new. It is there because we know something about the \emph{other} group: if the outputs of $\Rbar$ sit where $G_{\Rbar}$ is small, then this is a rare event, and before it the vector was longer.
\begin{proof}
\begin{steps}
\item $-\Sx{K'_R}\le\log\Tr\bigl[\xi\,(\xi_{K'_R}\otimes G_{\Rbar}^{-1})\bigr]-n\,\kappa_{\Rbar}$.
\why{\ru{ES5} with $K=K'_R$, $J=\Rbar'K'_{\Rbar}$ and $G=G_{\Rbar}$. By step (1) of the last proof, with $R$ and $\Rbar$ exchanged, $\xi$ sits on the range of $G_{\Rbar}$.}
\item Let $V=G_{\Rbar}^{-1/2}\,T_{\Rbar}\,\Pi_{\Rbar}$. This is a contraction, and $G_{\Rbar}^{-1/2}\,w=V\,T_R\,v_2$.
\why{$VV^\dagger=G_{\Rbar}^{-1/2}\,G_{\Rbar}\,G_{\Rbar}^{-1/2}$ is the projection onto the range of $G_{\Rbar}$, so $\norm V\le1$ (\ru{LA3}). And $w=T_{\Rbar}\Pi_{\Rbar}\,T_Rv_2$, as in step (1) of the last proof.}
\item $\Tr\bigl[\xi\,(\xi_{K'_R}\otimes G_{\Rbar}^{-1})\bigr]=\frac1p\,\Tr\bigl[\xi_{K'_R}\,(VT_Rv_2)_{K'_R}\bigr]$.
\why{The left side is $\frac1p\bra w\xi_{K'_R}\otimes G_{\Rbar}^{-1}\ket w$. Write $G_{\Rbar}^{-1}=G_{\Rbar}^{-1/2}G_{\Rbar}^{-1/2}$ and use (2): it is the expectation value of $\xi_{K'_R}$ in the vector $VT_Rv_2$. Use \ru{VE1}.}
\item This is at most $\frac1p\,\bignorm{(T_Rv_2)_{K'_R}}$.
\why{$\xi_{K'_R}$ has the trace one, so the trace in (3) is at most the largest eigenvalue of the marginal (\ru{LA4}). $V$ acts on $\Rbar K_{\Rbar}$ and not on $K'_R$, and it is a contraction. So it can be left out (\ru{VE2}).}
\item $\bignorm{(T_Rv_2)_{K'_R}}\lel2^{n[\Ip XY-\sum_{e\in R}\Sp{\tau_e}+\sum_{e\in R}\delta_e]}$.
\why{$(v_2)_{K_R}\lel2^{n(\Ip XY-\sum_{e\in R}\Sp{\tau_e})}\,\one$ by \ru{RR3}, because $K_R$ contains one register of each row. Apply the two checks of $R$, one after the other. Each acts on a site outside $K_R$ and on its partner in $K_R$. \ru{CR1} gives a factor $c(T_e)\lel2^{n\delta_e}$ for each (\ru{KC3}).}
\item The claim holds.
\whyend{Insert (4) and (5) in (1), divide by $n$ (\ru{LO3}), and use $\frac1n\log\frac1p=\ell$.}
\end{steps}
\end{proof}

\begin{numbers}
One copy, $K_R=D_1A_1$ and $\delta_e=0$, $\kappa_{\Rbar}=0$. Example 1: the bound is $1-1-1+0+0-0=-1$. Example 2: $0-1-1+0+1-0=-1$. In both examples $\Sx{K'_R}=1$. Both bounds are the true values.
\end{numbers}

\subsection{The third entropy: a lower bound}\label{ss:third}

This estimate will be used three times: here, for the repeated checks, and for the experiments with dropped partners. So we state it in a form that covers all of them. In this section $C_e=T_e$ for all four sites, and the operator $\Lambda$ in the proposition is the identity.

\begin{proposition}[third entropy; compare \cite{BFF}, (43)]\label{p:third}
For $e\in R$ let $C_e$ be an operator on the site $e$ and its partner, with a decomposition for the cut between them, such that $c(C_e^\dagger)\lel2^{n\delta'_e}$. For $e\in\Rbar$ let $C_e$ be an operator on the site $e$ and its partner $k_e$ with $\Tr_{k_e}[C_e^\dagger C_e]\lel2^{n(\Sp{\tau_e}-g_e)}\,\one_e$. Let $\Lambda$ be a contraction on the outputs $R'$ of the sites $R$. Let $w=\Lambda\,(C_A\otimes C_B\otimes C_C\otimes C_D)\,v_2\ne0$, $p=\norm w^2$ and $\xi=\frac1p\proj w$. Then
\begin{multline*}
-\frac1n\Sxc{R'}{\Rbar'K'_R}\ \le\ \Sp{\Rbar}-\Sp{ABCD}+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]\\
-\sum_{e\in\Rbar}g_e+\sum_{e\in R}\delta'_e+\frac1n\log\frac1p+o(1) .
\end{multline*}
\end{proposition}
\emph{In words:} this is a lower bound for the uncertainty about $R'$ that is left for somebody who holds $\Rbar'$ and $K'_R$. It comes from the environment. By \ru{RR2} and \ru{ST2} the systems outside the environment have small eigenvalues, so much is unknown about them. The checks fix a part of this, and what remains unknown is counted here.
\begin{proof}
By \ru{ST3} we may apply the checks of $R$ first and those of $\Rbar$ last. $\Lambda$ acts on $R'$ and commutes with everything that comes after it.
\proofpart{Part A. The checks of $R$.}
\begin{steps}
\item $(v_2)_{ABCD\,B_1D_1A_1C_1}\lel2^{-n(\Sp{ABCD}+h_X+h_Y)}\;\one_R\otimes\Pi_{\Rbar}\otimes\rho$ with $\rho=\rho_X\otimes\rho_Y$.
\why{\ru{RR2}, and $(v_0)_{ABCD}\lel2^{-n\Sp{ABCD}}\,\one_R\otimes\Pi_{\Rbar}$ (\ru{ST2}, \ru{LO2}). On $R$ we keep the identity, because \ru{ES3} asks for it.}
\item Let $e$ be one of the two sites of $R$. There is $\sigma_1\ge0$ on $k'_e$ and the other three registers with
\[
C_e(\one_e\otimes\rho)C_e^\dagger\le\one_{e'}\otimes\sigma_1,\qquad \Tr_{k'_e}\sigma_1\le c(C_e^\dagger)\,\Tr_{k_e}\rho .
\]
Here $e'$ and $k'_e$ are the outputs on the side of the site and on the side of the partner.
\why{\ru{CR2} with $U=e$, $V=k_e$; the other three registers are the further systems there.}
\item Apply the check of the other site of $R$ in the same way, to $\sigma_1$. The result is an operator $\sigma\ge0$ on $K'_RK_{\Rbar}$ with
\[
\Tr_{K'_R}\sigma\ \le\ \prod_{e\in R}c(C_e^\dagger)\ \Tr_{K_R}\rho\ \lel\ 2^{n[\sum_{e\in R}\delta'_e+\Sp A+\Sp B-\sum_{e\in\Rbar}\Sp{\tau_e}]}\;\one_{K_{\Rbar}} .
\]
\why{\ru{CR2} once more. Take the trace over the other partner in the second inequality of (2), and combine the two inequalities (\ru{PT1}). This is the first bound. The second one is the assumption on $c(C_e^\dagger)$ and the first line of \ru{RR3} for the block $K=K_{\Rbar}$, which contains one register of each row.}
\item After the checks of $R$ and after $\Lambda$ the marginal on $R'\,\Rbar\,K'_RK_{\Rbar}$ is $\lel2^{-n(\Sp{ABCD}+h_X+h_Y)}\;\one_{R'}\otimes\Pi_{\Rbar}\otimes\sigma$.
\why{Apply the two checks to both sides of (1) (\ru{LO2}; \ru{VE3} for the left side). In each step the other tensor factors, $\Pi_{\Rbar}$ and the identity on the other site, stay as they are (\ru{LA5}). Then apply $\Lambda$: $\Lambda\one\Lambda^\dagger\le\one$ (\ru{LA3}).}
\end{steps}

\proofpart{Part B. The checks of $\Rbar$, and the trace over their partners.} Let $C_{\Rbar}=\bigotimes_{e\in\Rbar}C_e$.
\begin{steps}[resume]
\item For all large $n$, $w_{R'\Rbar'K'_R}\le\one_{R'}\otimes H$ with $H=2^{-n(\Sp{ABCD}+h_X+h_Y)+f(n)}\;\Tr_{K'_{\Rbar}}\bigl[C_{\Rbar}\,(\Pi_{\Rbar}\otimes\sigma)\,C_{\Rbar}^\dagger\bigr]$ for some $f(n)=o(n)$. $H$ is a positive operator on $\Rbar'K'_R$.
\why{Apply $C_{\Rbar}$ to both sides of (4) and take the trace over the partners of $\Rbar$ after their checks (\ru{LO2}; \ru{VE3} for the left side).}
\item $\Tr\bigl[C_{\Rbar}(\Pi_{\Rbar}\otimes\sigma)C_{\Rbar}^\dagger\bigr]=\Tr\bigl[C_{\Rbar}^\dagger C_{\Rbar}\,(\Pi_{\Rbar}\otimes\Tr_{K'_R}\sigma)\bigr]$.
\why{The trace is cyclic. The traces over $K'_R$, $K_{\Rbar}$ and $\Rbar$ may be taken in any order (\ru{PT1}). We take $K'_R$ first; $C_{\Rbar}$ does not act on it (\ru{PT2}). This order is important: (3) is a bound for $\Tr_{K'_R}\sigma$. For $\sigma$ itself we have no bound that is good enough.}
\item $\Tr\bigl[C_{\Rbar}^\dagger C_{\Rbar}\,(\Pi_{\Rbar}\otimes\one_{K_{\Rbar}})\bigr]=\Tr_{\Rbar}\Bigl[\Pi_{\Rbar}\bigotimes_{e\in\Rbar}\Tr_{k_e}[C_e^\dagger C_e]\Bigr]\lel2^{n[\Sp{\Rbar}+\sum_{e\in\Rbar}(\Sp{\tau_e}-g_e)]}$.
\why{Take the trace over the partners first. $\Pi_{\Rbar}$ does not act on them (\ru{PT2}), and $C_{\Rbar}$ is a product of two operators on different pairs (\ru{PT6}). Insert the assumption on the partial traces (\ru{LA4}). What is left is $\Tr\Pi_{\Rbar}=\rk\Pi_{\Rbar}\lel2^{n\Sp{\Rbar}}$ (\ru{TP1}).}
\item $\frac1n\log\Tr H\le\Sp{\Rbar}-\Sp{ABCD}+[\Ip X{DY}+\Ip Y{CX}]-\sum_{e\in\Rbar}g_e+\sum_{e\in R}\delta'_e+o(1)$.
\why{Insert the bound (3) in (6) (the trace with $C_{\Rbar}^\dagger C_{\Rbar}\ge0$ keeps $\le$, \ru{LA4}), and then use (7). The exponents are $-\Sp{ABCD}-h_X-h_Y$ from (5), $\sum_R\delta'_e+\Sp A+\Sp B-\sum_{\Rbar}\Sp{\tau_e}$ from (3), and $\Sp{\Rbar}+\sum_{\Rbar}\Sp{\tau_e}-\sum_{\Rbar}g_e$ from (7). The terms with $\Sp{\tau_e}$ cancel. By \eqref{e:hsum}, $-h_X-h_Y+\Sp A+\Sp B$ is the square bracket.}
\item The claim holds.
\whyend{\ru{ES3} with $U=R'$, $Z=\Rbar'K'_R$ gives $-\Sxc{R'}{\Rbar'K'_R}\le\log\Tr H+\log\frac1p$. Divide by $n$ and insert (8).}
\end{steps}
\end{proof}

\begin{numbers}
One copy, for \eqref{E1}: $\Rbar=BC$, $g_B=g_C=r=1$ and $\delta'_e=0$. Example 1: $\Ip X{DY}=\Ip Y{CX}=1$, and the bound is $1-1+[1+1]-2+0+0=0$. Example 2: $\Ip X{DY}=0$ and $\Ip Y{CX}=1$, and the bound is $1-1+[0+1]-2+0+1=0$. Both are the true values: in a GHZ state somebody who holds one of the systems knows the bit.
\end{numbers}

\subsection{The sum: the two numbers \texorpdfstring{$\kappa$}{kappa} cancel}\label{ss:sum}

Now insert the three bounds in \eqref{e:ssafour}, divided by $n$. The next table is the bookkeeping. Add up each line first, and then the last column.

\begin{table}[H]
\centering\small
\begin{tabular}{@{}l@{\ }c@{\ \ }c@{\ \ }c@{\ \ }l@{}}\toprule
&first&second&third&sum of the line\\
&$+\frac1n\Sx{R'K'_R}$&$-\frac1n\Sx{K'_R}$&$-\frac1n\Sxc{R'}{\Rbar'K'_R}$&\\\midrule
sites&$\Sp R$&&$\Sp{\Rbar}-\Sp{ABCD}$&$\Ip R{\Rbar}$\\
sources&&$\Ip XY$&$\Ip X{DY}+\Ip Y{CX}$&$\Ip XY+\Ip X{DY}+\Ip Y{CX}$\\
partners of $R$&$\sum_R(\Sp{\tau_e}-g_e)$&$-\sum_R\Sp{\tau_e}$&&$-\sum_Rg_e$\\
checks of $\Rbar$&&&$-\sum_{\Rbar}g_e$&$-\sum_{\Rbar}g_e$\\
checks of $R$&&$\sum_R\delta_e$&$\sum_R\delta'_e$&$\sum_R\chi_e$\\
success&&$\ell$&$\ell$&$2\ell$\\
where $\xi$ sits&$\kappa_R$&$-\kappa_{\Rbar}$&&$\kappa_R-\kappa_{\Rbar}$\\\bottomrule
\end{tabular}
\caption*{\textbf{Bookkeeping} for \eqref{e:ssafour}. For \eqref{e:ssafourbar} exchange $R$ and $\Rbar$.}
\end{table}
So for all large $n$
\begin{equation}\label{e:oneuse}
\sum_eg_e\ \le\ \Ip R{\Rbar}+\Ip XY+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]+\sum_{e\in R}\chi_e+2\ell+\kappa_R-\kappa_{\Rbar}+o(1) .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{t:four}]
\begin{steps}
\item \eqref{e:oneuse} holds with $R$ and $\Rbar$ exchanged.
\why{This is \eqref{e:ssafourbar} with Propositions~\ref{p:first}, \ref{p:second} and \ref{p:third}. All three are true for both groups, because both consist of one site of each row, and all four checks are checks in the sense of Definition~\ref{d:check}.}
\item For all large $n$
\[
\sum_eg_e\ \le\ \Ip R{\Rbar}+\Ip XY+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]+\tfrac12\sum_e\chi_e+2\ell+o(1) .
\]
\why{This is half of \eqref{e:oneuse} plus half of (1). \emph{The numbers $\kappa_R$ and $\kappa_{\Rbar}$ cancel}, because $\xi$ is the same state in both. All other terms are the same in both inequalities, except that $\sum_R\chi_e$ becomes $\sum_{\Rbar}\chi_e$.}
\item \eqref{e:four} holds.
\whyend{Insert $\ell\le u+t+\sum_ex_e+\theta$ from Proposition~\ref{p:success}. Let $n\to\infty$ with fixed $\theta$, and then $\theta\to0$. Everything else is a number that depends on one copy of $\psi$.}
\end{steps}
\end{proof}

To get \eqref{E1} we need one more identity. It replaces what the sources know by $r,s,P$ and $u$.
\begin{lemma}[what the sources know; compare \cite{BFF}, Section 6.3]\label{l:envrow}
\begin{equation}\label{e:env}
\Ip X{DY}+\Ip Y{CX}=r+s+P-u .
\end{equation}
\end{lemma}
\emph{In words:} if $B_1$ is mostly a guess, then $X$ knows little of what $B$ shares with $AC$. By step (3) below $X$ then also knows less about $DY$, by the same number of bits (for given $r$ and $P$). So each bit of the price $u$ makes the left side smaller by one bit.
\begin{proof}
\begin{steps}
\item $\Ip X{DY}+\Ipc B{AC}X=\Ip B{AC}+\Ipc X{DY}B$.
\why{Write $S$ for $S_\psi$. The left side is $S(X)+S(DY)-S(DXY)+S(BX)+S(ACX)-S(X)-S(ABCX)$. By purity $S(DXY)=S(ABC)$ and $S(ABCX)=S(DY)$. So it is $S(BX)+S(ACX)-S(ABC)$. The right side is $S(B)+S(AC)-S(ABC)+S(BX)+S(BDY)-S(B)-S(BDXY)$. By purity $S(BDY)=S(ACX)$ and $S(BDXY)=S(AC)$. So it is $S(BX)+S(ACX)-S(ABC)$ as well.}
\item $\Ip B{AC}=r+\Ipc ABC$.
\why{Chain rule \ru{EN2}: $\Ip B{AC}=\Ip BC+\Ipc BAC$, and $\Ipc BAC=\Ipc ABC$ because the definition is symmetric.}
\item $\Ip X{DY}=r+\Ipc ABC+\Ipc X{DY}B-\Ipc B{AC}X$.
\why{Insert (2) in (1) and bring $\Ipc B{AC}X$ to the right side.}
\item $\Ip Y{CX}=s+\Ipc ABD+\Ipc Y{CX}A-\Ipc A{BD}Y$.
\why{The mirror of (3).}
\item $\Ip X{DY}+\Ip Y{CX}=r+s+P-u$.
\whyend{Add (3) and (4). The four terms with a plus sign, apart from $r$ and $s$, are $P$, and the two terms with a minus sign are $u$.}
\end{steps}
\end{proof}
In example 1 the left side is $1+1=2$ and the right side is $1+1+0-0=2$. In example 2 they are $0+1=1$ and $1+1+0-1=1$.

\begin{proof}[Proof of Theorem~\ref{t:first}]
\begin{steps}
\item $2(r+s)\le\Ip{AD}{BC}+\Ip XY+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]+(a+b)+2(u+t)$.
\why{Theorem~\ref{t:four} for the choice in the table of Section~\ref{ss:fourstatement}. The gains are $s,s,r,r$. The costs are $a,a,b,b$, and half of their sum is $a+b$. All prices of the checks are $0$ (Lemma~\ref{l:pair}).}
\item $2(r+s)\le\Ip{AD}{BC}+\Ip XY+(r+s+P-u)+(a+b)+2(u+t)$.
\why{Lemma~\ref{l:envrow}.}
\item \eqref{E1} holds.
\whyend{Subtract $r+s$ from both sides of (2). For $u$: $2-1=1$.}
\end{steps}
\end{proof}

\paragraph{Why $u$ and $2t$?} The success exponent is paid twice, in the second and in the third entropy. It contains $u+t$. This makes $2u+2t$. One $u$ comes back, because the environment is random if the source knows little: this is \eqref{e:env}. The second preparations leave random twins as well, $D_2$ and $C_2$, but our comparison with random registers (\ru{RR1}) is made before they exist. So no $t$ comes back. To use these twins we would need a soft cut after $\Wp BD$. It would act on the input $B_1$ of this preparation. But $B_1$ is still needed for its own check, and then the proof of \ru{CU4} does not work (question~\ref{q:nocut}). We do not claim that the factor $2$ of $t$ is necessary. The factor $1$ of $u$ is necessary (Section~\ref{ss:optimal}).

\begin{watch}
\emph{The order of the limits.} First $n\to\infty$, then $\theta\to0$. The number $\theta$ is fixed while $n$ grows, and ``for all large $n$'' in Proposition~\ref{p:success} depends on $\theta$. This does no harm: for each fixed $\theta$ we get an inequality between fixed numbers with the error $2\theta$, and then we let $\theta\to0$.
\end{watch}

\begin{numbers}
All numbers are per copy. In both examples all costs and $\kappa_R,\kappa_{\Rbar}$ are $0$, and $\xi$ is a GHZ state on all systems. In the column ``bound'' the terms stand in the order of the three propositions.
\begin{center}\small
\begin{tabular}{@{}lllrr@{}}\toprule
&&bound&value of the bound&true value\\\midrule
example 1&$\Sx{R'K'_R}\le$&$1+(1-1)+(1-1)+0$&$1$&$1$\\
&$-\Sx{K'_R}\le$&$1-1-1+0+0-0$&$-1$&$-1$\\
&$-\Sxc{R'}{\Rbar'K'_R}\le$&$1-1+[1+1]-2+0+0$&$0$&$0$\\\midrule
example 2&$\Sx{R'K'_R}\le$&$1+(1-1)+(1-1)+0$&$1$&$1$\\
&$-\Sx{K'_R}\le$&$0-1-1+0+1-0$&$-1$&$-1$\\
&$-\Sxc{R'}{\Rbar'K'_R}\le$&$1-1+[0+1]-2+0+1$&$0$&$0$\\\bottomrule
\end{tabular}
\end{center}
The sum of the three bounds is $0$ in both examples, so nothing is lost. \eqref{E1} reads $2\le1+1+0+0+0+0+0=2$ in example 1 and $2\le1+0+0+1+0+0+0=2$ in example 2. Both are equalities.
\end{numbers}

\begin{numbers}
\emph{An example in which $\kappa$ is not zero.} In both running examples $\kappa_R=\kappa_{\Rbar}=0$. Now let $A$ and $D$ share one Bell pair, and let all other systems be empty. One copy, with the choice for \eqref{E1}.

\emph{The experiment.} $u=\Ipc A{BD}Y=2$ and $t=\Ipc D{AC}B=2$. Nobody else knows anything about $A$ and $D$, so $D_1$ and $A_1$ are two random qubits. The check of $A$ with $D_1$ asks whether they are in the Bell state; it succeeds with probability $\frac14$. After it $D$ is in a Bell pair with the twin $D_2$ and still knows nothing about $A_1$. So the check of $D$ with $A_1$ succeeds with probability $\frac14$ again, and $p=\frac1{16}$, $\ell=4=u+t$. The outputs of all checks are trivial, so all entropies that occur are $0$.

\emph{The numbers $\kappa$.} $G_R$ is a number: the square of the overlap between ``$AD$ is in the Bell state'' and ``$AD_1$ and $DA_1$ are in Bell states''. It is $\frac14$. So $\kappa_R=\log4=2$. All systems of $\Rbar=BC$ are trivial, so $\kappa_{\Rbar}=0$. For $A$ and for $D$ we have $\delta_e=1$, $\delta'_e=-1$ and $\chi_e=a=0$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
&$R=AD$ kept&$\Rbar=BC$ kept\\\midrule
first entropy&$0+(1-2)+(1-2)+\kappa_R=0$&$0+\kappa_{\Rbar}=0$\\
second entropy&$0-1-1+1+1+\ell-\kappa_{\Rbar}=4$&$0+\ell-\kappa_R=2$\\
third entropy&$0+0-0-1-1+\ell=2$&$0+0-2-2+0+\ell=0$\\\midrule
sum&$6$&$2$\\\bottomrule
\end{tabular}
\end{center}
The first bound for $R$ is exact. Without $\kappa_R$ it would be $-2$, and this is false. In the other use the same $\kappa_R$ comes back. The mean of the two sums is $4$. This is the right side minus the left side of \eqref{e:four}: $\ 0+0+0+0+2\cdot4-(2+2)=4$.
\end{numbers}

\subsection{The other choice of the partners: a second family}\label{ss:secondchoice}

Give $A$ the partner $B_1$, $C$ the partner $D_1$, $B$ the partner $A_1$ and $D$ the partner $C_1$. Then the gains are $\Ip AB$ for $A$ and $B$, and $\Ip CD$ for $C$ and $D$. Take $R=CD$ and $\Rbar=AB$, and again the companions of Section~\ref{ss:twopair}. The costs are $c,c,a',a'$.

\begin{theorem}[first member of the second family]\label{t:firstN}
For every pure state $\psi$ on $ABCDXY$
\begin{equation}
2\,\Ip AB+2\,\Ip CD\ \le\ z+r+s+\Ip XY+P+u+2t+c+a' .\tag{N$_1$}\label{N1}
\end{equation}
\end{theorem}
\begin{proof}
\begin{steps}
\item $2\,\Ip AB+2\,\Ip CD\le\Ip{CD}{AB}+\Ip XY+(r+s+P-u)+(c+a')+2(u+t)$.
\why{Theorem~\ref{t:four} for this choice, and Lemma~\ref{l:envrow}.}
\item \eqref{N1} holds.
\whyend{$\Ip{CD}{AB}=z$. For $u$: $2-1=1$.}
\end{steps}
\end{proof}
In example 1 it reads $4\le1+2+1=4$. In example 2 it reads $4\le1+2+0+0+1=4$.

\subsection{Other choices: bounds for the excess}\label{ss:excesschoice}

Theorem~\ref{t:four} allows more choices. Here one more identity is useful. The four systems $A,B,C,D$ can be divided into two pairs in several ways, and
\begin{equation}\label{e:cross}
\Ip{AD}{BC}=z+\Ip AB+\Ip CD-(r+s) .
\end{equation}
(Both sides are $\Sp{AD}+\Sp{BC}-\Sp{ABCD}$: on the right $\Sp{AB}$, $\Sp{CD}$ and all entropies of single systems cancel.)

\emph{The same partners, other groups.} Take the partners of \eqref{E1}, but the groups $R=AB$ and $\Rbar=CD$. Each group still has one site in each row. Then $\Ip R{\Rbar}$ is $z$.

\emph{Mixed partners.} In row $X$ take the partners as for \eqref{E1}, $A$ with $D_1$ and $C$ with $B_1$. In row $Y$ take them as for \eqref{N1}, $B$ with $A_1$ and $D$ with $C_1$. Take $R=AD$ and $\Rbar=BC$.

\begin{corollary}[the excess]\label{c:excess1}
For every pure state $\psi$ on $ABCDXY$
\begin{align}
r+s-z&\le\Ip XY+P+u+2t+a+b,\label{e:excess0}\\
r+s-z&\le\Ip XY+P+u+2t+\tfrac12(a+b+c+a') .\label{e:excess1}
\end{align}
\end{corollary}
\begin{proof}
\begin{steps}
\item \eqref{e:excess0} holds.
\why{Theorem~\ref{t:four} with the partners of \eqref{E1} and $R=AB$, and Lemma~\ref{l:envrow}: $2(r+s)\le z+\Ip XY+(r+s+P-u)+(a+b)+2(u+t)$. The gains and the costs of the four checks are as before, and only $\Ip R{\Rbar}$ has changed. Subtract $r+s+z$.}
\item For the mixed partners $\ s+r+\Ip AB+\Ip CD\le\Ip{AD}{BC}+\Ip XY+(r+s+P-u)+\frac12(a+b+c+a')+2(u+t)$.
\why{Theorem~\ref{t:four} with $R=AD$, and Lemma~\ref{l:envrow}. The gains of $A,C,B,D$ are $\Ip AD=s$, $\Ip CB=r$, $\Ip BA$ and $\Ip DC$, and the costs are $a,b,a',c$.}
\item \eqref{e:excess1} holds.
\whyend{Insert \eqref{e:cross} in (2). The terms $\Ip AB+\Ip CD$ cancel, and $r+s$ remains once on the left side.}
\end{steps}
\end{proof}
So \eqref{E1} and \eqref{e:excess0} have the same right side apart from $\Ip{AD}{BC}$: the number $r+s-\min\{z,\Ip{AD}{BC}\}$ is at most $\Ip XY+P+u+2t+a+b$.

\emph{The two bounds are not independent.} Both follow from \eqref{E1} and \eqref{N1}. Put $\sigma=r+s$, $k=\Ip AB+\Ip CD$ and $\Omega=\Ip XY+P+u+2t$. By \eqref{e:costs}
\[
a+b-c-a'=2\,\bigl[\Sp{AD}+\Sp{BC}-\Sp{AB}-\Sp{CD}\bigr]=2\,(k-\sigma) .
\]
By \eqref{e:cross} the right side minus the left side is $z+k-2\sigma+\Omega+a+b$ for \eqref{E1}, $z+\sigma-2k+\Omega+c+a'$ for \eqref{N1}, and $z-\sigma+\Omega+a+b$ for \eqref{e:excess0}. Insert $c+a'=a+b-2k+2\sigma$. Then the third number is $\frac45$ of the first one plus $\frac15$ of the second one. For \eqref{e:excess1} the factors are $\frac35$ and $\frac25$. So the corollary contains convenient forms and no new inequalities.

\begin{remember}
One experiment, four pair checks, one state $\xi$, strong subadditivity twice. The entropy of $R'K'_R$ is bounded by the trace of an operator, without the success probability, and we pay $\kappa_R$. In the second use the same $\kappa_R$ comes back. So the success exponent is paid only twice, and only one half of the costs of the checks.
\end{remember}

\section{Repeated checks: every member of the family}\label{s:repeat}

\subsection{Statement}\label{ss:repeatstatement}

The partners and the groups $R,\Rbar$ are chosen as in Section~\ref{ss:fourstatement}. All four checks are pair checks, and the companions of each of them may be any division of the other four systems. So the gain of the site $e$ is $\Ip e{\tau_e}$, and $\chi_e$ is the cost \eqref{e:chi} for its pair and its companions. The next theorem is the main result of Sections~\ref{s:four} and \ref{s:repeat}.

\begin{mainbox}
\begin{theorem}[general theorem]\label{t:general}
For every pure state $\psi$ on $ABCDXY$, every choice as above and every integer $M\ge1$
\begin{equation}\label{e:general}
\sum_e\Ip e{\tau_e}\ \le\ \Ip R{\Rbar}+r+s+\Ip XY+P+u+2t+\bigl(M-\tfrac12\bigr)\sum_{e\in R}\chi_e+\tfrac12\,3^{1-M}\sum_{e\in\Rbar}\chi_e .
\end{equation}
\end{theorem}
\end{mainbox}
For $M=1$ this is Theorem~\ref{t:four} for pair checks, with Lemma~\ref{l:envrow}: the costs of both groups have the factor $\frac12$. If $M$ grows, the costs of $\Rbar$ become unimportant very fast, and the costs of $R$ become more important, but only slowly. Three of the cases that we have seen for $M=1$ become families. (In the fourth one, \eqref{e:excess0}, both groups have the same costs $a+b$. So $M=1$ gives the best bound, and a larger $M$ gives nothing new.) A version without the costs of $\Rbar$ stands at the end of Section~\ref{ss:elimination}.

\begin{corollary}[three families]\label{c:families}
For every pure state $\psi$ on $ABCDXY$ and every integer $M\ge1$
\begin{align}
r+s\ &\le\ \Ip{AD}{BC}+\Ip XY+P+u+2t+(2M-1)\,a+3^{1-M}\,b,\tag{E$_M$}\\
2\,\Ip AB+2\,\Ip CD\ &\le\ z+r+s+\Ip XY+P+u+2t+(2M-1)\,c+3^{1-M}\,a',\tag{N$_M$}\\
r+s-z\ &\le\ \Ip XY+P+u+2t+\bigl(M-\tfrac12\bigr)(a+c)+\tfrac12\,3^{1-M}(b+a').\label{e:excessM}
\end{align}
\end{corollary}
\begin{proof}
\begin{steps}
\item \eqref{EM} holds.
\why{Theorem~\ref{t:general} for the choice of Section~\ref{ss:fourstatement}. The left side is $2(r+s)$. The two costs in $R=AD$ are $a,a$, and those in $\Rbar=BC$ are $b,b$. Subtract $r+s$.}
\item \eqref{NM} holds.
\why{The same for the choice of Section~\ref{ss:secondchoice}. The costs in $R=CD$ are $c,c$, and those in $\Rbar=AB$ are $a',a'$; and $\Ip{CD}{AB}=z$.}
\item \eqref{e:excessM} holds.
\whyend{The same for the mixed partners of Section~\ref{ss:excesschoice}, with $R=AD$. The costs of $A$ and $D$ are $a$ and $c$, and those of $B$ and $C$ are $a'$ and $b$. Insert \eqref{e:cross}, as in the proof of Corollary~\ref{c:excess1}.}
\end{steps}
\end{proof}

\subsection{The idea: many checks, and only the last one has to be paid}\label{ss:repeatidea}

\paragraph{What could be better?} In \eqref{E1} the costs $a$ and $b$ have the same factor. Suppose that $b$ is large and $a$ is small. Then we would like to avoid paying $b$. The simplest way is to drop the partners of $\Rbar=BC$. A dropped partner has no cost. But then the trick of Section~\ref{s:four} does not work. It needs both groups, because $\kappa_R$ has to come back in the second use. With $R$ alone we have to use the older estimate \ru{ES1} for the first entropy. What does it cost? With one check the answer is simple. One gets $r+s\le\Ip{AD}{BC}+\Ip XY+P+2u+3t+2a$ (end of Section~\ref{ss:elimination}). So $b$ is gone, but $u$ and $t$ are paid once more. The rest of this section shows how to make $b$ small and to keep the factors $1$ and $2$ of $u$ and $t$.

\paragraph{Only the last step is paid.} Let $S$ be the last operation on $R$ and its partners. So $w=S\,w_{\rm before}$. The estimate \ru{ES1} contains the trace norm of the matrix of $w$. This is at most $\norm S_2$ times the length of $w_{\rm before}$. So the first entropy has to pay only
\[
\log\frac{\norm{w_{\rm before}}^2}{\norm w^2} .
\]
This is large only if the last operation alone succeeds rarely.

\paragraph{Repeat the check.} $T$ maps the site and its partner to two new systems. $T^\dagger$ maps them back. Apply $T$, then $T^\dagger$, then $T$, and so on, $m$ operators in total. Call the vector after $m$ operators $w_m$, and let $2^{-n\ell_m}$ be its squared length. The vector $\Psi$ is accepted by all of them, so $\ell_m\le u+t$ \emph{for every $m$}. The numbers $\ell_1,\ell_2,\ell_3,\dots$ cannot all be much larger than their predecessors, because they are bounded. So for some $m$ the last step costs little.

\emph{In the flat case} $T^\dagger T$ is a projection. Then the second check changes nothing: who has passed once, passes always, and $\ell_1=\ell_2=\ell_3=\dots$. In general $T^\dagger T$ has eigenvalues of very different size. A vector may pass the check by luck, although it lies in an eigenspace with a small eigenvalue $x$. It passes $m$ checks with the probability $x^m$ only.

\begin{numbers}
\emph{A toy example.} Let the vector before the checks consist of two parts. One part lies where $T^\dagger T=1$, and its squared length is only $2^{-3n}$. The other part has about the length $1$ and lies where $T^\dagger T=2^{-n}$. Then $\norm{w_m}^2$ is about $2^{-3n}+2^{-mn}$, and
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}\toprule
$m$&$0$&$1$&$2$&$3$&$4$&$5$\\\midrule
$\ell_m$&$0$&$1$&$2$&$3$&$3$&$3$\\
last step, $\ell_m-\ell_{m-1}$&&$1$&$1$&$1$&$0$&$0$\\\bottomrule
\end{tabular}
\end{center}
After three checks the two parts are equally long. After that the first part is the larger one, and nothing is lost any more: the fourth check is free.
\end{numbers}

\paragraph{What it costs.} Each operator acts across the cut between the sites and their partners. So for $m$ operators the cost is $m\,\chi_e$. And the success exponent is paid in the second and in the third entropy as before. Altogether this will give, for each $m$, an inequality of the form
\begin{equation}\label{e:shortm}
\Delta\ \le\ 3\,\ell_m-\ell_{m-1}+m\sum_{e\in R}\chi_e ,
\end{equation}
where $\Delta$ stands for all terms that do not depend on $m$. And Theorem~\ref{t:four} will give $\Delta\le2\,\ell_1+\frac12\sum_e\chi_e$.

\paragraph{Eliminate the unknown numbers.} We do not know $\ell_1,\ell_2,\dots$. But $\ell_1$ stands with a plus sign in one inequality and with a minus sign in the next one. Take one third of $\Delta\le2\,\ell_1+\frac12\sum_e\chi_e$ and two thirds of \eqref{e:shortm} for $m=2$. Then $\ell_1$ cancels, and what is left is
\[
\Delta\ \le\ 2\,\ell_2+\tfrac32\sum_{e\in R}\chi_e+\tfrac16\sum_{e\in\Rbar}\chi_e .
\]
This is the case $M=2$. The next step with $m=3$ removes $\ell_2$, and so on. In every step the costs of $\Rbar$ are divided by three, because they enter only through the first inequality. In the end only $\ell_M\le u+t$ is left. This is the whole proof. Now we do it step by step.

\subsection{A check that is applied \texorpdfstring{$m$}{m} times}\label{ss:mtimes}

\begin{definition}[repeated check]\label{d:repeated}
Let $T$ be a pair check (Lemma~\ref{l:pair}), an operator from $UV$ to $U'V'$, and $m\ge1$ an integer. The \emph{check applied $m$ times} is the product of $m$ operators
\[
T^{(m)}=\ \cdots\,T\,T^\dagger\,T ,
\]
alternately $T$ and $T^\dagger$, where the one on the right is $T$. It acts first. So $T^{(1)}=T$, $T^{(2)}=T^\dagger T$ and $T^{(3)}=TT^\dagger T$. We put $T^{(0)}=\one$. Let $S_m$ be the last operator, so $T^{(m)}=S_m\,T^{(m-1)}$, and
\[
\Theta_m=S_mS_m^\dagger=\begin{cases}TT^\dagger&\text{for odd }m,\\T^\dagger T&\text{for even }m.\end{cases}
\]
\end{definition}
For odd $m$ the outputs of $T^{(m)}$ are the systems $U',V'$ of $T$. For even $m$ they are $U$ and $V$ themselves; then we write $U'=U$ and $V'=V$. So $\Theta_m$ is always an operator on the outputs $U'V'$. $T^{(m)}$ contains $\lceil\frac m2\rceil$ times $T$ and $\lfloor\frac m2\rfloor$ times $T^\dagger$. (These symbols mean: $\frac m2$ rounded up, and $\frac m2$ rounded down.)

\emph{The decomposition.} $T=\sum_iF_i\otimes H_i$ is the decomposition of step (3) in the proof of Lemma~\ref{l:pair}. We multiply out. With lists $\mathbf i=(i_1,\dots,i_m)$ of indices,
\begin{equation}\label{e:decompm}
T^{(m)}=\sum_{\mathbf i}F_{\mathbf i}\otimes H_{\mathbf i},\qquad F_{\mathbf i}=\cdots F_{i_3}F_{i_2}^\dagger F_{i_1},\qquad H_{\mathbf i}=\cdots H_{i_3}H_{i_2}^\dagger H_{i_1} .
\end{equation}
This is the decomposition that we choose for $T^{(m)}$.

\begin{lemma}[the repeated check]\label{l:repeated}
Let $T$ be the pair check of Lemma~\ref{l:pair} for the site $U$ with a partner of type $V$, and $\delta,\delta',\chi$ its numbers. Let $m\ge1$ be fixed, and $\delta'_m=\lceil\frac m2\rceil\,\delta'+\lfloor\frac m2\rfloor\,\delta$.
\begin{itemize}[leftmargin=3.2em]
\item[\rulelabel{RC1}\textbf{\textsf{RC1}}] \emph{Success.} $T^{(m)\dagger}T^{(m)}=(T^\dagger T)^m\in\Lc{UV}0$.
\item[\rulelabel{RC2}\textbf{\textsf{RC2}}] \emph{Across the cut.} $c(T^{(m)\dagger})\lel2^{n\delta'_m}$.
\item[\rulelabel{RC3}\textbf{\textsf{RC3}}] \emph{For the first two entropies.}
\[
\bignorm{\Tr_{V'}\Theta_m}\cdot\Bignorm{\sum_{\mathbf i}F_{\mathbf i}^\dagger F_{\mathbf i}}\cdot\Bignorm{\sum_{\mathbf i}H_{\mathbf i}H_{\mathbf i}^\dagger}\ \lel\ 2^{n(m\chi+\Spc VU-\delta'_m)} .
\]
\end{itemize}
\end{lemma}
\emph{In words.} \ru{RC1}: to apply the check more often does not make its success exponent larger. \ru{RC2} and \ru{RC3} give the two numbers that will be needed for the entropies. Each of them depends on whether $m$ is odd or even. In the sum of the exponents $\delta'_m$ cancels, and $m\chi+\Spc VU$ is left. So each application costs $\chi$.
\begin{proof}
\proofpart{Part A. Success.}
\begin{steps}
\item $T^{(m)\dagger}T^{(m)}=(T^\dagger T)^m$.
\why{Multiply out. For $m=2$: $(T^\dagger T)^\dagger(T^\dagger T)=(T^\dagger T)^2$. For $m=3$: $(TT^\dagger T)^\dagger(TT^\dagger T)=T^\dagger T\,T^\dagger T\,T^\dagger T$. In general $T^{(m)\dagger}T^{(m)}$ is a product of $2m$ operators, alternately $T^\dagger$ and $T$.}
\item \ru{RC1} holds: $(T^\dagger T)^m\in\Lc{UV}0$.
\why{Let $\theta>0$. An eigenvalue $x$ of $T^\dagger T$ satisfies $x^m<2^{-n\theta}$ exactly if $x<2^{-n\theta/m}$. So $\one\{(T^\dagger T)^m<2^{-n\theta}\}=\one\{T^\dagger T<2^{-n\theta/m}\}$. The expectation value of the second projection in $\Psi$ tends to $0$, because $T^\dagger T\in\Lc{UV}0$ (Lemma~\ref{l:pair}); use Definition~\ref{d:class} with $\frac\theta m$ in the place of $\theta$. Here $m$ is fixed while $n$ grows.}
\end{steps}

\proofpart{Part B. Four norms.} For the decomposition of $T$ itself let
\begin{center}\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}l@{\quad}l@{\qquad\qquad}l@{\quad}l@{}}\toprule
norm&its exponent&norm&its exponent\\\midrule
$c_1=\bignorm{\sum_iF_i^\dagger F_i}$&$\Sp{U\Uh}-\Sp U$&$c_3=\bignorm{\sum_iH_i^\dagger H_i}$&$\Sp{UV}-\Sp V$\\
$c_2=\bignorm{\sum_iF_iF_i^\dagger}$&$\Sp{U\Uh}-\Sp{\Uh}$&$c_4=\bignorm{\sum_iH_iH_i^\dagger}$&$\Sp{UV}-\Sp{\Vh}$\\\bottomrule
\end{tabular}
\end{center}
These are steps (7) and (11) in the proof of Lemma~\ref{l:pair}. ``The exponent of $c_1$ is $x$'' means here $c_1\lel2^{nx}$.
\begin{steps}[resume]
\item $c_2c_4=c(T)$ has the exponent $\delta$, and $c_1c_3=c(T^\dagger)$ has the exponent $\delta'$. The product of all four norms has the exponent $\delta+\delta'=\chi$.
\why{Definition~\ref{d:crossing}, and steps (12), (13) and (14) in the proof of Lemma~\ref{l:pair}.}
\item For the products in \eqref{e:decompm}
\begin{align*}
\Bignorm{\sum_{\mathbf i}F_{\mathbf i}^\dagger F_{\mathbf i}}&\le c_1^{\lceil m/2\rceil}c_2^{\lfloor m/2\rfloor},&
\Bignorm{\sum_{\mathbf i}H_{\mathbf i}^\dagger H_{\mathbf i}}&\le c_3^{\lceil m/2\rceil}c_4^{\lfloor m/2\rfloor},\\
\Bignorm{\sum_{\mathbf i}F_{\mathbf i}F_{\mathbf i}^\dagger}&\le c_2^{\lceil m/2\rceil}c_1^{\lfloor m/2\rfloor},&
\Bignorm{\sum_{\mathbf i}H_{\mathbf i}H_{\mathbf i}^\dagger}&\le c_4^{\lceil m/2\rceil}c_3^{\lfloor m/2\rfloor}.
\end{align*}
\why{Sum over one index after the other, and begin in the middle of the product. As an example take $m=2$: $\sum_{i_2}F_{i_1}^\dagger F_{i_2}F_{i_2}^\dagger F_{i_1}\le c_2\,F_{i_1}^\dagger F_{i_1}$ (\ru{LA1}, \ru{LA2}~(c)), and the sum over $i_1$ is at most $c_2c_1\one$. For $F_{\mathbf i}^\dagger F_{\mathbf i}$ every factor $F_i$ gives $c_1$ and every factor $F_i^\dagger$ gives $c_2$, because $(F_i^\dagger)^\dagger F_i^\dagger=F_iF_i^\dagger$. For $F_{\mathbf i}F_{\mathbf i}^\dagger$ it is the other way round. For the $H$ the numbers are $c_3$ and $c_4$ in the same way. There are $\lceil\frac m2\rceil$ factors without and $\lfloor\frac m2\rfloor$ factors with the sign~$^\dagger$.}
\item \ru{RC2} holds: $c(T^{(m)\dagger})\le(c_1c_3)^{\lceil m/2\rceil}(c_2c_4)^{\lfloor m/2\rfloor}\lel2^{n\delta'_m}$.
\why{$c(T^{(m)\dagger})$ is the product of the two norms in the first line of (4). Insert (3).}
\end{steps}

\proofpart{Part C. The partial trace of $\Theta_m$, and \ru{RC3}.}
\begin{steps}[resume]
\item For even $m$: $\norm{\Tr_{V'}\Theta_m}\lel2^{n(\Sp{UV}-\Sp U)}$.
\why{$\Theta_m=T^\dagger T$ and $V'=V$. This is \ru{KC2} for the pair check, because $\Spc VU=\Sp{UV}-\Sp U$.}
\item For odd $m$: $\norm{\Tr_{V'}\Theta_m}\lel2^{n(\Sp{UV}-\Sp{\Uh})}$.
\why{$\Theta_m=TT^\dagger=2^{n\Sp{UV}}\,\mathsf M^\dagger\mathsf M$, where $\mathsf M$ is the matrix of the vector $\varphi$ in \eqref{e:pairphi}. So $\Theta_m$ is the transpose of $2^{n\Sp{UV}}\,\varphi_{\Uh\Vh}$ (\ru{VE4}~(b)), and $\Tr_{V'}\Theta_m$ is the transpose of $2^{n\Sp{UV}}\,\varphi_{\Uh}$. In step (16) of the same proof take the trace over $U$: $\Pi_{\Uh}$ is pulled out (\ru{PT2}), and $\Pi_U$ is left out (\ru{PT5}). So $\varphi_{\Uh}\le\Pi_{\Uh}\omega_{\Uh}\Pi_{\Uh}\lel2^{-n\Sp{\Uh}}\one$ (\ru{TP3}). A matrix and its transpose have the same norm (\ru{LA2}~(e)).}
\item \ru{RC3} holds for even $m$.
\why{By (4) the last two norms in \ru{RC3} have the product $\le(c_1c_2c_3c_4)^{m/2}$, with the exponent $\frac m2\chi$. With (6) the sum is $\frac m2\chi+\Spc VU$. This is the number in \ru{RC3}, because $\delta'_m=\frac m2(\delta+\delta')=\frac m2\chi$.}
\item \ru{RC3} holds for odd $m$.
\whyend{By (4) the last two norms have the product $\le(c_1c_2c_3c_4)^{(m-1)/2}c_1c_4$. With (7) the sum of the exponents is $\frac{m-1}2\chi+[\Sp{U\Uh}-\Sp U]+[\Sp{UV}-\Sp{\Vh}]+[\Sp{UV}-\Sp{\Uh}]$. Since $\delta=\Sp{UV}+\Sp{U\Uh}-\Sp{\Uh}-\Sp{\Vh}$, this is $\frac{m-1}2\chi+\delta+\Spc VU$. On the other side $\delta'_m=\frac{m-1}2\chi+\delta'$, so $m\chi+\Spc VU-\delta'_m=\frac{m-1}2\chi+\chi-\delta'+\Spc VU$, which is the same number.}
\end{steps}
\end{proof}

\emph{Related work.} Others have applied such an operator twice before. In \cite{Note220}, Section 5, a rescaled marginal of the state is used as a test, and it is applied twice. There the reason is a different one: one application moves systems across the cut in one direction only. Definition~\ref{d:repeated}, Lemma~\ref{l:repeated} and the idea to pay less by repeating a check are from the earlier companion text \cite{SharperForms} (Section~\ref{ss:companion}). New here are two things: the loss of the last check is written as $\ell_m-\ell_{m-1}$, and the unknown exponents are eliminated with the help of Theorem~\ref{t:four}. In works of other authors we did not find this use of a repeated check.

\subsection{The projection that belongs to a check}\label{ss:projection}

The partners of $\Rbar$ are dropped in this section, so a simple check is enough for them. But it has to fit the pair check $T_e$ of the last section. We take the projection onto the eigenvectors of $T_e^\dagger T_e$ with eigenvalues of at least $2^{-n\theta}$, where $\theta>0$ is small and fixed.

\begin{lemma}\label{l:projection}
Let $T$ be a check of $U$ with a partner of type $V$, with the price $0$ and the gain $g$. Let $\theta>0$ and $Q=\one\{T^\dagger T\ge2^{-n\theta}\}$. Then
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\qquad}l@{}}
\rulelabel{PQ1}\textbf{\textsf{PQ1}}&$Q$ is a projection, and $Q\in\Lc{UV}0$&it accepts $\Psi$,\\[2pt]
\rulelabel{PQ2}\textbf{\textsf{PQ2}}&$\Tr_VQ\lel2^{n(\Sp V-g+\theta)}\,\one_U$&its gain is at least $g-\theta$,\\[2pt]
\rulelabel{PQ3}\textbf{\textsf{PQ3}}&$Q\le2^{n\theta}\,T^\dagger T$&who passes $Q$ also passes $T$, up to a small factor.
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
\begin{steps}
\item \ru{PQ1} holds.
\why{$\one-Q=\one\{T^\dagger T<2^{-n\theta}\}$, and $\bra\Psi\one-Q\ket\Psi\to0$, because $T^\dagger T\in\Lc{UV}0$ (Definition~\ref{d:class}). So $Q$ is accepting, and accepting effects have the exponent $0$ (\ru{EX5}).}
\item \ru{PQ3} holds.
\why{\ru{LA6} for the operator $T^\dagger T$ and the number $2^{-n\theta}$: $T^\dagger T\ge2^{-n\theta}\,Q$.}
\item \ru{PQ2} holds.
\whyend{Take the trace over $V$ in (2) and use \ru{KC2}.}
\end{steps}
\end{proof}
(The projection $E_{UV}$ of Section~\ref{ss:direct} has the first two properties as well, but not the third one. We need the third one in order to compare the new vectors with the vector of Section~\ref{s:four}.)

\subsection{The vectors, and their lengths}\label{ss:lengths}

We fix $M\ge1$ and $\theta>0$. The vector $v_2$ after the preparations is that of Section~\ref{ss:experiment}. Put
\begin{equation}\label{e:wm}
w_0=\bigl(Q_e\otimes Q_f\bigr)\,v_2,\qquad w_m=\bigotimes_{d\in R}T_d^{(m)}\;w_0\qquad(m=1,\dots,M),
\end{equation}
where $e,f$ are the two sites of $\Rbar$ and $Q_e,Q_f$ are the projections of Lemma~\ref{l:projection} for their pair checks. So first the two sites of $\Rbar$ are checked, with projections, and then the two sites of $R$ are checked $m$ times. Let
\[
p_m=\norm{w_m}^2,\qquad \ell_m=\frac1n\log\frac1{p_m} .
\]

\begin{lemma}[lengths]\label{l:lengths}
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item For all large $n$ and $m=0,1,\dots,M$: $\ \ell_m\le u+t+\theta$. In particular $w_m\ne0$.
\item Let $\ell$ be the success exponent of Section~\ref{s:four}, for the vector $w=(T_R\otimes T_{\Rbar})v_2$. Then $\ell\le\ell_1+2\theta$.
\end{enumerate}
\end{lemma}
\begin{proof}
\begin{steps}
\item (a) holds.
\why{Proposition~\ref{p:success} with $C_d=T_d^{(m)}$ for $d\in R$ and $C_e=Q_e$ for $e\in\Rbar$. By \ru{RC1} and \ru{PQ1} all four exponents $x_e$ are $0$. (For $m=0$, $C_d=\one$, which has the exponent $0$ as well.)}
\item $p_1=\bra{v_2}T_R^\dagger T_R\otimes Q_e\otimes Q_f\ket{v_2}\le2^{2n\theta}\,\bra{v_2}T_R^\dagger T_R\otimes T_{\Rbar}^\dagger T_{\Rbar}\ket{v_2}=2^{2n\theta}\,p$.
\why{$Q_e^\dagger Q_e=Q_e\le2^{n\theta}\,T_e^\dagger T_e$ by \ru{PQ3}, and the same for $f$. Multiply the inequalities (\ru{LA5}).}
\item (b) holds.
\whyend{Take the logarithm in (2) and divide by $-n$.}
\end{steps}
\end{proof}

\begin{numbers}
One copy. Both examples are flat, and $T_e^\dagger T_e$ is the projection ``the two bits are equal''. So $Q_e=T_e^\dagger T_e$. Example 1: all $\ell_m=0$. Example 2: the check of $C$ with $B_1$ tests the guess, so $\ell_0=1$. The checks of $R=AD$ are free after that, and $\ell_m=1$ for all $m$.
\end{numbers}

\subsection{The most likely class}\label{ss:class}

The number $\mu$ that is introduced now appears in the first entropy with one sign and in the second entropy with the other sign. So we do not have to know it. But the vector has to be such that \emph{one} number $\mu$ is right for both estimates. For this we select a part of the vector.

Let $T=\bigotimes_{d\in R}T_d$ be the product of the two checks of $R$, and $\sum_jF_j\otimes H_j$ the decomposition of $T^{(m)}=\bigotimes_{d\in R}T_d^{(m)}$ into products for the cut $R\,|\,K_R$. Here $j$ runs over all pairs of lists, one from \eqref{e:decompm} for each of the two sites, and $F_j$, $H_j$ are the tensor products of the two operators. Then all norms that occur are products of the norms for the two sites (\ru{LA2}~(d)). Put
\[
\hat G=\sum_jF_j\,\Pi_R\,F_j^\dagger ,
\]
a positive operator on the outputs $R'$. \emph{In words:} it says where the outputs on the side of the sites can be.

\begin{lemma}[the most likely class]\label{l:class}
Let $1\le m\le M$. There is a number $N$ that does not depend on $n$, such that for all large $n$ there are a number $\mu>0$ and a projection $\Lambda$ on $R'$ with
\[
\norm{\Lambda\,w_m}^2\ge\frac{p_m}N,\qquad \Lambda\hat G\Lambda\le2^{n\theta}\,\mu\,\Lambda,\qquad \Tr\Lambda\le\frac1\mu\,\Tr\hat G .
\]
\end{lemma}
\emph{In words:} we ask ``in which interval is the eigenvalue of $\hat G$?'' There are only $J$ intervals (classes), and $J$ does not grow with $n$. All eigenvalues below the lowest class together have at most half of the probability. So at least one class has a probability of at least $\frac1{2J}=\frac1N$. We keep the runs with this answer.
\begin{proof}
\begin{steps}
\item There is a number $c_0\ge0$ that does not depend on $n$ with $\norm{\sum_jH_j^\dagger H_j}\le2^{nc_0}$ and $\hat G\le2^{nc_0}\one$ for all large $n$.
\why{$\hat G\le\sum_jF_jF_j^\dagger$, because $\Pi_R\le\one$ (\ru{LA1}). By step (4) in the proof of Lemma~\ref{l:repeated} both norms are bounded by products of numbers with fixed exponents.}
\item Let $c_0'=c_0+u+t+1$ and $\Lambda_0=\one\{\hat G<2^{-nc_0'}\}$. Then $\norm{\Lambda_0w_m}^2\le2^{-n(u+t+1)}$.
\why{$\Pi_Rw_0=w_0$, because $\Pi_Rv_2=v_2$ (\ru{ST4}) and the $Q_e$ act on other systems. So $\Lambda_0w_m=\sum_j(\Lambda_0F_j\Pi_R)\,(H_jw_0)$. By \ru{LA9}~(a) its squared length is at most $\norm{\Lambda_0\hat G\Lambda_0}\,\sum_j\norm{H_jw_0}^2$. The first factor is at most $2^{-nc_0'}$ (\ru{LA6}). The second one is $\bra{w_0}\sum_jH_j^\dagger H_j\ket{w_0}\le2^{nc_0}$, because $\norm{w_0}\le\norm{v_2}\le\norm{v_0}\le1$: the $Q_e$ are projections, and the preparations are contractions (\ru{PR1}, \ru{CU1}, \ru{ST1}).}
\item For all large $n$: $\norm{\Lambda_0w_m}^2\le\frac12p_m$.
\why{By Lemma~\ref{l:lengths}~(a), or the same argument with $\frac12$ in the place of $\theta$, $p_m\ge2^{-n(u+t+\frac12)}$ for all large $n$.}
\item Let $J$ be an integer with $J\theta>c_0+c_0'$. Divide the numbers from $2^{-nc_0'}$ to $2^{nc_0}$ into $J$ classes
\[
\bigl[\,\mu_i,\ 2^{n\theta}\mu_i\,\bigr),\qquad \mu_i=2^{-nc_0'+in\theta},\qquad i=0,\dots,J-1 .
\]
Let $\Lambda_{(i)}$ be the projection onto the eigenvectors of $\hat G$ with an eigenvalue in the class $i$. Then $\sum_i\norm{\Lambda_{(i)}w_m}^2\ge\frac12p_m$.
\why{By (1) every eigenvalue of $\hat G$ is in one of the classes or below $2^{-nc_0'}$. The projections are orthogonal to each other, and together with $\Lambda_0$ they add up to $\one$. So the sum is $p_m-\norm{\Lambda_0w_m}^2$. Use (3).}
\item There is a class $i$ with $\norm{\Lambda_{(i)}w_m}^2\ge\frac{p_m}{2J}$. Take $N=2J$, $\mu=\mu_i$ and $\Lambda=\Lambda_{(i)}$.
\why{One of $J$ numbers is at least their sum divided by $J$.}
\item The other two claims hold.
\whyend{On the range of $\Lambda$ the eigenvalues of $\hat G$ are less than $2^{n\theta}\mu$; this is the second claim. They are at least $\mu$, so $\hat G\ge\mu\Lambda$. Take the trace; this is the third claim.}
\end{steps}
\end{proof}

\subsection{One use of strong subadditivity}\label{ss:onerepeat}

\begin{proposition}[$R$ is checked $m$ times, $\Rbar$ once]\label{p:oneuse}
For $1\le m\le M$ and all large $n$
\begin{multline}\label{e:oneusem}
\sum_e\Ip e{\tau_e}\ \le\ \Ip R{\Rbar}+\Ip XY+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]\\
+m\sum_{e\in R}\chi_e+3\,\ell_m-\ell_{m-1}+3\theta+o(1) .
\end{multline}
\end{proposition}
\emph{In words:} compare this with \eqref{e:oneuse}. There are no numbers $\kappa$ any more. Instead the success exponent is paid three times, but the exponent before the last check is subtracted.
\begin{proof}
Let $\Lambda$ and $\mu$ be as in Lemma~\ref{l:class}, $\hat w=\Lambda w_m$, $\hat p=\norm{\hat w}^2$ and $\xi=\frac1{\hat p}\proj{\hat w}$. Let $R'$ be the outputs on the side of the sites $R$, and $K'$ those on the side of their partners. The partners of $\Rbar$ are traced out, and the sites $\Rbar$ stay as they are. Strong subadditivity (\ru{EN3}) for $\xi$ says
\begin{equation}\label{e:ssarepeat}
0\ \le\ \Sx{R'K'}-\Sx{K'}-\Sxc{R'}{\Rbar K'} .
\end{equation}
\proofpart{Part A. The first entropy.}
\begin{steps}
\item $\frac1n\log\frac1{\hat p}\le\ell_m+o(1)$.
\why{$\hat p\ge p_m/N$ by Lemma~\ref{l:class}, and $\frac1n\log N\to0$, because $N$ does not depend on $n$.}
\item Let $S=\bigotimes_{d\in R}S_{d,m}$ be the last operator of each of the two checks, so that $w_m=S\,w_{m-1}$. Then $\Sx{R'K'}\le\log\norm{\Lambda S}_2^2+\log p_{m-1}+\log\frac1{\hat p}$.
\why{The matrix of $\hat w$ for the cut $R'K'\,|\,$rest is $\Lambda S$ times the matrix of $w_{m-1}$ (\ru{VE4}~(a)). So its trace norm is at most $\norm{\Lambda S}_2\,\norm{w_{m-1}}$ (\ru{VE7}, \ru{VE4}~(c)). Insert this in \ru{ES1}.}
\item $\norm{\Lambda S}_2^2=\Tr\bigl[\Lambda\,SS^\dagger\bigr]\le\bignorm{\Tr_{K'}SS^\dagger}\,\Tr\Lambda\le\bignorm{\Tr_{K'}SS^\dagger}\,\frac1\mu\,\Tr\hat G$.
\why{$\Lambda$ acts on $R'$ only, so the trace over $K'$ can be taken first (\ru{PT2}). Use \ru{LA4}, and then Lemma~\ref{l:class}.}
\item $\Tr\hat G=\Tr\bigl[\bigl(\sum_jF_j^\dagger F_j\bigr)\Pi_R\bigr]\le\bignorm{\sum_jF_j^\dagger F_j}\,\rk\Pi_R$.
\why{The trace is cyclic. Use \ru{LA4} and $\Tr\Pi_R=\rk\Pi_R$.}
\end{steps}

\proofpart{Part B. The second entropy.}
\begin{steps}[resume]
\item $\hat w=\sum_j(\Lambda F_j\Pi_R)\otimes H_j\;w_0$, and for this decomposition the constant $c$ of Definition~\ref{d:crossing} is $\norm{\Lambda\hat G\Lambda}\cdot\bignorm{\sum_jH_jH_j^\dagger}\le2^{n\theta}\,\mu\,\bignorm{\sum_jH_jH_j^\dagger}$.
\why{$\Pi_Rw_0=w_0$ as in step (2) of the last proof. The first factor of $c$ is the norm of $\sum_j(\Lambda F_j\Pi_R)(\Lambda F_j\Pi_R)^\dagger=\Lambda\hat G\Lambda$. Use Lemma~\ref{l:class}.}
\item $\norm{\hat w_{K'}}\lel2^{n\theta}\,\mu\,\bignorm{\sum_jH_jH_j^\dagger}\,2^{n(\Ip XY-\sum_{e\in R}\Sp{\tau_e})}$.
\why{\ru{CR1} for the vector $w_0$ and the operator in (5), with $J=K_R$. The marginal $(w_0)_{K_R}$ is at most $(v_2)_{K_R}$, because the $Q_e$ are contractions on other systems (\ru{VE2}). \ru{RR3} bounds $(v_2)_{K_R}$.}
\item $-\Sx{K'}\le\log\norm{\hat w_{K'}}+\log\frac1{\hat p}$.
\why{\ru{ES2}.}
\end{steps}

\proofpart{Part C. The first two entropies together: $\mu$ cancels.}
\begin{steps}[resume]
\item $\displaystyle\bignorm{\Tr_{K'}SS^\dagger}\cdot\bignorm{\sum_jF_j^\dagger F_j}\cdot\bignorm{\sum_jH_jH_j^\dagger}\lel2^{n\sum_{e\in R}(m\chi_e+\Spc{\tau_e}e-\delta'_{e,m})}$, where $\delta'_{e,m}$ is the number $\delta'_m$ for the site $e$.
\why{All three norms are products over the two sites of $R$ (\ru{PT6}, \ru{LA2}~(d)). Use \ru{RC3} for each site.}
\item $\displaystyle\frac1n\bigl[\Sx{R'K'}-\Sx{K'}\bigr]\le\Sp R+\Ip XY+\sum_{e\in R}\bigl(m\chi_e-\Ip e{\tau_e}-\delta'_{e,m}\bigr)+2\,\ell_m-\ell_{m-1}+\theta+o(1)$.
\why{Add (2) and (7), and insert (3), (4) and (6). \emph{The factors $\frac1\mu$ and $\mu$ cancel.} The three norms are bounded in (8), and $\rk\Pi_R\lel2^{n\Sp R}$ (\ru{TP1}). By (1) each $\log\frac1{\hat p}$ gives $\ell_m$, and $\frac1n\log p_{m-1}=-\ell_{m-1}$. Finally $\Spc{\tau_e}e-\Sp{\tau_e}=-\Ip e{\tau_e}$.}
\end{steps}

\proofpart{Part D. The third entropy, and the sum.}
\begin{steps}[resume]
\item $\displaystyle-\frac1n\Sxc{R'}{\Rbar K'}\le\Sp{\Rbar}-\Sp{ABCD}+\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]-\sum_{e\in\Rbar}\Ip e{\tau_e}+2\theta+\sum_{e\in R}\delta'_{e,m}+\ell_m+o(1)$.
\why{Proposition~\ref{p:third} with $C_e=T_e^{(m)}$ for $e\in R$, $C_e=Q_e$ for $e\in\Rbar$ and the projection $\Lambda$. Its assumptions are \ru{RC2} and \ru{PQ2}; the gain of $Q_e$ is $\Ip e{\tau_e}-\theta$. Use (1).}
\item The claim holds.
\whyend{Insert (9) and (10) in \eqref{e:ssarepeat}, divided by $n$. $\delta'_{e,m}$ cancels, and $\Sp R+\Sp{\Rbar}-\Sp{ABCD}=\Ip R{\Rbar}$.}
\end{steps}
\end{proof}

\subsection{Proof of the general theorem}\label{ss:elimination}

\begin{proof}[Proof of Theorem~\ref{t:general}]
Put $\chi_R=\sum_{e\in R}\chi_e$, $\chi_{\Rbar}=\sum_{e\in\Rbar}\chi_e$, and let
\[
\Delta=\sum_e\Ip e{\tau_e}-\Ip R{\Rbar}-\Ip XY-\bigl[\Ip X{DY}+\Ip Y{CX}\bigr] .
\]
This is a number that depends on one copy of $\psi$ and on the choice of the partners, but not on $m$, $n$ or $\theta$.
\begin{steps}
\item \emph{All four partners kept:} $\Delta\le2\,\ell_1+\frac12(\chi_R+\chi_{\Rbar})+4\theta+o(1)$.
\why{This is step (2) in the proof of Theorem~\ref{t:four}, with $\ell\le\ell_1+2\theta$ from Lemma~\ref{l:lengths}~(b).}
\item \emph{$R$ checked $m$ times, for $m=2,\dots,M$:} $\Delta\le3\,\ell_m-\ell_{m-1}+m\,\chi_R+3\theta+o(1)$.
\why{This is Proposition~\ref{p:oneuse}.}
\item For $m=1,2,\dots,M$: $\ \Delta\le2\,\ell_m+\bigl(m-\frac12\bigr)\chi_R+\frac12\,3^{1-m}\,\chi_{\Rbar}+4\theta+o(1)$.
\why{By induction. For $m=1$ this is (1). Let it be true for $m$. Take one third of it, and two thirds of (2) for $m+1$:}
\begin{align*}
\Delta&\le\tfrac13\Bigl[2\,\ell_m+\bigl(m-\tfrac12\bigr)\chi_R+\tfrac12\,3^{1-m}\chi_{\Rbar}+4\theta\Bigr]+\tfrac23\Bigl[3\,\ell_{m+1}-\ell_m+(m+1)\chi_R+3\theta\Bigr]+o(1)\\
&=2\,\ell_{m+1}+\bigl(m+\tfrac12\bigr)\chi_R+\tfrac12\,3^{-m}\chi_{\Rbar}+\tfrac{10}3\theta+o(1) .
\end{align*}
{\small\color{whyc}$\ell_m$ cancels: $\frac23-\frac23=0$. The factor of $\chi_R$ is $\frac13(m-\frac12)+\frac23(m+1)=m+\frac12$. This is the claim for $m+1$.\par}
\item $\Delta\le2(u+t)+\bigl(M-\frac12\bigr)\chi_R+\frac12\,3^{1-M}\,\chi_{\Rbar}$.
\why{Take (3) for $m=M$ and insert $\ell_M\le u+t+\theta$ from Lemma~\ref{l:lengths}~(a). Let $n\to\infty$ with fixed $\theta$ and $M$, and then $\theta\to0$.}
\item \eqref{e:general} holds.
\whyend{Insert the definition of $\Delta$ and $\Ip X{DY}+\Ip Y{CX}=r+s+P-u$ (Lemma~\ref{l:envrow}). For $u$: $2-1=1$.}
\end{steps}
\end{proof}
This completes the proof of Theorem~\ref{t:main1} and of the second family. \hfill$\blacksquare$

\emph{Where does the power of three come from?} In (2) the new exponent $\ell_m$ has the factor $3$ and the old one the factor $-1$. In (1) the factor is $2$. To remove $2\,\ell_1$ one needs twice as much of the inequality with $m=2$, and then $6\,\ell_2$ has to be removed in the next step, and so on. So the inequality (1), the only one that contains $\chi_{\Rbar}$, has in the end only the part $3^{1-M}$ of the whole weight.

\paragraph{A bound without the costs of $\Rbar$.} In this proof the costs of $\Rbar$ come from step (1), where all four partners are kept. One can also do without step (1), and begin with Proposition~\ref{p:oneuse} for $m=1$. It contains $\ell_0$, the exponent of the vector before the first check of $R$, and we know that $\ell_0\ge0$. Put $\eta_M=2/(3^M-1)$, so $\eta_1=1$, $\eta_2=\frac14$, $\eta_3=\frac1{13}$. \emph{For every pure state $\psi$ on $ABCDXY$, every choice as in Theorem~\ref{t:general} and every $M\ge1$}
\begin{equation}
\sum_e\Ip e{\tau_e}\ \le\ \Ip R{\Rbar}+r+s+\Ip XY+P+u+2t+\bigl(M-\tfrac12\bigr)\chi_R+\eta_M\Bigl[u+t+\frac M2\,\chi_R\Bigr].\tag{\ref{e:general}$'$}\label{e:noRbar}
\end{equation}
For the partners of \eqref{EM} we have $R=AD$ and $\chi_R=2a$. After subtraction of $r+s$ this is
\begin{equation}
r+s\ \le\ \Ip{AD}{BC}+\Ip XY+P+u+2t+(2M-1)\,a+\eta_M\,(u+t+M\,a).\tag{E$'_M$}\label{EMp}
\end{equation}
\begin{proof}[Proof of \eqref{e:noRbar}]
\begin{steps}
\item $\Delta\le3\,\ell_m-\ell_{m-1}+m\,\chi_R+3\theta+o(1)$ for $m=1,\dots,M$.
\why{Proposition~\ref{p:oneuse}, now also for $m=1$.}
\item $\frac12(3^M-1)\,\Delta\le3^M\ell_M-\ell_0+\frac14\bigl[(2M-1)\,3^M+1\bigr]\chi_R+\frac32(3^M-1)\,\theta+o(1)$.
\why{Multiply (1) by $3^{m-1}$ and add over $m$. All exponents except the last and the first one cancel, because $3^{m-1}(3\ell_m-\ell_{m-1})=3^m\ell_m-3^{m-1}\ell_{m-1}$. The other sums are $\sum_{m=1}^M3^{m-1}=\frac12(3^M-1)$ and $\sum_{m=1}^Mm\,3^{m-1}=\frac14[(2M-1)\,3^M+1]$; the last formula follows by induction.}
\item $\ell_0\ge0$ and $\ell_M\le u+t+\theta$.
\why{$\norm{w_0}\le\norm{v_2}\le\norm{v_0}\le1$, as in step (2) of the proof of Lemma~\ref{l:class}. The second bound is Lemma~\ref{l:lengths}~(a).}
\item $\Delta\le(2+\eta_M)(u+t)+\bigl(M-\frac12+\frac12M\eta_M\bigr)\chi_R$.
\why{Insert (3) in (2), divide by $\frac12(3^M-1)$, and let $n\to\infty$ and then $\theta\to0$. The factors are $\frac{2\cdot3^M}{3^M-1}=2+\eta_M$ and $\frac{(2M-1)\,3^M+1}{2(3^M-1)}=M-\frac12+\frac M{3^M-1}$.}
\item \eqref{e:noRbar} holds.
\whyend{As in step (5) of the last proof: insert the definition of $\Delta$ and Lemma~\ref{l:envrow}.}
\end{steps}
\end{proof}
Since $\eta_M\le3^{1-M}$, with equality for $M=1$, \eqref{EMp} says: \emph{in \eqref{EM} the number $b$ may be replaced by $u+t+Ma$.} In the same way $a'$ may be replaced by $u+t+Mc$ in \eqref{NM}. This helps if $b$ is large compared with $u+t+Ma$. For $M=1$, \eqref{EMp} is
\[
r+s\ \le\ \Ip{AD}{BC}+\Ip XY+P+2u+3t+2a .
\]
This is inequality (e) of Theorem A in the companion text \cite{SharperForms}, and (c) there is the same for the second family. For $M\ge2$ the bounds are new here. (Section 19 of \cite{SharperForms} contains weaker ones for the second family. They have $\frac1M$ in the place of $\eta_M$, and the cost is $2M\,c$.) No \eqref{EMp} follows from the other inequalities of this text, that is, from Theorem~\ref{t:general}, \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF}, and it is the same for the second family (Section~\ref{ss:neither}).

\begin{numbers}
\emph{The two running examples} are flat and have no costs. All $\ell_m$ are equal: $0$ in example 1 and $1$ in example 2. \eqref{e:oneusem} reads $4\le1+1+2+0+0=4$ in example 1 and $4\le1+0+1+0+3-1=4$ in example 2, for every $m$. \eqref{EM} reads $2\le2$ in both examples, for every $M$. \eqref{EMp} reads $2\le2$ in example 1 and $2\le2+\eta_M$ in example 2.

\emph{A state with costs.} Let $A$ and $Y$ share one Bell pair, and let $B$ and $X$ share $k$ Bell pairs. All other systems are empty. Then $a=2$, $b=2k$, and $r,s,u,t,P$ and all other terms in \eqref{EM} are $0$. So \eqref{EM} reads $0\le2(2M-1)+2k\cdot3^{1-M}$. This is true, and it is far from an equality. But it shows which member gives the smallest right side:
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
&$M=1$&$M=2$&$M=3$&$M=4$&$M=5$&$M=6$\\\midrule
$k=1$&$\mathbf{4.0}$&$6.7$&$10.2$&$14.1$&$18.0$&$22.0$\\
$k=10$&$22.0$&$12.7$&$\mathbf{12.2}$&$14.7$&$18.2$&$22.1$\\
$k=100$&$202.0$&$72.7$&$32.2$&$21.4$&$\mathbf{20.5}$&$22.8$\\\bottomrule
\end{tabular}
\end{center}
The bound \eqref{EMp} with $M=1$ gives $4$ here, for every $k$. So for $k\ge2$ it is better than every member. A member is better if $u+t$ is large compared with $b$.
\end{numbers}

\subsection{One formula for all \texorpdfstring{$M$}{M}}\label{ss:oneformula}

If $a$ and $b$ are given, one can take the best $M$. The result is almost given by a simple formula.

\begin{corollary}[one formula]\label{c:formula}
For every pure state on $ABCDXY$ with $a>0$
\begin{equation}\label{e:formula}
r+s\ \le\ \Ip{AD}{BC}+\Ip XY+P+u+2t+2a\,\Bigl[1+\log_3\Bigl(1+\frac ba\Bigr)\Bigr] .
\end{equation}
If $a=0$, this is true without the last term, for every $b$.
\end{corollary}
\emph{In words:} if $a$ is much smaller than $b$, then $b$ enters only through a logarithm. And if $a=0$, then $b$ does not matter at all.
\begin{proof}
\begin{steps}
\item Let $a=0$. Then the claim holds.
\why{\eqref{EM} contains the last term $3^{1-M}b$, and it holds for every $M$. Let $M\to\infty$.}
\item Let $a>0$. Put $\lambda=\log_3(1+\frac ba)$. Let $M-1$ be the largest integer that is at most $\lambda$, and $f=\lambda-(M-1)$. So $0\le f<1$ and $M\ge1$.
\why{$\lambda\ge0$, because $b\ge0$.}
\item $\displaystyle3^{1-M}\,\frac ba\le3^f$.
\why{$\frac ba=3^\lambda-1\le3^\lambda$, and $3^{1-M}3^\lambda=3^f$.}
\item $3^f\le1+2f$ for $0\le f\le1$.
\why{The function $3^f$ is convex. So between $0$ and $1$ it lies below the straight line through its values $1$ and $3$ at the two ends.}
\item $\displaystyle(2M-1)+3^{1-M}\,\frac ba\le2\lambda+2$.
\why{$2M-1=2\lambda-2f+1$. Add (3) and use (4).}
\item The claim holds.
\whyend{Multiply (5) by $a$ and insert it in \eqref{EM}.}
\end{steps}
\end{proof}
For the state in the last box with $k=100$ the last term of \eqref{e:formula} is $4\,[1+\log_3101]\approx20.8$. The best member gives $20.5$. The same formula holds for the second family, with $c$ and $a'$ in the places of $a$ and $b$.

\begin{remember}
\begin{itemize}[itemsep=1pt]
\item A check may be repeated. The success exponent stays below $u+t$, so the increments $\ell_m-\ell_{m-1}$ cannot all be large. In the first entropy only the last increment is paid.
\item Each repetition costs $\chi_R$. The payment of $\chi_{\Rbar}$ is divided by three.
\item The only fact about entropies that was used is strong subadditivity, once for each of the states $\xi$ with $m=2,\dots,M$, and twice for the state of Section~\ref{s:four}.
\end{itemize}
\end{remember}

\subsection{The family written out in entropies}\label{ss:writtenfamily}

The Introduction contains the inequalities in two other forms, without the system $Y$: once with conditional entropies and informations of the five-party state, and once with plain entropies. Here is why all these forms say the same.

\begin{lemma}\label{l:written}
For every pure state on $ABCDXY$
\begin{align}
\Ip XY&=\Sp X+\Spc X{ABCD},&\Ipc X{DY}B&=\Spc XB+\Spc X{AC},\label{e:w1}\\
\Ipc A{BD}Y&=\Ipc A{BD}{CX},&\Ipc Y{CX}A&=\Spc{CX}A+\Spc{CX}{BD},\label{e:w2}
\end{align}
and
\begin{equation}\label{e:w3}
\begin{aligned}
a&=\Spc AD+\Spc A{CX}+\Ipc D{CX}A,&b&=\Spc CB+\Spc C{AX}+\Ipc B{AX}C,\\
c&=\Spc CD+\Spc C{AX}+\Ipc D{AX}C,&a'&=\Spc AB+\Spc A{CX}+\Ipc B{CX}A .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
\begin{steps}
\item Let $W'$ be the block of all systems outside $UVW$. Then $\Ipc UVW=\Spc UW+\Spc U{W'}$.
\why{$\Ipc UVW=\Spc UW-\Spc U{VW}$, and $\Spc U{VW}=-\Spc U{W'}$ by \ru{EN5}.}
\item The claims hold.
\whyend{The first equation in \eqref{e:w2} is \ru{EN5}. All others are (1): in \eqref{e:w1} with $U=X$ and $W'=ABCD$ or $AC$; in \eqref{e:w2} with $U=CX$ and $W'=BD$; in \eqref{e:w3} for $\Ipc A{BY}D$, $\Ipc C{DY}B$, $\Ipc C{BY}D$ and $\Ipc A{DY}B$, where $W'$ is $CX$, $AX$, $AX$ and $CX$.}
\end{steps}
\end{proof}

\begin{lemma}\label{l:plain}
For every pure state on $ABCDXY$, with $S=S_\psi$, the right side minus the left side of \eqref{EM} is
\begin{equation}\label{e:plain}
\begin{aligned}
&3\,[S(AD)+S(BC)]+2\,[S(AC)+S(BD)]+2\,[S(BX)+S(BCDX)]+4\,S(ACX)\\
&\ +S(ABC)+S(ABD)-4\,[S(A)+S(B)]-2\,[S(C)+S(D)]\\
&\ -S(CX)-S(ABCX)-6\,S(ABCD)\\
&\ +(2M-1)\,\bigl[2S(AD)+2S(ACX)-S(A)-S(D)-S(CX)-S(ACDX)\bigr]\\
&\ +3^{1-M}\,\bigl[2S(BC)+2S(ACX)-S(B)-S(C)-S(AX)-S(ABCX)\bigr] .
\end{aligned}
\end{equation}
For \eqref{NM} replace $S(AD)+S(BC)$ in the first line by $S(AB)+S(CD)$, and the two square brackets with $M$ by
\[
\begin{aligned}
&2S(CD)+2S(ACX)-S(C)-S(D)-S(AX)-S(ACDX)\quad\text{and}\\
&2S(AB)+2S(ACX)-S(A)-S(B)-S(CX)-S(ABCX) .
\end{aligned}
\]
\end{lemma}
\begin{proof}
\begin{steps}
\item The terms with $M$ are $a$ and $b$, or $c$ and $a'$.
\why{This is \eqref{e:costs} with $\Sp{BY}=\Sp{ACDX}$ and $\Sp{DY}=\Sp{ABCX}$ (\ru{EN1}).}
\item The first three lines are $\Ip{AD}{BC}+\Ip XY+u+2t+P-r-s$.
\why{Write all terms in entropies and add. By purity $S(Y)=S(ABCDX)$, $S(XY)=S(ABCD)$, $S(BDY)=S(ACX)$, $S(BDXY)=S(AC)$, $S(ACXY)=S(BD)$ and $S(AY)=S(BCDX)$.}
\begin{center}\small
\begin{tabular}{@{}l@{\quad}l@{}}\toprule
$\Ip{AD}{BC}$&$S(AD)+S(BC)-S(ABCD)$\\
$\Ip XY$&$S(X)+S(ABCDX)-S(ABCD)$\\
$\Ipc B{AC}X$&$S(BX)+S(ACX)-S(X)-S(ABCX)$\\
$\Ipc A{BD}{CX}$&$S(ACX)+S(BCDX)-S(CX)-S(ABCDX)$\\
$2\,\Ipc D{AC}B$&$2S(BD)+2S(ABC)-2S(B)-2S(ABCD)$\\
$2\,\Ipc C{BD}A$&$2S(AC)+2S(ABD)-2S(A)-2S(ABCD)$\\
$\Ipc ABC$&$S(AC)+S(BC)-S(C)-S(ABC)$\\
$\Ipc ABD$&$S(AD)+S(BD)-S(D)-S(ABD)$\\
$\Ipc X{DY}B$&$S(BX)+S(ACX)-S(B)-S(AC)$\\
$\Ipc Y{CX}A$&$S(BCDX)+S(ACX)-S(A)-S(BD)$\\
$-r$&$-S(B)-S(C)+S(BC)$\\
$-s$&$-S(A)-S(D)+S(AD)$\\\bottomrule
\end{tabular}
\end{center}
{\small\color{whyc}$S(X)$ and $S(ABCDX)$ cancel. The other terms add up to the first three lines of \eqref{e:plain}.\par}
\item For \eqref{NM} only two terms change.
\whyend{The first line is now $z=S(AB)+S(CD)-S(ABCD)$ instead of $\Ip{AD}{BC}$. And the last two lines, $-r-s$, are replaced by $+r+s-2\,\Ip AB-2\,\Ip CD$. In the sum $S(AD)+S(BC)$ then has the factor $1-1=0$, and $S(AB)+S(CD)$ has the factor $1+2=3$. The single systems give $-S(A)-S(B)-S(C)-S(D)$, as before.}
\end{steps}
\end{proof}

\section{Every member is needed, and no finite list is enough}\label{s:needed}

Is it really necessary to have infinitely many inequalities? One could think that a few of them imply all others. This section shows that this is not so: for every $m$ the member \eqref{EM} with $M=m$ does not follow from all the other ones. And no finite list of linear inequalities describes the same region as the whole family. The letter $m$ is the number of a table in this section, and $q=3^m$. No experiment is made here; we only calculate with lists of numbers.

\subsection{Tables, and the two statements}\label{ss:tables}

A \emph{table} is a function $f$ that gives a number to every block of the six labels $A,B,C,D,X,Y$, with $f(\emptyset)=0$ and $f(J)=f(J^c)$. The second property imitates purity. So a table is the same as a list of $31$ numbers, one for every nonempty block of the five labels $A,B,C,D,X$. For a table, $\Sp J$ in the definitions of the informations is replaced by $f(J)$, and we ask whether an inequality holds for these numbers. Tables can be added and multiplied by numbers. If $f$ and $f'$ obey a linear inequality (without a constant), then $f+f'$ and $\lambda f$ with $\lambda\ge0$ obey it, too.

\emph{Why do tables help, although most of them belong to no state?} Suppose that an inequality could be derived from other inequalities by adding them. Then it would hold for every table that obeys the other ones. So one table that obeys the others and violates the inequality shows that there is no such derivation.

\paragraph{The order of the labels.} An inequality for five systems can be used with other names. For instance one can write $C$ for $A$ and $A$ for $C$ everywhere. With $Y$ there are six labels and $720$ orders. We prove both statements below in two versions. In version (a) every inequality is used only as it is written in Theorem~\ref{t:main1}. In version (b) everything that the general theorem gives is used, in all $720$ orders.

\begin{mainbox}
\begin{theorem}[every member is needed]\label{t:needed}
For every integer $m\ge1$ there is a table $\mathbf t_m$ of integers with the following properties.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item It obeys all instances of strong subadditivity and weak monotonicity and all inequalities \eqref{EM} with $M\ne m$. It violates \eqref{EM} with $M=m$.
\item Take all inequalities of Theorem~\ref{t:general}: for all partners, all groups $R$, all companions, all $M$, and for all $720$ orders of the six labels. Among them $\mathbf t_m$ violates only the one in \textup{(a)}.
\end{enumerate}
\end{theorem}
\begin{theorem}[no finite list]\label{t:nolist}
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item Let $\mathcal C$ be the set of all tables that obey strong subadditivity, weak monotonicity and \eqref{EM} for all $M\ge1$. There is no finite list of linear inequalities whose common solutions are exactly the tables in $\mathcal C$.
\item The same is true for the set of all tables that obey strong subadditivity, weak monotonicity and all inequalities in \textup{(b)} of Theorem~\ref{t:needed}.
\end{enumerate}
\end{theorem}
\end{mainbox}
In other words: $\mathcal C$ is not a polyhedron.

\emph{What does ``needed'' mean?} Needed among the inequalities in the theorem. In Section~\ref{ss:meaning} we add more inequalities, those of Theorems~\ref{t:main3} and \ref{t:main4} and \eqref{BFF} among them, and every member is still needed. A new inequality that is not known yet could be stronger than all members at once. Theorem~\ref{t:nolist} does not exclude this: it is about lists that describe \emph{the same} region and not a smaller one. 

\subsection{The idea: two Bell pairs against one table}\label{ss:buildingblocks}

\paragraph{A table that violates everything.} Let $\mathbf f$ be the following table. It is from \cite{BFF}, Section 2, where it is the first example of a table that obeys strong subadditivity and does not belong to a state.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
&value&exceptions\\\midrule
one label&$3$&none\\
two labels&$4$&$XY$: $6$\\
three labels&$5$&$ACX$, $BDY$: $3$\\\bottomrule
\end{tabular}
\end{center}
(Blocks of four and five labels are complements of smaller ones.) On $\mathbf f$ we have $r=s=3+3-4=2$ and $\Ip{AD}{BC}=4+4-6=2$. All other numbers in \eqref{EM} are $0$: for instance $\Ipc B{AC}X=4+3-3-4=0$ and $\Ip XY=3+3-6=0$. So \eqref{EM} reads $4\le2$, for every $M$. The table violates every member by the same amount $2$.

\paragraph{Bell pairs repair it.} Let $[UV]$ be the table of a Bell pair between $U$ and $V$: a block has the value $1$ if it contains exactly one of the two labels, and $0$ otherwise. An information is $2$ if the pair connects its two sides, and $0$ otherwise (Lemma~\ref{l:bell}). For the pair $[AY]$ we have $a=2$, for $[BX]$ we have $b=2$, and all other numbers in \eqref{EM} are $0$ in both cases. So in the member $M$ the pair $[AY]$ counts $2(2M-1)$, and the pair $[BX]$ counts $2\cdot3^{1-M}$. If we add $\alpha$ pairs of the first kind and $\beta$ pairs of the second kind, then the repair of the member $M$ is
\[
2\alpha(2M-1)+2\beta\,3^{1-M} .
\]
As a function of $M$ this is a growing straight line plus a falling exponential. Such a sum has one minimum. Choose $\alpha$ and $\beta$ such that the minimum is at $M=m$. Then the member $m$ gets the smallest repair. Take so many copies of $\mathbf f$ that this repair is just too small, and all others are large enough.

\paragraph{The numbers.} Write
\[
E_M=\PhE+(2M-1)\,a+3^{1-M}\,b,\qquad\PhE=\Ip{AD}{BC}+\Ip XY+P+u+2t-r-s .
\]
This is the right side minus the left side of \eqref{EM}, and $\PhE$ is the part without the costs. Take $(4m+3)$ copies of $\mathbf f$, two pairs $[AY]$ and $q=3^m$ pairs $[BX]$. Then $\PhE=-2(4m+3)$, $a=4$ and $b=2q$, and
\begin{equation}\label{e:Gvalue}
E_M=-2(4m+3)+4(2M-1)+2\cdot3^{m+1-M}=G(M-m),\qquad G(j)=8j-10+6\cdot3^{-j} .
\end{equation}
The function $G$ decides everything:
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
$j$&$-3$&$-2$&$-1$&$0$&$1$&$2$&$3$\\\midrule
$G(j)$&$128$&$28$&$0$&$-4$&$0$&$6\frac23$&$14\frac29$\\\bottomrule
\end{tabular}
\end{center}
\begin{lemma}\label{l:G}
$G(0)=-4$, $G(1)=G(-1)=0$, and $G(j)>6$ for all integers $j$ with $|j|\ge2$.
\end{lemma}
\begin{proof}
$G$ is convex, because $3^{-j}$ is convex. $G(1)<G(2)$, so $G$ grows from $1$ on, and $G(j)\ge G(2)=6\frac23$ for $j\ge2$. $G(-1)<G(-2)$, so $G(j)\ge G(-2)=28$ for $j\le-2$.
\end{proof}

\paragraph{One more term, for the other orders.} With this table version (a) is proved. But if the labels are used in other orders, more inequalities are violated. So we replace $[BX]$ by a larger table that has the same values $\PhE=0$, $a=0$, $b=2$ in the given order, and that is large in the other orders:
\begin{equation}\label{e:tm}
\begin{aligned}
\mathbf g&=12\,\mathbf f+4\,[AD]+[BC]+[AC]+[BD]+[BX],\\
\mathbf t_m&=(4m+3)\,\mathbf f+2\,[AY]+3^m\,\mathbf g .
\end{aligned}
\end{equation}
These are the tables of Theorem~\ref{t:needed}.
\begin{center}\small
\begin{tabular}{@{}lcccccccc@{}}\toprule
&$\mathbf f$&$[AD]$&$[BC]$&$[AC]$&$[BD]$&$[BX]$&$[AY]$&$\mathbf g$\\\midrule
$\PhE$&$-2$&$4$&$4$&$2$&$2$&$0$&$0$&$-24+16+4+2+2+0=0$\\
$a$&$0$&$0$&$0$&$0$&$0$&$0$&$2$&$0$\\
$b$&$0$&$0$&$0$&$0$&$0$&$2$&$0$&$2$\\\bottomrule
\end{tabular}
\end{center}
(For instance for $[AD]$: $s=2$, $u=2$, $t=2$ and nothing else, so $\PhE=2+4-2=4$.) So \eqref{e:Gvalue} holds for $\mathbf t_m$ as well.

\subsection{Strong subadditivity for \texorpdfstring{$\mathbf f$}{f}}\label{ss:ssaf}

First we reduce the many instances of strong subadditivity to a short list.
\begin{lemma}[compare \cite{BFF}, Section 2]\label{l:elementary}
A table satisfies all instances of strong subadditivity and weak monotonicity if and only if $I(i{:}j|K)\ge0$ for all pairs of different labels $i,j$ and all sets $K$ of at most two of the other four labels.
\end{lemma}
\begin{proof}
\begin{steps}
\item Every $I(U{:}V|W)$ is a sum of terms $I(i{:}j|K)$ with single labels $i\in U$, $j\in V$.
\why{Apply the chain rule \ru{EN2} until both sides are single labels. It holds for tables, because its proof only adds and subtracts.}
\item If $K$ has three or four labels, then $I(i{:}j|K)=I(i{:}j|K')$, where $K'$ contains the labels outside $ijK$, and $K'$ has one or no label.
\why{The proof of \ru{EN5} uses only $f(J)=f(J^c)$.}
\item Weak monotonicity is strong subadditivity for a table with $f(J)=f(J^c)$.
\why{The proof of \ru{EN6}: $S(U|V)+S(U|W)=I(U{:}E|V)$, where $E$ contains all labels outside $UVW$.}
\item The table satisfies all instances if and only if $I(i{:}j|K)\ge0$ for all $K$ with at most two labels.
\whyend{Let $I(i{:}j|K)\ge0$ for all $K$ with at most two labels. By (2) this holds for all $K$. By (1) all instances of strong subadditivity hold, and by (3) all instances of weak monotonicity. The other direction: $I(i{:}j|K)\ge0$ is itself an instance of strong subadditivity.}
\end{steps}
\end{proof}

\begin{lemma}\label{l:fssa}
$\mathbf f$ and all tables $\mathbf t_m$ obey strong subadditivity and weak monotonicity.
\end{lemma}
\begin{proof}
\begin{steps}
\item \emph{$K$ is empty:} $I(i{:}j)=3+3-\mathbf f(ij)\ge0$.
\why{$\mathbf f(ij)$ is $4$ or $6$.}
\item \emph{$K=\{k\}$:} $I(i{:}j|k)=\mathbf f(ik)+\mathbf f(jk)-3-\mathbf f(ijk)\ge4+4-3-5=0$.
\why{Every pair has at least the value $4$, and every triple at most $5$.}
\item \emph{$K=\{k,l\}$:} $I(i{:}j|kl)=\mathbf f(ikl)+\mathbf f(jkl)-\mathbf f(kl)-\mathbf f(k'l')\ge0$, where $k',l'$ are the two labels outside $ijkl$.
\why{$kl$ and $k'l'$ are disjoint, so at most one of them is $XY$. If none of the two triples is exceptional, the value is at least $5+5-6-4=0$. Let one of them be exceptional, say $ikl$. Then $jkl$ is not, because $ACX$ and $BDY$ are disjoint. The pair $kl$ lies in $ikl$, and $k'l'$ lies in the complement of $ikl$, which is the other exceptional triple. So none of them is $XY$, and the value is $3+5-4-4=0$.}
\item $\mathbf t_m$ obeys both.
\whyend{It is a sum of $\mathbf f$ and tables of Bell pairs, with factors $\ge0$. Bell pairs are states. Use Lemma~\ref{l:elementary} for $\mathbf f$.}
\end{steps}
\end{proof}

\subsection{Proof for the given order}\label{ss:givenorder}

\begin{proof}[Proof of Theorem~\ref{t:needed}~\textup{(a)}]
\begin{steps}
\item $E_M(\mathbf t_m)=G(M-m)$ for all $M\ge1$.
\why{By the list after \eqref{e:tm}, $\PhE(\mathbf t_m)=-2(4m+3)$, $a(\mathbf t_m)=4$ and $b(\mathbf t_m)=2\cdot3^m$. This is \eqref{e:Gvalue}.}
\item $E_m(\mathbf t_m)=-4$, and $E_M(\mathbf t_m)\ge0$ for $M\ne m$.
\why{Lemma~\ref{l:G}.}
\item The claim holds.
\whyend{(2) and Lemma~\ref{l:fssa}.}
\end{steps}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:nolist}~\textup{(a)}]
Suppose that there is such a list: linear functions $l_1,\dots,l_k$ of the $31$ numbers and constants $c_1,\dots,c_k$, such that a table $t$ is in $\mathcal C$ if and only if $l_i(t)\ge c_i$ for all $i$.
\begin{steps}
\item $c_i\le0$ for every $i$, and $l_i(t)\ge0$ for every $t\in\mathcal C$.
\why{All inequalities that define $\mathcal C$ have no constant. So $0\in\mathcal C$, which gives $0\ge c_i$. And if $t\in\mathcal C$, then $\lambda t\in\mathcal C$ for every $\lambda>0$, so $\lambda\,l_i(t)\ge c_i$. For $\lambda\to\infty$ this is possible only if $l_i(t)\ge0$.}
\item For every $m$ there is an $i$ with $l_i(\mathbf t_m)<0$.
\why{$\mathbf t_m$ is not in $\mathcal C$. So $l_i(\mathbf t_m)<c_i\le0$ for some $i$.}
\item There are two numbers $m$ and $m'$ with $|m-m'|\ge2$ and the same $i$ in (2). So $l_i(\mathbf t_m+\mathbf t_{m'})<0$.
\why{There are infinitely many $m$ and only $k$ values of $i$. So one $i$ belongs to infinitely many $m$. The function $l_i$ is linear.}
\item But $\mathbf t_m+\mathbf t_{m'}\in\mathcal C$.
\why{All inequalities except those with $M=m$ and $M=m'$ hold for both tables, so they hold for the sum. For $M=m$ the value is $E_m(\mathbf t_m)+E_m(\mathbf t_{m'})=-4+G(m-m')>-4+6>0$ by Lemma~\ref{l:G}. For $M=m'$ it is the same with $m$ and $m'$ exchanged.}
\item (3) and (4) contradict (1). So there is no such list.
\whyend{(1) says that $l_i$ is $\ge0$ on $\mathcal C$.}
\end{steps}
\end{proof}
\emph{In words:} every table $\mathbf t_m$ has to be cut off by some inequality of the list. If one inequality cuts off two of the tables, it also cuts off their sum. But the sum of two tables is allowed if their numbers differ by at least $2$. So every inequality of the list can cut off at most two of the tables, with neighbouring numbers, and a finite list is not enough.

\subsection{Proof for all orders}\label{ss:allorders}

Now all $720$ orders are allowed, all partners, all groups $R$, all companions and all $M$. These are many inequalities, but two numbers are enough to control them.

\begin{proof}[Proof of Theorem~\ref{t:needed}~\textup{(b)}]
Put $\sigma=r+s$, $k=\Ip AB+\Ip CD$, $\Omega=\Ip XY+P+u+2t$, and
\[
\PhN=z+\sigma-2k+\Omega,\qquad\PhE=z+k-2\sigma+\Omega .
\]
By \eqref{e:cross} this $\PhE$ is the number of Section~\ref{ss:buildingblocks}, and $\PhN$ is the same for \eqref{NM}. They are also defined for another order of the labels; then all letters are replaced.
\begin{steps}
\item \emph{All choices of partners and groups.} The right side minus the left side of \eqref{e:general} is
\[
\Phi_*+\bigl(M-\tfrac12\bigr)\sum_{e\in R}\chi_e+\tfrac12\,3^{1-M}\sum_{e\in\Rbar}\chi_e ,
\]
where $\Phi_*$ is given by this list:
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcc@{}}\toprule
partners&$R=AB$ or $CD$&$R=AD$ or $BC$\\\midrule
all four as for \eqref{NM}&$\PhN$&$\frac13(2\PhN+\PhE)$\\
all four as for \eqref{EM}&$\frac13(\PhN+2\PhE)$&$\PhE$\\
mixed&$\frac13(2\PhN+\PhE)$&$\frac13(\PhN+2\PhE)$\\\bottomrule
\end{tabular}
\end{center}
\why{$\Phi_*=\Ip R{\Rbar}+\sigma+\Omega-\sum_e\Ip e{\tau_e}$. Here $\Ip R{\Rbar}$ is $z$ or, by \eqref{e:cross}, $z+k-\sigma$. The sum is $2k$, $2\sigma$ or $k+\sigma$ in the three lines. So the four entries that are not $\PhN$ or $\PhE$ are $z-k+\Omega=\frac13(2\PhN+\PhE)$ and $z-\sigma+\Omega=\frac13(\PhN+2\PhE)$.}
\item \emph{The table $\mathbf f$ in the $720$ orders.} $\PhN=\PhE=-2$ in the eight orders that map the pair $\{X,Y\}$ and the pair of triples $\{ACX,BDY\}$ to themselves. In all other orders $\PhN,\PhE\ge6$.
\why{After a change of the order the value $6$ stands at some pair, and the value $3$ stands at two triples that are complements of each other. Let $h_{ij}=1$ for this pair, $g_{ijk}=1$ for these triples, and $0$ for all other pairs and triples. In plain entropies (Section~\ref{ss:writtenfamily})
\begin{align*}
\PhE&=3[S(AD)+S(BC)]+2[S(AC)+S(BD)+S(AY)+S(BX)]-S(CX)-S(DY)-6S(XY)\\
&\quad+4S(ACX)+S(ABC)+S(ABD)-4[S(A)+S(B)]-2[S(C)+S(D)] .
\end{align*}
Insert $S(i)=3$, $S(ij)=4+2h_{ij}$ and $S(ijk)=5-2g_{ijk}$:
\begin{align*}
\PhE&=18-12h_{XY}+6(h_{AD}+h_{BC})+4(h_{AC}+h_{BD}+h_{AY}+h_{BX})-2(h_{CX}+h_{DY})\\*
&\quad-8g_{ACX}-2(g_{ABC}+g_{ABD}) .
\end{align*}
$\PhN$ has $h_{AB}+h_{CD}$ in the place of $h_{AD}+h_{BC}$. Exactly one $h$ is $1$, and at most one of these three $g$ is $1$. If $h_{XY}=0$, both numbers are at least $18-2-8=8$. If $h_{XY}=1$, then $X$ and $Y$ are in different special triples, as in $\mathbf f$. So $ABC$ is not special, because its complement $DXY$ contains both, and $ABD$ is not special either. Then both numbers are $6-8g_{ACX}$.}
\item \emph{Bell pairs.} $\PhN$ and $\PhE$ are $\ge0$ for all of them:
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}\toprule
&$AB,CD$&$AD,BC$&$AC,BD,CY,DX$&$XY$&$AX,AY,BX,BY,CX,DY$\\\midrule
$\PhN$&$4$&$10$&$2$&$6$&$0$\\
$\PhE$&$10$&$4$&$2$&$6$&$0$\\\bottomrule
\end{tabular}
\end{center}
\why{Lemma~\ref{l:bell}. For example for $CD$: $k=2$ and $t=4$, and $z,\sigma,\Ip XY,P,u$ are $0$. So $\PhN=-4+8$ and $\PhE=2+8$.}
\item \emph{In the $712$ other orders nothing is violated.}
\why{$\mathbf t_m$ is a sum of $\mathbf f$ and Bell pairs with factors $\ge0$. By (2) and (3) $\PhN,\PhE\ge0$, so by (1) every $\Phi_*\ge0$. And all $\chi_e\ge0$ by strong subadditivity.}
\item \emph{Four orders are left:} the given one, $A\leftrightarrow C$, $B\leftrightarrow D$, and both together.
\why{The eight orders in (2) are made from $A\leftrightarrow C$, $B\leftrightarrow D$ and the mirror $A\leftrightarrow B$, $C\leftrightarrow D$, $X\leftrightarrow Y$. The mirror maps the set of all inequalities of Theorem~\ref{t:general} to itself: it only exchanges the two rows. So an order and its mirror image give the same inequalities.}
\item \emph{The costs in these orders.} Let $U$ be one of $A,C$, and $V$ one of $B,D$. Among all divisions of the other four systems into companions, the one of Section~\ref{ss:twopair} has the smallest cost $\chi_{UV}$ on $\mathbf t_m$.
\why{On $\mathbf f$, $\chi_{UV}=2+2\mathbf f(U\Uh)-\mathbf f(\Uh)-\mathbf f(\Vh)$. This is $2+6-4-4=0$ for the companions of Section~\ref{ss:twopair}, because there $U\Uh$ is $ACX$. For all other divisions it is at least $2$: if $\Uh$ or $\Vh$ is empty, $2+6-0-4=4$; if one of them is a single label, $2+8-3-5=2$ (the triple that occurs contains $U$ and $V$, so it is not special, and no pair is $XY$); if one of them is $XY$, $2+10-6-4=2$; otherwise $2+10-4-4=4$. So on $\mathbf t_m$ another division costs at least $2(12q+4m+3)$. This is more than every cost in the list in (7).}
\item \emph{The numbers in the four orders.} Put $\nu=8m+6$.
\begin{center}\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lllcccc@{}}\toprule
order&$\PhN$&$\PhE$&$\chi_{AB}$&$\chi_{CD}$&$\chi_{AD}$&$\chi_{BC}$\\\midrule
as given&$30q-\nu$&$-\nu$&$12q+4$&$10q$&$4$&$2q$\\
$A\leftrightarrow C$&$4-\nu$&$30q+4-\nu$&$2q$&$4$&$10q$&$12q+4$\\
$B\leftrightarrow D$&$2q-\nu$&$32q-\nu$&$4$&$2q$&$12q+4$&$10q$\\
both&$32q+4-\nu$&$2q+4-\nu$&$10q$&$12q+4$&$2q$&$4$\\\bottomrule
\end{tabular}
\end{center}
\why{$\mathbf f$ gives $-2(12q+4m+3)=-24q-\nu$ to both $\PhN$ and $\PhE$, and nothing to the costs. The Bell pairs are $4q[AD]$, $q[BC]$, $q[AC]$, $q[BD]$, $q[BX]$, $2[AY]$ in the given order. After $A\leftrightarrow C$ they are $4q[CD]$, $q[AB]$, $q[AC]$, $q[BD]$, $q[BX]$, $2[CY]$, and so on. Use the numbers in (3). A Bell pair adds $2$ to $\chi_{UV}$ if it connects $U$ with a companion of $V$ or $V$ with a companion of $U$, see \eqref{e:chi}.}
\item \emph{Only the smaller one of $\PhN,\PhE$ matters.} The two mixed values $\frac13(2\PhN+\PhE)$ and $\frac13(\PhN+2\PhE)$ are at least $10q-\nu\ge16$.
\why{In each order one of the two numbers is at least $30q-\nu$, and the other one is at least $-\nu$. And $10\cdot3^m-8m-6$ is $16$ for $m=1$ and grows with $m$.}
\item \emph{The smaller one.} In the four orders it is $c_0-\nu$ with $c_0=0,\,4,\,2q,\,2q+4$. By (1) it belongs to the partners of \eqref{EM}, with the costs $\chi_{AD}$ and $\chi_{BC}$, if it is $\PhE$, and to those of \eqref{NM}, with $\chi_{AB}$ and $\chi_{CD}$, if it is $\PhN$. In each order one of these two costs is $4$ and the other one is $2q$. So the sums over the two groups are $8$ and $4q$.
\why{Read this off from the list in (7). Each cost occurs for two sites.}
\item \emph{If the group with the sum $8$ is $R$}, the value is $c_0-\nu+8(M-\frac12)+2q\,3^{1-M}=c_0+G(M-m)$. For $c_0\ge4$ it is $\ge0$. For $c_0=0$ it is the inequality \eqref{EM} itself, in the given order.
\why{$-\nu+8M-4=8(M-m)-10$ and $2q\,3^{1-M}=6\cdot3^{m-M}$. And $G\ge-4$ by Lemma~\ref{l:G}.}
\item \emph{If the group with the sum $4q$ is $R$:} for $M=1$ this is the same inequality as in (10), because both groups have the factor $\frac12$. For $M\ge2$ the value is at least $c_0-\nu+6q\ge4$.
\why{$(M-\frac12)4q\ge6q$, and $6\cdot3^m-8m-6$ is $4$ for $m=1$ and grows with $m$.}
\item The claim holds.
\whyend{By (4), (8), (10) and (11) the only violated inequality is \eqref{EM} with $M=m$, in the given order. (In the list of all inequalities it occurs several times: also in the mirrored order, and for $M=1$ with $R$ and $\Rbar$ exchanged.) Here the companions are those of Section~\ref{ss:twopair}. With another division all values are larger, by (6), and for $M=m$ the value grows by at least $\frac12\,3^{1-m}\cdot12\,q=18$. So with other companions this inequality is not violated either. Strong subadditivity and weak monotonicity hold by Lemma~\ref{l:fssa}, and they do not depend on the order.}
\end{steps}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:nolist}~\textup{(b)}]
It is the same as for (a). In step (4) use (b) of Theorem~\ref{t:needed}: $\mathbf t_m$ and $\mathbf t_{m'}$ obey all inequalities except \eqref{EM} with $M=m$ and $M=m'$ in the given order, and for these two the values of the sum are the same as in (a).
\end{proof}

\subsection{The second family}\label{ss:neededN}

For \eqref{NM} take
\begin{align*}
\mathbf g'&=12\,\mathbf f+4\,[CD]+[AB]+[AC]+[BD]+[AY]+[BX],\\
\mathbf t'_m&=(8m+10)\,\mathbf f+2\,[CY]+2\,[DX]+3^m\,\mathbf g' .
\end{align*}
In the given order $\mathbf t'_m$ has $\PhN=-16m-12$, $c=8$ and $a'=4q$. So the right side minus the left side of \eqref{NM} is
\[
-16m-12+8(2M-1)+4\cdot3^{m+1-M}=2\,G(M-m) .
\]
This is $-8$ for $M=m$ and $\ge0$ for all other $M$. So every member of the second family is needed, too, and Theorem~\ref{t:nolist}~(a) holds for it with the same proof.

\emph{All orders.} For $m\ge2$ version (b) holds as well. The proof is the same. In the four orders (as given, $A\leftrightarrow C$, $B\leftrightarrow D$, both) the smaller one of $\PhN,\PhE$ is $\PhN,\PhE,\PhE,\PhN$. It is $c_0-16m-12$ with $c_0=0,\ 2q-4,\ 2q-4,\ 4q-8$, and the two sums of costs are $16$ and $8q$. For $m\ge2$ the last three $c_0$ are at least $14$, so in these orders nothing is violated. For $m=1$ they are $2,2,4$, and $\mathbf t'_1$ violates three more inequalities with $M=1$, by $6$, $6$ and $4$. So for $m=1$ we take another table,
\[
\mathbf t''_1=25\,\mathbf f+4\,[AB]+4\,[CD]+[CY]+[DX]+2\,[AY]+2\,[BX] .
\]
In the $712$ other orders $\PhN$ and $\PhE$ are at least $6\cdot25$. In the four orders they are
\begin{center}\small
\begin{tabular}{@{}lccl@{}}\toprule
order&$\PhN$&$\PhE$&costs that belong to the smaller one\\\midrule
as given&$-14$&$34$&$c=4$, $\ a'=8$\\
$A\leftrightarrow C$&$36$&$-12$&$a=4$, $\ b=8$\\
$B\leftrightarrow D$&$36$&$-12$&$a=8$, $\ b=4$\\
both&$-10$&$38$&$c=8$, $\ a'=4$\\\bottomrule
\end{tabular}
\end{center}
(Another division into companions costs at least $2\cdot25$.) The two mixed values $\frac13(2\PhN+\PhE)$ and $\frac13(\PhN+2\PhE)$ are at least $2$. In the given order the right side minus the left side of \eqref{NM} is $-14+4(2M-1)+8\cdot3^{1-M}$. This is $-2$ for $M=1$, $\frac23$ for $M=2$, and larger for $M\ge3$. If the costs $4$ and $8$ change their roles, the value is the same for $M=1$ and larger for $M\ge2$. In the other three orders the smallest values are $0$, $0$ and $2$, at $M=1$. So $\mathbf t''_1$ violates only \eqref{NM} with $M=1$. Together: \emph{version (b) of Theorem~\ref{t:needed} holds for every member of the second family.}

\subsection{What this means, and what it does not mean}\label{ss:meaning}
\begin{itemize}[itemsep=3pt]
\item \emph{More inequalities do not help.} For every $m$ and in all $720$ orders $\mathbf t_m$ also obeys the bounds \eqref{F3} to \eqref{F6} with fixed factors, \eqref{G}, and the inequality of Berta, Fanizza and Fraser. In the eight orders in which $\mathbf f$ violates them, the right side minus the left side of each of them is at least $20\cdot3^m-8m-6\ge46$ on $\mathbf t_m$. (This is proved in Section~\ref{ss:neither}, in steps (2) to (6) and (8) of the proof of Proposition~\ref{p:tables}.)

The table $\mathbf t_m$ also obeys the four inequalities from which \eqref{F3} to \eqref{F6} are made, step (2) in the proof of \eqref{F3} and \eqref{e:exp1} to \eqref{e:exp3}, in all orders. They are linear. On $\mathbf f$ their right side minus their left side is $-2$ in the eight orders and at least $10$ in the others. (Insert $h_{ij}$ and $g_{ijk}$ as in step (2) of Section~\ref{ss:allorders}; the two special triples always divide the special pair.) For Bell pairs it is
\begin{center}\small
\begin{tabular}{@{}lcccccccc@{}}\toprule
&$AD$&$BC$&$AB$&$CD$&$AC,BD$&$CY,DX$&$XY$&all others\\\midrule
step (2) for \eqref{F3}&$12$&$16$&$10$&$16$&$2$&$8$&$10$&$0$\\
\eqref{e:exp1}&$16$&$8$&$14$&$22$&$2$&$8$&$10$&$0$\\
\eqref{e:exp2}&$12$&$12$&$10$&$18$&$2$&$6$&$6$&$0$\\
\eqref{e:exp3}&$18$&$18$&$4$&$8$&$2$&$8$&$10$&$0$\\\bottomrule
\end{tabular}
\end{center}
So on $\mathbf t_m$ it is at least $12\cdot3^m-8m-6\ge22$ in the eight orders. (The smallest value is that of \eqref{e:exp3} after $B\leftrightarrow D$.) In the other $712$ orders no piece gives a negative number.

And $\mathbf t_m$ obeys the bounds \eqref{e:noRbar} without the costs of $\Rbar$, for all choices, all $M$ and in all orders. Their right side minus their left side is $\Phi_*+(M-\frac12)\chi_R+\eta_M\bigl[u+t+\frac M2\chi_R\bigr]$, with $\Phi_*$ from step (1) in Section~\ref{ss:allorders}. By the steps (4), (5) and (8) there, only four orders and the smaller one of $\PhN$ and $\PhE$ have to be examined. In each of these orders $5\cdot3^m$ pairs stand at $AD$, $BC$, $AB$ or $CD$. Each of them has $u+t=4$, and all other pieces have $0$. So $u+t=20\cdot3^m$. By step (9) $\chi_R$ is $8$ or $4\cdot3^m$. If $\chi_R=8$, then the value is larger than $8j-10+40\cdot3^{-j}$ with $j=M-m$, because $\eta_M>2\cdot3^{-M}$. This is larger than $10$ for every integer $j$. If $\chi_R=4\cdot3^m$, then the value is at least $24\cdot3^m-8m-6$ for $M=1$ and at least $6\cdot3^m-8m-6\ge4$ for $M\ge2$. (Another division into companions only makes the costs larger.)

So even with all these inequalities together the member $M=m$ is needed. And no finite list of linear inequalities describes the region of all of them together. The proof of Theorem~\ref{t:nolist} remains the same, because each of these inequalities holds for the sum of two tables if it holds for both.

The tables of Section~\ref{ss:neededN} obey all these inequalities, too. So every member of the second family is needed in the same sense. \emph{For \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF}:} in the four orders $5\cdot3^m$ pairs of $\mathbf t'_m$ and $8$ pairs of $\mathbf t''_1$ stand at $AD$, $BC$, $AB$ or $CD$, where each of the six values is at least $11$. So the values are at least $31\cdot3^m-16m-20>0$ and $88-50$. \emph{For the four inequalities behind them:} in the four orders the smallest value for $\mathbf t'_m$ with $m\ge2$ is that of \eqref{e:exp3} in the given order, $16\cdot3^m-16m+12$, and for $\mathbf t''_1$ it is $64-50$. \emph{For \eqref{e:noRbar}:} in these orders $u+t$ is $20\cdot3^m$ for $\mathbf t'_m$ and $32$ for $\mathbf t''_1$. For $\mathbf t'_m$ the value is more than $16j-20+40\cdot3^{-j}>9$ if $\chi_R=16$, and at least $12\cdot3^m-16m-12\ge8$ if $\chi_R=8\cdot3^m$. For $\mathbf t''_1$ it is at least $6$.
\item \emph{A stronger inequality may exist.} All statements of this section are about the inequalities that are named here. One new inequality could imply all members at once. Then $M$ would be a parameter of the proof and not a property of the entropies.
\item \emph{This is not a statement about states.} No table $\mathbf t_m$ belongs to a state, or to a limit of states; this is what the theorem \eqref{EM} says. We do not know whether the closure of the set of entropies of all states of five systems is a polyhedron. (For eight or more systems it is not, see \cite{OKeefe} and Section~\ref{ss:otherwork}.) And we know no state that violates \eqref{EM} without the terms with $a$ and $b$. So no known state tests the factors $2M-1$ and $3^{1-M}$. (For a Bell pair between $B$ and $X$ the right side minus the left side is only $2\cdot3^{1-M}$, but there $a=0$.)
\end{itemize}

\section{A check through a third system}\label{s:third}

From here on we go back to the original question, the excess $r+s-z$. In this section and the next two we look for bounds that contain only $\Ip XY$, $u$, $P$ and $t$, each with a fixed factor. So the costs $a$, $b$, $c$ and $a'$ must not appear in the result. This section prepares one more check for this purpose.

\subsection{The problem with the costs, and the idea}\label{ss:thirdidea}

\paragraph{One of the four costs is harmless.} The cost $c=\Ipc C{BY}D+\Ipc D{AX}C$ of the pair $CD$ is at most $P+t$ for every state. We shall prove this in Lemma~\ref{l:threeids}. So a pair check of $C$ and $D$ can be paid with terms that are in the result anyway.

\paragraph{The other ones are not.} $a$, $b$ and $a'$ cannot be paid with the terms of the result. For a Bell pair between $A$ and $Y$ all four terms of the result, $\Ip XY$, $u$, $P$ and $t$, are $0$, but $a=a'=2$. For a Bell pair between $B$ and $X$ they are $0$, too, but $b=a'=2$. Other companions do not help. In a pair check of $A$ and $D$ the system $Y$ is a companion of $D$ or of $A$. In the first case the cost is $2$ for the Bell pair $AY$, and in the second case for the Bell pair $DY$. For $B$ and $C$ use $X$ and the Bell pairs $BX$ and $CX$ in the same way, and for $A$ and $B$ the Bell pairs $AX$ and $BX$. For all these Bell pairs the four terms are $0$ (Section~\ref{ss:bell}). So no pair check in which $A$ or $B$ takes part has a cost that we can pay. But the kept group $R$ must contain one site of each row. If the partners of $A$ and $B$ cannot be kept, then $R=CD$ is the only choice, and this is too little for the best factors that we know.

\paragraph{The idea.} Let $B$ have a partner of type $C$. We do not compare $B$ with the partner directly. First we make from $B$ a new register $D_5$ that behaves like $D$, with a twin $D_6$, in the same way in which registers were made from $X$. (The names $D_3$ and $D_4$ are needed in Section~\ref{s:fixed456}.) Then we compare $D_5$ with the partner, by the pair check of $D$ and $C$. This check has the harmless cost $c$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 reg/.style={draw=prepc,fill=prepc!7,circle,minimum size=.8cm,inner sep=0pt},
 old/.style={draw=black!60,fill=black!4,circle,minimum size=.8cm,inner sep=0pt},
 keep/.style={draw=testc,line width=.9pt}]
\node[old] (B) at (0,0) {$B$}; \node[reg] (D) at (5.6,0) {$D_5$}; \node[reg] (C) at (11.6,0) {$C_1$};
\draw[flow,prepc] (B)--(D) node[midway,above,font=\footnotesize] {made from $B$, price $\Ipc CDB$};
\draw[keep] (D)--(C) node[midway,above,font=\footnotesize] {pair check of $D$ and $C$, cost $c$};
\end{tikzpicture}
\end{center}
What do we lose? The preparation has a price. And the gain is now what $D$ and $C$ know about each other, $\Ip CD$, and not $\Ip BC$.

\subsection{The lemma}\label{ss:thirdlemma}

\begin{lemma}[check through a third system]\label{l:third}
Let $U$, $V$, $G$ be three disjoint blocks. Let $T$ be a pair check of $G$ with a partner of type $V$ (Lemma~\ref{l:pair}), and $\delta,\delta'$ its costs. Let $\Wp UG$ be the preparation that makes from $U$ a register $G_1$ of type $G$ with a twin $G_2$ (Definition~\ref{d:W}). Put
\[
\widetilde T=T\,\Wp UG ,
\]
where $T$ acts on the register $G_1$ and on the partner. The outputs $U$, $G_2$ and the output of $T$ on the side of $G_1$ belong to the side of the site. The output of $T$ on the side of the partner belongs to the side of the partner. Then $\widetilde T$ is a check of the site $U$ with a partner of type $V$, with
\[
\text{the price }\ \Ipc GVU,\qquad\text{the gain }\ \Ip GV,\qquad\text{and the costs }\ \delta,\ \delta' .
\]
\end{lemma}
\emph{In words:} the price is what $G$ and $V$ share beyond what the site knows. This is the usual price of a preparation. The gain and the costs are those of the pair $GV$. The price is paid in the success probability, and the costs are paid across the cut.
\begin{proof}
Write $W=\Wp UG$. Let $T=\sum_kF_k\otimes H_k$ be the decomposition of $T$ in Lemma~\ref{l:pair}, with $F_k$ on $G_1$ and $H_k$ on the partner.
\begin{steps}
\item \emph{Price:} $\widetilde T^\dagger\widetilde T=W^\dagger\,(T^\dagger T)\,W\in\Lc{UV}{\Ipc GVU}$.
\why{$T^\dagger T\in\Lc{GV}0$ (Lemma~\ref{l:pair}). Together with the identity on $U$ it is in $\Lc{UGV}0$ (\ru{EX7}; the identity has the exponent $0$). Now use \ru{PR3} with $U,G,V$ in the places of $X,B,L$.}
\item \emph{Gain:} $\Tr_V[\widetilde T^\dagger\widetilde T]\lel2^{n(\Sp V-\Ip GV)}\,\one_U$.
\why{$W$ does not act on the partner, so $\Tr_V[\widetilde T^\dagger\widetilde T]=W^\dagger\,\Tr_V[T^\dagger T]\,W$ (\ru{PT2}). By \ru{KC2} for $T$ the operator in the middle is $\lel2^{n(\Sp V-\Ip GV)}\,\one$. And $W^\dagger W\le\one$ (\ru{PR1}).}
\item \emph{The decomposition.} $\widetilde T=\sum_k(F_kW)\otimes H_k$.
\why{$W$ acts on the side of the site only. Here $F_kW$ is an operator from $U$ to all outputs on the side of the site: first $W$ makes $U,G_1,G_2$ from $U$, and then $F_k$ acts on $G_1$.}
\item \emph{First cost:} $c(\widetilde T)\le c(T)\lel2^{n\delta}$.
\why{$\sum_kF_kWW^\dagger F_k^\dagger\le\sum_kF_kF_k^\dagger$, because $WW^\dagger\le\one$ (\ru{LA3}, \ru{LA1}). The sum with $H_kH_k^\dagger$ does not change.}
\item \emph{Second cost:} $c(\widetilde T^\dagger)\le c(T^\dagger)\lel2^{n\delta'}$.
\whyend{$\sum_kW^\dagger F_k^\dagger F_kW=W^\dagger\bigl(\sum_kF_k^\dagger F_k\bigr)W\le\bignorm{\sum_kF_k^\dagger F_k}\,W^\dagger W\le\bignorm{\sum_kF_k^\dagger F_k}\,\one$ (\ru{LA1}, \ru{PR1}).}
\end{steps}
\end{proof}

\begin{watch}
\emph{The third system must be different from the type of the partner.} In the lemma $G$ and $V$ are disjoint blocks. This is used twice. There is a pair check only for two disjoint blocks. And in step (1) the operator $T^\dagger T$ is put on the state $\Psi$, with the new register read as $G$ and the partner read as $V$. One could be tempted to take a block $G$ that contains $V$, for example $G=CD$ for a partner of type $C$. Then $C$ would have to play both roles at once, and this is not possible. The formula for the price shows it, too: with $CD$ in the place of the union $GV$ it gives $\Spc CB$ for the site $B$, and this is $-1$ if $B$ and $C$ share a Bell pair. A negative price would mean that the check succeeds more often than always.
\end{watch}

\paragraph{Which ones do we use?} Four of them, all with the pair $CD$ and the companions of Section~\ref{ss:twopair}:
\begin{center}\small
\begin{tabular}{@{}llllll@{}}\toprule
site&partner of type&through&price&gain&cost\\\midrule
$B$&$C$&$D_5$&$y_B=\Ipc CDB$&$\Ip CD$&$c$\\
$A$&$D$&$C_5$&$y_A=\Ipc CDA$&$\Ip CD$&$c$\\
$C$&$D$&directly&$0$&$\Ip CD$&$c$\\
$D$&$C$&directly&$0$&$\Ip CD$&$c$\\\bottomrule
\end{tabular}
\end{center}
From now on
\begin{equation}\label{e:y}
y_A=\Ipc CDA,\qquad y_B=\Ipc CDB .
\end{equation}
The mirror exchanges $y_A$ and $y_B$. In words: $y_B$ is what $C$ and $D$ share beyond what $B$ knows.

\begin{numbers}
One copy. In both examples $y_A=y_B=0$: every site knows the bit. From $B$ a copy $D_5$ of the bit is made, and then $D_5$ is compared with the partner $C_1$. This is the same as to compare $B$ with $C_1$.

\emph{A Bell pair between $C$ and $D$}, all other systems empty: $y_B=2$ and $\Ip CD=2$. $B$ knows nothing. So $D_5$ is a completely random qubit, and it is found in a Bell pair with a given partner with probability $\frac14=2^{-2}$. This is the price.
\end{numbers}

\section{Fixed factors: proof of (F3)}\label{s:f3}

In this section we prove
\begin{mainbox}
\[
2\max\{r,s\}-z\ \le\ \Ip XY+u+4P+6t .\tag{F3}
\]
\end{mainbox}
It is enough to prove $2s-z\le\Ip XY+u+4P+6t$. The mirror of this is the same with $2r$ on the left side, because the mirror exchanges $r$ and $s$ and leaves the other numbers as they are.

\subsection{The choice}\label{ss:f3choice}

The registers are the same as in Section~\ref{s:four}: $B_1$ and $D_1$ in row $X$, $A_1$ and $C_1$ in row $Y$. But now two partners are kept and two are dropped:
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}\toprule
site&partner&check&price&gain&cost&group\\\midrule
$C$&$D_1$&pair check&$0$&$\Ip CD$&$c$&$R$, kept\\
$B$&$C_1$&pair check through $D_5$&$y_B$&$\Ip CD$&$c$&$R$, kept\\
$A$&$B_1$&direct check&$0$&$\Ip AB$&&$\Rbar$, dropped\\
$D$&$A_1$&direct check&$0$&$\Ip AD=s$&&$\Rbar$, dropped\\\bottomrule
\end{tabular}
\end{center}
So $R=BC$ and $\Rbar=AD$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 reg/.style={draw=prepc,fill=prepc!7,circle,minimum size=.74cm,inner sep=0pt},
 old/.style={draw=black!60,fill=black!4,circle,minimum size=.74cm,inner sep=0pt},
 ask/.style={draw=testc,line width=.9pt,densely dashed},
 keep/.style={draw=testc,line width=.9pt}]
\node[old] (X) at (0,0) {$X$}; \node[reg] (B1) at (2.5,0) {$B_1$}; \node[reg] (D1) at (5.0,0) {$D_1$};
\node[old] (A) at (2.5,-1.3) {$A$}; \node[old] (C) at (5.0,-1.3) {$C$};
\draw[flow,prepc] (X)--(B1); \draw[flow,prepc] (B1)--(D1);
\draw[ask] (B1)--(A) node[midway,right] {$\Ip AB$}; \draw[keep] (D1)--(C) node[midway,right] {$\Ip CD$};
\node[old] (Y) at (7.3,0) {$Y$}; \node[reg] (A1) at (9.8,0) {$A_1$}; \node[reg] (C1) at (12.3,0) {$C_1$};
\node[old] (D) at (9.8,-1.3) {$D$}; \node[reg] (Dp) at (12.3,-1.3) {$D_5$}; \node[old] (B) at (14.8,-1.3) {$B$};
\draw[flow,prepc] (Y)--(A1); \draw[flow,prepc] (A1)--(C1); \draw[flow,prepc] (B)--(Dp) node[midway,above,font=\footnotesize] {price $y_B$};
\draw[ask] (A1)--(D) node[midway,right] {$s$}; \draw[keep] (C1)--(Dp) node[midway,right] {$\Ip CD$};
\end{tikzpicture}
\caption{The experiment for \eqref{F3}. Grey: original systems. Green: new registers; an arrow means ``is made from''. Full lines: pair checks, whose partners are kept; both have the cost $c$. Dashed lines: direct checks, whose partners are thrown away. At each line stands its gain.}
\label{f:f3}
\end{figure}

\emph{Why this choice?} The gains of dropped partners count twice; this is shown in the next subsection. So we want one of them to be $s$, because $2s$ is on the left side of \eqref{F3}. That is the check of $D$ with $A_1$. Then $C_1$ is left for $B$. The direct comparison of $B$ and $C_1$ would have the cost $b$, which we cannot pay. With the detour through $D_5$ the cost is $c$.

\subsection{One use of strong subadditivity with two dropped partners}\label{ss:oneuse}

The next proposition is the counterpart of Theorem~\ref{t:four}. We state it for a general choice, because it will be used three times.

\begin{proposition}[two kept and two dropped partners]\label{p:dropped}
Choose the partners and the groups as in Section~\ref{ss:fourstatement}. Let each site of $R$ be checked by a check with the price $x_e$, the gain $g_e$ and the cost $\chi_e$ (Definition~\ref{d:check}). Let each site $e$ of $\Rbar$ be checked with its partner by the direct check, and put $g_e=\Ip e{\tau_e}$. Then
\begin{equation}\label{e:dropped}
\sum_{e\in R}g_e+2\sum_{e\in\Rbar}g_e\ \le\ \Ip R{\Rbar}+\Ip XY+2\,(r+s+P)+u+3t+\sum_{e\in R}\chi_e+3\sum_{e\in R}x_e .
\end{equation}
\end{proposition}
\emph{What is different from Theorem~\ref{t:four}?} The gains of the dropped partners are counted twice, and their costs do not appear. But strong subadditivity is used only once, and the success exponent is paid three times.

\paragraph{The short vector.} Let $v_3=(E_e\otimes E_f)\,v_2$ be the vector after the two direct checks; $e,f$ are the two sites of $\Rbar$, and $E_e$ is the projection $E_{e\tau_e}$ for the site $e$ and its partner. Then let $w=\bigl(\bigotimes_{d\in R}T_d\bigr)\,v_3$ with the two checks of $R$. The direct checks are made first. In the first entropy only the last operations have to be paid (Section~\ref{ss:repeatidea}), so we have to know how long $v_3$ is. It turns out that it is often very short, and this gives back a large part of the payment.

\begin{lemma}[short vector]\label{l:short}
$\norm{v_3}^2\lel2^{-n\lambda}$ with
\[
\lambda=\sum_{e\in\Rbar}g_e-\bigl[\Ip X{DY}+\Ip Y{CX}\bigr]=\sum_{e\in\Rbar}g_e-(r+s+P)+u .
\]
\end{lemma}
\emph{The idea.} Suppose first that the two partners were completely random. For a given state of the site $e$ the direct check accepts only the part $2^{-ng_e}$ of all states of its partner. So both checks together would succeed with probability $2^{-n\sum g_e}$. The true registers are better, because $X$ and $Y$ know something. By \ru{RR1} they are better by at most the factor $2^{n[\Ip X{DY}+\Ip Y{CX}]}$. The product is $2^{-n\lambda}$.
\begin{proof}
\begin{steps}
\item $\norm{v_3}^2=\Tr\bigl[(E_e\otimes E_f)\,(v_2)_{ABCD\,K_{\Rbar}}\bigr]$.
\why{$E_e\otimes E_f$ is a projection (\ru{JP1}), so $\norm{v_3}^2=\bra{v_2}E_e\otimes E_f\ket{v_2}$. Use \ru{VE1}.}
\item $(v_2)_{ABCD\,K_{\Rbar}}\le2^{n(-h_X-h_Y+\Sp A+\Sp B-\sum_{e\in\Rbar}\Sp{\tau_e})}\;(v_0)_{ABCD}\otimes\one_{K_{\Rbar}}$.
\why{Take the trace over the partners of $R$ in \ru{RR2} (\ru{PT1}), and use the first line of \ru{RR3} for $K=K_{\Rbar}$ (\ru{LA5}).}
\item $\Tr\bigl[(E_e\otimes E_f)\,\bigl((v_0)_{ABCD}\otimes\one\bigr)\bigr]\lel2^{n\sum_{e\in\Rbar}(\Sp{\tau_e}-g_e)}$.
\why{Take the trace over the two partners first (\ru{PT1}, \ru{PT2}, \ru{PT6}): $\Tr_{k_e}E_e\lel2^{n(\Sp{\tau_e}-g_e)}\,\one$ by Lemma~\ref{l:direct}. What is left is $\Tr(v_0)_{ABCD}=\norm{v_0}^2\le1$ (\ru{VE1}, \ru{ST1}).}
\item The claim holds.
\whyend{Insert (2) in (1) (\ru{LA4}) and then (3). The terms with $\Sp{\tau_e}$ cancel. By \eqref{e:hsum}, $-h_X-h_Y+\Sp A+\Sp B=\Ip X{DY}+\Ip Y{CX}$. The second form of $\lambda$ is Lemma~\ref{l:envrow}.}
\end{steps}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:dropped}]
Let $p=\norm w^2$, $\ell=\frac1n\log\frac1p$ and $\xi=\frac1p\proj w$, and let $T_R$ be the product of the two checks of $R$.
\begin{steps}
\item For every $\theta>0$ and all large $n$: $\ \ell\le u+t+\sum_{e\in R}x_e+\theta$.
\why{Proposition~\ref{p:success}. The direct checks have the price $0$ and $E_e^\dagger E_e=E_e$ (Lemma~\ref{l:direct}).}
\item \emph{First entropy:} $\frac1n\Sx{R'K'_R}\le\Sp R+\sum_{e\in R}(\Sp{\tau_e}-g_e)+\ell-\lambda+o(1)$.
\why{$\Pi_Rv_3=v_3$, because $\Pi_Rv_2=v_2$ (\ru{ST4}) and the direct checks act on other systems. So the matrix of $w=T_R\Pi_Rv_3$ for the cut $R'K'_R\,|\,$rest is $T_R\Pi_R$ times the matrix of $v_3$ (\ru{VE4}~(a)), and its trace norm is at most $\norm{T_R\Pi_R}_2\,\norm{v_3}$ (\ru{VE7}). By \ru{ES1} the entropy is at most $\log\norm{T_R\Pi_R}_2^2+\log\norm{v_3}^2+\log\frac1p$. Here $\norm{T_R\Pi_R}_2^2=\Tr[\Pi_RT_R^\dagger T_R]$ is $\Tr G_R$, which was bounded in step (4) of the proof of Proposition~\ref{p:first}. And $\log\norm{v_3}^2\le-n\lambda+o(n)$ by Lemma~\ref{l:short}.}
\item \emph{Second entropy:} $-\frac1n\Sx{K'_R}\le\Ip XY-\sum_{e\in R}\Sp{\tau_e}+\sum_{e\in R}\delta_e+\ell+o(1)$.
\why{$(v_3)_{K_R}\le(v_2)_{K_R}$, because the direct checks are contractions on other systems (\ru{VE2}). \ru{RR3} bounds $(v_2)_{K_R}$. Each of the two checks of $R$ multiplies the largest eigenvalue by at most $c(T_e)\lel2^{n\delta_e}$ (\ru{CR1}, \ru{KC3}). Then use \ru{ES2}.}
\item \emph{Third entropy:} $-\frac1n\Sxc{R'}{\Rbar K'_R}\le\Sp{\Rbar}-\Sp{ABCD}-\lambda+\sum_{e\in R}\delta'_e+\ell+o(1)$.
\why{Proposition~\ref{p:third} with $C_e=T_e$ for $e\in R$, $C_e=E_e$ for $e\in\Rbar$ and $\Lambda=\one$. By the definition of $\lambda$ the square bracket minus $\sum_{\Rbar}g_e$ is $-\lambda$.}
\item $0\le\Ip R{\Rbar}+\Ip XY-\sum_{e\in R}g_e+\sum_{e\in R}\chi_e+3\,\ell-2\lambda+o(1)$.
\why{Strong subadditivity (\ru{EN3}) for $\xi$: $0\le\Ixc{R'}{\Rbar}{K'_R}=\Sx{R'K'_R}-\Sx{K'_R}-\Sxc{R'}{\Rbar K'_R}$. Insert (2), (3) and (4).}
\item The claim holds.
\whyend{Insert (1) in (5), let $n\to\infty$ and then $\theta\to0$. Insert $2\lambda=2\sum_{\Rbar}g_e-2(r+s+P)+2u$. For $u$: $3-2=1$.}
\end{steps}
\end{proof}
\emph{The same number $\lambda$ helps twice.} If $X$ knows little, the registers are mostly guesses. Then the environment is random (third entropy), and most wrong guesses are gone already before the last two checks are made (first entropy). So two of the three payments of $u$ come back.

\begin{numbers}
One copy, for the choice of Section~\ref{ss:f3choice}. Example 1: $\lambda=1+1-2=0$, and \eqref{e:dropped} reads $2+4\le1+1+2\cdot2+0=6$. Example 2: $\lambda=1+1-1=1$: the guess $B_1$ is tested in the direct check of $A$, and $\norm{v_3}^2=\frac12$. \eqref{e:dropped} reads $2+4\le1+0+4+1=6$. Both are equalities.
\end{numbers}

\subsection{Three identities}\label{ss:threeids}

\begin{lemma}\label{l:threeids}
For every pure state on $ABCDXY$, with $y_A=\Ipc CDA$ and $y_B=\Ipc CDB$,
\begin{align}
c&=P+t-(y_A+y_B)-\bigl[\Ipc XYA+\Ipc XYB\bigr]-2\,\Ipc AB{CD},\label{e:id1}\\
\Ip AB+\Ip CD&=r+s-t+(y_A+y_B)+\Ipc AB{CD}+\Ipc CD{AB},\label{e:id2}\\
2\,\Ip CD&=r+s-t+2(y_A+y_B)-\bigl[\Ipc ABC+\Ipc ABD\bigr]+2\,\Ipc AB{CD}.\label{e:id3}
\end{align}
In particular $c\le P+t-(y_A+y_B)\le P+t$.
\end{lemma}
\emph{In words.} \eqref{e:id1}: the cost $c$ can be paid with $P$ and $t$, and $y_A+y_B$ is even left over. \eqref{e:id2}: if $t$ is small, then $\Ip CD$ and $\Ip AB$ together are at least about as large as $r+s$. (They can be larger: for a Bell pair between $A$ and $B$ their sum is $2$, but $t=r=s=0$.) \eqref{e:id3}: if $P$ is small as well, then already $2\,\Ip CD$ is at least about as large as $r+s$. So an upper bound for the information of the pairs $CD$ and $AB$ gives an upper bound for $r+s$.

In the tables of the proof we write $S$ for $S_\psi$.
\begin{proof}
\proofpart{The first identity.}
\begin{steps}
\item \eqref{e:id1} holds.
\why{Bring all terms with a minus sign to the other side. Then both sides are sums of entropies. By purity (\ru{EN1}) $S(BDY)=S(ACX)$, $S(BDXY)=S(AC)$, $S(ACXY)=S(BD)$, $S(BCDY)=S(AX)$ and $S(ACDX)=S(BY)$ on the left, and $S(AXY)=S(BCD)$ and $S(BXY)=S(ACD)$ on the right.}
\begin{center}\small
\begin{tabular}{@{}l@{\quad}l@{}}\toprule
$\Ipc ABC$&$S(AC)+S(BC)-S(C)-S(ABC)$\\
$\Ipc ABD$&$S(AD)+S(BD)-S(D)-S(ABD)$\\
$\Ipc X{DY}B$&$S(BX)+S(ACX)-S(B)-S(AC)$\\
$\Ipc Y{CX}A$&$S(AY)+S(ACX)-S(A)-S(BD)$\\
$\Ipc D{AC}B$&$S(BD)+S(ABC)-S(B)-S(ABCD)$\\
$\Ipc C{BD}A$&$S(AC)+S(ABD)-S(A)-S(ABCD)$\\
$-\Ipc C{BY}D$&$-S(CD)-S(ACX)+S(D)+S(AX)$\\
$-\Ipc D{AX}C$&$-S(CD)-S(ACX)+S(C)+S(BY)$\\\midrule
sum, $P+t-c$&$S(AC)+S(BD)+S(BC)+S(AD)+S(AX)+S(AY)+S(BX)+S(BY)$\\
&$-2S(A)-2S(B)-2S(CD)-2S(ABCD)$\\\midrule
$\Ipc CDA$&$S(AC)+S(AD)-S(A)-S(ACD)$\\
$\Ipc CDB$&$S(BC)+S(BD)-S(B)-S(BCD)$\\
$\Ipc XYA$&$S(AX)+S(AY)-S(A)-S(BCD)$\\
$\Ipc XYB$&$S(BX)+S(BY)-S(B)-S(ACD)$\\
$2\,\Ipc AB{CD}$&$2S(ACD)+2S(BCD)-2S(CD)-2S(ABCD)$\\\midrule
sum&$S(AC)+S(AD)+S(BC)+S(BD)+S(AX)+S(AY)+S(BX)+S(BY)$\\
&$-2S(A)-2S(B)-2S(CD)-2S(ABCD)$\\\bottomrule
\end{tabular}
\end{center}
{\small\color{whyc}In the first sum $S(C)$, $S(D)$, $S(ABC)$, $S(ABD)$ and $S(ACX)$ cancel, and of $S(AC)$ and $S(BD)$ one term each is left. In the second sum $S(ACD)$ and $S(BCD)$ cancel. The two sums are equal.\par}
\item $c\le P+t-(y_A+y_B)\le P+t$.
\why{The terms that are left out are $\ge0$ by \ru{EN3}.}
\end{steps}
\proofpart{The third identity.}
\begin{steps}[resume]
\item $\Ip CD+\Ipc BCD=r+y_B$ and $\Ip CD+\Ipc ADC=s+y_A$.
\why{Chain rule \ru{EN2}, each information in two ways: both sides of the first equation are $\Ip C{BD}$, and both sides of the second one are $\Ip D{AC}$.}
\item $\Ipc BCD=\Ipc ABD+\Ipc C{BD}A-y_A-\Ipc AB{CD}$.
\why{Chain rule \ru{EN2}: $\Ipc B{AC}D$ is $\Ipc BCD+\Ipc AB{CD}$, and it is also $\Ipc ABD+\Ipc BC{AD}$. And $\Ipc C{BD}A=y_A+\Ipc BC{AD}$. Eliminate $\Ipc BC{AD}$.}
\item $\Ipc ADC=\Ipc ABC+\Ipc D{AC}B-y_B-\Ipc AB{CD}$.
\why{The mirror of (4).}
\item \eqref{e:id3} holds.
\why{Add the two equations in (3) and insert (4) and (5). The sum $\Ipc C{BD}A+\Ipc D{AC}B$ is $t$.}
\end{steps}
\proofpart{The second identity.}
\begin{steps}[resume]
\item $2\,\Ip AB=r+s-t+\bigl[\Ipc ABC+\Ipc ABD\bigr]+2\,\Ipc CD{AB}$.
\why{Chain rule \ru{EN2}: $\Ip B{AC}$ is $\Ip AB+\Ipc BCA$, and it is also $r+\Ipc ABC$. And $\Ipc C{BD}A=\Ipc BCA+\Ipc CD{AB}$. So $\Ip AB=r+\Ipc ABC-\Ipc C{BD}A+\Ipc CD{AB}$. Add the mirror image.}
\item \eqref{e:id2} holds.
\whyend{This is half of \eqref{e:id3} plus half of (7).}
\end{steps}
\end{proof}

\begin{numbers}
In both examples $P$, $t$, $c$ and all conditional informations on the right sides are $0$. \eqref{e:id2} reads $1+1=1+1$, and \eqref{e:id3} reads $2=2$.
\end{numbers}

\subsection{The proof}\label{ss:f3proof}

\begin{proof}[Proof of \eqref{F3}]
\begin{steps}
\item $2\,\Ip CD+2\,\Ip AB+2s\le\Ip{AD}{BC}+\Ip XY+2(r+s+P)+u+3t+2c+3y_B$.
\why{Proposition~\ref{p:dropped} for the choice of Section~\ref{ss:f3choice}. The checks of $R=BC$ have the gain $\Ip CD$ and the cost $c$ each, and the prices $0$ and $y_B$ (Lemma~\ref{l:third}). The gains of the two direct checks are $\Ip AB$ and $s$.}
\item $\Ip AB+\Ip CD+2s\le z+r+s+\Ip XY+2P+u+3t+2c+3y_B$.
\why{Insert $\Ip{AD}{BC}=z+\Ip AB+\Ip CD-(r+s)$ from \eqref{e:cross}.}
\item $\Ip AB+\Ip CD\ge r+s-t+y_A+y_B$.
\why{\eqref{e:id2}. Two terms that are $\ge0$ are left out.}
\item $2c\le2P+2t-2(y_A+y_B)$.
\why{Lemma~\ref{l:threeids}.}
\item $2s-z\le\Ip XY+u+4P+6t-3y_A$.
\why{Insert (3) and (4) in (2). The terms $r+s$ cancel. For $P$: $2+2=4$. For $t$: $3+2+1=6$. For $y_B$: $3-2-1=0$. \emph{The price of the detour is paid back exactly.} For $y_A$: $-2-1=-3$.}
\item $2s-z\le\Ip XY+u+4P+6t$.
\why{$y_A\ge0$ by \ru{EN3}.}
\item $2r-z\le\Ip XY+u+4P+6t$.
\why{The mirror of (6).}
\item \eqref{F3} holds.
\whyend{(6) and (7).}
\end{steps}
\end{proof}

\begin{remark}[what was thrown away]\label{r:rest3}
If one keeps everything in steps (3) to (6), then $2s-z\le\Ip XY+u+4P+6t$ holds with the following terms subtracted on the right side:
\[
3\,\Ipc CDA+2\bigl[\Ipc XYA+\Ipc XYB\bigr]+5\,\Ipc AB{CD}+\Ipc CD{AB} .
\]
For $2r-z$ replace $\Ipc CDA$ by $\Ipc CDB$.
\end{remark}

\begin{numbers}
In both examples $y_A=y_B=c=P=t=0$. (2) reads $1+1+2\le1+2+1=4$ in example 1 and $4\le1+2+0+1=4$ in example 2. \eqref{F3} reads $1\le1$ in both.
\end{numbers}

\section{Three more pairs of factors: (F4), (F5) and (F6)}\label{s:fixed456}

\eqref{F3} has the factor $4$ of $P$ and the factor $6$ of $t$. This section shows that one of the two factors can be made smaller if the other one is made larger. (In \eqref{F4} and \eqref{F5} the left side is smaller, too.)
\begin{mainbox}
\begin{align}
r+s+\tfrac12|r-s|-z&\ \le\ \Ip XY+u+\tfrac92\,P+\tfrac{11}2\,t,\tag{F4}\\
r+s-z&\ \le\ \Ip XY+u+\tfrac{11}3\,P+7\,t,\tag{F5}\\
2\max\{r,s\}-z&\ \le\ \Ip XY+u+\tfrac{11}2\,(P+t).\tag{F6}
\end{align}
\end{mainbox}
No new idea is needed. Each of them is a sum of two inequalities of the kind that we have already proved, and the unwanted terms cancel in the sum. For this we need three experiments. Two of them have one or two more registers.

\subsection{Rows with one more register}\label{ss:longrows}

The preparation $\Wp BD$ takes the register $B_1$ and gives it back together with a new register of type $D$ and a twin. So it can be applied to $B_1$ again. In the \emph{long row} $X$ it is applied twice. The first application makes a register $D_3$ with the twin $D_4$, and the second one makes $D_1$ with the twin $D_2$. Then one site of the row is checked with $D_3$ and the other one with $D_1$. The register $B_1$ is not checked. The long row $Y$ is the mirror image: $A_1\to C_3$ with the twin $C_4$, then $A_1\to C_1$ with the twin $C_2$. To make further registers from $B_1$ is an idea of Berta, Fanizza and Fraser (\cite{BFF}, Section 8).

\begin{lemma}[long rows]\label{l:long}
Let row $X$ be long. Let $e$ be the site that is checked with $D_3$ and $f$ the site that is checked with $D_1$, so $\{e,f\}=\{A,C\}$. Then Theorem~\ref{t:four} and Proposition~\ref{p:dropped} hold with $\tau_e=\tau_f=D$, if one adds the additional price $\Ipc DfB$ to the sum of the prices of the checks. So the right side grows by $2\,\Ipc DfB$ in \eqref{e:four} and by $3\,\Ipc DfB$ in \eqref{e:dropped}.

For a long row $Y$ with the sites $e$ (checked with $C_3$) and $f$ (checked with $C_1$) the additional price is $\Ipc CfA$.
\end{lemma}
\emph{In words:} the additional register has a price. The register that is made last is checked with one site only, so its price is only $\Ipc DfB$. The register that is made first has the old price, which is a part of $t$.
\begin{proof}
We go through Section~\ref{s:four} once more and say what changes. Everything about the rows is in Proposition~\ref{p:success} and in Lemmas~\ref{l:oneregister} and \ref{l:random}.
\proofpart{Part A. The success probability.} Let $x_e$ and $x_f$ be the prices of the two checks. $M_e=C_e^\dagger C_e$ acts on $e$ and $D_3$, and $M_f=C_f^\dagger C_f$ on $f$ and $D_1$.
\begin{steps}
\item \emph{The check of $f$, before $D_1$ was made.} $N_f=\Wp BD^\dagger M_f\Wp BD$ is an operator on $B_1f$, and $N_f\in\Lc{Bf}{x_f+\Ipc DfB}$.
\why{$M_f\in\Lc{fD}{x_f}$, with $D_1$ read as $D$. It is also in $\Lc{BfD}{x_f}$, because the identity on $B$ has the exponent $0$ (\ru{EX7}). Use \ru{PR3} with $B,D,f$ in the places of $X,B,L$. Only the site $f$ is checked with $D_1$.}
\item \emph{Both checks of the row.} $M_e\otimes N_f\in\Lc{ABCD}{x_e+x_f+\Ipc DfB}$.
\why{$M_e\in\Lc{eD}{x_e}$, with $D_3$ read as $D$. The blocks $eD$ and $Bf$ are disjoint, so the exponents add up (\ru{EX7}).}
\item \emph{Before $D_3$ was made} the exponent grows by $\Ipc D{AC}B$, and \emph{before $B_1$ was made} by $\Ipc B{AC}X$.
\why{\ru{PR3} with $B,D,AC$ in the places of $X,B,L$; the operator of (2) acts on $A,C$, on the new register $D_3$ and also on the input register $B_1$, and \ru{PR3} allows this. Then \ru{CU4}, as in step (3) of the proof of Proposition~\ref{p:success}.}
\item So Proposition~\ref{p:success} holds with the additional term $\Ipc DfB$.
\why{The other row is not changed, and the two rows act on disjoint blocks. Continue as in steps (5) to (7) there.}
\end{steps}

\proofpart{Part B. The registers.} Let $W_1$ be the application of $\Wp BD$ that makes $D_3$, and $W_2$ the one that makes $D_1$. Now $\rho_X=\Tr_{D_2D_4}[W_2W_1W_1^\dagger W_2^\dagger]$.
\begin{steps}[resume]
\item \ru{RM1} holds for the two registers $D_3$ and $D_1$: the marginal of $\rho_X$ on each of them is at most $2^{n(\Sp B-\Sp D)}\,\one$.
\why{\emph{For $D_3$:} $W_2$ maps $B_1$ to $B_1D_1D_2$, and all three are traced out. A contraction on traced systems can only decrease the result (\ru{PR1}, \ru{PT5}), so $W_2$ can be left out. What is left is $\Tr_{B_1D_4}[W_1W_1^\dagger]\le2^{n(\Sp B-\Sp D)}\one$ by \ru{PR2}. \emph{For $D_1$:} take the trace over $D_3$ and $D_4$ first. $W_2$ does not act on them, and $\Tr_{D_3D_4}[W_1W_1^\dagger]\le\one_{B_1}$ by \ru{PR2}. So the result is at most $W_2W_2^\dagger$ (\ru{PT2}, \ru{LA1}). Then the trace over $B_1$ and $D_2$ is at most $2^{n(\Sp B-\Sp D)}\one$ by \ru{PR2}.}
\item \ru{RM2}, \ru{RR2} and \ru{RR3} hold, too.
\why{\ru{RM2}: as in the proof of Lemma~\ref{l:oneregister}, after the trace over $X$ and $B_2$, \ru{CU3} leaves at most $2^{n(\Sp X-\Sp B)}$ times what the later preparations make of $\one_{B_1}$; then use (5). \ru{RR2}: \ru{RR1} is about $v_1$, and $v_1$ has not changed. Apply the preparations of the new row to both sides. \ru{RR3} follows from \ru{RM1} and \ru{RM2} as before.}
\end{steps}

\proofpart{Part C. The rest.}
\begin{steps}[resume]
\item The three entropy estimates and Lemma~\ref{l:short} hold as before.
\whyend{Their proofs use the rows only through \ru{ST4}, \ru{RR2} and \ru{RR3}. The register $B_1$ is not checked. It is traced out before the checks are applied. So Theorem~\ref{t:four} and Proposition~\ref{p:dropped} follow with the new bound for $\ell$.}
\end{steps}
\end{proof}

\subsection{The three experiments}\label{ss:threeexp}

We write $y_A=\Ipc CDA$ and $y_B=\Ipc CDB$ as before. In all three experiments the only pair check is that of $C$ and $D$, directly or through a third system. So the cost is always $c$.

\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
&experiment (1)&experiment (2)&experiment (3)\\\midrule
$A$&$D_1$ through $C_5$, kept&$D_3$ through $C_5$, kept&$B_1$, direct, dropped\\
$B$&$C_3$, direct, dropped&$C_3$ through $D_5$, kept&$A_1$, direct, dropped\\
$C$&$B_1$, direct, dropped&$D_1$, kept&$D_1$, kept\\
$D$&$C_1$, kept&$C_1$, kept&$C_1$, kept\\
long rows&$Y$&$X$ and $Y$&none\\\midrule
prices, and new registers&$y_A+y_A$&$y_A+y_B+y_B+y_A$&$0$\\
gains&$\Ip CD$ twice, $r$ twice&$\Ip CD$ four times&$\Ip CD$ twice, $\Ip AB$ twice\\
result&\eqref{e:exp1}&\eqref{e:exp2}&\eqref{e:exp3}\\\bottomrule
\end{tabular}
\end{center}
\emph{How to read the line with the prices:} in experiment (1) the price of the detour of $A$ is $y_A$. In row $Y$ the register $C_3$ is made first, for $B$, and then $C_1$ for $D$; the additional price is $\Ipc CDA=y_A$. In experiment (2) the prices of the detours are $y_A$ and $y_B$. The long row $X$ makes $D_3$ for $A$ and then $D_1$ for $C$, with the additional price $\Ipc DCB=y_B$, and the long row $Y$ makes $C_3$ for $B$ and then $C_1$ for $D$, with the additional price $y_A$.

\begin{lemma}\label{l:threeexp}
For every pure state on $ABCDXY$
\begin{align}
\Ip CD-\Ip AB+4r&\ \le\ z+r+s+\Ip XY+u+2P+3t+2c+6y_A,\label{e:exp1}\\*
3\,\Ip CD-\Ip AB&\ \le\ z+\Ip XY+u+P+2t+2c+4(y_A+y_B),\label{e:exp2}\\*
2\,\Ip CD+4\,\Ip AB&\ \le\ z+2(r+s)+\Ip XY+u+2P+3t+2c.\label{e:exp3}
\end{align}
\end{lemma}
\begin{proof}
In each case insert \eqref{e:cross}, $\Ip{AD}{BC}=z+\Ip AB+\Ip CD-(r+s)$.
\begin{steps}
\item \eqref{e:exp1}: $\ 2\,\Ip CD+4r\le\Ip{AD}{BC}+\Ip XY+2(r+s+P)+u+3t+2c+6y_A$.
\why{Proposition~\ref{p:dropped} with $R=AD$, and Lemma~\ref{l:long} for row $Y$. The gains of $R$ are $\Ip CD$ twice. Those of $\Rbar=BC$ are $\Ip BC=r$ twice, and they count twice. The prices are $y_A$ for the detour and $y_A$ for the additional register, and they are paid three times.}
\item \eqref{e:exp2}: $\ 4\,\Ip CD\le\Ip{AD}{BC}+\Ip XY+(r+s+P-u)+2c+2(u+t)+4(y_A+y_B)$.
\why{Theorem~\ref{t:four} with $R=AD$, $\Rbar=BC$, with Lemma~\ref{l:envrow}, and Lemma~\ref{l:long} for both rows. All four gains are $\Ip CD$, and all four costs are $c$. The prices are $2(y_A+y_B)$ altogether, and they are paid twice.}
\item \eqref{e:exp3}: $\ 2\,\Ip CD+4\,\Ip AB\le z+\Ip XY+2(r+s+P)+u+3t+2c$.
\whyend{Proposition~\ref{p:dropped} with $R=CD$ and $\Rbar=AB$. Here $\Ip R{\Rbar}=z$, and nothing has to be inserted.}
\end{steps}
\end{proof}
Experiment (3) is that of a companion text \cite{FixedFactors}; there \eqref{e:exp3} is called the central inequality.

\begin{numbers}
In both examples $\Ip AB=\Ip CD=r=s=z=1$, and $c=y_A=y_B=P=t=0$, $\Ip XY+u=1$. \eqref{e:exp1}: $1-1+4\le1+2+1=4$. \eqref{e:exp2}: $3-1\le1+1=2$. \eqref{e:exp3}: $2+4\le1+4+1=6$. All are equalities.
\end{numbers}

\subsection{Proof of (F4)}\label{ss:f4}

We add \eqref{e:exp1} and the inequality of Section~\ref{s:f3}. In this sum $\Ip AB$ cancels.
\begin{proof}
\begin{steps}
\item $2\,\Ip CD+2s+4r\le2z+2(r+s)+2\bigl[\Ip XY+u\bigr]+4P+6t+4c+3y_B+6y_A$.
\why{Add \eqref{e:exp1} and step (2) in the proof of \eqref{F3}.}
\item $3r+s\le2z+2\bigl[\Ip XY+u\bigr]+4P+\bigl[\Ipc ABC+\Ipc ABD\bigr]+7t+4c+y_B+4y_A$.
\why{$2\,\Ip CD\ge r+s-t+2(y_A+y_B)-[\Ipc ABC+\Ipc ABD]$ by \eqref{e:id3}. Insert this in (1) and subtract $2(r+s)$.}
\item $3r+s\le2z+2\bigl[\Ip XY+u\bigr]+8P+\bigl[\Ipc ABC+\Ipc ABD\bigr]+11t-3y_B$.
\why{$4c\le4P+4t-4(y_A+y_B)$ by Lemma~\ref{l:threeids}. For $y_B$: $1-4=-3$. For $y_A$: $4-4=0$.}
\item $\frac12(3r+s)-z\le\Ip XY+u+\frac92P+\frac{11}2t$.
\why{$\Ipc ABC+\Ipc ABD\le P$ and $y_B\ge0$. Divide by $2$.}
\item \eqref{F4} holds.
\whyend{If $r\ge s$, then $\frac12(3r+s)=r+s+\frac12|r-s|$, and (4) is \eqref{F4}. If $s\ge r$, take the mirror of (4).}
\end{steps}
\end{proof}

\subsection{Proof of (F5)}\label{ss:f5}

Now we add \eqref{e:exp2} and twice \eqref{e:exp3}. Then $\Ip AB$ and $\Ip CD$ have the same factor, and \eqref{e:id2} can be used.
\begin{proof}
\begin{steps}
\item $7\bigl[\Ip AB+\Ip CD\bigr]\le3z+4(r+s)+3\bigl[\Ip XY+u\bigr]+5P+8t+6c+4(y_A+y_B)$.
\why{\eqref{e:exp2} plus twice \eqref{e:exp3}.}
\item $7(r+s)\le3z+4(r+s)+3\bigl[\Ip XY+u\bigr]+5P+15t+6c-3(y_A+y_B)$.
\why{$\Ip AB+\Ip CD\ge r+s-t+(y_A+y_B)$ by \eqref{e:id2}.}
\item $3(r+s-z)\le3\bigl[\Ip XY+u\bigr]+11P+21t-9(y_A+y_B)$.
\why{$6c\le6P+6t-6(y_A+y_B)$ by Lemma~\ref{l:threeids}.}
\item \eqref{F5} holds.
\whyend{$y_A,y_B\ge0$. Divide by $3$.}
\end{steps}
\end{proof}

\subsection{Proof of (F6)}\label{ss:f6}

Here we add three times \eqref{e:exp2} and the mirror of \eqref{e:exp1}.
\begin{proof}
\begin{steps}
\item $\Ip CD-\Ip AB+4s\le z+r+s+\Ip XY+u+2P+3t+2c+6y_B$.
\why{The mirror of \eqref{e:exp1}.}
\item $10\,\Ip CD-4\,\Ip AB+4s\le4z+r+s+4\bigl[\Ip XY+u\bigr]+5P+9t+8c+12y_A+18y_B$.
\why{Three times \eqref{e:exp2} plus (1).}
\item $4s\le4z+r+s+4\bigl[\Ip XY+u\bigr]+13P+17t+4\,\Ip AB-10\,\Ip CD+4y_A+10y_B$.
\why{$8c\le8P+8t-8(y_A+y_B)$ by Lemma~\ref{l:threeids}.}
\item $10\,\Ip CD\ge5(r+s)-5t+10(y_A+y_B)-5\bigl[\Ipc ABC+\Ipc ABD\bigr]$.
\why{Five times \eqref{e:id3}.}
\item $4\,\Ip AB\le4r+4\,\Ipc ABC$.
\why{$\Ip AB\le\Ip B{AC}=r+\Ipc ABC$ (\ru{EN4}, \ru{EN2}).}
\item $8s\le4z+4\bigl[\Ip XY+u\bigr]+22P+22t$.
\why{Insert (4) and (5) in (3). The terms with $r$ cancel: $1+4-5=0$. For $s$: $1-5=-4$, and it goes to the left side. For $t$: $17+5=22$. The terms $5[\Ipc ABC+\Ipc ABD]+4\,\Ipc ABC$ are at most $9P$, and $13+9=22$. What is left of $y_A$ and $y_B$ is $-6y_A\le0$.}
\item $2s-z\le\Ip XY+u+\frac{11}2(P+t)$, and the same with $r$ in the place of $s$.
\why{Divide (6) by $4$. Then take the mirror.}
\item \eqref{F6} holds.
\whyend{This is (7).}
\end{steps}
\end{proof}
This completes the proof of Theorem~\ref{t:main3}. \hfill$\blacksquare$

\begin{remark}[what was thrown away]\label{r:rest456}
If one keeps all terms in the three proofs, then one may subtract the following numbers on the right sides:
\begin{align*}
\text{\eqref{F4}, for }r\ge s:\quad&\tfrac32\,\Ipc CDB+2\bigl[\Ipc XYA+\Ipc XYB\bigr]+5\,\Ipc AB{CD}\\
&\ +\tfrac12\bigl[\Ipc X{DY}B+\Ipc Y{CX}A\bigr],\\
\text{\eqref{F5}:}\quad&3\bigl[\Ipc CDA+\Ipc CDB\bigr]+2\bigl[\Ipc XYA+\Ipc XYB\bigr]+\tfrac{19}3\,\Ipc AB{CD}\\
&\ +\tfrac73\,\Ipc CD{AB},\\
\text{\eqref{F6}, for }2s:\quad&\tfrac32\,\Ipc CDA+2\bigl[\Ipc XYA+\Ipc XYB\bigr]+\tfrac{13}2\,\Ipc AB{CD}\\
&\ +\tfrac94\bigl[\Ipc X{DY}B+\Ipc Y{CX}A\bigr]+\Ipc ABD+\Ipc BCA .
\end{align*}
\end{remark}

\subsection{The four bounds written out in entropies}\label{ss:writtenfixed}

\begin{lemma}\label{l:plainfixed}
Let $\alpha,\beta$ be numbers. For every pure state on $ABCDXY$, with $S=S_\psi$, the right side minus the left side of $\ r+s-z\le\Ip XY+u+\alpha P+\beta t\ $ is
\begin{equation}\label{e:plainfixed}
\begin{aligned}
&S(AB)+S(CD)+(1+\alpha)\,[S(BC)+S(AD)]+\beta\,[S(AC)+S(BD)]\\
&\ +(1+\alpha)\,[S(BX)+S(BCDX)]+(\beta-\alpha)\,[S(ABC)+S(ABD)]+(2+2\alpha)\,S(ACX)\\
&\ -(1+\alpha+\beta)\,[S(A)+S(B)]-(1+\alpha)\,[S(C)+S(D)]\\
&\ -S(CX)-S(ABCX)-(2+2\beta)\,S(ABCD) .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Take the table in the proof of Lemma~\ref{l:plain}. Here the lines with $\Ip XY$, $\Ipc B{AC}X$, $\Ipc A{BD}{CX}$, $-r$ and $-s$ have the factor $1$. The two lines with $2\,\Ipc D{AC}B$ and $2\,\Ipc C{BD}A$ have the factor $\frac\beta2$, and the four lines of $P$ have the factor $\alpha$. In the place of $\Ip{AD}{BC}$ there is $z=S(AB)+S(CD)-S(ABCD)$. Add.
\end{proof}
For $2s-z$ on the left side one has to subtract $s-r=S(A)+S(D)-S(AD)-S(B)-S(C)+S(BC)$ from \eqref{e:plainfixed}, and for \eqref{F4} half of this. With integer factors the results are
\begin{equation}\label{e:F3plain2}
\begin{aligned}
&12\,S(A)+10\,S(B)+4\,S(C)+6\,S(D)+S(CX)+S(ABCX)+14\,S(ABCD)\\
&\quad\le\ S(AB)+S(CD)+6\,S(AD)+4\,S(BC)+6\,[S(AC)+S(BD)]\\
&\quad\qquad+5\,[S(BX)+S(BCDX)]+2\,[S(ABC)+S(ABD)]+10\,S(ACX)
\end{aligned}
\end{equation}
for \eqref{F3} with $2s$,
\begin{equation}\label{e:F4plain}
\begin{aligned}
&23\,S(A)+21\,S(B)+10\,S(C)+12\,S(D)+2\,S(CX)+2\,S(ABCX)+26\,S(ABCD)\\
&\quad\le\ 2\,[S(AB)+S(CD)]+12\,S(AD)+10\,S(BC)+11\,[S(AC)+S(BD)]\\
&\quad\qquad+11\,[S(BX)+S(BCDX)]+2\,[S(ABC)+S(ABD)]+22\,S(ACX)
\end{aligned}
\end{equation}
for \eqref{F4} with $s\ge r$, multiplied by $2$,
\begin{equation}\label{e:F5plain}
\begin{aligned}
&35\,[S(A)+S(B)]+14\,[S(C)+S(D)]+3\,S(CX)+3\,S(ABCX)+48\,S(ABCD)\\
&\quad\le\ 3\,[S(AB)+S(CD)]+14\,[S(AD)+S(BC)]+21\,[S(AC)+S(BD)]\\
&\quad\qquad+14\,[S(BX)+S(BCDX)]+10\,[S(ABC)+S(ABD)]+28\,S(ACX)
\end{aligned}
\end{equation}
for \eqref{F5}, multiplied by $3$, and
\begin{equation}\label{e:F6plain}
\begin{aligned}
&26\,S(A)+22\,S(B)+11\,S(C)+15\,S(D)+2\,S(CX)+2\,S(ABCX)+26\,S(ABCD)\\
&\quad\le\ 2\,[S(AB)+S(CD)]+15\,S(AD)+11\,S(BC)+11\,[S(AC)+S(BD)]\\
&\quad\qquad+13\,[S(BX)+S(BCDX)]+26\,S(ACX)
\end{aligned}
\end{equation}
for \eqref{F6} with $2s$, multiplied by $2$. The other half of \eqref{F3}, \eqref{F4} and \eqref{F6} is obtained by exchanging $S(A)$ with $S(B)$, $S(C)$ with $S(D)$ and $S(AD)$ with $S(BC)$. In each line the factors on both sides have the same sum ($48$, $96$, $152$ and $104$), as it must be, because both sides are equal if all entropies are $1$.

\section{A bound that is never weaker than that of Berta, Fanizza and Fraser}\label{s:stronger}

In this section we prove Theorem~\ref{t:main4}:
\begin{mainbox}
\[
r+s-z\ \le\ \Ip XY+P+2u+3t+3\,g ,\qquad g=(z-r)+(z-s) .\tag{G}
\]
\end{mainbox}
This is inequality (a) of Theorem~A in the companion text \cite{SharperForms}, and the proof is the one given there, in the language of this text. Two things are new compared with Sections~\ref{s:four} to \ref{s:fixed456}: a check that brings in two further systems as helpers (Section~\ref{ss:mediated}), and a variant of Proposition~\ref{p:dropped} (Section~\ref{ss:gproof}). The repeated checks of Section~\ref{s:repeat} and the check through a third system of Section~\ref{s:third} are not used.

\emph{A warning about the letter $g$.} In this section $g$ without an index is always the number above: the part of $z$ that is not between $B$ and $C$, plus the part that is not between $A$ and $D$. With the index of a site, $g_e$ is the gain of a check. (In Definition~\ref{d:check}, where only one check is considered, the gain is written $g$ without an index.)

\subsection{Why it is never weaker}\label{ss:gcompare}

\begin{lemma}\label{l:signs}
$z\ge r$, $z\ge s$ and $g\ge|r-s|\ge0$.
\end{lemma}
\begin{proof}
\begin{steps}
\item $r=\Ip BC\le\Ip{AB}C\le\Ip{AB}{CD}=z$, and $s=\Ip AD\le\Ip{AB}D\le\Ip{AB}{CD}=z$.
\why{\ru{EN4}: information can only grow if one side gets more systems.}
\item $|r-s|=|(z-s)-(z-r)|\le(z-s)+(z-r)=g$.
\whyend{Both brackets are $\ge0$ by (1). The difference of two such numbers is at most their sum.}
\end{steps}
\end{proof}

\begin{proposition}\label{p:gbff}
For every state the right side of \eqref{G} is smaller than the right side of \eqref{BFF} by at least $u+3g$. So \eqref{G} implies \eqref{BFF}, and it is strictly better if $u>0$ or $g>0$. If $u=g=0$, both say the same.
\end{proposition}
\begin{proof}
\begin{steps}
\item The right side of \eqref{BFF} minus the right side of \eqref{G} is $u+12g-6|r-s|-3g=u+9g-6|r-s|$.
\why{Both contain $\Ip XY+P+3t$ once. \eqref{BFF} has $3u$, and \eqref{G} has $2u$.}
\item $u+9g-6|r-s|\ge u+3g\ge0$.
\why{$|r-s|\le g$ and $g\ge0$ by Lemma~\ref{l:signs}, and $u\ge0$ by \ru{EN3}.}
\item If $u=g=0$, both right sides are $\Ip XY+P+3t$.
\whyend{$g=0$ gives $|r-s|=0$ by Lemma~\ref{l:signs}.}
\end{steps}
\end{proof}
The converse is false. \eqref{G} does not follow from strong subadditivity, weak monotonicity and \eqref{BFF}: the table $\hat{\mathbf f}$ in Proposition~\ref{p:tables}~(a) obeys all of them and violates \eqref{G}. It does not even follow from the whole family of \cite{BFF}, because $\hat{\mathbf f}$ obeys this family as well (this is from the literature, see Section~\ref{ss:neither}).

\subsection{The idea}\label{ss:gidea}

The registers are the same as before: $B_1$ and $D_1$ in row $X$, $A_1$ and $C_1$ in row $Y$. As in Section~\ref{s:f3}, two partners are kept and two are dropped:
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}\toprule
site&partner&check&price&gain&cost&group\\\midrule
$C$&$D_1$&check with the helpers $B,A$&$z$&$r+s$&$-(r+s)$&$R$, kept\\
$B$&$A_1$&check with the helpers $C,D$&$z$&$r+s$&$-(r+s)$&$R$, kept\\
$A$&$B_1$&direct check&$0$&$\Ip AB$&&$\Rbar$, dropped\\
$D$&$C_1$&direct check&$0$&$\Ip CD$&&$\Rbar$, dropped\\\bottomrule
\end{tabular}
\end{center}
So $R=BC$ and $\Rbar=AD$.

\emph{Strategy in outline.}
\begin{enumerate}[itemsep=2pt]
\item \emph{A check whose numbers contain only $z$, $r$ and $s$.} A kept partner needs a check that is careful across the cut between the site and its partner. The pair check is careful, but it costs one of the numbers $a$, $b$, $c$, $a'$. Here is another way. To compare $C$ with a register of type $D$, take a \emph{fresh} copy of the pair $BA$. Compare $C$ with the fresh $B$, and the register with the fresh $A$. These two comparisons act on different systems. If both succeed, then $C$ and the register have become correlated, to the extent that the fresh $B$ and $A$ are.
\item \emph{One use of strong subadditivity,} as in Section~\ref{ss:oneuse}. The gains $\Ip AB$ and $\Ip CD$ of the two direct checks stand on the left side, each of them once. (In \eqref{e:dropped} they stand there twice. Here we do not use that the vector before the last checks is short, see Section~\ref{ss:gproof}.)
\item \emph{They cancel.} On the right side stands $\Ip R{\Rbar}=\Ip{AD}{BC}$, and by \eqref{e:cross} it contains $\Ip AB+\Ip CD$ as well. So we do not have to know how large this sum is. What is left contains only $z$, $r$, $s$ and the terms $\Ip XY$, $P$, $u$, $t$. This is \eqref{G}.
\end{enumerate}

\subsection{A check with two helpers}\label{ss:mediated}

\paragraph{Averaging over a fresh system.} We need one more rule for exponents. \ru{EX9} is about the partial trace $\Tr_UQ$ of an accepting effect $Q$ on $UV$. Now suppose that the system $U$ is supplied as a fresh one, in the state $\omega_U$ and without any correlation with $V$. If $V$ is in the state $\sigma$, then $Q$ succeeds with the probability $\Tr[(\omega_U\otimes\sigma)Q]=\Tr\bigl[\sigma\,\Tr_U[\omega_UQ]\bigr]$ (\ru{PT4}). So the effect on $V$ is $\Tr_U[\omega_UQ]$.

\begin{lemma}[averaging over a fresh system; compare \cite{BFF}, equation (36)]\label{l:fresh}
\rulelabel{EX11}\textup{(\textsf{EX11})} Let $U,V$ be disjoint blocks and let $Q$ be a sequence of accepting effects on $UV$. Then $\Tr_U[\,\omega_U\,Q\,]\in\Lc V{\Ip UV}$.
\end{lemma}
\emph{In words:} if $U$ and $V$ have $\Ip UV$ bits of information about each other, then a fresh $U$ passes as the right partner of $V$ with a probability of at least about $2^{-n\Ip UV}$.
\begin{proof}
\begin{steps}
\item $Q'=\Pi_UQ\,\Pi_U$ is a sequence of accepting effects, and $\Tr_UQ'\in\Lc V{-\Spc UV}$.
\why{$\Pi_U$ is a contraction that almost fixes $\Psi$ (\ru{TP4}). So $Q'$ is accepting by \ru{EX3}. Use \ru{EX9}.}
\item $\Tr_U[\omega_UQ]\ge2^{-n\Sp U-f(n)}\;\Tr_UQ'$ for some $f(n)=o(n)$.
\why{$\omega_U\ge2^{-n\Sp U-f(n)}\,\Pi_U$ by \ru{TP2}. The weighted partial trace grows with the weight (\ru{PT4}), so the left side is at least $2^{-n\Sp U-f(n)}\,\Tr_U[\Pi_UQ]$. And $\Tr_U[\Pi_UQ]=\Tr_U[\Pi_UQ\,\Pi_U]$, because $\Pi_U^2=\Pi_U$ and operators on $U$ are cyclic under $\Tr_U$ (\ru{PT3}).}
\item The claim holds.
\whyend{\ru{EX5} with $c=-\Sp U$: the exponent is $-\Spc UV+\Sp U=\Ip UV$.}
\end{steps}
\end{proof}

We also need a second form of \ru{VE1}, for operators that act on further systems as well.

\factstatement{VE9}{\emph{An operator that acts on a vector and on further systems.} Let $w$ be a vector on some systems, $J$ a block of them, and $M$ an operator on $J$ and on further systems $Z$ that do not belong to $w$. Then $\bra wM\ket w$ is an operator on $Z$, and $\bra wM\ket w=\Tr_J[w_JM]$.}
\factproof{For vectors $x,x'$ on $Z$ the number $\bra x\bigl(\bra wM\ket w\bigr)\ket{x'}$ is $\Tr\bigl[(\ket{x'}\bra x\otimes\proj w)M\bigr]=\Tr\bigl[(\ket{x'}\bra x\otimes w_J)M\bigr]=\bra x\Tr_J[w_JM]\ket{x'}$ (\ru{PT1}, \ru{PT2}). So the two operators on $Z$ have the same matrix elements, and they are equal.}

\paragraph{Notation.} Let $U,V,\Uh,\Vh$ be disjoint blocks. They need not contain all six systems. $U$ is the site and $V$ is the type of the partner, as always. $\Uh$ and $\Vh$ are called the \emph{helpers}. (For the pair check the letters $\Uh,\Vh$ stand for the companions. Here the two blocks have another role.) Put
\[
i=\Ip U{\Uh},\qquad j=\Ip V{\Vh},\qquad l=\Ip{UV}{\Uh\Vh} .
\]
(The letter $l$ is not the success exponent $\ell$ of the whole experiment.) For the site $C$ with a partner of type $D$ we shall take $\Uh=B$ and $\Vh=A$. Then $i=r$, $j=s$ and $l=z$.

\begin{lemma}[check with two helpers; compare \cite{BFF}, Lemma 4]\label{l:mediated}
There is a check $T$ of the site $U$ with a partner of type $V$ with the price $l$, the gain $i+j$ and the costs
\[
\delta=-\Sp{\Uh},\qquad \delta'=\Sp{\Uh}-i-j .
\]
So its cost is $\chi=\delta+\delta'=-(i+j)$.
\end{lemma}
The cost is negative or $0$. This is allowed: $\delta$ and $\delta'$ say by which factors the two bounds of Section~\ref{s:across} change. To bring in the fresh vector alone makes the first bound, for the largest eigenvalue, better by the factor $2^{-n\Sp{\Uh}}$ and the second one worse by the factor $2^{n\Sp{\Uh}}$ (compare ``add a Bell pair'' in Section~\ref{s:across}). Together this costs nothing. The two comparisons then make the second bound smaller by the factor $2^{-n(i+j)}$. So $\delta'$ can be positive or negative, but $\delta+\delta'\le0$. What one pays for this is the price $l$.

\paragraph{The operator.} Let $O'$ be the block of all systems outside $\Uh\Vh$. Take a fresh copy of the whole vector $\Psi$ on new registers, which we call again $\Uh,\Vh$ and $O'$, and put
\[
\ket q=\bigl(\Pi_{\Uh}\otimes\Pi_{\Vh}\bigr)\ket\Psi\qquad\text{on the new registers }\Uh\,\Vh\,O' .
\]
We need $O'$ only to have the helpers in a pure state. If two checks of this kind are used in one experiment, each of them gets its own fresh copy. Fresh copies are allowed: $\psi$ is a given, known state, so more copies of it can be prepared, independent of the first ones. (Only the copying of an \emph{unknown} state is impossible.) $O'$ contains, among others, a fresh copy of $U$ and a fresh copy of $V$. No operator ever acts on $O'$. The check is
\begin{equation}\label{e:medT}
T=E_{U\Uh}\,E_{V\Vh}\,\ket q,\qquad U'=U\Uh,\qquad V'=V\Vh O' .
\end{equation}
It maps a vector $\ket x$ on $UV$ to $E_{U\Uh}E_{V\Vh}(\ket x\otimes\ket q)$. Here $E_{U\Uh}$ acts on the given site $U$ and on the fresh $\Uh$, and $E_{V\Vh}$ acts on the given partner $V$ and on the fresh $\Vh$. After the check the helper $\Uh$ stays on the side of the site, and $\Vh$ and $O'$ stay on the side of the partner. All of them are kept (question~\ref{q:rest}).

\emph{For example}, let all systems hold the same random bit. Then the helpers are two equal random bits. The check succeeds if the bits of $U$ and $V$ are equal and agree with them: $T^\dagger T=\frac12\bigl(\proj{00}+\proj{11}\bigr)$ for one copy. So the site and its partner are tested for equality, as in the pair check, but success is rarer by the factor $\frac12$.

\paragraph{Flat case first.} Let $\psi$ be flat. Then $\ket q=\ket\Psi$, $E_{U\Uh}=\Pi_{U\Uh}$ and $E_{V\Vh}=\Pi_{V\Vh}$. We count possibilities. Suppose that the value $u$ of $U$ and the value $v$ of $V$ form a typical pair.
\begin{itemize}
\item \emph{How often does the check succeed?} If the fresh pair $\hat u\hat v$ fits $uv$, then $\hat u$ fits $u$ and $\hat v$ fits $v$, and the check succeeds. A fresh system that should have $l$ bits of information with the given one fits with a probability of about $2^{-nl}$ (\ru{EX11}). So the check succeeds at least that often, and we may take the price $l$. (It can succeed more often, because it does not compare the two pairs as a whole.)
\item \emph{How many $v$ are accepted for a given $u$, if each $v$ counts with the probability that it is accepted?} The fresh $\hat u$ fits $u$ with probability $2^{-ni}$. Given $\hat v$, there are $2^{n\Spc V{\Vh}}=2^{n(\Sp V-j)}$ fitting $v$. Together $2^{n(\Sp V-i-j)}$. So the gain is $i+j$.
\item \emph{What happens across the cut?} The fresh helpers bring new randomness, $\Sp{\Uh}$ bits, to both sides. This makes eigenvalues smaller, by the factor $2^{-n\Sp{\Uh}}$. So $\delta=-\Sp{\Uh}$. The number $\delta'$ is computed below.
\end{itemize}
In the general case the same is true up to $2^{o(n)}$. The proof is short, and we give it only once, for the general case.

\begin{proof}[Proof of Lemma~\ref{l:mediated}]
\proofpart{Part A. The price, \ru{KC1}.}
\begin{steps}
\item $T^\dagger T=\Tr_{\Uh\Vh}\bigl[q_{\Uh\Vh}\,(E_{U\Uh}\otimes E_{V\Vh})\bigr]$, where $q_{\Uh\Vh}$ is the marginal of $q$.
\why{The two projections act on disjoint blocks, so their product is a projection, and $T^\dagger T=\bra qE_{U\Uh}E_{V\Vh}\ket q$. This is an operator on $UV$. Use \ru{VE9} with $w=q$, $J=\Uh\Vh$ and $Z=UV$.}
\item $T^\dagger T=\Tr_{\Uh\Vh}\bigl[\omega_{\Uh\Vh}\,(E_{U\Uh}\otimes E_{V\Vh})\bigr]$.
\why{$q_{\Uh\Vh}=(\Pi_{\Uh}\otimes\Pi_{\Vh})\,\omega_{\Uh\Vh}\,(\Pi_{\Uh}\otimes\Pi_{\Vh})$ by \ru{VE3}. Under the trace over $\Uh\Vh$ the projections can be moved to $E_{U\Uh}\otimes E_{V\Vh}$ (\ru{PT3}), where they do nothing (\ru{JP1}).}
\item $E_{U\Uh}\otimes E_{V\Vh}$ is accepting on $UV\Uh\Vh$.
\why{Each of the two projections almost fixes $\Psi$ (\ru{JP2}), so it is accepting. They act on disjoint blocks, so their product is accepting (\ru{EX2}).}
\item \ru{KC1} holds with the price $l$: $T^\dagger T\in\Lc{UV}{\Ip{UV}{\Uh\Vh}}$.
\why{\ru{EX11}. The block that is supplied without correlations is $\Uh\Vh$, and the remaining block is $UV$.}
\end{steps}

\proofpart{Part B. The gain, \ru{KC2}.}
\begin{steps}[resume]
\item $\Tr_V[T^\dagger T]\lel2^{n\Spc V{\Vh}}\,\Tr_{\Uh}[q_{\Uh}\,E_{U\Uh}]$.
\why{Take $\Tr_V$ in (1). By \ru{JP3}, $\Tr_VE_{V\Vh}\lel2^{n\Spc V{\Vh}}\,\one_{\Vh}$. Insert this: the weighted partial trace grows with the operator (\ru{PT4}). Then nothing acts on $\Vh$ any more, and its trace turns $q_{\Uh\Vh}$ into $q_{\Uh}$.}
\item $q_{\Uh}\lel2^{-n\Sp{\Uh}}\,\one$ and $q_{\Vh}\lel2^{-n\Sp{\Vh}}\,\one$.
\why{$\Pi_{\Vh}$ acts outside $\Uh$, so $q_{\Uh}\le\Pi_{\Uh}\omega_{\Uh}\Pi_{\Uh}$ by \ru{VE2} and \ru{VE3}. \ru{TP3} gives the bound. For $q_{\Vh}$ exchange the names $\Uh$ and $\Vh$; the definition of $q$ does not change.}
\item $\Tr_V[T^\dagger T]\lel2^{n(\Spc V{\Vh}-\Sp{\Uh}+\Spc{\Uh}U)}\,\one_U$.
\why{Insert (6) in (5): the weighted partial trace grows with the weight (\ru{PT4}). By \ru{JP3}, $\Tr_{\Uh}E_{U\Uh}\lel2^{n\Spc{\Uh}U}\one_U$.}
\item \ru{KC2} holds with the gain $i+j$: $\Tr_V[T^\dagger T]\lel2^{n(\Sp V-i-j)}\,\one_U$.
\why{$\Spc V{\Vh}=\Sp V-j$ and $\Spc{\Uh}U-\Sp{\Uh}=-i$.}
\end{steps}

\proofpart{Part C. The costs, \ru{KC3} and \ru{KC4}.} Let $\ket m$ be an orthonormal basis of $\Uh$, and $\ket{q_m}=\braket mq$, a vector on $\Vh O'$. So $\ket q=\sum_m\ket m\otimes\ket{q_m}$.
\begin{steps}[resume]
\item $T=\sum_mF_m\otimes H_m$ with
\[
F_m=E_{U\Uh}\bigl(\one_U\otimes\ket m\bigr):\ U\to U\Uh,\qquad H_m=E_{V\Vh}\bigl(\one_V\otimes\ket{q_m}\bigr):\ V\to V\Vh O' .
\]
\why{Insert $\ket q=\sum_m\ket m\ket{q_m}$ in \eqref{e:medT}.}
\item $\sum_mF_mF_m^\dagger=E_{U\Uh}\le\one$.
\why{$\sum_m\proj m=\one_{\Uh}$ and $E_{U\Uh}^2=E_{U\Uh}$.}
\item $\sum_mH_mH_m^\dagger=E_{V\Vh}\,(\one_V\otimes q_{\Vh O'})\,E_{V\Vh}\le\norm{q_{\Vh O'}}\,\one$.
\why{$\sum_m\proj{q_m}=\Tr_{\Uh}\proj q=q_{\Vh O'}$. And $E_{V\Vh}$ is a contraction.}
\item $\sum_mH_mH_m^\dagger\lel2^{-n\Sp{\Uh}}\,\one$.
\why{$q$ is a vector for the cut $\Uh\,|\,\Vh O'$, so $\norm{q_{\Vh O'}}=\norm{q_{\Uh}}$ by \ru{VE5}. Use (6).}
\item $\sum_mF_m^\dagger F_m=\Tr_{\Uh}E_{U\Uh}\lel2^{n\Spc{\Uh}U}\,\one$.
\why{$F_m^\dagger F_m=\bra mE_{U\Uh}\ket m$. The sum over $m$ is the partial trace over $\Uh$, and \ru{JP3} bounds it.}
\item $\sum_mH_m^\dagger H_m=\Tr_{\Vh}[q_{\Vh}\,E_{V\Vh}]\lel2^{-nj}\,\one$.
\why{$H_m^\dagger H_m=\bra{q_m}E_{V\Vh}\ket{q_m}$. The sum over $m$ is $\bra qE_{V\Vh}\ket q$. Use \ru{VE9} with $J=\Vh$ and $Z=V$. By (6) and \ru{JP3} the exponent is $-\Sp{\Vh}+\Spc{\Vh}V=-j$.}
\item \ru{KC3} holds: $c(T)\lel2^{n\delta}$ with $\delta=-\Sp{\Uh}$.
\why{$c(T)$ is the product of the norms of the sums in (10) and (12).}
\item \ru{KC4} holds: $c(T^\dagger)\lel2^{n\delta'}$ with $\delta'=\Sp{\Uh}-i-j$.
\whyend{$c(T^\dagger)$ is the product of the norms of the sums in (13) and (14). The exponent is $\Spc{\Uh}U-j=\Sp{\Uh}-i-j$.}
\end{steps}
\end{proof}

\begin{numbers}
Both examples, $U=C$, $V=D$, $\Uh=B$, $\Vh=A$, one copy: $i=j=l=1$ and $\Sp{\Uh}=1$. The helpers $B,A$ are two equal random bits. The check succeeds if the bits of $C$ and $D_1$ are equal \emph{and} agree with the bit of the helpers. For equal bits this has probability $\frac12$. So the price is $1$, the gain is $2$, $\delta=-1$, $\delta'=1-2=-1$, and the cost is $-2$.

Directly: $T^\dagger T=\frac12(\proj{00}+\proj{11})$, so $\Tr_V[T^\dagger T]=\frac12\one=2^{\Sp D-2}\one$. The pair check of $C$ and $D$ has the price $0$, the gain $1$ and the cost $0$. What will count is the gain minus the cost minus three times the price (Proposition~\ref{p:dropped2}): $2+2-3=1$ here, $1-0-0=1$ for the pair check.
\end{numbers}

\emph{Related work.} Berta, Fanizza and Fraser \cite{BFF} use the same two comparisons (their Lemma 4), but in their version the helpers are averaged out and do not appear in the result. Their success operator is, up to a factor $2^{o(n)}$, the operator $2^{n\nu}\,T^\dagger T$ with the $T$ of Lemma~\ref{l:mediated} and a number $\nu$ between $i$ and $j$. So its effect is $2^{2n\nu}(T^\dagger T)^2$, and the small number $2^{-nl}$ appears twice. In our language their check has the price $2(l-\nu)$, the gain $i+j-\nu$ and the costs $\delta=\delta'=2\nu-i-j$. (The price can be smaller than ours: in our two examples their check accepts equal bits with certainty.) What counts for a kept partner is the gain minus the cost minus three times the price. This is $3(i+j)+\nu-6l$ for their check and $2(i+j)-3l$ for ours. The difference, ours minus theirs, is $(l-\nu)+(l-i)+(l-j)\ge0$. \emph{In words:} in their version the helpers are brought in, used, and brought back to where they came from. Here they are left where they are. Not to go back is an idea of \cite{BFF}, too, for the \emph{preparations} (Section 5.1 and Figure 2 there). Other devices with a similar aim are in \cite[Lemma 14 and Section 8.1]{Peng} and in \cite[equation (16)]{Nine}. We did not find in these works helpers that stay in the final state and are sorted to the two sides.

\subsection{The proof}\label{ss:gproof}

Proposition~\ref{p:dropped} uses that the vector after the direct checks is short. Here we do not use this.

\begin{proposition}[two dropped partners, without the short vector]\label{p:dropped2}
Under the assumptions of Proposition~\ref{p:dropped}
\begin{equation}\label{e:dropped2}
\sum_{e}g_e\ \le\ \Ip R{\Rbar}+\Ip XY+(r+s+P)+2u+3t+\sum_{e\in R}\chi_e+3\sum_{e\in R}x_e .
\end{equation}
The sum on the left side runs over all four sites.
\end{proposition}
\emph{Which of the two is better?} The right side minus the left side of \eqref{e:dropped2} is larger than that of \eqref{e:dropped} by the number $\lambda$ of Lemma~\ref{l:short}. So \eqref{e:dropped} is better if $\lambda>0$, and \eqref{e:dropped2} is better if $\lambda<0$. For the choice of Section~\ref{ss:gidea} we use the second form: there the gains of the dropped partners count once, and then they cancel. It also contains $P$ only once.
\begin{proof}
We use the notation of the proof of Proposition~\ref{p:dropped}.
\begin{steps}
\item \emph{First entropy:} $\frac1n\Sx{R'K'_R}\le\Sp R+\sum_{e\in R}(\Sp{\tau_e}-g_e)+\ell+o(1)$.
\why{This is step (2) in the proof of Proposition~\ref{p:dropped} with $\norm{v_3}\le1$ in the place of Lemma~\ref{l:short}. The vector $v_3$ is obtained from $v_0$ by the preparations and the two direct checks. All of them are contractions (\ru{CU1}, \ru{PR1}, \ru{JP1}), and $\norm{v_0}\le1$ by \ru{ST1}.}
\item $0\le\Ip R{\Rbar}+\Ip XY-\sum_{e\in R}g_e+\sum_{e\in R}\chi_e+3\,\ell-\lambda+o(1)$.
\why{As step (5) there: insert (1) and the steps (3) and (4) of that proof in strong subadditivity for $\xi$. Now $\lambda$ occurs only once, in the third entropy.}
\item The claim holds.
\whyend{Insert $\ell\le u+t+\sum_{e\in R}x_e+\theta$, step (1) there, let $n\to\infty$ and then $\theta\to0$. Insert $\lambda=\sum_{e\in\Rbar}g_e-(r+s+P)+u$ from Lemma~\ref{l:short}. For $u$: $3-1=2$.}
\end{steps}
\end{proof}
This is the master inequality of the companion text \cite{SharperForms} (Theorem 12.1 there). It has the form of Theorem 14 in \cite{BFF}, equation (52). There $3u$ stands in the place of $2u$, and the checks of the dropped partners have a price as well.

\begin{proof}[Proof of \eqref{G}]
\begin{steps}
\item \emph{The two kept checks.} For the site $C$ with a partner of type $D$ take the check of Lemma~\ref{l:mediated} with $U=C$, $V=D$, $\Uh=B$, $\Vh=A$. For the site $B$ with a partner of type $A$ take it with $U=B$, $V=A$, $\Uh=C$, $\Vh=D$. Both have the price $z$, the gain $r+s$ and the cost $-(r+s)$.
\why{First check: $i=\Ip CB=r$, $j=\Ip DA=s$ and $l=\Ip{CD}{BA}=z$. Second check: $i=\Ip BC=r$, $j=\Ip AD=s$ and $l=\Ip{BA}{CD}=z$.}
\item $2(r+s)+\Ip AB+\Ip CD\le\Ip{AD}{BC}+\Ip XY+(r+s+P)+2u+3t-2(r+s)+6z$.
\why{Proposition~\ref{p:dropped2} for the choice of Section~\ref{ss:gidea}. The partners of $A$ and $C$ are $B_1$ and $D_1$, those of $B$ and $D$ are $A_1$ and $C_1$, and each group contains one site of each row, as required in Section~\ref{ss:fourstatement}. The direct checks of $A$ and $D$ have the gains $\Ip AB$ and $\Ip DC=\Ip CD$. The sum of the costs is $-2(r+s)$, and three times the sum of the prices is $6z$.}
\item $4(r+s)\le7z+\Ip XY+P+2u+3t$.
\why{Insert $\Ip{AD}{BC}=z+\Ip AB+\Ip CD-(r+s)$ from \eqref{e:cross}. The sum $\Ip AB+\Ip CD$ stands on both sides. Subtract it. On the right side $-(r+s)+(r+s)-2(r+s)=-2(r+s)$. Bring this to the left side.}
\item \eqref{G} holds.
\whyend{Subtract $3(r+s)+z$ from both sides. The left side is $r+s-z$. On the right side $7z-3(r+s)-z=6z-3(r+s)=3(2z-r-s)=3g$.}
\end{steps}
\end{proof}
This completes the proof of Theorem~\ref{t:main4}. \hfill$\blacksquare$

\emph{Where does the improvement over \eqref{BFF} come from?} From four changes; the details are in \cite{SharperForms}. For dropped partners we use the direct check, which needs no helpers. For kept partners the helpers stay in the final state. We keep the partners of $B$ and $C$, and not those of $A$ and $B$, so that $\Ip AB+\Ip CD$ cancels. And the soft cut has a larger level than the cut in \cite{BFF} (Section~\ref{ss:different}); this gives $2u$ in the place of $3u$. The first three changes together replace $12g-6|r-s|$ by $3g$.

\begin{numbers}
Example 1: $z=r=s=\Ip AB=\Ip CD=\Ip{AD}{BC}=\Ip XY=1$ and $u=t=P=g=0$. Step (2) reads $4+1+1\le1+1+2-4+6=6$, and \eqref{G} reads $1\le1$. Both are equalities. Example 2: the same, but $\Ip XY=0$ and $u=1$. Step (2) reads $6\le1+0+2+2-4+6=7$, and \eqref{G} reads $1\le2$. Here \eqref{BFF} reads $1\le3$.
\end{numbers}

\subsection{The bound written out in entropies}\label{ss:gwritten}

\begin{lemma}\label{l:gplain}
For every pure state on $ABCDXY$, with $S=S_\psi$, the right side minus the left side of \eqref{G} is
\begin{equation}\label{e:gplain}
\begin{aligned}
&7\,[S(AB)+S(CD)]+5\,[S(AD)+S(BC)]+3\,[S(AC)+S(BD)]+3\,[S(BX)+S(BCDX)]\\
&\ +2\,[S(ABC)+S(ABD)]+6\,S(ACX)\\
&\ -8\,[S(A)+S(B)]-5\,[S(C)+S(D)]-S(X)-S(ABCDX)\\
&\ -2\,[S(CX)+S(ABCX)]-14\,S(ABCD) .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
\begin{steps}
\item \eqref{e:plainfixed} with $\alpha=1$ and $\beta=3$ is the right side minus the left side of $r+s-z\le\Ip XY+u+P+3t$.
\why{Lemma~\ref{l:plainfixed}.}
\item $u=S(BX)+S(BCDX)+2\,S(ACX)-S(X)-S(ABCDX)-S(CX)-S(ABCX)$.
\why{$\Ipc B{AC}X=S(BX)+S(ACX)-S(X)-S(ABCX)$ and $\Ipc A{BD}Y=S(AY)+S(BDY)-S(Y)-S(ABDY)$. By purity (\ru{EN1}) $S(AY)=S(BCDX)$, $S(BDY)=S(ACX)$, $S(Y)=S(ABCDX)$ and $S(ABDY)=S(CX)$.}
\item $3g=6\,[S(AB)+S(CD)-S(ABCD)]-3\,[S(A)+S(B)+S(C)+S(D)]+3\,[S(AD)+S(BC)]$.
\why{$g=2z-r-s$ with $z=S(AB)+S(CD)-S(ABCD)$, $r=S(B)+S(C)-S(BC)$ and $s=S(A)+S(D)-S(AD)$.}
\item The claim holds.
\whyend{Add (1), (2) and (3). For instance $S(AB)$: $1+6=7$. $S(AD)$: $2+3=5$. $S(BX)$: $2+1=3$. $S(ACX)$: $4+2=6$. $S(A)$: $-5-3=-8$. $S(C)$: $-2-3=-5$. $S(CX)$: $-1-1=-2$. $S(ABCD)$: $-8-6=-14$.}
\end{steps}
\end{proof}
The positive factors have the sum $46$, and so have the negative ones, as it must be, because both sides of \eqref{G} are equal if all entropies are $1$.

\section{Comparison}\label{s:comparison}

\subsection{With two companion texts}\label{ss:companion}

Experiment (3) of Section~\ref{ss:threeexp} was studied before in a companion text \cite{FixedFactors}. Without checks through a third system, but with long rows, it gives
\[
2\max\{r,s\}-z\le\Ip XY+u+4P+7t\qquad\text{and}\qquad r+s-z\le\Ip XY+u+5P+6t .
\]
These are (F1) and (F2) there, and a third bound (F0), with the factors $4$ and $8$, follows from (F1). \eqref{F3} implies all of them, because $r+s\le2\max\{r,s\}$ and $P,t\ge0$. An earlier text \cite{SharperForms} contains five inequalities with a larger factor of $u$, and the idea to repeat a pair check. There the repetition lowers the factor of $u$ from $2$ to $1+\frac1m$, at the price of larger factors of $P$ and $t$. One of the five inequalities, (a), is \eqref{G}. Its proof in Section~\ref{s:stronger} is taken from there. (In that text the three entropies are estimated once for all kinds of kept checks. Here Proposition~\ref{p:dropped2} takes the place of these estimates.) Two others, (c) and (e), are the bounds \eqref{e:noRbar} of Section~\ref{ss:elimination} with $M=1$, for the partners of \eqref{NM} and of \eqref{EM}.

\subsection{With Berta, Fanizza and Fraser: which bound is better?}\label{ss:which}

The inequality of Berta, Fanizza and Fraser (\cite{BFF}, Theorem 1) contains the number $g=(z-r)+(z-s)$ of Section~\ref{s:stronger}. In our notation it says that for every state
\begin{equation}
r+s-z\ \le\ \Ip XY+P+3u+3t+12\,g-6\,|r-s| .\tag{BFF}\label{BFFsec}
\end{equation}
\eqref{G} is never weaker than this (Proposition~\ref{p:gbff}). For the other bounds it depends on the state. Write \eqref{F3} in the form $r+s-z\le\Ip XY+u+4P+6t-|r-s|$. Then the right side of \eqref{BFF} minus this right side is
\[
2u+12g-5|r-s|-3P-3t ,
\]
and the right side of \eqref{G} minus this right side is $u+3g+|r-s|-3P-3t$. So \eqref{F3} is better if $u$ or $g$ is large compared with $P$ and $t$, and \eqref{BFF} and \eqref{G} are better in the opposite case. Both cases occur. For a Bell pair between $A$ and $C$, $g=4$ and $u=P=t=0$: \eqref{BFF} says $-2\le48$, \eqref{G} says $-2\le12$, and \eqref{F3} says $-2\le0$. If $C$ is a random qubit of its own, that is, if $C$ shares a Bell pair with $Y$, then $P=2$ and the other numbers are $0$: \eqref{BFF} and \eqref{G} say $0\le2$, and \eqref{F3} says $0\le8$. (The further inequalities of \cite{BFF} give smaller factors of $g$. Among the bounds for $r+s-z$ by the same numbers, $\Ip XY+P$, $u$, $t$, $g$ and $|r-s|$, that follow from their whole family, the best one for $t=0$ is $r+s-z\le\Ip XY+P+3u+7g-|r-s|$; this is their Theorem 20. For the Bell pair between $A$ and $C$ it says $-2\le28$. For general $t$ this theorem gives five bounds $r+s-z\le\Ip XY+P+3u+(\beta t+\gamma g-\varepsilon|r-s|)/q$ with five sets of numbers, and always $\beta/q\ge3$ and $(\gamma-\varepsilon)/q\ge6$. Since $|r-s|\le g$, the right side of \eqref{G} is smaller than each of them, by at least $u+3g$.)

The family contains terms of a different kind, the costs $a$, $b$, $c$ and $a'$. In the forms \eqref{e:excess0} and \eqref{e:excessM} it bounds the same left side with the factors $1,1,1,2$ of $\Ip XY$, $P$, $u$ and $t$. None of the other inequalities has so small factors of all four terms. So these forms are the best ones if the costs in them are small. In \eqref{e:excess0} these are $a$ and $b$: they are small if $A$ has to do with $B$ and $Y$ only through $D$, $D$ with $C$ and $X$ only through $A$, $B$ with $A$ and $X$ only through $C$, and $C$ with $D$ and $Y$ only through $B$. In \eqref{e:excessM} the costs $a$ and $c$ have to be small. $b$ and $a'$ have only the factor $\frac12\,3^{1-M}$ there, so they may be large if $M$ is large. (Bell pairs show the difference: one between $A$ and $D$ gives $a=b=0$ but $c=a'=2$, and one between $C$ and $D$ gives $a=b=2$. One between $X$ and $Y$ costs nothing.) If the costs are large compared with all other terms, these forms are the worst ones.

\subsection{What does not follow from the others}\label{ss:neither}

Some inequalities follow from other ones. \eqref{BFF} follows from \eqref{G} (Proposition~\ref{p:gbff}). And \eqref{e:excess0} and \eqref{e:excess1} are sums of \eqref{E1} and \eqref{N1} with positive factors (end of Section~\ref{ss:excesschoice}). But \eqref{EM}, \eqref{NM}, \eqref{F3} to \eqref{F6} and \eqref{G} do not follow from each other, not even together with strong subadditivity and if one uses them for other orders of the systems. For the members of the two families (Section~\ref{ss:meaning}) and for \eqref{G} this is shown against all the other inequalities together. For \eqref{F3} to \eqref{F6} we show less: none of them follows from the families, \eqref{BFF} and \eqref{G}, and none of them follows from the other three. Whether one of them follows from the other three together with the families and \eqref{G} is not examined here. We use tables again (Section~\ref{ss:tables}). They are made from three kinds of pieces: the table $\mathbf f$ of Section~\ref{ss:buildingblocks}, Bell pairs, and the table $[ABCDY]$ of the GHZ state on these five systems (a block has the value $1$ if it contains some of the five labels but not all of them, and $0$ otherwise). The next list gives, for each piece, the numbers in the family and the right side minus the left side of the other inequalities. All numbers are for the given order of the labels. (For $[AC]$, $[BC]$ and $[BD]$, which occur in (c) and in Proposition~\ref{p:noRbar}, see Section~\ref{ss:bell} and step (4) of the proof.)
\begin{center}\small\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
&\multicolumn{3}{c}{\eqref{EM}}&\multicolumn{3}{c}{\eqref{NM}}&&&&&&\\
piece&$\PhE$&$a$&$b$&$\PhN$&$c$&$a'$&\eqref{F3}&\eqref{F4}&\eqref{F5}&\eqref{F6}&\eqref{G}&\eqref{BFF}\\\midrule
$\mathbf f$&$-2$&$0$&$0$&$-2$&$0$&$0$&$-2$&$-2$&$-2$&$-2$&$-2$&$-2$\\
$[ABCDY]$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$1$&$2$\\
$[AY]$&$0$&$2$&$0$&$0$&$0$&$2$&$0$&$0$&$0$&$0$&$0$&$0$\\
$[BX]$&$0$&$0$&$2$&$0$&$0$&$2$&$0$&$0$&$0$&$0$&$0$&$0$\\
$[CY]$&$2$&$0$&$2$&$2$&$2$&$0$&$8$&$9$&$\frac{22}3$&$11$&$2$&$2$\\
$[AD]$&$4$&$0$&$0$&$10$&$2$&$2$&$12$&$12$&$16$&$11$&$16$&$24$\\
$[CD]$&$10$&$2$&$2$&$4$&$0$&$0$&$24$&$22$&$28$&$22$&$12$&$12$\\
$[XY]$&$6$&$0$&$0$&$6$&$0$&$0$&$18$&$20$&$\frac{50}3$&$24$&$6$&$6$\\\bottomrule
\end{tabular}
\end{center}
$\PhN$ and $\PhE$ are the parts of \eqref{NM} and \eqref{EM} without the costs (Section~\ref{ss:allorders}). For a sum of pieces the numbers add up. (In \eqref{F3}, \eqref{F4}, \eqref{F6} and \eqref{BFF} there is a maximum or an absolute value. But in all pieces except $[AD]$ we have $r=s$. So for all pieces the same one of the two linear inequalities is the stronger one. \eqref{G} is linear.)

\begin{proposition}\label{p:tables}
All tables in this proposition obey strong subadditivity and weak monotonicity.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $\hat{\mathbf f}=\mathbf f+[ABCDY]$ obeys \eqref{BFF} in every order of the labels. It violates every member of both families and \eqref{F3}, \eqref{F4}, \eqref{F5} and \eqref{F6}, each by $2$, and \eqref{G} by $1$. If one adds $[ABCDY]$ once more, the table obeys \eqref{G}, too, in every order, and it still violates all the others, also \eqref{e:excess0} and \eqref{e:excessM}, each by $2$.
\item $6\,\hat{\mathbf f}+[CY]+3\bigl([AY]+[BX]\bigr)$ obeys \eqref{BFF} and all inequalities of Theorem~\ref{t:general}, for every $M$ and in every order. It violates \eqref{F3}, \eqref{F4}, \eqref{F5} and \eqref{F6} by $4$, $3$, $\frac{14}3$ and $1$. If one adds $6\,[ABCDY]$, all this remains true, and the table also obeys \eqref{G} in every order.
\item For every $m\ge1$ the table $\mathbf t_m+(12\cdot3^m+4m+3)\,[ABCDY]$ obeys \eqref{BFF}, \eqref{G}, \eqref{F3} to \eqref{F6} and all inequalities of Theorem~\ref{t:general} in every order, except one: it violates \eqref{EM} with $M=m$, by $4$.
\item $2\,\mathbf f+[CY]+[AY]+[BX]$ obeys all inequalities of Theorem~\ref{t:general} and \eqref{F3} to \eqref{F6} in every order. It violates \eqref{BFF} and \eqref{G}, each by $2$. The table $3\,\hat{\mathbf f}+[CY]+[AY]+[BX]$ obeys the same inequalities and also \eqref{BFF} in every order, and it violates \eqref{G} by $1$.
\item Each of the following tables violates one of the bounds \eqref{F3} to \eqref{F6} and obeys the other three in every order:
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llrrrr@{}}\toprule
violates&table&\eqref{F3}&\eqref{F4}&\eqref{F5}&\eqref{F6}\\\midrule
\eqref{F3}&$90\,\mathbf f+5\,[AD]+6\,[XY]$&$-12$&$0$&$0$&$19$\\
\eqref{F4}&$88\,\mathbf f+13\,[AY]+9\,[BX]+6\,[CD]+4\,[CY]$&$0$&$-8$&$\frac{64}3$&$0$\\
\eqref{F5}&$9\,\mathbf f+[XY]$&$0$&$2$&$-\frac43$&$6$\\
\eqref{F6}&$6\,\mathbf f+[AD]$&$0$&$0$&$4$&$-1$\\\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
\end{proposition}
\begin{proof}
For a table $T$ let $V(T)$ be the right side minus the left side of one of the six inequalities \eqref{F3}, \eqref{F4}, \eqref{F5}, \eqref{F6}, \eqref{G}, \eqref{BFF}.
\begin{steps}
\item \emph{Strong subadditivity and weak monotonicity} hold for all tables.
\why{They are sums of $\mathbf f$ and tables of states, with factors $\ge0$. Use Lemma~\ref{l:fssa}.}
\item $V(T+T')\ge V(T)+V(T')$, and $V(kT)=k\,V(T)$ for $k\ge0$.
\why{This has to be said, because $V$ is not always linear: it can contain $\max\{r,s\}$ or $|r-s|$. But this term stands with a minus sign, and $\max\{r+r',s+s'\}\le\max\{r,s\}+\max\{r',s'\}$. For $|r-s|$ it is the same.}
\item \emph{The table $\mathbf f$ in the $720$ orders.} $V(\mathbf f)=-2$ in the eight orders of step (2) in Section~\ref{ss:allorders}. In the other $712$ orders $V(\mathbf f)\ge10$ for \eqref{G} and $V(\mathbf f)\ge14$ for the other five.
\why{Insert $S(i)=3$, $S(ij)=4+2h_{ij}$, $S(ijk)=5-2g_{ijk}$, as in that step. For the bound $r+s-z\le\Ip XY+u+\alpha P+\beta t$ this gives, by \eqref{e:plainfixed},
\begin{align*}
&6+4\alpha+4\beta+2(h_{AB}+h_{CD})+2(1+\alpha)(h_{BC}+h_{AD}+h_{BX}+h_{AY})+2\beta(h_{AC}+h_{BD})\\*
&\ -2(h_{CX}+h_{DY})-(4+4\beta)h_{XY}-2(\beta-\alpha)(g_{ABC}+g_{ABD})-(4+4\alpha)g_{ACX} .
\end{align*}
If $XY$ and $ACX$ are special, this is $-2$; these are the eight orders. If $XY$ is special and $ACX$ is not, then $g_{ABC}=g_{ABD}=0$ as in Section~\ref{ss:allorders}, and it is $4\alpha+2$. If another pair is special, it is at least $4\alpha+4\beta+4-\max\{4+4\alpha,2(\beta-\alpha)\}=4\beta$ for our four pairs of factors. Moreover $r=2-2h_{BC}$ and $s=2-2h_{AD}$. So $r=s$ if $XY$ is special, and otherwise $|r-s|\le2$. So the term with $|r-s|$ changes only the last number, to at least $4\beta-2\ge20$. And $4\alpha+2\ge16$. For \eqref{BFF} the same calculation gives
\begin{align*}
&78-64\,h_{XY}-16\,g_{ACX}-4(g_{ABC}+g_{ABD})-6(h_{CX}+h_{DY})+8(h_{BX}+h_{AY})\\*
&\ +16(h_{BC}+h_{AD})+6(h_{AC}+h_{BD})+50(h_{AB}+h_{CD}) ,
\end{align*}
that is, $-2$, $14$ and at least $56$ in the three cases. For \eqref{G} take the first formula with $\alpha=1$ and $\beta=3$ and add $u=4+2(h_{BX}+h_{AY}-h_{CX}-h_{DY})-4g_{ACX}$ and $3g=12+12(h_{AB}+h_{CD}-h_{XY})+6(h_{BC}+h_{AD})$ (here $g$ is the number $(z-r)+(z-s)$). The result is
\begin{align*}
&38-28\,h_{XY}-12\,g_{ACX}-4(g_{ABC}+g_{ABD})-4(h_{CX}+h_{DY})+6(h_{BX}+h_{AY})\\*
&\ +10(h_{BC}+h_{AD})+6(h_{AC}+h_{BD})+14(h_{AB}+h_{CD}) ,
\end{align*}
that is, $-2$, $10$ and at least $22$ in the three cases.}
\item \emph{States.} $V\ge0$ on every Bell pair and on the GHZ state of any five of the six systems. In the eight orders $[ABCDY]$ becomes $[ABCDY]$ or $[ABCDX]$. On both $V=0$ for \eqref{F3} to \eqref{F6}, $V=1$ for \eqref{G}, and $V=2$ for \eqref{BFF}.
\why{The six inequalities hold for all states. The numbers for Bell pairs are in Section~\ref{ss:bell}. For \eqref{BFF} they are $50$ for $AC,BD$; $24$ for $AD,BC$; $16$ for $AB$; $12$ for $CD$; $6$ for $XY$; $2$ for $CY,DX$; and $0$ for the other pairs.}
\item \emph{In the $712$ other orders no table in the proposition violates anything.}
\why{For the six inequalities use (2), (3) and (4). For Theorem~\ref{t:general}: $\PhN,\PhE\ge6$ on $\mathbf f$ and $\ge0$ on Bell pairs, by steps (2) and (3) in Section~\ref{ss:allorders}. They are also $\ge0$ on the GHZ state of five systems, because there one system is trivial (Proposition~\ref{p:trivial}, Part B). And all costs are $\ge0$.}
\item \emph{Four orders are left:} as given, $A\leftrightarrow C$, $B\leftrightarrow D$, and both together. In these orders $[ABCDY]$ does not change, $\PhN$, $\PhE$ and the four costs are $0$ on it, and $\PhN=\PhE=-2$ on $\mathbf f$.
\why{As in step (5) of Section~\ref{ss:allorders}, the mirror images give the same inequalities.}
\item \emph{(a) holds.}
\why{On $\hat{\mathbf f}$ we have $V=-2+0$ for \eqref{F3} to \eqref{F6}, $V=-2+1=-1$ for \eqref{G} and $V=-2+2=0$ for \eqref{BFF}. Every member of both families, \eqref{e:excess0} and \eqref{e:excessM} have the value $-2$, because all costs are $0$. With one more $[ABCDY]$ the value is $-2+2=0$ for \eqref{G}, $-2+4=2$ for \eqref{BFF} and $-2$ for all the others.}
\item \emph{(c) holds,} and already $\mathbf t_m$ obeys \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF} in all orders.
\why{In the four orders the $4\cdot3^m$ pairs $[AD]$ of $\mathbf t_m$ stand at $AD$, $CD$, $AB$ or $BC$. There each of the six $V$ is at least $11$. So $V(\mathbf t_m)\ge44\cdot3^m-2(12\cdot3^m+4m+3)=20\cdot3^m-8m-6\ge46$ by (2), (3) and (4). The table $[ABCDY]$ adds numbers $\ge0$. For Theorem~\ref{t:general} use Theorem~\ref{t:needed}; here $[ABCDY]$ adds numbers $\ge0$, too, and $0$ to \eqref{EM} in the given order.}
\item \emph{(b) holds.}
\why{In the four orders the Bell pairs are $[CY]+3[AY]+3[BX]$, $\,[AY]+3[CY]+3[BX]$, $\,[CY]+3[AY]+3[DX]$ and $[AY]+3[CY]+3[DX]$. By the list above and Section~\ref{ss:bell} the numbers are
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}\toprule
order&$\PhN=\PhE$&$a$&$b$&$c$&$a'$\\\midrule
as given&$-10$&$6$&$8$&$2$&$12$\\
$A\leftrightarrow C$&$-6$&$2$&$12$&$6$&$8$\\
$B\leftrightarrow D$&$-4$&$12$&$2$&$8$&$6$\\
both&$0$&$8$&$6$&$12$&$2$\\\bottomrule
\end{tabular}
\end{center}
(Another division into companions costs at least $2\cdot6=12$ on $6\mathbf f$, by step (6) in Section~\ref{ss:allorders}. So it gives nothing smaller.) Since $\PhN=\PhE$, all numbers $\Phi_*$ in Section~\ref{ss:allorders} are equal. Let $\chi_R$ and $\chi_{\Rbar}$ be the sums of the costs over the two groups. In every line $a+b=c+a'=14$, so $\chi_R+\chi_{\Rbar}=28$ for every choice of partners and groups. So for $M=1$ the value is $\Phi_*+14\ge4$. For $M\ge2$ it is at least $\Phi_*+\frac32\chi_R$. Each $\chi_R$ is a sum of two of the four costs, or twice one of them. It is $4$ or at least $8$. If it is at least $8$, the value is at least $-10+12$. If $\chi_R=4$, then $\chi_{\Rbar}=24$, and the value is at least $-10+2(2M-1)+12\cdot3^{1-M}$. This is $0$ for $M=2$, $\frac43$ for $M=3$, and at least $4$ for $M\ge4$. For \eqref{BFF}, $V(\hat{\mathbf f})=0$ and $V\ge0$ on the Bell pairs. The violations in the given order are $-12+8$, $-12+9$, $-12+\frac{22}3$ and $-12+11$. Now add $6\,[ABCDY]$. This adds $0$ to \eqref{F3} to \eqref{F6} and numbers $\ge0$ to everything else. For \eqref{G} the sum of the twelve $[ABCDY]$ and the six $\mathbf f$ is $12-12=0$, and the Bell pairs give $2$, $6$, $8$ and $12$ in the four orders.}
\item \emph{(d) holds.}
\why{In the first two orders the Bell pairs are $[AY],[BX],[CY]$. Here $\PhN=\PhE=-4+2=-2$ and $(a,b,c,a')=(2,4,2,4)$. In the other two they are $[AY],[CY],[DX]$, with $\PhN=\PhE=0$ and $(4,2,4,2)$. (Another division costs at least $2\cdot2=4$.) So $\chi_R+\chi_{\Rbar}=12$ and $\chi_R\ge4$ for every choice. The value is $\Phi_*+6\ge4$ for $M=1$ and at least $\Phi_*+\frac32\cdot4\ge4$ for $M\ge2$. For \eqref{F3} to \eqref{F6} at least one pair $[CY]$ is there, so $V\ge-4+\frac{22}3>0$. In the given order $V=-4+2=-2$ for \eqref{BFF} and for \eqref{G}. Now take $3\,\hat{\mathbf f}$ in the place of $2\,\mathbf f$. The Bell pairs and the costs are the same, and $\PhN=\PhE$ is $-6+2=-4$ in the first two orders and $-6+4=-2$ in the other two. (Another division costs at least $2\cdot3=6$.) So the value is at least $-4+6=2$ for $M=1$ and at least $-4+\frac32\cdot4=2$ for $M\ge2$. For \eqref{F3} to \eqref{F6} it is at least $-6+\frac{22}3>0$. For \eqref{BFF} it is $0+2$ in the first two orders and $0+4$ in the other two. For \eqref{G} it is $-3+2=-1$ in the given order.}
\item \emph{(e) holds.}
\whyend{In each sum at most one of the pairs $[AD]$ and $[BC]$ occurs, and $r=s$ on all other pieces. So here the values add up. They are, for \eqref{F3}, \eqref{F4}, \eqref{F5}, \eqref{F6}:
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lllll@{}}\toprule
table that violates&as given&$A\leftrightarrow C$&$B\leftrightarrow D$&both\\\midrule
\eqref{F3}&$-12,\,0,\,0,\,19$&$48,\,50,\,60,\,74$&$28,\,50,\,\frac{40}3,\,94$&$-12,\,0,\,0,\,19$\\
\eqref{F4}&$0,\,-8,\,\frac{64}3,\,0$&$0,\,13,\,\frac{46}3,\,33$&$0,\,13,\,\frac{46}3,\,33$&$120,\,154,\,\frac{292}3,\,222$\\
\eqref{F5}&$0,\,2,\,-\frac43,\,6$&$0,\,2,\,-\frac43,\,6$&$0,\,2,\,-\frac43,\,6$&$0,\,2,\,-\frac43,\,6$\\
\eqref{F6}&$0,\,0,\,4,\,-1$&$12,\,10,\,16,\,10$&$8,\,10,\,\frac{20}3,\,14$&$0,\,0,\,4,\,-1$\\\bottomrule
\end{tabular}
\end{center}
In each line all negative numbers belong to one and the same bound, the one in the first column.}
\end{steps}
\end{proof}
\emph{What does this say?}
\begin{itemize}[itemsep=2pt]
\item (a): none of the new inequalities, \eqref{G} included, follows from strong subadditivity, weak monotonicity and \eqref{BFF}. And \eqref{G} implies none of the others.
\item (b) and (c): the bounds with fixed factors do not follow from the family and \eqref{G}, and no member of the family follows from the bounds with fixed factors and \eqref{G}.
\item (d): the family and the bounds with fixed factors do not imply \eqref{BFF}. Even together with \eqref{BFF} they do not imply \eqref{G}. So, together with (b) and (c): none of our Theorems~\ref{t:main1}, \ref{t:main3} and \ref{t:main4} follows from the other two.
\item (e): none of the four bounds with fixed factors follows from the other three.
\end{itemize}

Proposition~\ref{p:tables} does not mention the bounds \eqref{e:noRbar} without the costs of $\Rbar$. The next proposition says that they change nothing in this list, and that no \eqref{EMp} follows from the other inequalities. (The table in its part (c) violates the same bound for the partners of \eqref{NM}, too, by the same number, because there $\PhN=\PhE$ and $c=a$. But not every bound \eqref{e:noRbar} is new: if both groups have the same costs, it follows from \eqref{e:general} with $M=1$.)

\begin{proposition}[the bounds without the costs of $\Rbar$]\label{p:noRbar}
Take the bounds \eqref{e:noRbar} for all choices and all $M\ge1$, in every order of the labels.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
\item $\hat{\mathbf f}$ violates \eqref{EMp} for every $M$, by $2-\eta_M$.
\item The tables in (c) and (d) of Proposition~\ref{p:tables} obey all these bounds, both tables in (d). So does the second table in (b), the one with the added $6\,[ABCDY]$.
\item Let $M\ge1$ and $k=3^{M-1}$. The table
\[
(6M+2+3k)\,\mathbf f+M\,[AC]+(M+k)\,[XY]+[AY]+[CY]+(2k-1)\,[BX]
\]
obeys strong subadditivity, weak monotonicity, all inequalities of Theorem~\ref{t:general}, \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF}, in every order. It violates \eqref{EMp} by $4-2M\eta_M\ge2$.
\end{enumerate}
\end{proposition}
\begin{proof}
\begin{steps}
\item The right side minus the left side of \eqref{e:noRbar} is $\Phi_*+\bigl(M-\frac12\bigr)\chi_R+\eta_M\bigl[u+t+\frac M2\,\chi_R\bigr]$, with $\Phi_*$ from step (1) in Section~\ref{ss:allorders}. In the $712$ orders of step (5) of the last proof it is $\ge0$ on all these tables.
\why{There $\Phi_*\ge0$, by that step. And $u$, $t$ and $\chi_R$ are $\ge0$ by strong subadditivity.}
\item \emph{(a) holds.}
\why{On $\hat{\mathbf f}$ we have $\PhE=-2$, $a=0$, $u=1$ and $t=0$.}
\item \emph{(b) holds for the tables in (c) and (d).}
\why{$\mathbf t_m$ obeys the bounds by Section~\ref{ss:meaning}, and $[ABCDY]$ adds numbers $\ge0$. For the first table in (d): $\Phi_*\ge-2$ and $\chi_R\ge4$ by step (10) of the last proof, so $(M-\frac12)\chi_R\ge2$. For the second one $\Phi_*\ge-4$, $\chi_R\ge4$ and $u+t=3$. So the value is at least $-4+2+5$ for $M=1$ and at least $-4+6$ for $M\ge2$.}
\item \emph{(b) holds for the second table in (b) of Proposition~\ref{p:tables},} $6\,\mathbf f+12\,[ABCDY]+[CY]+3([AY]+[BX])$.
\why{In the four orders $u+t=12$, and $\Phi_*$ and the costs are those of step (9). Let first $\chi_R=4$. In the given order the value is $-10+2(2M-1)+\eta_M(12+2M)$. This is $6$, $0$ and $\frac{18}{13}$ for $M=1,2,3$, and more than $4$ for $M\ge4$. In the other three orders $\Phi_*\ge-6$, and the value is at least $-6+2+14$ for $M=1$ and at least $-6+6$ for $M\ge2$. Otherwise $\chi_R\ge8$, and the value is at least $-10+4+16$ for $M=1$ and at least $-10+12$ for $M\ge2$.}
\item \emph{The table in (c) obeys Theorem~\ref{t:general}.}
\why{It is a sum of $\mathbf f$ and tables of states. Write $m$ for the number $M$ in Theorem~\ref{t:general}, and $j=m-M$. $A\leftrightarrow C$ does not change the table. In the given order $\PhN=\PhE=-2(6M+2+3k)+2M+6(M+k)+2=-(4M+2)$ and $(a,b,c,a')=(2,4k,2,4k)$. Each row has one site with the cost $2$ and one with $4k$. So $\chi_R$ is $4$, $2+4k$ or $8k$, and $\chi_R+\chi_{\Rbar}=4+8k$. If $\chi_R=4$, the value is $-(4M+2)+4(m-\frac12)+4k\,3^{1-m}=4\,(j-1+3^{-j})\ge0$. Otherwise it is at least $4(k-M)\ge0$, its value for $m=1$. After $B\leftrightarrow D$ the pairs $[BX]$ become $[DX]$. Then $\PhN=\PhE=4k-4M-4$, and the costs are $(4k,2,4k,2)$. If $\chi_R=4$, the value is $4k-6+4(j+3^{-j})\ge4k-2$. Otherwise it is at least $8k-4M-2\ge2$. (Another division into companions costs at least $2(6M+2+3k)$. This is more than $4k$.)}
\item \emph{It obeys \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF}.}
\why{In the given order the values are $8M+12k+4$, $10M+14k+5$, $\frac13(20M+10+32k)$, $14M+18k+7$, $8M-2$ and $44M-2$. After $B\leftrightarrow D$ the pairs $[DX]$ add numbers $\ge0$. For the $712$ orders see step (5) of the last proof.}
\item \emph{It violates \eqref{EMp}.}
\whyend{$u$ and $t$ are $0$ on all its pieces. So the value is $-(4M+2)+2(2M-1)+2M\eta_M=-(4-2M\eta_M)$. And $M\eta_M=\frac{2M}{3^M-1}\le1$.}
\end{steps}
\end{proof}

\emph{All uses of the inequalities are covered.} One may also put several labels in one place, for instance $AB$ in the place of $A$. Then another place is empty, and all inequalities of Theorem~\ref{t:general}, the bounds \eqref{e:noRbar}, \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF} follow from strong subadditivity alone (Section~\ref{ss:trivial}; the proof there uses nothing else, so it holds for tables as well).

\emph{The whole family of \cite{BFF}.} From \eqref{BFF} the authors go on to a large family of further inequalities, in which more registers are made before the checks. (This family can be reduced to a finite list; this is their Theorem 17. So it describes a polyhedron.) From the literature: the table $\hat{\mathbf f}$ satisfies \emph{all} inequalities of this family. It is the seventh row of the file \texttt{anc/trees/normal-form/lifts.json} in their supplement, and the statement is a part of the proof of their Theorem 20 (page 35). The tables in (a), (b) and (c) and the second table in (d) of Proposition~\ref{p:tables} are sums of $\hat{\mathbf f}$ and tables of states. So they satisfy the whole family as well, and the conclusions of (a), (b) and (c) and what (d) says about \eqref{G} remain true if \eqref{BFF} is replaced by the whole family.

\emph{Inequalities for more systems.} An inequality for six or more systems can also be used for five systems, if some of its places stay empty or contain several systems. For the inequalities that are known explicitly this gives nothing new. For the inequality of \cite{BFF} for six systems it is shown there (page 40): with one empty place it follows from strong subadditivity and weak monotonicity. The inequalities that are written out in \cite{OKeefe}, \cite{Nine}, \cite{Peng}, \cite{Titov} and \cite{Note220} were examined with exact numbers, Theorem 16 of \cite{Peng} by a short calculation and the others by a program: whatever one puts in their places, for five systems they are consequences of strong subadditivity and weak monotonicity. (Some of these texts also describe general methods that give more inequalities. We did not examine those.)

\emph{The factor of $u$.} More is true. Suppose that an inequality
\[
r+s-z\ \le\ c_1\,\Ip XY+c_2\,u+\alpha\,P+\beta\,t+\gamma\,(z-r)+\gamma'(z-s)
\]
follows from strong subadditivity, weak monotonicity and the whole family of \cite{BFF}. Then it holds for $\hat{\mathbf f}$. There $r=s=z=3$ and $u=1$, and all other terms on the right side are $0$. So $3\le c_2$. Their family never gives a factor of $u$ below $3$, no matter how large the other factors are.

\emph{Consequence for states.} No quantum state has entropies proportional to one of the tables in the two propositions, and no sequence of states comes arbitrarily close to it. An inequality with fixed coefficients that holds for all states also holds for limits and for positive multiples of their entropies, and here at least one is violated by a fixed amount.

\subsection{What is different in the proof}\label{ss:different}

The plan is that of \cite{BFF}: many copies; registers $B_1,D_1$ from $X$ and $A_1,C_1$ from $Y$; four checks; the success probability computed along the rows; the environment that the first preparations leave behind; estimates for three entropies; strong subadditivity for the final state. So are the class $\Lc Ha$ and most lemmas of Sections~\ref{s:typical} to \ref{s:across} and \ref{ss:normestimates}. Further registers in a row are theirs as well (their Section 8), and also the freedom to choose which partners are kept (their Theorem 14). There are seven differences. The first two, and the fifth, are also in the companion text \cite{FixedFactors}, and the first two and the last one in \cite{SharperForms}.
\begin{enumerate}[itemsep=3pt]
\item \emph{The environment.} Berta, Fanizza and Fraser delete all eigenvectors of the environment whose eigenvalues are larger than about $2^{-n(h-\iota)}$, where $\iota$ is the price of the same preparation. We lower the large eigenvalues, and we lower them to the smaller value $2^{-nh}$ (Section~\ref{s:cutting}). The price of later checks has the same bound $\iota$ in both cases. The reason is that one factor in a Cauchy--Schwarz estimate is a success probability; they bound it by $1$, and we keep it (Lemma~\ref{l:piece}).

Maley \cite{Maley} studies this step of \cite{BFF} for its own sake: how small can the eigenvalues of the environment be made, if later checks may become rarer by a given exponent? Maley shows that the level is never larger than $h+\Ipc XOB$ at the price $\iota$ (equation (2.3) there; it follows from inequality (2.2) there, which is our \ru{RR1} in the language of states). For one example, a random bit $X$ and two pure qubit states of $L$, Theorem~1.1 there says that the best level at the price $\iota=\Ip BL$ is $1$. If $B$ repeats the bit of $X$ and $O$ is empty, the soft cut has this level, and the level of \cite{BFF} is $1-\Ip BL$. So in this example the larger level was known. Maley draws no conclusion for entropy inequalities.
\item \emph{The pair check.} For their Theorem 1 the authors of \cite{BFF} check all four sites with a test that uses two further systems as helpers; the helpers are then averaged out (their Lemma 4). Our pair check uses the amplitudes of the state $\psi$ itself. It grew out of an operator in \cite{Astra}, Section 2. There the marginal of a pair of systems, rescaled, is applied as a filter, for states whose entropies are close to one special table, and its effect across the cut is bounded by an expansion like the one in step (2) of the proof of Lemma~\ref{l:pair}. Here the operator is made from the amplitudes, so that the rescaled marginal is its effect $T^\dagger T$; the companions can be chosen freely; and the costs are computed for every state. (Checks with plain typical projections, after which the checked registers are thrown away, also occur in \cite{Titov}, in a proof for sixteen systems, and in a similar form in \cite{Nine}, Section 3.4. And the note \cite{Note220}, Section 3.5, also makes a test from a marginal of the state itself.)
\item \emph{All four partners are kept, and one state is used twice} (Section~\ref{s:four}). In \cite{BFF} two partners are kept and two are discarded, and strong subadditivity is used once for the final state. The price of the experiment then appears three times. Here it appears twice, because the first entropy is bounded by the trace of an operator that does not know the success probability.
\item \emph{Repeated checks, and the elimination of the unknown exponents} (Section~\ref{s:repeat}). This is where the parameter $M$ comes from. The idea to repeat a pair check is from an earlier text \cite{SharperForms}. The elimination of the exponents, and with it the factor $3^{1-M}$, is new.
\item \emph{The length of the vector before the last checks} (Lemma~\ref{l:short}). That this length enters the estimate of the first entropy is in \cite{BFF}, Lemma 12 (the number $\lambda$ there). They use it for the checks of additional sites, which occur for six systems; in their experiment for five systems $\lambda$ is $0$. Here the length is taken after the two direct checks, and it is bounded with the help of the soft cut, by the comparison with random registers.
\item \emph{The check through a third system} (Section~\ref{s:third}).
\item \emph{The check with two helpers, for \eqref{G}} (Section~\ref{ss:mediated}). Its two comparisons are those of Lemma 4 in \cite{BFF}. There the helpers are averaged out. Here they are kept and sorted to the two sides; the numbers of both versions are compared at the end of Section~\ref{ss:mediated}. Moreover the dropped partners have direct checks, which need no helpers, and the partners of $B$ and $C$ are kept, so that $\Ip AB+\Ip CD$ cancels (Section~\ref{ss:gproof}).
\end{enumerate}

\subsection{Other inequalities beyond strong subadditivity}\label{ss:otherwork}
\emph{Under exact conditions.} Linden and Winter \cite{LW} proved an inequality for four parties that holds if three conditional informations are exactly $0$. Majenz \cite[Theorem 2.9]{Majenz} showed that one of the three may be different from $0$, if it is added to the bound. Cadney, Linden and Winter \cite{CLW} proved infinitely many inequalities with two such conditions. The inequalities of this text have no conditions.

\emph{For all states.} Besides the inequalities for five systems, \cite{BFF} contains one for six systems (their Theorem 21). In December 2026 and on 1 January 2027 other authors proved different inequalities that hold for all states and do not follow from strong subadditivity and weak monotonicity. They have eight or more systems, for example a paper with eight \cite{OKeefe} and one with nine systems \cite{Nine}, Peng \cite{Peng} with twelve and twenty, Titov \cite{Titov} with sixteen, and the note \cite{Note220} with $28$. (All these texts, \cite{BFF} included, are recent and, as far as we know, not refereed.)

\emph{Infinite families, and regions that are not polyhedra.} For classical random variables Mat\'u\v s \cite{Matus} found infinitely many inequalities for the entropies of four variables and showed that the region of all entropies is not a polyhedron. For quantum states other authors proved in December 2026 corresponding statements about the region of all entropies: Peng \cite{Peng} for twenty or more systems, Titov \cite{Titov} for sixteen or more, \cite{Nine} for nine or more, and \cite{OKeefe} for eight or more. For five systems this is open, as far as we know. Our Theorem~\ref{t:nolist} is a statement of a different kind: it is about the inequalities that are known for five systems, and not about the region of all entropies.

As far as we know, it is open whether there is an inequality for all states of four parties beyond strong subadditivity and weak monotonicity.

\section{Checks on simple states}\label{s:simple}

Here we compute both sides for the GHZ states and for Bell pairs, and we look at the cases in which the inequalities say nothing new. Such checks find wrong signs, wrong letters and mistakes in the bookkeeping. They say little about the factors of $P$ and $t$ and about the costs: for the GHZ states of Section~\ref{ss:ghz} and for all Bell pairs \eqref{EM}, \eqref{F3} to \eqref{F6} and \eqref{G} would be true even without these terms, and \eqref{G} also without the term with $g$. (This is not so for every GHZ state. If $A$, $C$, $D$ and $Y$ hold the bit and $B$ and $X$ are empty, then $r=0$, $s=z=t=1$ and $\Ip XY=u=P=0$, so \eqref{F3}, \eqref{F4} and \eqref{F6} need the term with $t$. And \eqref{NM} needs a term with $t$ for a Bell pair between $C$ and $D$, and a term with $P$ if $A$, $B$, $X$ and $Y$ hold the bit and $C$ and $D$ are empty: there it reads $2\le1+P$ with $P=2$.)

\subsection{GHZ states}\label{ss:ghz}
\emph{Example 1}, the same random bit in all six systems. Each information that we need is $1+1-1=1$, and each conditional information is $1+1-1-1=0$. So $r=s=z=\Ip{AD}{BC}=\Ip XY=\Ip AB=\Ip CD=1$, and $u$, $t$, $P$ and all costs are $0$. For every $M$, \eqref{EM} reads $2\le2$ and \eqref{NM} reads $4\le4$. \eqref{F3} to \eqref{F6} and \eqref{G} read $1\le1$.

\emph{Example 2}, the same with empty $X$. Now $\Ip XY=0$ and $u=\Ipc B{AC}X=\Ip B{AC}=1$; everything else is as before. All these inequalities are equalities again, except \eqref{G}, which reads $1\le2$. The same holds if $Y$ is empty and $X$ knows the bit; then $\Ipc A{BD}Y=1$.

\subsection{One Bell pair}\label{ss:bell}
Let two of the six systems, call them $i$ and $j$, share a Bell pair, and let the other four be empty. All informations can then be read off from the letters, by the following rule.

\begin{lemma}\label{l:bell}
For a Bell pair between $i$ and $j$ and disjoint blocks $U,V,W$ ($W$ may be empty; then the information is $\Ip UV$): $\Ipc UVW=2$ if one of $i,j$ lies in $U$ and the other one in $V$. In all other cases $\Ipc UVW=0$.
\end{lemma}
\begin{proof}
$\Sp J=1$ if $J$ contains exactly one of $i,j$, and $\Sp J=0$ otherwise. Insert this in $\Sp{UW}+\Sp{VW}-\Sp W-\Sp{UVW}$. The expression does not change if $U$ and $V$ are exchanged or if $i$ and $j$ are exchanged. So the following cases are enough.
\begin{steps}
\item $i\in U$, $j\in V$: the value is $1+1-0-0=2$.
\why{$UW$ contains only $i$. $VW$ contains only $j$. $W$ contains none of them, and $UVW$ contains both.}
\item $i\in U$, $j\in W$: the value is $0+1-1-0=0$.
\why{$UW$ and $UVW$ contain both. $VW$ and $W$ contain only $j$.}
\item $i\in U$, and $j$ is in none of the three blocks: the value is $1+0-0-1=0$.
\why{$UW$ and $UVW$ contain only $i$. $VW$ and $W$ contain none of them.}
\item $i\in W$, and $j$ is in none of the three blocks: the value is $1+1-1-1=0$.
\why{All four blocks contain only $i$.}
\item Both in the same block, or both in none: the value is $0$.
\whyend{Each of the four blocks contains either both or none of them, so all four entropies are $0$.}
\end{steps}
\end{proof}
With the lemma one only has to look where the two letters stand. For example, for the pair $AD$: $s=z=2$, $r=0$; $\Ipc A{BD}Y=2$, so $u=2$; $\Ipc D{AC}B=2$, so $t=2$; $\Ip{AD}{BC}=0$; and $c=a'=2$, because $\Ipc D{AX}C=\Ipc A{DY}B=2$. All other terms are $0$. In the next table $\PhE$ is the right side minus the left side of \eqref{EM} without the costs, and $\PhN$ the same for \eqref{NM}.
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}\toprule
&\multicolumn{3}{c}{\eqref{EM}}&\multicolumn{3}{c}{\eqref{NM}}&\multicolumn{5}{c}{right side minus left side of}\\
pair&$\PhE$&$a$&$b$&$\PhN$&$c$&$a'$&\eqref{F3}&\eqref{F4}&\eqref{F5}&\eqref{F6}&\eqref{G}\\\midrule
$AX,BY,CX,DY$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$&$0$\\
$AY$&$0$&$2$&$0$&$0$&$0$&$2$&$0$&$0$&$0$&$0$&$0$\\
$BX$&$0$&$0$&$2$&$0$&$0$&$2$&$0$&$0$&$0$&$0$&$0$\\
$CY$&$2$&$0$&$2$&$2$&$2$&$0$&$8$&$9$&$\frac{22}3$&$11$&$2$\\
$DX$&$2$&$2$&$0$&$2$&$2$&$0$&$8$&$9$&$\frac{22}3$&$11$&$2$\\
$AC$, $BD$&$2$&$0$&$0$&$2$&$0$&$0$&$2$&$2$&$2$&$2$&$14$\\
$XY$&$6$&$0$&$0$&$6$&$0$&$0$&$18$&$20$&$\frac{50}3$&$24$&$6$\\
$AD$, $BC$&$4$&$0$&$0$&$10$&$2$&$2$&$12$&$12$&$16$&$11$&$16$\\
$CD$&$10$&$2$&$2$&$4$&$0$&$0$&$24$&$22$&$28$&$22$&$12$\\
$AB$&$10$&$2$&$2$&$4$&$0$&$0$&$20$&$22$&$\frac{56}3$&$26$&$12$\\\bottomrule
\end{tabular}
\end{center}
No number is negative. The first line says more: one can add such pairs to any state without changing the two sides of the inequalities in this table, because the entropies of independent systems add up. The pairs $AY$ and $BX$ change only the costs. This is used in Section~\ref{s:needed}.

\subsection{If one system is missing}\label{ss:trivial}

\begin{proposition}\label{p:trivial}
If at least one of the systems $A,B,C,D,X,Y$ is trivial (one-dimensional), then all inequalities of Theorem~\ref{t:general}, for every $M$, and \eqref{F3} to \eqref{F6} and \eqref{G} follow from strong subadditivity. The same is true for \eqref{BFF}.
\end{proposition}
\begin{proof}
Let $\PhN,\PhE$ be the numbers of Section~\ref{ss:allorders}. We use \ru{EN4} (more systems, more information) and the chain rule \ru{EN2} without quoting them each time.
\proofpart{Part A. The fixed factors, \eqref{G} and \eqref{BFF}.}
\begin{steps}
\item \emph{$A$ is trivial:} $s=0$ and $r\le t$.
\why{$r=\Ip BC\le\Ip C{BD}=\Ipc C{BD}A\le t$.}
\item \emph{$C$ is trivial:} $r=0$ and $s\le P+t$.
\why{$s=\Ip AD\le\Ip A{BD}=\Ip AB+\Ipc ADB$. Here $\Ip AB=\Ipc ABC\le P$ and $\Ipc ADB\le\Ipc D{AC}B\le t$.}
\item \emph{$X$ is trivial:} $r\le u$ and $s\le u+t$.
\why{$u\ge\Ipc B{AC}X=\Ip B{AC}$. So $r=\Ip BC\le u$ and $\Ip AB\le u$. And $s\le\Ip AB+\Ipc ADB\le u+t$ as in (2).}
\item If $B$, $D$ or $Y$ is trivial, the same holds with $r$ and $s$ exchanged. So $\max\{r,s\}\le u+P+t$ in all cases.
\why{The mirror. It exchanges $r$ and $s$, and it leaves $u$, $P$ and $t$ as they are.}
\item \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF} hold.
\why{Their left sides are at most $2\max\{r,s\}-z\le\max\{r,s\}\le u+P+t$, because $z\ge\max\{r,s\}$ (Lemma~\ref{l:signs}). Each right side contains $u$, $P$ and $t$ at least once, and all other terms are $\ge0$; for \eqref{G} and \eqref{BFF} this uses $g\ge0$ and $12g-6|r-s|\ge6g\ge0$ from Lemma~\ref{l:signs}.}
\end{steps}

\proofpart{Part B. The general theorem.} It is enough to show $\PhN\ge0$ and $\PhE\ge0$.
\begin{steps}[resume]
\item If $\PhN,\PhE\ge0$, then all inequalities of Theorem~\ref{t:general} hold.
\why{By step (1) in Section~\ref{ss:allorders} the right side minus the left side is $\PhN$, $\PhE$ or a mean of them, plus costs that are $\ge0$.}
\item $\PhE\ge0$, that is, $r+s\le\Ip{AD}{BC}+\Ip XY+P+u+2t$.
\why{\emph{$A$ or $C$ trivial:} $r+s\le P+t$ by (1) and (2). \emph{$X$ trivial:} $r\le u$ by (3), and $s\le\Ip AB+\Ipc ADB\le\Ip{AD}{BC}+t$. The other three cases are the mirror images, and $\PhE$ does not change in the mirror.}
\item $\PhN\ge0$, that is, $2\,\Ip AB+2\,\Ip CD\le z+r+s+\Ip XY+P+u+2t$.
\whyend{\emph{$A$ trivial:} $\Ip AB=0$, and $\Ip CD\le\Ip C{BD}=\Ipc C{BD}A\le t$. \emph{$C$ trivial:} $\Ip CD=0$. Here $\Ip AB=\Ipc ABC$, and also $\Ip AB\le\Ip A{BD}=s+\Ipc ABD$. So $2\,\Ip AB\le s+P$. \emph{$X$ trivial:} $\Ip AB\le u$ by (3), and $\Ip AB\le\Ip B{AC}=r+\Ipc ABC\le z+P$. Moreover $\Ip CD\le\Ip C{BD}=r+\Ipc CDB$ and $\Ip CD\le\Ip D{AC}=s+\Ipc CDA$, so $2\,\Ip CD\le r+s+t$. Add the three bounds. The other three cases are the mirror images.}
\end{steps}
\end{proof}

\begin{corollary}[nothing new for four parties]\label{c:four}
Let $\rho$ be a state of four systems, and let a fifth system purify it. Put these five systems, in any order and in any grouping, in the places $A,B,C,D,X,Y$. Then all inequalities of Theorem~\ref{t:general}, the bounds \eqref{e:noRbar}, \eqref{F3} to \eqref{F6}, \eqref{G} and \eqref{BFF} follow from strong subadditivity.
\end{corollary}
\begin{proof}
\begin{steps}
\item At least one of the six places stays empty.
\why{The six places have to be disjoint blocks of five systems.}
\item The inequalities follow from strong subadditivity.
\whyend{An empty block is a trivial system. Use Proposition~\ref{p:trivial}. For \eqref{e:noRbar}: by its proof every number $\Phi_*$ of Section~\ref{ss:allorders} is $\ge0$, and the right side of \eqref{e:noRbar} minus its left side is such a number plus terms that are $\ge0$.}
\end{steps}
\end{proof}
For \eqref{BFF} there is a shorter argument in \cite{BFF}, page 41. For the whole family of \cite{BFF} the corresponding statement is their Theorem 24.

\subsection{States for which nothing new is said}\label{ss:classical}

For four systems $A,B,X,Y$ the inequality
\begin{equation}\label{e:ingleton}
\Ip AB\ \le\ \Ipc ABX+\Ipc ABY+\Ip XY
\end{equation}
is called Ingleton's inequality \cite{Ingleton}. It does not hold for all states, and not even for all classical random variables $A,B,X,Y$. But it holds for many states. For these the new inequalities follow from strong subadditivity.

\begin{proposition}\label{p:ingleton}
Let a pure state on $ABCDXY$ satisfy \eqref{e:ingleton}. Then $r+s-z\le\Ip XY+u$, as a consequence of strong subadditivity. All inequalities of Theorem~\ref{t:general}, \eqref{F3} to \eqref{F6} and \eqref{G} then follow, too.
\end{proposition}
\begin{proof}
\begin{steps}
\item $\Ip AB-(r+s-z)=\Ipc A{BC}D+\Ipc BDC$.
\why{Write $S$ for $S_\psi$. The left side is $S(CD)-S(ABCD)-S(C)+S(BC)-S(D)+S(AD)$; the terms $S(A)$, $S(B)$ and $S(AB)$ cancel. The right side is $S(AD)+S(BCD)-S(D)-S(ABCD)$ plus $S(BC)+S(CD)-S(C)-S(BCD)$. This is the same. (The identity is also in \cite{BFF}, equation (24).)}
\item $u=\Ipc ABX+\Ipc ABY+\Ipc BC{AX}+\Ipc AD{BY}$.
\why{Chain rule \ru{EN2}: $\Ipc B{AC}X=\Ipc BAX+\Ipc BC{AX}$ and $\Ipc A{BD}Y=\Ipc ABY+\Ipc AD{BY}$.}
\item The following identity holds:
\begin{equation}\label{e:ingid}
\begin{aligned}
\Ip XY+u-(r+s-z)&=\bigl[\,\Ipc ABX+\Ipc ABY+\Ip XY-\Ip AB\,\bigr]\\
&\quad+\Ipc BC{AX}+\Ipc AD{BY}+\Ipc A{BC}D+\Ipc BDC .
\end{aligned}
\end{equation}
\why{Add (1) and (2), and $\Ip XY-\Ip AB$ on both sides.}
\item $r+s-z\le\Ip XY+u$. In the following let $\Xi\ge0$ be the left side of \eqref{e:ingid}.
\why{The square bracket in \eqref{e:ingid} is $\ge0$ by assumption, and the other four terms are $\ge0$ by \ru{EN3}.}
\item \eqref{F3} to \eqref{F6} and \eqref{G} hold.
\why{$|r-s|\le P+t$: by the chain rule $\Ip AB$ is $r+\Ipc ABC-\Ipc BCA$ and also $s+\Ipc ABD-\Ipc ADB$, and $\Ipc BCA$, $\Ipc ADB$ are parts of $t$. So by (4) the left sides of \eqref{F3} to \eqref{F6} are at most $\Ip XY+u+P+t$. For \eqref{G} (4) alone is enough, because $u$, $P$, $t$ and $g$ are $\ge0$.}
\item $\PhE=\Xi+P+t+y_A+y_B+\Ipc AB{CD}+\Ipc CD{AB}\ge0$.
\why{$\PhE=z+k-2\sigma+\Omega$ with $k=\Ip AB+\Ip CD$, $\sigma=r+s$ and $\Omega=\Ip XY+P+u+2t$. Insert $k$ from \eqref{e:id2}.}
\item $\PhN=\Xi+P+4t-2(y_A+y_B)-2\,\Ipc AB{CD}-2\,\Ipc CD{AB}\ge0$.
\why{The equality is obtained in the same way from $\PhN=z+\sigma-2k+\Omega$. Then use three bounds: $P+t\ge(y_A+y_B)+2\,\Ipc AB{CD}$, by \eqref{e:id1} and $c\ge0$; $t\ge y_A+y_B$; and $t\ge2\,\Ipc CD{AB}$. The last two are \ru{EN4} and the chain rule for the two terms of $t$. Their sum is $P+3t$.}
\item All inequalities of Theorem~\ref{t:general} hold.
\whyend{(6), (7), and step (6) in the proof of Proposition~\ref{p:trivial}.}
\end{steps}
\end{proof}

For the same reason as in Corollary~\ref{c:four} the bounds \eqref{e:noRbar} follow as well. Two important kinds of states satisfy \eqref{e:ingleton}:
\begin{itemize}
\item \emph{Stabiliser states} (\cite{LMRW}, \cite{GrossWalter}). A stabiliser state of $m$ qubits is the common eigenvector, with eigenvalue $1$, of $2^m$ commuting products of Pauli matrices with signs. The GHZ states and the Bell pairs are of this kind. So are the \emph{graph states}: one starts with qubits in the state $(\ket0+\ket1)/\sqrt2$ and applies the gate $\mathrm{diag}(1,1,1,-1)$ to some of the pairs. (Each of our six systems may consist of several of the $m$ qubits.)
\item \emph{States with $\Spc X{ABCD}\ge0$}, for instance if $A,B,C,D,X$ are classical random variables, or if $X$ and $ABCD$ are not entangled. Here is the reason; it is from \cite{BFF}, Remark 7. First, $\Ip AB\le\Ip A{BX}=\Ip AX+\Ipc ABX$ by \ru{EN4} and \ru{EN2}. Second, $\Ip AX=\Sp X-\Spc XA\le\Sp X$, because $\Spc XA\ge\Spc X{ABCD}\ge0$ by \ru{EN3}. Third, $\Ip XY=\Sp X+\Spc X{ABCD}\ge\Sp X$ by \eqref{e:w1}. Together $\Ip AB\le\Ip XY+\Ipc ABX$.
\end{itemize}
\emph{What does this mean for tests?} A state that violates $r+s-z\le\Ip XY+u$ has to violate Ingleton's inequality, and by more than the sum of the last four terms in \eqref{e:ingid}. We know no such state. Tests with stabiliser states, however many, can find a mistake in a single step of the proof, but they cannot refute the theorems. And no test with states that we know of says anything about the factors of $a$, $b$, $c$, $a'$ and about the second $t$ in the family.

\section{Questions a careful reader will ask}\label{s:questions}

\question{The probability $p$ may be as small as $2^{-5n}$. Is it allowed to use strong subadditivity for such a rare state?}{q:rare}
Yes. Strong subadditivity is a theorem about all states, that is, about all positive operators with trace one. $\xi=\proj w/p$ is such an operator, so the theorem applies. How rare $\xi$ is plays a role only through the terms $\log\frac1p$ in Lemma~\ref{l:three}.

\question{The pair checks may have a norm larger than one. Is $p$ still a probability?}{q:norm}
Not always. The pair check $T=2^{n\Sp{UV}/2}\mathsf M^\dagger$ can have a large norm, and then $p=\norm w^2$ may be larger than one and $\ell$ may be negative. The proof never uses $p\le1$. It uses only that $\xi=\proj w/p$ is a state, and upper bounds for $\ell$ and $\ell_m$ (Proposition~\ref{p:success}). If one wants a real measurement, one multiplies each pair check by $2^{-nc}$ with a fixed number $c$ that is so large that the result is a contraction. The state $\xi$ does not change at all, because the factor cancels in $\proj w/p$.

\question{$B_1$ plays the role of $B$ while $B$ is still there. Does this violate the no-cloning theorem (an unknown quantum state cannot be copied)?}{q:clone}
No. $B_1$ is not a copy of $B$. It is a register that passes certain checks with a certain probability, and the checks change the state. Example: let $A$ and $B$ share a Bell pair, and let $X$ be trivial. The preparation produces a Bell pair $B_1B_2$. A check of $A$ with $B_1$ projects these two systems onto a Bell pair. It succeeds with probability $\frac14$; this is the price $\Ip B{A}=2$. After success $A$ is in a Bell pair with $B_1$, and $B$ is in a Bell pair with $B_2$. So $A$ has left $B$ and is now entangled with $B_1$. At no time are both $B$ and $B_1$ entangled with $A$.

\question{The checks destroy the original correlations. Why are we allowed to conclude something about $\psi$ from $\xi$?}{q:destroy}
We never claim that $\xi$ looks like $\psi$. We claim inequalities for entropies of $\xi$, and the numbers in these inequalities are entropies of $\psi$. They come from the typical projections and from the pair checks, which are built from the marginals and the amplitudes of $\psi$.

\question{In Section~\ref{s:four} strong subadditivity is used twice. Why does this help? One could use it twice for two different states.}{q:samestate}
The two inequalities contain the numbers $\kappa_R$ and $\kappa_{\Rbar}$ with opposite signs. These numbers belong to the final state, and we do not know them. If the two inequalities were about different states, the numbers would be different ones and would not cancel. If $G_R$ and $G_{\Rbar}$ are projections, as in the two examples, then both numbers are $0$. Then one use is enough, and one gets $\sum_{e\in R}\chi_e$ in the place of $\frac12\sum_e\chi_e$.

\question{Why are the two sites of a group taken from different rows?}{q:rows}
The marginal of $v_2$ on one register of row $X$ and one register of row $Y$ is bounded by a product, and each factor is a marginal of a single register (\ru{RR3}). Two registers of the same row, $B_1$ and $D_1$, are strongly correlated, because $D_1$ was made from $B_1$. For them we would get a worse bound.

\question{Why does a check with a dropped partner not need the constants $c(T)$ and $c(T^\dagger)$?}{q:dropped}
Go through the three estimates in Section~\ref{ss:oneuse}. In the first one the check is applied before the kept checks, and only the length of the vector after it is used. In the second one it acts on the other side of the cut, and there any contraction is harmless. In the third one it is applied last, and its partner is traced out in the same step. So the partner never appears in a bound after the check.

\question{In the check with two helpers the register $O'$ is carried along. Can it be dropped?}{q:rest}
No. In the first entropy estimate we bound the entropy of \emph{all} outputs of the kept checks together, by the number $\norm{T_R\Pi_R}_2$. If $O'$ were moved to the environment, the check would act across the cut in this estimate, and we would have to pay for it. On the side of the site or on the side of the partner it costs nothing. We put it on the side of the partner: steps (11) and (12) of the proof of Lemma~\ref{l:mediated} use only the eigenvalues of $q$ on $\Uh$. (On the side of the site it would work as well. Then $\Sp{\Vh}$ stands in the place of $\Sp{\Uh}$ in $\delta$ and $\delta'$, and the cost is the same.)

\question{In Section~\ref{s:repeat} only the two sites of $R$ are checked many times. Would it help to repeat the checks of $\Rbar$ as well, or to choose different numbers of repetitions for the two sites of $R$?}{q:tworepetitions}
We know no better inequality of this kind. We do not claim that there is none.

\question{What is the meaning of $M$?}{q:meaningM}
In the proof $M$ is the number of times a check is applied. In the inequality it is a free parameter: each $M$ gives a true inequality for every state. One may choose the best one for the given values of $a$ and $b$, and \eqref{e:formula} says what one gets in this way. It is not known whether $M$ has a meaning for the set of all entropies. If a stronger inequality holds that implies all members, then it has none (Section~\ref{ss:meaning}).

\question{The normalisation factor $\alpha$ of $W$ can be exponentially large. Is this a problem?}{q:alpha}
No. This happens if $\Spc BX<0$. But then $\Tr_BE_{XB}$ is exponentially small, and the product $\alpha^2\Tr_BE_{XB}$ is at most $\one$ (\ru{PR1}). Example~\ref{ex:bell} shows it for a Bell pair.

\question{Why is there no soft cut after the second preparation?}{q:nocut}
The input of the second preparation is $B_1$, and $B_1$ is used afterwards: in its own check, or, in a long row, in the next preparation. So it is not environment. The proof of \ru{CU4} needs that later checks do not touch the input system. (Only after the last preparation of a long row $B_1$ is not used any more. There a soft cut would be allowed. We do not use it.)

\question{Where is the quantum part of the proof?}{q:quantum}
In the environment. Compare the level $h_X$ with the price $\iota_X=\Ipc B{AC}X$ of the same preparation. By \eqref{e:hiota} and the definitions, $h_X-\iota_X=-\Spc B{XDY}-\Ipc X{DY}B$. So the level is larger than the price only if the conditional entropy $\Spc B{XDY}$ is negative. Then $B$ is entangled with the systems $X,D,Y$ together. In the example of the Bell pair $BX$ the level is $1$ and the price is $0$ (Section~\ref{ss:cutexamples}). Berta, Fanizza and Fraser show in Section 6.4 of \cite{BFF} that negative conditional entropies of this kind are essential for their proof: without the contribution of the environment it would give only an inequality that already follows from strong subadditivity and weak monotonicity. See also Section~\ref{ss:classical}.

\question{We use strong subadditivity. Why is the result not just a consequence of strong subadditivity?}{q:ssa}
We use it for states $\xi$ which have more systems than $\psi$ and are obtained from $\psi$ by operations with a small success probability. An inequality for $\xi$ becomes an inequality for $\psi$ only through the estimates of Sections~\ref{s:four}, \ref{s:repeat}, \ref{s:f3} and \ref{s:stronger}. The table $\mathbf f$ of Section~\ref{ss:buildingblocks} shows that the results are not sums of instances of strong subadditivity for $\psi$.

\question{Are the factors in \eqref{F3} to \eqref{F6} the best possible ones?}{q:factors}
The factors $1$ of $\Ip XY$ and of $u$ cannot be lowered (Section~\ref{ss:optimal}). In \eqref{F3}, \eqref{F4} and \eqref{F6} a term with $t$ is needed: if $A$, $C$ and $D$ hold the same random bit and $B$ and $X$ are empty (then $Y$ holds it, too), the left sides are $1$, $\frac12$ and $1$, while $\Ip XY=u=P=0$ and $t=1$. So the factor of $t$ is at least $1$, $\frac12$ and $1$. Whether $P$ is needed there, and whether \eqref{F5} needs $P$ or $t$, we do not know. If a state obeys Ingleton's inequality (Section~\ref{ss:classical}), then $r+s-z\le\Ip XY+u$, and also $2\max\{r,s\}-z\le\Ip XY+u+t$. (For the second one insert $s-r=\Ipc ABC-\Ipc BCA-\Ipc ABD+\Ipc ADB$ and $\Ipc ABC\le\Ipc BDC+\Ipc A{BC}D$ in \eqref{e:ingid}; for $r-s$ take the mirror.) So only a state that violates Ingleton's inequality could show that these terms are needed. The proof loses something in several places. A part of the loss is known exactly (Remarks~\ref{r:rest3} and \ref{r:rest456}).

\question{Do the theorems hold in infinite dimension?}{q:infinite}
We assume finite dimension, because Lemma~\ref{l:typ} uses that the variance of $Z$ is finite. Berta, Fanizza and Fraser \cite[Section 6.3]{BFF} explain how to pass to infinite dimension for a linear inequality with finitely many finite entropies, by restricting the spaces to finite rank. Our inequalities are of this kind, if they are written without $Y$ as in Sections~\ref{ss:writtenfamily}, \ref{ss:writtenfixed} and \ref{ss:gwritten}. We do not repeat the argument here.

\section{Status: what was checked, and what was not}\label{s:status}

\paragraph{Who did what.} The plan of the proofs and many lemmas are due to Berta, Fanizza and Fraser \cite{BFF}; the comparison with random registers is an inequality of Maley \cite{Maley}; the pair check grew out of an operator in \cite{Astra}, and the check with two helpers is a variant of a check in \cite{BFF} (Section~\ref{ss:different}). The other parts were found, and the whole text was written and checked, by AI agents for A.~Milekhin. In the following ``reader'' and ``auditor'' mean such an agent. ``Independent'' means that the agent had not taken part in the work before. The readers and auditors are instances of the same family of models, so they may share errors. As far as we know, no human has checked the whole proof yet.

{\small
\begin{longtable*}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}p{0.69\linewidth}@{}}
\toprule
statement&checks\\\midrule
\endhead
the general theorem (Theorem~\ref{t:general}) for every $M$, and with it \eqref{EM} and \eqref{NM}&found by one agent. Then checked by three independent auditors. One of them derived it from the statement, without having read the proof. One tried to break the proof. One tested the statement for $M=1,2,3$ and $5$ on about $828\,000$ states in all $720$ orders of the systems. They found no error in it\\\addlinespace[4pt]
\eqref{F3} and \eqref{F4}&found by another agent. Then checked by two independent auditors. One of them derived both from the statements, without having read the proof, and the other one tried to break the proof. They found no error in the two bounds\\\addlinespace[4pt]
\eqref{F5} and \eqref{F6}&\eqref{F5} was derived three times, by different agents. \eqref{F6} was found by the first agent; before this text was written, only the identity behind it had been checked by others\\\addlinespace[4pt]
\eqref{G} (Theorem~\ref{t:main4}) and Section~\ref{s:stronger}&added to this text on 4 January 2027, after everything in the following lines. So what is said there about readers and programs does not include it. The second tables in Proposition~\ref{p:tables}~(a), (b) and (d) were checked by hand only. \eqref{G} is inequality (a) of Theorem~A in the companion text \cite{SharperForms}. There it was found in three steps by three agents, first with $3u$ and $4g$, then with $3u$ and $3g$, and at last with $2u$ and $3g$. Its proof was read by several readers, and it was proved in Lean~4, together with the written-out form \eqref{Gout}, with the statement that it implies \eqref{BFF}, and with its part of Proposition~\ref{p:trivial}. The files belong to that text. The check with two helpers (Lemma~\ref{l:mediated}) is taken from there almost word for word. Two things are written in another way here: rule \ru{EX11} is derived from \ru{EX9}, and Proposition~\ref{p:dropped2} takes the place of the master inequality. What is said about \eqref{G} and the tables of Section~\ref{ss:neither} is new, except that $\hat{\mathbf f}$ obeys \eqref{BFF} in every order and violates \eqref{G} by $1$; this is in \cite{SharperForms}, too, also as a formal proof. The agent who coordinated the work wrote these passages and recomputed them. Then five independent readers read them by hand, one part each: (1)~the proof, after a derivation of \eqref{G} of their own; (2)~the comparison with \cite{SharperForms}, with the text of \cite{BFF} and with the description of the Lean files; (3)~all numbers about \eqref{G} and the tables, in all orders of the labels; (4)~the whole text, for sentences that \eqref{G} makes wrong; (5)~the Introduction and the outline alone, from which this reader rebuilt the proof, evaluated the three forms of \eqref{G} on eight states and two of them on all Bell pairs, and looked for a violation. \emph{Result:} no wrong step in the proof and no wrong number. One mathematical sentence of the Introduction was false (that in example 2, too, every entropy in \eqref{Gplain} is $1$). About thirty more sentences in the explanations, in the credits and in the history were corrected, and two gaps in Section~\ref{ss:neither} were closed. After that one more independent reader checked all changed passages by hand and read Section~\ref{s:stronger} once more. This led to about ten small corrections, which the coordinating agent checked\\\addlinespace[4pt]
Theorems~\ref{t:needed} and \ref{t:nolist}&found by the first agent, with a proof by hand for every $m$ and all orders. The argument for the $720$ orders is that of one of the auditors, who had used it for other tables. Before this text was written, three other agents had checked the tables with separate programs, for $m\le4$, $m\le5$ and $m\le8$; the last one is the author of this text\\\addlinespace[4pt]
all results, before the text was written&the author of this text, a further agent, first derived the results from short outlines, and only then read the proofs. This was done for Theorem~\ref{t:general} with every $M$, for the check through a third system, and for \eqref{F3}, \eqref{F4} and \eqref{F5}. All constants agreed. The derivation was not completely blind: besides the outlines the author had read a message with the main idea of the family in a few lines. The tables that work in all orders, and \eqref{F6}, were not derived by the author but taken over and checked\\\addlinespace[4pt]
steps that are new in this text&three steps are simpler than in the first proof: the two estimates with $G_R$ in Section~\ref{s:four} (before, the monotonicity of the relative entropy was used), the most likely class in Section~\ref{ss:class} (before, logarithms of operators), and the proof of Theorem~\ref{t:nolist} (before, extreme rays of a polyhedron). They were checked step by step by the first reader, see below\\\addlinespace[4pt]
the bounds \eqref{e:noRbar} without the costs of $\Rbar$&found by an independent reader of this text (the third one of the five below). For $M=1$ they are older, see Section~\ref{ss:companion}. Derived again by the agent who coordinated the work, and by the author of this text. Proposition~\ref{p:noRbar} was added by the author; the table in its part (c) is from one of the last two readers. Its tables, and those of Section~\ref{ss:meaning}, were also checked with exact integers in all $720$ orders\\\addlinespace[4pt]
the tools, Sections~\ref{s:background} and \ref{s:typical} to \ref{s:across}, and the proof of Lemma~\ref{l:pair}&almost word for word from the companion text \cite{FixedFactors}. They had been read before by several independent readers, in an earlier text and in the companion text, and the lemmas were also proved in Lean~4\\\addlinespace[4pt]
a formal proof: what it contains&written by another agent in the proof assistant Lean~4. For every state of five systems of any finite dimension, and for every pure state of six systems: Theorem~\ref{t:main1} with its written-out forms \eqref{EMout} and Lemma~\ref{l:plain}; the second family \eqref{NM}; Theorem~\ref{t:general} for all partners, both kinds of groups, all companions and every $M$; Theorem~\ref{t:main3} with the written-out forms \eqref{F3out}, \eqref{F3plain} and those of Section~\ref{ss:writtenfixed}; the bounds \eqref{e:excess0intro} and \eqref{e:excessintro}; the formula \eqref{e:formulaintro}. About tables: Theorem~\ref{t:main2}, and Theorems~\ref{t:needed} and \ref{t:nolist} in both versions. Also: Proposition~\ref{p:optimal}; that \eqref{F3} implies the bounds of the companion text \cite{FixedFactors} (Section~\ref{ss:companion}); Proposition~\ref{p:tables} (a), (b), (d) and (e); the table of the $15$ Bell pairs (Section~\ref{ss:bell}); Propositions~\ref{p:trivial} and \ref{p:ingleton}; the values of example 1 and of the mirror image of example 2 ($Y$ is empty, and $X$ holds the bit); strong subadditivity, weak monotonicity and the existence of purifications. Only the three standard axioms of Lean are used. Strong subadditivity and the facts about typical subspaces are taken, with their proofs, from the public repository that also contains \cite{Note220}\\\addlinespace[4pt]
the formal proof: what it does not contain&everything else. In particular: Theorem~\ref{t:main4} and everything that is said about \eqref{G} (for the theorem itself see above); the second tables in Proposition~\ref{p:tables}~(a), (b) and (d); the tables of Section~\ref{ss:neededN}; that the tables $\mathbf t_m$ obey \eqref{F3} to \eqref{F6} and \eqref{BFF} in the other orders (Section~\ref{ss:meaning} and part (c) of Proposition~\ref{p:tables}; only the given order is there, and only without the copies of $[ABCDY]$); that $\hat{\mathbf f}$ obeys the whole family of \cite{BFF}; the statement about \eqref{BFF} in Proposition~\ref{p:trivial}; the bounds \eqref{e:noRbar} (they need rule \ru{CU1}; the formal proof does not use this rule elsewhere, because it works without Lemma~\ref{l:class}) and Proposition~\ref{p:noRbar}; the term with $t$ (Section~\ref{ss:optimal}) and the remark at the end of Section~\ref{ss:excesschoice}; the numerical tests; all statements about the literature\\\addlinespace[4pt]
the formal proof: where it goes another way&the number of copies is fixed and all errors are explicit; the limit is taken only once. Another operator takes the place of the projection $E_{UV}$. The losses of repeated checks are estimated with an inequality for the logarithm, and not with the classes of Section~\ref{ss:class}. Dropped partners are checked with the projection of Lemma~\ref{l:projection}, and not with the direct check. Rows with one more register (Lemma~\ref{l:long}) do not occur; a third system made from the partner takes their place, with the same price and cost. For the $720$ orders the plan with the two numbers $\PhN$ and $\PhE$ is the same, but the finite tables are computed by Lean\\\addlinespace[4pt]
the formal proof: how it was checked&the complete files were checked from an empty folder by the agent who wrote them, and once more by the agent who coordinated the work: everything was compiled again from the sources, Lean's kernel accepts all definitions and theorems, and each theorem has exactly its statement. A second kernel, a program that other people wrote in another language, accepts the main theorems with everything that they use. The coordinating agent wrote Theorems~\ref{t:main1}, \ref{t:main2} and \ref{t:main3}, \eqref{NM}, \eqref{e:excess0intro} and \eqref{e:excessintro} down once more, from the Introduction alone; they follow from the formal theorems. A further agent tested the files. Before it saw them it wrote the theorems in its own words, in three forms with different definitions, one of them with abstract Hilbert spaces; all three follow from the formal theorems. It also built $77$ changed versions of the files (wrong signs, wrong factors, missing conditions); in none of them do the theorems go through. It followed everything that the main theorems use, and found no circle and no gap. It repeated the finite checks with a separate program, for the $720$ orders with $m$ up to $8$ and $M$ up to $14$. Two more kernels accept the main theorems as well: lean4lean, which is modelled on Lean's own kernel, and that of a newer version of Lean. Two of its attacks on the script that checks the files succeeded; the proof was not affected. The script was changed, and now it refuses both\\\addlinespace[4pt]
this text, the proofs&read by an independent reader. This reader first derived Theorem~\ref{t:four}, the family for every $M$, Theorem~\ref{t:main2}, the check through a third system and \eqref{F3} from the statements, the tools and short hints (but did not find \eqref{F5} in this way). Then this reader checked every step of Sections~\ref{s:background} and \ref{s:typical} to \ref{s:fixed456}, and repeated the calculations and the tables with separate programs. No wrong step was found\\\addlinespace[4pt]
this text, the rest&read by a second independent reader, who evaluated all forms of the inequalities on three states with the Introduction alone, rebuilt the proofs with the outline alone, checked Sections~\ref{s:needed}, \ref{ss:neither} and \ref{s:simple} by hand and with separate programs, and compared the statements about other recent works with their texts (not those about \cite{LR}, \cite{Pippenger}, \cite{Schumacher} and \cite{Ingleton} to \cite{Matus}). No error was found in the theorems, the tables and the examples. (For \eqref{F4} and \eqref{F6} one identity was missing in the outline. It was added.)\\\addlinespace[4pt]
corrections&both readers found false or misleading sentences in the explanations. In the proofs they found no wrong step, but two incomplete reasons (Lemmas~\ref{l:size} and \ref{l:class}) and two statements that were not precise (the companions in Theorem~\ref{t:general}, and Lemma~\ref{l:long}). All this was corrected. Then the second reader read all changes, and checked the new formulas with a program, also the bound \eqref{e:excess0intro}, which was added after the first reading; the first reader confirmed this bound, too. No new error was found in a formula or a proof. A few sentences that were not exact were changed after that. These last changes were checked by the author and by the agent who coordinated the work\\\addlinespace[4pt]
this text, five more readers&five further independent readers read the second draft, one part each. They worked by hand. (1)~The abstract, Sections~\ref{s:intro}, \ref{s:howto}, \ref{s:story}, \ref{s:questions} and the outline. This reader evaluated \eqref{E1}, $(\mathrm E_2)$, \eqref{N1} and \eqref{F3} in all forms on five states, derived every coefficient again, rebuilt the proofs from the outline, proved Section~\ref{ss:allorders} and Proposition~\ref{p:tables} again in all orders, and compared Section~\ref{s:intro} with the formal statements. (2)~Sections~\ref{s:across} to \ref{s:four}: every step and the sum of all estimates, and two test states in which $\kappa$ or a cost is not zero. (3)~Section~\ref{s:repeat}: every step, for every division into companions, every group and every $M$. This reader found the bounds \eqref{e:noRbar}. (4)~Sections~\ref{s:needed}, \ref{s:comparison} and \ref{s:simple}: all numbers and all $720$ orders; the statements about \cite{BFF} were compared with its text and its supplement. This reader found the state for the term with $t$ (Section~\ref{ss:optimal}), the table $\mathbf t''_1$ (Section~\ref{ss:neededN}), and that two of the inequalities follow from others. (5)~Sections~\ref{s:third} to \ref{s:fixed456} and the tools that they use: every step; the experiment for \eqref{F3} was carried through for two more Bell pairs. \emph{Result:} no error in a theorem, in a step of a proof or in a printed number. About fifteen sentences in the explanations were false or misleading, among them: that nothing follows from the other inequalities, that it is not known whether the term with $t$ is needed, and when the costs are small. They were corrected. All changes after that were read by the agent who coordinated the work\\\addlinespace[4pt]
this text, the last two readers&two more independent readers read the sixth draft: one all changes since the second draft, and one the title, the abstract, Sections~\ref{s:intro} and \ref{s:comparison} to \ref{s:status} and the description of the formal proof as a whole. They derived the new passages again by hand. No error was found in a theorem, in a step of a proof or in a printed number. About fifteen sentences were corrected, and one table was replaced by a table for every $M$ (Proposition~\ref{p:noRbar}~(c)), which one of these readers had found. These last changes were checked by the author and by the agent who coordinated the work\\\addlinespace[4pt]
statements about tables&Theorems~\ref{t:needed}, \ref{t:nolist} and Proposition~\ref{p:tables} are proved by hand in this text, for all $720$ orders. Three agents have also checked them with separate programs and exact integers, for a range of values of $m$ and $M$. The tables of Sections~\ref{ss:neededN} and \ref{ss:meaning} and of Proposition~\ref{p:noRbar} were checked in the same way by the author. Outside this section only one statement of the text rests on a program: that the inequalities for eight and more systems which are known explicitly give nothing new for five systems (Section~\ref{ss:neither}). The author's programs and their logs are in the folder \texttt{checks} next to the source files of this text\\\addlinespace[4pt]
the numbers in this text&all identities, the exact remainders and all written-out forms were checked by programs with exact fractions, as they are printed, by the author and by the first reader. The formulas that were added later were checked in the same way by the second reader. All values for the examples, the Bell pairs and the tables were computed by programs, for the tables also in all $720$ orders of the labels\\\bottomrule
\end{longtable*}
}

\paragraph{Numerical tests.} \emph{The experiments themselves} were carried out numerically for states for which all typical projections are exact with a single copy: graph states of six qubits. The author did this with $2000$ states each for \eqref{E1}, for \eqref{N1} and for the mixed partners of Section~\ref{ss:excesschoice} (the qubits were distributed over the six systems at random; in $521$ of these $6000$ cases one of the numbers $\kappa$ is not zero), with all $32\,768$ graph states for checks that are applied twice, with $4048$ states for \eqref{F3}, and with $320$, $32$ and $10\,192$ states for the three experiments of Section~\ref{ss:threeexp}. Every bound for the success exponent, for the short vector and for the entropies holds, and every one of them is attained for some states. The first reader made similar tests with other programs, for $600$ graph states (for the experiments of Section~\ref{ss:threeexp} only the success exponents), and also tested the new entropy estimates on $300$ random examples that are not flat. \emph{The inequalities} were evaluated on $200\,000$ states in all $720$ orders of the systems: random states, sparse states, states close to GHZ states, and states of a kind that often violates Ingleton's inequality, with local dimensions two and three. There was no violation. \eqref{G} was not part of these tests. For the companion text \cite{SharperForms} it was evaluated on $576\,768$ states by one agent and on $468\,768$ states by another one, without a violation.

These tests are a check against errors, not a proof. And they say nothing about the factors of $a$, $b$, $c$ and $a'$: no test state violated the stronger inequalities that one gets if the costs are left out. For graph states this is clear in advance, because only states that violate Ingleton's inequality could violate them (Section~\ref{ss:classical}). Of the $200\,000$ states $12\,414$ violate Ingleton's inequality in at least one of the $720$ orders. An optimiser that looked for a violation of the stronger inequalities, in $960$ runs, did not find one either. (Such a search can miss a violation.)

\paragraph{Open points.}
\begin{itemize}
\item No referee has seen the results.
\item The formal proof does not contain everything (see the table).
\item We do not know whether the terms with the costs are necessary, whether $P$ is necessary in the other inequalities than \eqref{NM}, whether \eqref{F5}, \eqref{G}, \eqref{e:excess0intro} and \eqref{e:excessintro} need a term with $t$, and whether \eqref{G} needs the term with $g$. And we do not know the best factors (Section~\ref{ss:open}, question~\ref{q:factors}).
\item The search of public sources (Section~\ref{ss:open}) was made before the results of Theorems~\ref{t:main1} to \ref{t:main3} were found. It looked for \eqref{G} in an earlier form with larger factors. A search cannot exclude an earlier source.
\end{itemize}

\section*{Acknowledgement}
We would like to thank AI For Science Grant from Anthropic which made this work possible.
This material is based upon work supported by the U.S. National Science Foundation under Grant No. 2610025. We thank the University of Kentucky Center for Computational Sciences and Information Technology Services Research Computing for their support and use of the Morgan and Lipscomb Compute Clusters and associated research computing resources.

\end{document}